%% file: paper.tex
\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{07654e6e0fb1fe09365571f003cbaa5793bcdecd4482f03880a5ccede71bbe09}
\newcommand{\lowerresult}{R0100}
\newcommand{\lowerbatch}{B0044}
\newcommand{\lowerrev}{ac5be2873f928d97c54b94723df7fa4f029a019b5e92351713026851b7c42c1b}
\newcommand{\fixedbatch}{B0050}
\newcommand{\fixedrev}{0f42f19b47463ec5cc127d0672321e734f7e8accfb0a0d124fc4fefc661592bc}

\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\dfc}{def}
\DeclareMathOperator{\Img}{im}
\DeclareMathOperator{\Endo}{End}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\lc}{lc}
\DeclareMathOperator{\rank}{rank}
\newcommand{\cP}{\mathcal P}
\newcommand{\cM}{\mathcal M}
\newcommand{\cL}{\mathcal L}
\newcommand{\cV}{\mathcal V}
\newcommand{\cY}{\mathcal Y}
\newcommand{\Sf}{\mathfrak S}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\lw}{\lim\nolimits_\omega}

\title{Almost commuting pairs of matrices are close in rank to commuting pairs}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Almost commuting pairs of matrices}

\hypersetup{
  pdftitle={Almost commuting pairs of matrices are close in rank to commuting pairs},
  pdfauthor={Yifeng Li},
  pdfsubject={For every epsilon > 0 there is delta > 0 such that for every field k, every n and all n x n matrices A, B over k with rank(AB - BA) < delta n there are commuting n x n matrices A', B' over k with rank(A - A') < epsilon n and rank(B - B') < epsilon n, where A' is invertible whenever A is and B' is invertible whenever B is. This answers Arzhantseva's question for two matrices. Explicit pairs A, B of size 2m\textasciicircum 2 whose commutators have rank 2 and rank 1 satisfy rank(A - A') + rank(B - B') >= m and >= m/2, respectively, for all commuting A', B' of the same size, and every delta that has the above property for some epsilon <= 1/64 is less than 19 epsilon\textasciicircum 2. If only B may be changed, some B' commuting with A has rank(B - B') <= binomial(q+1, 2) rank(AB - BA), where q is the degree of the minimal polynomial of A, and B' can be taken invertible with binomial(q+2, 3) in place of binomial(q+1, 2) when B is invertible; explicit pairs of size 4m with commutator of rank 4, in which each matrix has rank distance at least m from every matrix commuting with the other, show that for epsilon <= 1/4 no delta > 0 works when only one matrix may be changed.},
  pdfkeywords={almost commuting matrices, rank metric, stability, linear sofic approximations, ultrafilters, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
We prove that for every $\varepsilon>0$ there is $\delta>0$ such that for every field $k$, every $n$
and all $n\times n$ matrices $A,B$ over $k$ with $\rank(AB-BA)<\delta n$ there are $n\times n$
matrices $A',B'$ over $k$ with $A'B'=B'A'$, $\rank(A-A')<\varepsilon n$ and
$\rank(B-B')<\varepsilon n$, where $A'$ is invertible whenever $A$ is and $B'$ is invertible whenever
$B$ is. The number $\delta$ depends only on $\varepsilon$, not on the field or on $n$. This answers
Arzhantseva's question for two matrices, and shows that $\mathbb Z^2$, the polynomial algebra
$F[x,y]$ and the Laurent polynomial algebra $F[x^{\pm1},y^{\pm1}]$ are rank-stable over every field
$F$, with exact solutions of the same size. The proof splits the space along the kernels of the
powers of a polynomial in the two matrices of nearly maximal kernel density, uses cyclic shifts on
vectors with independent images where no polynomial of bounded degree has a large kernel, and treats
polynomial relations by induction on their irreducible factors through finite-dimensional quotients
of polynomial algebras. Explicit pairs $A,B$ of size $2m^2$ whose commutators
have rank $2$ and rank $1$ satisfy $\rank(A-A')+\rank(B-B')\ge m$ and $\ge m/2$, respectively, for
all commuting $A',B'$ of the same size, and every $\delta$ that has the above property for some
$\varepsilon\le1/64$ is less than $19\varepsilon^2$. If only $B$ may be changed, some $B'$ commuting
with $A$ has $\rank(B-B')\le\binom{q+1}2\rank(AB-BA)$, where $q$ is the degree of the minimal
polynomial of $A$, and $B'$ can be taken invertible with $\binom{q+2}3$ in place of $\binom{q+1}2$
when $B$ is invertible; explicit pairs of size $4m$ with commutator of rank $4$, in which each matrix
has rank distance at least $m$ from every matrix commuting with the other, show that for
$\varepsilon\le1/4$ no $\delta>0$ works when only one matrix may be changed. The theorem, its proof,
the consequences and the results with one matrix fixed are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\input{sections/intro}

\section{Consequences}\label{sec:consequences}

\input{sections/consequences}

\section{One matrix fixed}\label{sec:fixed}

\input{sections/fixed}

\section{Ranks, almost invariant subspaces and block sums}\label{sec:prelim}

\input{sections/prelim}

\section{Ordered evaluation of polynomials in two variables}\label{sec:eval}

\input{sections/eval}

\section{Vectors with independent images}\label{sec:indep}

\input{sections/indep}

\section{Polynomials in two variables}\label{sec:poly}

\input{sections/poly}

\section{Sequences along an ultrafilter}\label{sec:seq}

\input{sections/seq}

\section{Kernels of powers and the choice of polynomials}\label{sec:fitting}

\input{sections/fitting}

\section{Pairs without relations of bounded degree}\label{sec:free}

\input{sections/free}

\section{A relation in each of two coordinates}\label{sec:finite}

\input{sections/finite}

\section{One monic irreducible relation}\label{sec:monic}

\input{sections/curve}

\section{Polynomial relations}\label{sec:relation}

\input{sections/relation}

\section{Proof of the main theorem}\label{sec:main}

\input{sections/main}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them.
For \cref{sec:intro} and \cref{sec:prelim} to \cref{sec:main} these are declarations of batch
\texttt{B0038} of \cite{clarelab2026math} at commit \texttt{\rev}; a path such as
\texttt{B0038/Main.lean} denotes the file \texttt{batches/B0038/B0038/Main.lean}, and the names are
relative to the namespace \texttt{B0038}. For \cref{sec:consequences} they are declarations of the
Lake project \texttt{papers/P0010/lean} of \cite{li2026math}; the path
\texttt{P0010/Consequences.lean} denotes the file \texttt{papers/P0010/lean/P0010/Consequences.lean},
and the names are relative to the namespace \texttt{P0010}; \path{thm_main_complex} in the row of
\cref{thm:main} is also a declaration of this file. For \cref{prop:delta}, \cref{cor:delta} and the
lemmas in the proof of \cref{prop:delta} they are also declarations of batch \texttt{\lowerbatch} of \cite{clarelab2026math} at
commit \texttt{\lowerrev}; a path such as \texttt{B0044/Main.lean} denotes the file
\texttt{batches/B0044/B0044/Main.lean}, and the names are relative to the namespace
\texttt{B0044}. For the numbered statements of \cref{sec:fixed} other than
\cref{cor:fixed-bounded,cor:regimes} they are declarations of batch \texttt{\fixedbatch} of
\cite{clarelab2026math} at commit \texttt{\fixedrev}; a path such as \texttt{B0050/Main.lean} denotes
the file \texttt{batches/B0050/B0050/Main.lean}, and the names are relative to the namespace
\texttt{B0050}. For \cref{thm:fixed,prop:fixed-unstable,cor:fixed-degree} they are also, and for
\cref{cor:fixed-bounded,cor:regimes} they are, declarations of \texttt{P0010/OneSided.lean}, which
denotes the file \texttt{papers/P0010/lean/P0010/OneSided.lean}, and the names are relative to the
namespace \texttt{P0010}.

\input{leanmap}

\end{document}

%% file: sections/intro.tex
The question whether two matrices that almost commute are close to two matrices that commute,
independently of the size of the matrices, has been studied for several norms and several classes of
matrices; Arzhantseva traces the topic back to von Neumann (1929) and notes that the answers depend on
the type of matrices, the norm and the underlying field \cite[p.~1035]{Arzhantseva2024OWRQuestions}.
As Ioana states, the question was posed by Rosenthal \cite{Rosenthal1969} for the normalised
Hilbert--Schmidt norm and by Halmos \cite{Halmos1976} for the operator norm
\cite[p.~4027]{Ioana2025}. In the operator norm, Lin's theorem \cite{Lin1997}, in the form stated by
Hastings \cite[p.~1]{Hastings2009}, says that for every $\varepsilon>0$ there is $\delta>0$ such that
self-adjoint matrices $A,B$ of norm at most $1$ with $\|AB-BA\|\le\delta$ are within $\varepsilon$ of
commuting matrices, whatever their size. For unitary matrices the answer in the operator norm is
negative: Voiculescu gives unitaries $U_n,V_n$ with $\|U_nV_n-V_nU_n\|\to0$ that admit no commuting
unitaries $U_n',V_n'$ with $\|U_n-U_n'\|+\|V_n-V_n'\|\to0$ \cite[Proposition]{Voiculescu1983}.
Exel and Loring show that Voiculescu's unitaries $\Omega_n,S_n$ have no commuting approximants of any
kind: for $n\ge7$ and all commuting complex $n\times n$ matrices $X,Y$ one has
$\max\{\|X-\Omega_n\|,\|Y-S_n\|\}\ge\sqrt{2-|1-\omega_n|}-1$, where $\omega_n=e^{2\pi i/n}$
\cite[Theorem]{ExelLoring1989}; Elek and Grabowski also note that the example works when the
commuting approximants are not required to be unitary \cite[pp.~1059--1060]{ElekGrabowski2021}. For general matrices the answer in the
operator norm is negative by a result of Choi \cite{Choi1988}, as Ioana records \cite[p.~4027]{Ioana2025}.

In the normalised Hilbert--Schmidt norm, Hadwin and Li prove a version of Lin's theorem for tuples
of contractions whose commutators and self-commutators are small in the trace norms $\|\cdot\|_p$,
which are then close to commuting normal contractions \cite[Theorem~4.2]{HadwinLi2009}. Ioana
constructs contractions $A_n,B_n\in M_{d_n}(\mathbb C)$ for which $A_nB_n-B_nA_n$ and
$A_nB_n^*-B_n^*A_n$ tend to zero in the normalised Hilbert--Schmidt norm, while
$\inf_n(\|A_n-A_n'\|_2+\|B_n-B_n'\|_2)>0$ for all matrices $A_n',B_n'$ satisfying both
$A_n'B_n'=B_n'A_n'$ and $A_n'B_n'^*=B_n'^*A_n'$ \cite[Theorem~A]{Ioana2025}. For
permutations with the normalised Hamming distance, Arzhantseva and P\u{a}unescu prove that almost
commuting permutations are close to commuting permutations: for every $\varepsilon>0$ there is
$\delta>0$ such that any two permutations $p_1,p_2$ of a finite set whose commutator
$p_1p_2p_1^{-1}p_2^{-1}$ moves fewer than a proportion $\delta$ of the points are within normalised
Hamming distance $\varepsilon$ of two commuting permutations. For each fixed finite number of
permutations the analogous assertion holds, with $\delta$ allowed to depend on their number
\cite[Definition~3.2 and Corollary~6.5]{ArzhantsevaPaunescu2015}.

This paper concerns the rank metric. For a field $k$ and $A,B\in M_n(k)$ the normalised rank
distance is $\rank(A-B)/n$. Arzhantseva and P\u{a}unescu define the normalised rank metric on
$M_n(F)$ for an arbitrary field $F$; they define linear sofic groups through metric ultraproducts of
the groups $\mathrm{GL}_{n_k}(\mathbb C)$, and linear sofic algebras over $F$ through ultraproducts of
the algebras $M_{n_k}(F)$ \cite[Notation~2.1, Observation~2.4 and Definitions~4.1
and~4.2]{ArzhantsevaPaunescu2017}. In the rank metric, two matrices almost commute if
$\rank(AB-BA)$ is small compared with $n$, and they are close to $A',B'$ if $\rank(A-A')$ and
$\rank(B-B')$ are small compared with $n$. We prove the following theorem.

\begin{theorem}\label{thm:main}
For every real number $\varepsilon>0$ there is a real number $\delta>0$ such that for every field
$k$, every $n\in\mathbb N$ and all $A,B\in M_n(k)$ with $\rank(AB-BA)<\delta n$ there are
$A',B'\in M_n(k)$ with $A'B'=B'A'$, $\rank(A-A')<\varepsilon n$ and $\rank(B-B')<\varepsilon n$,
such that $A'$ is invertible if $A$ is invertible and $B'$ is invertible if $B$ is invertible.
\end{theorem}

The number $\delta$ depends only on $\varepsilon$; it does not depend on the field $k$ or on $n$.
The proof is by compactness and gives no explicit positive lower bound for a $\delta$ that has the
property of \cref{thm:main} for a given $\varepsilon$. In the other direction, every such $\delta$ is
less than $19\varepsilon^2$ when $\varepsilon\le1/64$ (\cref{cor:delta}). When only one of the two
matrices may be changed, no such $\delta$ exists for $\varepsilon\le1/4$, over any field
(\cref{prop:fixed-unstable}); with $A$ fixed, $B$ is within rank distance
$\binom{q+1}2\rank(AB-BA)$ of a matrix commuting with $A$, $q$ the degree of the minimal polynomial
of $A$ (\cref{thm:fixed}).

\subsection{Earlier results in the rank metric}

Elek and Grabowski proved the rank-metric statement over the complex numbers for tuples of matrices
that are closed under taking adjoints and almost commute in the rank metric
\cite[Theorem~6]{ElekGrabowski2021}; for two matrices this covers pairs $A,B$ such that $A$, $B$,
$A^*$ and $B^*$ pairwise almost commute, in particular pairs in which each of $A$ and $B$ is unitary
or self-adjoint \cite[Theorem~1]{ElekGrabowski2021}. They remark, without proof, that with more
effort their argument could also handle tuples of normal matrices with spectrum contained in the
union of the real line and the unit circle \cite[Remark~8]{ElekGrabowski2021}. Their theorems state commuting outputs. Their
Remarks~3, item~3, states that Theorem~1 implies that $\mathbb Z^k$ is stable with respect to the
rank metric as defined there, that is, for unitary inputs and invertible outputs of a possibly
different size compared after extension by zeros \cite[Remarks~3, item~3]{ElekGrabowski2021}. We
read the tolerances in the order of their Theorem~1. The definition immediately preceding the
remarks quantifies the defect tolerance $\delta$ before the conclusion tolerance $\varepsilon$
\cite[the definition before Remarks~3]{ElekGrabowski2021}. In their proof the commuting tuple is obtained from Lemma~17 of
their paper, applied in the proof of Theorem~6, as a simultaneously diagonalisable tuple of matrices
of the same size \cite[Lemma~17 and p.~1080]{ElekGrabowski2021}. In such a pair $A',B'$, replacing the
eigenvalue $0$ by $1$, in $A'$ when $A$ is invertible and in $B'$ when $B$ is invertible, keeps the
pair commuting, makes it invertible where required and at most doubles the rank distance
(\cref{lem:eigenvalue}). Their proof thus already
yields approximations of the same size with the required invertibility for the matrices they
consider. It covers most of the space by a direct sum of subspaces spanned by words of bounded length
in the matrices applied to a root vector, each identified with the polynomials of bounded degree
modulo an ideal with no nilpotents of that degree, and replaces the matrices on each of them by
simultaneously diagonalisable maps that agree with multiplication by the variables below the top
degree \cite[Corollary~16 and Lemma~17]{ElekGrabowski2021}; closedness under adjoints is used, as
they explain, to exclude these nilpotents and to make the direct sum large by an orthogonality
argument \cite[Section~2 and Lemmas~23--25]{ElekGrabowski2021}. In their Remark~2, Elek and
Grabowski write that they do not know whether the commuting matrices can be taken of the same type as
the given ones, for example unitary when the given ones are unitary, that they expect Theorem~1 to
remain true for arbitrary normal invertible matrices, and that a counterexample for arbitrary
invertible matrices would be of interest \cite[Remark~2]{ElekGrabowski2021}. Relative to their
results, \cref{thm:main} holds over every field, removes the closedness under adjoints and the
spectral conditions for pairs, and has $\delta$ independent of the field.

Bauer, Blachar and Greenfeld prove that every finite-dimensional algebra over a field is rank-stable
\cite[Theorem~5.1]{BauerBlacharGreenfeld2025}. For two matrices over a fixed field this covers pairs
$A,B$ with $f(A)=0$ and $g(B)=0$ for fixed nonzero polynomials $f$ and $g$, with $\delta$ depending on
$f$ and $g$, and with $A'$ and $B'$ satisfying $f(A')=0$ and $g(B')=0$, of a possibly different size
and compared after extension by zeros \cite[Definition~1.1 and Theorem~5.1]{BauerBlacharGreenfeld2025}.
Bachner proves, for a field $K$ and an amenable group $\Gamma$ whose group algebra $K\Gamma$ has no
zero divisors, that $K\Gamma$ is weakly stable if and only if $\Gamma$ is residually finite
\cite[Theorem~6.4(2)]{Bachner2026LinearSofic}. For $\Gamma=\mathbb Z^2$, weak stability of
$K\Gamma$ concerns, over a fixed field, the images of the two generators under linear maps from the
group algebra that are almost
multiplicative on a large subspace and give every nonzero element of bounded degree almost full rank
\cite[Definitions~3.2 and~6.2 and Remark~6.1]{Bachner2026LinearSofic}. For
permutation matrices, the theorem of Arzhantseva and P\u{a}unescu quoted above gives commuting
permutation matrices, since over every field the normalised rank distance of the permutation matrix
of a permutation from the identity is at most the normalised Hamming distance of the permutation from
the identity and at least half of it \cite[p.~847]{ArzhantsevaCherix2024}.

With one matrix fixed, Glebsky and Rivera prove over the complex numbers that for every $n\ge4$ and
every $A\in M_n(\mathbb C)$ with simple spectrum there is $X\in M_n(\mathbb C)$ with
$d_r(AX,XA)<2/n$ and $d_r(B,X)\ge1/2$ for every matrix $B$ commuting with $A$, where
$d_r(P,Q)=\rank(P-Q)/n$ is the normalised rank distance \cite[Theorem~8]{GlebskyRivera2008}. Wright
gives, over every field with at least $2k$ distinct nonzero elements, pairs of size $2k$ with
$\rank(AB-BA)=1$ in which every $B'$ commuting with $A$ has $\rank(B-B')\ge k$, and notes that in
the same example a change of $A$ of rank one makes it commute with $B$ \cite{WrightC80}. Wright
states, for invertible $A,B$ over an arbitrary field such that the minimal polynomial of $A$ has
degree $q$ and is a product of pairwise distinct irreducible polynomials, separable or not, that some
invertible $B'$ of the same size commutes with $A$ itself and satisfies
$\rank(B-B')\le\lfloor q\rank(AB-BA)/2\rfloor$, and that for even $q$ the factor $q/2$ is in general
best possible with $A$ fixed, by the example above \cite{WrightC82,WrightC80}. \Cref{thm:fixed} has
no hypothesis on the minimal polynomial and none on $A$, with the factors $\binom{q+1}2$ and, for
invertible $B$ and $B'$, $\binom{q+2}3$ in place of $q/2$; \cref{prop:fixed-unstable} gives pairs over
every field in which each of the two matrices is at rank distance at least a quarter of the size from
every matrix commuting with the other.

Glebsky and Rivera posed the problem in the rank metric in 2008, over the complex numbers. They
describe the similar problem for pairs of almost commuting matrices as open \enquote{as far as we
know}, and state it with $d_r$ the normalised rank distance: whether for every $\varepsilon>0$ there is $\delta>0$, independent of the size of the
matrices, such that for all $A,B$ with $d_r(AB,BA)<\varepsilon$ there are $\tilde A,\tilde B$ with
$\tilde A\tilde B=\tilde B\tilde A$, $d_r(\tilde A,A)<\delta$ and $d_r(\tilde B,B)<\delta$
\cite[Section~1]{GlebskyRivera2008}. In this sentence $\varepsilon$ and $\delta$ have the roles
opposite to those in \cref{thm:main}; read with the roles exchanged, the problem is answered by
\cref{thm:main} for $k=\mathbb C$. Arzhantseva asked in the open problem session of an Oberwolfach mini-workshop: \enquote{Are almost
commuting invertible matrices close to commuting invertible matrices in the normalised rank metric?}
\cite[Question~2, p.~1035]{Arzhantseva2024OWRQuestions}. The sentence after the question credits Elek
and Grabowski with a partial positive answer over $\mathbb C$. \Cref{thm:main} answers this question
for two matrices, over every field and with $\delta$ independent of the field and of the size
(\cref{cor:question}).

Several sources record the question in the rank metric as open. Bauer, Blachar and Greenfeld write that whether
$\mathbb Z^k$ is rank-stable without any spectral restrictions on the matrices remains open, with a
reference to Remark~2 of Elek and Grabowski \cite[Section~1.1, p.~3]{BauerBlacharGreenfeld2025}.
Arzhantseva and Cherix write that the $\mathcal F^{\mathrm{lin}}$-stability of virtually abelian
groups remains unknown, with a reference to Elek and Grabowski for a partial result
\cite[p.~873]{ArzhantsevaCherix2024}. Bachner writes that, for flexible $\mathbb C$-stability of finite-dimensional complex Lie
algebras, the abelian case is open and is equivalent to pointwise stability of $\mathbb Z^k$ as in
Elek and Grabowski \cite[Section~1, p.~4]{Bachner2026Uniform}. Mallahi-Karai and Mohammadi
Yekta credit Elek and Grabowski with some progress towards proving the stability of $\mathbb Z^2$ in
linear sofic approximation \cite[Section~6, p.~19]{MallahiKaraiMohammadiYekta2025}.

\Cref{sec:consequences} states four consequences of \cref{thm:main}: the answer to Arzhantseva's
question for two matrices (\cref{cor:question}), the stability of $\mathbb Z^2$ over every field in
the senses of Bachner, of Bauer, Blachar and Greenfeld, and of Arzhantseva and Cherix
(\cref{cor:z2}), the corresponding statements for $F[x,y]$ and for the two-dimensional abelian
Lie algebra (\cref{cor:poly}), and the rank-stability of the Laurent polynomial algebra
$F[x^{\pm1},y^{\pm1}]$ (\cref{cor:laurent}). In each of them $\delta$ depends only on $\varepsilon$,
and the exact solutions have the size of the given matrices. It also gives explicit pairs of size
$2m^2$ whose commutators have rank $2$ and rank $1$ and for which $\rank(A-A')+\rank(B-B')$ is at least $m$ and at least $m/2$ for every
commuting pair $A',B'$ of the same size; hence every $\delta$ that has the property of
\cref{thm:main} for some $\varepsilon\le1/64$ is less than $19\varepsilon^2$
(\cref{prop:delta,cor:delta}); an earlier example of this kind, with $\rank(AB-BA)\le3$, is stated
by SauersML \cite{SauersML2026}. \Cref{sec:fixed} treats the case in which one matrix stays fixed: the bound in terms of the degree
of the minimal polynomial (\cref{thm:fixed}), which gives a $\delta$ when this degree is bounded
(\cref{cor:fixed-bounded}), and pairs over every field in which each matrix is at rank distance at
least a quarter of the size from every matrix commuting with the other, so that for
$\varepsilon\le1/4$ no $\delta>0$ works when only one matrix may be changed
(\cref{prop:fixed-unstable}); \cref{cor:regimes} compares the two regimes.

\subsection{The proof}

We argue by contradiction. If \cref{thm:main} fails for some $\varepsilon$, then for every $i$ there
are a field $k_i$ and matrices $A_i,B_i\in M_{n_i}(k_i)$ with $\rank(A_iB_i-B_iA_i)<n_i/(i+1)$ for
which no pair $A',B'$ as in the theorem exists. The fields are kept separate: no ultraproduct of fields is
formed. Instead we fix a non-principal ultrafilter $\omega$ on $\mathbb N$ and work with limits along
$\omega$ of bounded real sequences, such as $\lim_{i\to\omega}\dim\ker A_i/n_i$. A setting
(\cref{def:setting}) consists of the fields $k_i$, the numbers $n_i$, the ultrafilter $\omega$ and two
propositions $\alpha$ and $\beta$, which in the proof of \cref{thm:main} record whether $A_i$,
respectively $B_i$, is invertible for $\omega$-almost all $i$. A system over a setting
(\cref{def:system}) is a sequence of pairs of endomorphisms whose commutators have negligible rank, a
sequence $e$ being negligible if for every $\varepsilon>0$ we have $e_i\le\varepsilon n_i$ for
$\omega$-almost all $i$. The system is admissible if the kernels of the $A_i$ have negligible dimension
when $\alpha$ holds and those of the $B_i$ when $\beta$ holds, and it is approximable if for every
$\tau>0$, for $\omega$-almost all $i$, there are commuting $A',B'$ with $\rk(A_i-A')\le\tau n_i$ and
$\rk(B_i-B')\le\tau n_i$, invertible when $\alpha$, respectively $\beta$, holds
(\cref{def:admissible,def:approx}). The sequence statement \cref{thm:seq} says that every admissible
system is approximable, and \cref{thm:main} follows from it at one index $i$. The ultrafilter gives
the dichotomy used for invertibility: if $\alpha$ fails, then $A_i$ is not invertible for
$\omega$-almost all $i$. All estimates for single pairs hold over every field with constants that
depend only on the integer parameters written in them, so $\delta$ does not depend on the field.

Polynomials in two variables are evaluated at a pair $F,G$ of endomorphisms in a fixed order, with
the powers of $F$ to the left (\cref{def:eval}); for almost commuting $F,G$ the evaluation is almost
multiplicative. For the proof of \cref{thm:seq} we choose a sequence of polynomials $f=(f_i)$ of
bounded degree for which the kernel density $\lambda_S(f)=\lim_{i\to\omega}\dim\ker
f_i(A_i;B_i)/n_i$ is within a small margin of its supremum. With $Q_i=f_i(A_i;B_i)$, the space $X_i$
splits, up to a subspace of small dimension and with subspaces of negligible defect under $A_i$ and
$B_i$, into a part $V_i$ meeting $\ker Q_i^J$ trivially and the kernel $Z_i=\ker Q_i^J$ of a power
(\cref{prop:fitting}). By the choice of $f$, no sequence of polynomials has a kernel of large density
on $V_i$ (\cref{prop:selection}). On $Z_i$ the compression of $f_i(A_i;B_i)^J$ vanishes, and the
evaluation of $f_i^J$ at the compressed pair has negligible rank. The commuting
approximations on the two parts are combined by block sums (\cref{prop:blocksum-approx}).

On a pair without relations of bounded degree, $\dim\ker\sum_{a,b<L}c(a,b)A^aB^b$ is small for every
nonzero coefficient array $c$. On a subspace of small codimension on which $BA^aB^b=A^aB^{b+1}$ for
$a,b$ below $L$, we choose vectors $v_l$ such that the vectors $A^aB^bv_l$ with $a,b<L$ are linearly
independent (\cref{lem:indep,lem:indep-many}), and replace $A$ and $B$ on their span by the cyclic
shifts of the indices $a$ and $b$ and by the identity on a complement (\cref{lem:rotation}). This
gives commuting invertible endomorphisms whose rank error in each coordinate is at most
$\dim V/L+\kappa+L^2+L^3\rk[A,B]$, where $\kappa$ bounds the kernel dimensions of the nonzero
evaluations of degree less than $L$ in each variable (\cref{prop:free-core,prop:free}).
The choice of vectors with independent images (\cref{lem:indep}, \cref{lem:indep-many}(b)) adapts the
linear tiling by root vectors of Theorem~2.2 and Lemmas~4.1 and~4.2 of Bachner
\cite{Bachner2026LinearSofic}. Theorem~2.2 there is a theorem on locally linearly dependent
operators, which Bachner attributes to Aupetit \cite[p.~87]{Aupetit1991} for $\mathbb C$, to
Bre\v{s}ar and \v{S}emrl \cite{BresarSemrl1999} for infinite fields and to Meshulam and \v{S}emrl
\cite{MeshulamSemrl2002} for all fields, and the case used here is its contrapositive for
finite-dimensional spaces, which we prove to keep the paper self-contained; the passage to a quotient
is the argument of his Lemma~4.1. The same greedy choice is used layer by layer in
\cref{sec:monic}. For these rectangular polynomial tiles we complete the two shifts periodically
(\cref{lem:rotation}), obtaining an explicit commuting invertible pair with a controlled boundary
error (\cref{prop:free-core}).

Polynomial relations are treated by induction on $\nu(q)=\deg_yq+\deg_xq$, splitting off one
irreducible factor $p$ at a time along the kernels of the powers of $p(A_i;B_i)$
(\cref{prop:induction,prop:relation}). For one irreducible relation $p$ with $p(A;B)^J$ of small rank,
we apply the substitution $x\mapsto x+y^D$ with $D$ larger than a common bound for the degrees of $p$ in the two variables; after
multiplication by a nonzero scalar the transformed polynomial is monic in $y$ (\cref{lem:lead}), and
the rank of the difference between the two corresponding evaluations, before this scalar
normalisation, is bounded by a constant depending on the degrees times $\rk[A,B]$
(\cref{lem:subst-eval}); we obtain a monic irreducible $P$ with $P(A-B^D;B)^J$ of small rank. If
invertibility of $A$ is required and $p$ divides $x$, or invertibility of $B$ is required and $p$
divides $y$, the whole space has negligible dimension (\cref{lem:degenerate}). Otherwise we split once
more, now along the kernels of the powers of $g_i(A_i-B_i^D)$ for a sequence $g$ of polynomials in one
variable of nearly maximal kernel density, and there are two cases. On the part where no polynomial
in $A-B^D$ alone has a large kernel, we find vectors $v_l$ in the kernels of the powers of
$E=P(A-B^D;B)$ such that the vectors $(A-B^D)^aB^bE^cv_l$ are linearly independent and behave as a
basis of a direct sum of quotient algebras $\cM(G,P,j)=(k[x]/(G))[y]/(\bar P^{\,j})$; multiplication by
the classes of $x$ and $y$ gives the commuting pair, and the polynomial $G$ is chosen by resultants
to make each of the classes whose invertibility is required a unit (\cref{sec:monic}). On the kernel
summand we first correct the first compressed matrix by a map of negligible rank so that the sheared
coordinate $\bar A_i-((B_i)_{Z_i})^D$ of the corrected pair is annihilated by $g_i^h$, with $g_i$
made monic, an exact relation in one variable. The resulting pair is an
approximate representation of the finite-dimensional algebra $\cM(g^h,P,J)$; on a subspace of small codimension it is an exact representation
(\cref{prop:exact-rep}), and on a further subspace the elements acting as $A$ and $B$ act invertibly
when required (\cref{lem:invertible-part}, \cref{sec:finite}).

Four obstacles determine this structure. The cyclic construction requires many vectors $v$ whose
rectangular families of images $A^aB^bv$ with $a,b<L$ are jointly linearly independent. Every vector
in the kernel of $p(A;B)$, for a nonzero polynomial $p$ of degree less than $L$ in each variable,
fails individually as such a vector. Our sufficient criterion for obtaining enough independent
families is a uniform upper bound for these kernel dimensions, and a large kernel can make the
estimate of \cref{prop:free-core} ineffective. Choosing $f$ with
kernel density within a small margin $\eta$ of the supremum removes this obstruction from $V_i$: the
kernel of a product $f_ig_i$ contains, up to a negligible error, the kernel of $Q_i$ together with
the kernel of $g_i(A_i;B_i)$ on $V_i$, these two meet in $0$, and a kernel of density at least $\eta$
on $V_i$ would make the kernel density of $fg$ exceed the supremum (\cref{prop:selection}).
On $Z_i$ a power of $f$ is a relation, and after the induction on the irreducible factors and the
substitution the relation is a power $P^J$ of a polynomial $P$ that is monic in $y$. Modulo $P^j$
every polynomial reduces to one of degree less than $j\deg_yP$ in $y$ with coefficients in $k[x]$,
and the relation gives no bound in $x$. A second polynomial $G$ in $x$ alone is needed: a polynomial
$g^h$ with $g_i^h(A_i-B_i^D)=0$ where one exists, which leads to the finite-dimensional algebra
$\cM(g^h,P,J)$, and otherwise an auxiliary $G$ of large degree, whose reduction affects few basis
vectors. In both cases the model is $(k[x]/(G))[y]/(\bar P^{\,j})$, a quotient of a polynomial
algebra in one variable extended by $y$. Finally, $E=P(A-B^D;B)$ has a $J$-th power of small rank,
but $E$ itself need not have small rank. The vectors are therefore chosen layer by layer, for
$j=J,J-1,\dots,1$: a vector $v_l$ of layer $j$ lies in $\ker E^j$, its top vector $E^{j-1}v_l$ lies in
$E^{j-1}(\ker E^j)$, and it carries the vectors $(A-B^D)^aB^bE^cv_l$ with $c<j$, in the place of the
basis elements $\bar x^a\bar y^b\bar P^{\,c}$ of $\cM(G,P,j)$; the linear independence of all these
vectors follows from that of the vectors with $c=j-1$ (\cref{lem:family,lem:blocks-indep}).

\Cref{sec:consequences} derives the consequences and proves the upper bounds on $\delta$.
\Cref{sec:fixed} proves \cref{thm:fixed} by primary cyclic decompositions of the space under $A$
and \cref{prop:fixed-unstable} by explicit block matrices built from a cyclic shift and a unipotent
matrix.
\Cref{sec:prelim} collects the linear algebra of
ranks, defects, compressions and block sums, \cref{sec:eval} the ordered evaluation of polynomials in
two variables, \cref{sec:indep} the choice of vectors with independent images, and \cref{sec:poly} the
substitution $x\mapsto x+y^D$, resultants and the quotient algebras. \Cref{sec:seq} introduces
settings and systems, \cref{sec:fitting} the splitting along the kernels of powers and the choice of
polynomials. \Cref{sec:free,sec:finite,sec:monic} treat pairs without relations of bounded degree, a
relation in each of two coordinates and one monic irreducible relation, \cref{sec:relation} polynomial
relations, and \cref{sec:main} proves \cref{thm:seq,thm:main}.

\Cref{thm:main} and the statements of
\cref{sec:prelim,sec:eval,sec:indep,sec:poly,sec:seq,sec:fitting,sec:free,sec:finite,sec:monic,sec:relation,sec:main}
are formalised in Lean~4 with Mathlib in batch
\href{https://github.com/clareLab/math/tree/\rev/batches/B0038}{\texttt{B0038}} of the repository
\cite{clarelab2026math}, published by the author, at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, where \cref{thm:main} is
the result \texttt{R0087}, and \cref{prop:delta} is the result \texttt{\lowerresult} of batch
\href{https://github.com/clareLab/math/tree/\lowerrev/batches/\lowerbatch}{\texttt{\lowerbatch}} of
the same repository at commit
\href{https://github.com/clareLab/math/tree/\lowerrev}{\texttt{\StrLeft{\lowerrev}{8}}}, and
\cref{thm:fixed,prop:fixed-unstable}, \cref{def:fixed-decomp} and the lemmas of \cref{sec:fixed} are formalised in batch
\href{https://github.com/clareLab/math/tree/\fixedrev/batches/\fixedbatch}{\texttt{\fixedbatch}} of
the same repository at commit
\href{https://github.com/clareLab/math/tree/\fixedrev}{\texttt{\StrLeft{\fixedrev}{8}}}, where
\cref{thm:fixed} consists of the results \texttt{R0109} and \texttt{R0110} and
\cref{prop:fixed-unstable} is the result \texttt{R0111}. The
consequences in \cref{sec:consequences} are formalised in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0010/lean}{\texttt{papers/P0010/lean}} of the
repository of this paper \cite{li2026math}, which imports batch \texttt{B0038} and restates the main
statements from it, imports batch \texttt{\lowerbatch} and restates \cref{prop:delta} from it,
and imports batch \texttt{\fixedbatch} and restates \cref{thm:fixed,prop:fixed-unstable} from it; the corollaries of \cref{sec:fixed} are proved there. \Cref{app:lean} lists the declarations
of \cref{thm:main}, of the numbered statements of \cref{sec:consequences}, of the numbered statements
of \cref{sec:fixed} and of the numbered statements of
\cref{sec:prelim,sec:eval,sec:indep,sec:poly,sec:seq,sec:fitting,sec:free,sec:finite,sec:monic,sec:relation,sec:main}.

%% file: sections/consequences.tex
We derive four consequences of \cref{thm:main}, whose proofs are short deductions from it, and close
with upper bounds on every $\delta$ that has the property of \cref{thm:main}
(\cref{prop:delta,cor:delta}). Matrix sizes in the first four subsections are positive. For a field $F$, $n\ge1$ and
$X\in M_n(F)$ we write $\rk_nX=\rank(X)/n$ for the normalised rank, and $\mathrm{GL}_n(F)$ for the
group of invertible matrices in $M_n(F)$. For $A,B\in\mathrm{GL}_n(F)$,
\begin{equation}\label{eq:commutator-rank}
ABA^{-1}B^{-1}-I=(AB-BA)A^{-1}B^{-1},\qquad\text{so}\qquad
\rank(ABA^{-1}B^{-1}-I)=\rank(AB-BA),
\end{equation}
because multiplication by invertible matrices does not change the rank; this identity is also stated
in \cite[Remark~2.3]{Bachner2026Uniform}.

We also record a lemma on simultaneously diagonalisable matrices, which is used in the discussion of
the work of Elek and Grabowski in the introduction.

\begin{lemma}\label{lem:eigenvalue}
Let $K$ be a field, $n\ge1$, $A,B,A',B'\in M_n(K)$ and $S\in\mathrm{GL}_n(K)$.
\begin{enumerate}[label=(\alph*)]
\item If $S^{-1}A'S$ is diagonal, then there is a diagonal matrix $D\in M_n(K)$ such that
  $A''=SDS^{-1}$ satisfies $\rank(A-A'')\le2\rank(A-A')$, $A''$ is invertible if $A$ is invertible,
  and $A''=A'$ if $A$ is not invertible.
\item If $S^{-1}A'S$ and $S^{-1}B'S$ are diagonal, then there are $A'',B''\in M_n(K)$ with
  $A''B''=B''A''$, $\rank(A-A'')\le2\rank(A-A')$ and $\rank(B-B'')\le2\rank(B-B')$, such that $A''$
  is invertible if $A$ is invertible, $B''$ is invertible if $B$ is invertible, $A''=A'$ if $A$ is not
  invertible and $B''=B'$ if $B$ is not invertible.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $A$ is not invertible, take $D=S^{-1}A'S$. Otherwise let $E$ be the diagonal matrix with
entry $1$ at the positions where $S^{-1}A'S$ has the diagonal entry $0$ and $0$ elsewhere, and take
$D=S^{-1}A'S+E$; all diagonal entries of $D$ are nonzero, so $A''$ is invertible, and
$\rank(A''-A')=\rank E=\dim\ker A'$. Since $n=\rank A\le\rank(A-A')+\rank A'$, we have
$\dim\ker A'\le\rank(A-A')$, hence $\rank(A-A'')\le\rank(A-A')+\rank(A'-A'')\le2\rank(A-A')$.
(b) Apply (a) to $A,A'$ and to $B,B'$ with the same $S$; the resulting matrices $SDS^{-1}$ and
$SD'S^{-1}$ commute because the diagonal matrices $D$ and $D'$ commute.
\end{proof}

\subsection{Arzhantseva's question}

Arzhantseva defines the normalised rank metric on $\mathrm{GL}_n(F)$, for a field $F$ and $n\ge1$, by
$d_{\mathrm{rk}}(A,B)=\frac1n\rank(A-B)$, and asks: \enquote{Are almost commuting invertible matrices
close to commuting invertible matrices in the normalised rank metric?}
\cite[Question~2, p.~1035]{Arzhantseva2024OWRQuestions}. The question fixes neither the number of
matrices nor the order of the quantifiers. For two matrices we read it as follows: for every
$\varepsilon>0$ there is $\delta>0$ such that for every $n\ge1$ and all $A,B\in\mathrm{GL}_n(F)$ with
$d_{\mathrm{rk}}(AB,BA)<\delta$ there are $A',B'\in\mathrm{GL}_n(F)$ with $A'B'=B'A'$,
$d_{\mathrm{rk}}(A,A')<\varepsilon$ and $d_{\mathrm{rk}}(B,B')<\varepsilon$. By
\eqref{eq:commutator-rank}, the condition $d_{\mathrm{rk}}(AB,BA)<\delta$ is equivalent to
$d_{\mathrm{rk}}(ABA^{-1}B^{-1},I)<\delta$.

\begin{corollary}\label{cor:question}
For every $\varepsilon>0$ there is $\delta>0$ such that for every field $F$, every $n\ge1$ and all
$A,B\in\mathrm{GL}_n(F)$ with $d_{\mathrm{rk}}(AB,BA)<\delta$ there are $A',B'\in\mathrm{GL}_n(F)$
with $A'B'=B'A'$, $d_{\mathrm{rk}}(A,A')<\varepsilon$ and $d_{\mathrm{rk}}(B,B')<\varepsilon$. In
particular Arzhantseva's Question~2 has a positive answer for two matrices, with $\delta$
independent of the field and of the size.
\end{corollary}

\begin{proof}
Let $\delta$ be as in \cref{thm:main} for $\varepsilon$. The hypothesis says
$\rank(AB-BA)<\delta n$. \Cref{thm:main} gives commuting $A',B'\in M_n(F)$ with
$\rank(A-A')<\varepsilon n$ and $\rank(B-B')<\varepsilon n$, and $A'$, $B'$ are invertible because
$A$ and $B$ are. Dividing by $n$ gives the claim.
\end{proof}

\subsection{\texorpdfstring{The group $\mathbb Z^2$}{The group Z\^{}2}}

We use the presentation $\mathbb Z^2=\langle x_1,x_2\mid x_1x_2x_1^{-1}x_2^{-1}\rangle$: the group
with this presentation is isomorphic to $\mathbb Z^2$ by an isomorphism that sends $x_1$ to $(1,0)$
and $x_2$ to $(0,1)$. We recall the following definitions from the cited versions, specifying the convention we use where
the source leaves it implicit.

Bachner defines the pointwise stability of a finitely presented group as follows
\cite[Section~1, p.~4]{Bachner2026Uniform}. For a generating set $S$ and a finite set $R$ of
relations, an $\varepsilon$-homomorphism is a map $\varphi\colon S\to\mathrm{GL}_n(F)$, $n\ge1$, such
that the relations of $R$ are $\varepsilon$-satisfied in $\mathrm{GL}_n(F)$, and the group is
pointwise $F$-stable if for every $\varepsilon>0$ there is $\delta>0$ such that for every
$\delta$-representation $\varphi\colon S\to\mathrm{GL}_n(F)$, the word the source uses here for a
$\delta$-homomorphism, there is a representation $\psi\colon S\to\mathrm{GL}_n(F)$ with
$\rk_n(\varphi(s)-\psi(s))\le\varepsilon$ for every $s\in S$. The same definition with
$\mathfrak{gl}_n(F)$ in place of $\mathrm{GL}_n(F)$ is given for finitely presented Lie algebras.
The source does not define \enquote{$\varepsilon$-satisfied} and refers to Bauer, Blachar and
Greenfeld for a precise definition. We adopt the reading of their relator condition with $\le$ in
place of $<$: a relator $r$ of a group is $\varepsilon$-satisfied by $\varphi$ if
$\rk_n(r(\varphi)-I)\le\varepsilon$, and a relation $r=0$ of a Lie algebra is $\varepsilon$-satisfied
if $\rk_n(r(\varphi))\le\varepsilon$. A representation $\psi$ is a map that satisfies the relations
exactly. For $\mathbb Z^2$ and $S=\{x_1,x_2\}$ a $\delta$-representation is thus a pair
$A_1,A_2\in\mathrm{GL}_n(F)$ with $\rk_n(A_1A_2A_1^{-1}A_2^{-1}-I)\le\delta$, and a representation
is a pair $B_1,B_2\in\mathrm{GL}_n(F)$ with $B_1B_2B_1^{-1}B_2^{-1}=I$.

Bauer, Blachar and Greenfeld write $\hat X$ for the infinite matrix, with finitely many nonzero
entries, obtained from $X\in M_n(F)$ by extension by zeros \cite[Section~1.1, p.~2]{BauerBlacharGreenfeld2025};
for $X\in M_n(F)$ and $Y\in M_{n'}(F)$ the nonzero entries of $\hat X-\hat Y$ lie in the upper left
block of size $\max\{n,n'\}$. Their Definition~6.1 reads, with $\mathrm{GL}_n(F)$ for the
inputs\footnote{The source prints $\mathrm{GL}_d(F)$ for the inputs; the next clause of the
definition uses $\mathrm{Id}_n$, and $\mathrm{GL}_n(F)$ is meant.}: a finitely presented group
$G=\langle x_1,\dots,x_d\mid P_1,\dots,P_r\rangle$ is rank-stable over a field $F$ if for every
$\varepsilon>0$ there is $\delta>0$ such that for any $n\ge1$ and $A_1,\dots,A_d\in\mathrm{GL}_n(F)$
with $\rk_n(P_j(A_1,\dots,A_d)-\mathrm{Id}_n)<\delta$ for all $j$ there are $n'\ge1$ and
$B_1,\dots,B_d\in\mathrm{GL}_{n'}(F)$ with $\rank(\hat A_i-\hat B_i)<\varepsilon n$ for all $i$ and
$P_j(B_1,\dots,B_d)=\mathrm{Id}_{n'}$ for all $j$ \cite[Definition~6.1]{BauerBlacharGreenfeld2025}.

Arzhantseva and Cherix consider, for a given field $K$, the family $\mathcal F^{\mathrm{lin}}$ of the
groups $\mathrm{GL}(n,K)$, $n\ge1$, with the normalised rank distance
$d_{\mathrm{rank}}(u,v)=\frac1n\rank(u-v)$ \cite[p.~847]{ArzhantsevaCherix2024}. A finite set $R$ of
relators in $m$ letters is $\mathcal F^{\mathrm{lin}}$-stable if for every $\varepsilon>0$ there is
$\delta>0$ such that for every group $\mathrm{GL}(n,K)$ of the family and all
$g_1,\dots,g_m\in\mathrm{GL}(n,K)$ with $d_{\mathrm{rank}}(r(g_1,\dots,g_m),e)<\delta$ for every
$r\in R$ there are $\tilde g_1,\dots,\tilde g_m\in\mathrm{GL}(n,K)$ with $r(\tilde g_1,\dots,\tilde
g_m)=e$ for every $r\in R$ and $d_{\mathrm{rank}}(g_i,\tilde g_i)<\varepsilon$ for every $i$
\cite[Definitions~4.7 and~4.8, p.~857]{ArzhantsevaCherix2024}.

\begin{corollary}\label{cor:z2}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every $\varepsilon>0$ there is $\delta>0$ such that for every field $F$, every $n\ge1$ and
  all $A_1,A_2\in\mathrm{GL}_n(F)$ with $\rk_n(A_1A_2A_1^{-1}A_2^{-1}-I)\le\delta$ there are
  $B_1,B_2\in\mathrm{GL}_n(F)$ with $B_1B_2B_1^{-1}B_2^{-1}=I$ and $\rk_n(A_i-B_i)\le\varepsilon$ for
  $i=1,2$. In particular, for every field $F$, the group $\mathbb Z^2$ is pointwise $F$-stable in the
  sense of Bachner, with the reading of $\varepsilon$-satisfied relations adopted above.
\item For every $\varepsilon>0$ there is $\delta>0$ such that for every field $F$, every $n\ge1$ and
  all $A_1,A_2\in\mathrm{GL}_n(F)$ with $\rk_n(A_1A_2A_1^{-1}A_2^{-1}-I)<\delta$ there are
  $B_1,B_2\in\mathrm{GL}_n(F)$ with $B_1B_2=B_2B_1$ and $\rank(A_i-B_i)<\varepsilon n$ for $i=1,2$.
  Hence for every $\varepsilon>0$ there is $\delta>0$ such that for every field $F$ the condition of
  Definition~6.1 of Bauer, Blachar and Greenfeld holds for the presentation above with these
  $\varepsilon$ and $\delta$, with $n'=n$. In particular, for every field $F$, the group
  $\mathbb Z^2$ is rank-stable over $F$ in the sense of that definition.
\item For every $\varepsilon>0$ there is $\delta>0$ such that for every field $F$, every $n\ge1$ and
  all $A_1,A_2\in\mathrm{GL}_n(F)$ with $d_{\mathrm{rk}}(A_1A_2A_1^{-1}A_2^{-1},I)<\delta$ there are
  $B_1,B_2\in\mathrm{GL}_n(F)$ with $B_1B_2B_1^{-1}B_2^{-1}=I$ and
  $d_{\mathrm{rk}}(A_i,B_i)<\varepsilon$ for $i=1,2$. In particular, for every field $F$, the set
  $\{x_1x_2x_1^{-1}x_2^{-1}\}$ is $\mathcal F^{\mathrm{lin}}$-stable over $F$ in the sense of
  Arzhantseva and Cherix.
\end{enumerate}
\end{corollary}

\begin{proof}
Let $\varepsilon>0$ and let $\delta_0$ be as in \cref{thm:main} for $\varepsilon$.

(b) Take $\delta=\delta_0$. By \eqref{eq:commutator-rank}, $\rank(A_1A_2-A_2A_1)<\delta_0n$, and
\cref{thm:main} gives commuting $B_1,B_2\in\mathrm{GL}_n(F)$ with $\rank(A_i-B_i)<\varepsilon n$.
Then $B_1B_2B_1^{-1}B_2^{-1}=I$, and with $n'=n$ we have $\rank(\hat A_i-\hat B_i)=\rank(A_i-B_i)$.

(c) Take $\delta=\delta_0$; this is the statement on $\rank(A_i-B_i)$ in (b) divided by $n$, together with
$B_1B_2B_1^{-1}B_2^{-1}=I$.

(a) Take $\delta=\delta_0/2$. A pair with $\rk_n(A_1A_2A_1^{-1}A_2^{-1}-I)\le\delta$ satisfies the
hypothesis of (c) with $\delta_0$, and the strict inequalities of (c) give the claim.
\end{proof}

Bachner records in Remark~2.3 of the cited version that it was not known whether $\mathbb Z$ is
uniformly $F$-stable for any field $F$ \cite[Remark~2.3]{Bachner2026Uniform}. \Cref{cor:z2}
concerns the stability of a finite presentation and does not establish uniform stability of the
group.

\subsection{\texorpdfstring{The algebra $F[x,y]$ and the abelian Lie algebra}{The algebra F[x,y] and the abelian Lie algebra}}

Bauer, Blachar and Greenfeld define, for a field $F$, that a finitely presented algebra
$\mathcal A=F\langle x_1,\dots,x_d\rangle/\langle P_1,\dots,P_r\rangle$ is rank-stable if for every
$\varepsilon>0$ there is $\delta>0$ such that for every $n\ge1$\footnote{The source writes
$n\in\mathbb N$ and $n'\in\mathbb N$; the normalised rank is defined only for $n\ge1$.} and all
$A_1,\dots,A_d\in M_n(F)$
with $\rk_nP_i(A_1,\dots,A_d)<\delta$ for every $i$ there are $n'\ge1$ and a solution
$B_1,\dots,B_d\in M_{n'}(F)$ of $P_1,\dots,P_r$ with $\rank(\hat A_i-\hat B_i)<\varepsilon n$ for
every $i$ \cite[Definition~1.1]{BauerBlacharGreenfeld2025}. By their Theorem~4.1, rank-stability of a
finitely presented algebra does not depend on its presentation
\cite[Theorem~4.1]{BauerBlacharGreenfeld2025}. We use the presentation
$F[x,y]=F\langle x_1,x_2\rangle/\langle x_1x_2-x_2x_1\rangle$: this quotient is isomorphic to the
polynomial algebra $F[x,y]$ by an isomorphism of $F$-algebras that sends $x_1$ to $x$ and $x_2$ to
$y$. The two-dimensional abelian Lie algebra over $F$ has the generators $e_1,e_2$ and the relation
$[e_1,e_2]=0$: the quotient of the free Lie algebra over $F$ on $e_1,e_2$ by the ideal generated by
$[e_1,e_2]$ is isomorphic to $F^2$ with the zero bracket by an isomorphism that sends $e_1$ and $e_2$
to the standard basis vectors. A $\delta$-representation in the
sense of Bachner, with the reading adopted above, is a pair $A_1,A_2\in\mathfrak{gl}_n(F)=M_n(F)$ with
$\rk_n(A_1A_2-A_2A_1)\le\delta$, and a representation is a commuting pair.

\begin{corollary}\label{cor:poly}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every $\varepsilon>0$ there is $\delta>0$ such that for every field $F$, every $n\ge1$ and
  all $A_1,A_2\in M_n(F)$ with $\rank(A_1A_2-A_2A_1)<\delta n$ there are $B_1,B_2\in M_n(F)$ with
  $B_1B_2-B_2B_1=0$ and $\rank(A_i-B_i)<\varepsilon n$ for $i=1,2$. Hence for every
  $\varepsilon>0$ there is $\delta>0$ such that for every field $F$ the condition of Definition~1.1 of
  Bauer, Blachar and Greenfeld holds for the presentation above with these $\varepsilon$ and
  $\delta$, with $n'=n$. In particular, for every field $F$, the algebra $F[x,y]$ with this
  presentation is rank-stable in the sense of that definition.
\item For every $\varepsilon>0$ there is $\delta>0$ such that for every field $F$, every $n\ge1$ and
  all $A_1,A_2\in M_n(F)$ with $\rk_n(A_1A_2-A_2A_1)\le\delta$ there are $B_1,B_2\in M_n(F)$ with
  $B_1B_2-B_2B_1=0$ and $\rk_n(A_i-B_i)\le\varepsilon$ for $i=1,2$. In particular, for every field
  $F$, the two-dimensional abelian Lie algebra over $F$ is pointwise $F$-stable in the sense of
  Bachner, with the reading of $\varepsilon$-satisfied relations adopted above.
\end{enumerate}
\end{corollary}

\begin{proof}
Let $\delta_0$ be as in \cref{thm:main} for $\varepsilon$; the invertibility clause of
\cref{thm:main} is not used. (a) Take $\delta=\delta_0$; \cref{thm:main} gives the commuting pair,
and with $n'=n$ we have $\rank(\hat A_i-\hat B_i)=\rank(A_i-B_i)$. (b) Take $\delta=\delta_0/2$. The
hypothesis gives $\rank(A_1A_2-A_2A_1)\le\delta_0n/2<\delta_0n$, and \cref{thm:main} gives commuting
$B_1,B_2\in M_n(F)$ with $\rk_n(A_i-B_i)<\varepsilon$.
\end{proof}

Bauer, Blachar and Greenfeld note that a finitely presented Lie algebra is rank-stable if and only if
its universal enveloping algebra is \cite[Section~1.1]{BauerBlacharGreenfeld2025}.

\subsection{The Laurent polynomial algebra}

We use the presentation
\begin{equation}\label{eq:laurent}
F[x^{\pm1},y^{\pm1}]=F\langle x_1,x_2,x_3,x_4\rangle/\langle x_1x_2-1,\ x_2x_1-1,\ x_3x_4-1,\
x_4x_3-1,\ x_1x_3-x_3x_1\rangle,
\end{equation}
with $x=x_1$, $x^{-1}=x_2$, $y=x_3$ and $y^{-1}=x_4$. The algebra with this presentation is
isomorphic to the group algebra $F[\mathbb Z^2]$, that is the Laurent polynomial algebra in $x$ and
$y$, by an isomorphism of $F$-algebras that sends $x_1,x_2,x_3,x_4$ to the basis elements of
$(1,0)$, $(-1,0)$, $(0,1)$ and $(0,-1)$. Bauer, Blachar and Greenfeld show that a
finitely presented group $G$ is rank-stable over $F$ if and only if its group algebra $F[G]$ is
rank-stable, both notions allowing the size to change
\cite[Theorem~6.3]{BauerBlacharGreenfeld2025}.

\begin{corollary}\label{cor:laurent}
For every $\varepsilon>0$ there is $\delta>0$ such that for every field $F$, every $n\ge1$ and all
$A_1,\dots,A_4\in M_n(F)$ with $\rank P(A_1,\dots,A_4)<\delta n$ for each of the five relations $P$
in \eqref{eq:laurent} there are $B_1,\dots,B_4\in M_n(F)$ with $P(B_1,\dots,B_4)=0$ for each of these
relations and $\rank(A_i-B_i)<\varepsilon n$ for every $i$. Hence for every $\varepsilon>0$ there is
$\delta>0$ such that for every field $F$ the condition of Definition~1.1 of Bauer, Blachar and
Greenfeld holds for the presentation \eqref{eq:laurent} with these $\varepsilon$ and $\delta$, with
$n'=n$. In particular, for every field $F$, the algebra $F[x^{\pm1},y^{\pm1}]$ with the presentation
\eqref{eq:laurent} is rank-stable in the sense of that definition.
\end{corollary}

\begin{proof}
We use the following bound. Let $X,Y\in M_n(F)$ and $r=\rank(XY-I)$. Then there is $U\in\mathrm{GL}_n(F)$ with
$\rank(X-U)\le r$ such that for every $C\in\mathrm{GL}_n(F)$
\[
\rank(X-C)\le r+\rank(U-C),\qquad\rank(Y-C^{-1})\le2r+\rank(U-C).
\]
Indeed, write $X=VDW$ with $V,W\in\mathrm{GL}_n(F)$ and $D$ diagonal with $s=\rank X$ entries $1$ and
the others $0$, and put $U=VW$. Then $\rank(X-U)=\rank(D-I)=n-s$, and $n\le\rank(XY)+r\le s+r$. The
bound on $\rank(X-C)$ is the triangle inequality, and the bound on $\rank(Y-C^{-1})$ follows from
$Y-C^{-1}=U^{-1}\bigl((XY-I)-(X-U)Y\bigr)-U^{-1}(U-C)C^{-1}$.

Let $\delta_0$ be as in \cref{thm:main} for $\varepsilon/2$, and take
$\delta=\min\{\delta_0/5,\varepsilon/4\}$. Write $r_1=\rank(A_1A_2-I)$, $r_3=\rank(A_3A_4-I)$ and
$r_5=\rank(A_1A_3-A_3A_1)$; these are less than $\delta n$. Let $U_1$ and $U_3$ be invertible matrices
as above for $(X,Y)=(A_1,A_2)$ and $(X,Y)=(A_3,A_4)$. The identity
\[
U_1U_3-U_3U_1=(A_1A_3-A_3A_1)-(A_1-U_1)U_3-A_1(A_3-U_3)+(A_3-U_3)U_1+A_3(A_1-U_1)
\]
gives $\rank(U_1U_3-U_3U_1)\le r_5+2r_1+2r_3<5\delta n\le\delta_0n$. By \cref{thm:main}, with
invertibility, there are commuting $C_1,C_3\in\mathrm{GL}_n(F)$ with $\rank(U_1-C_1)<\varepsilon n/2$
and $\rank(U_3-C_3)<\varepsilon n/2$. Put $B=(C_1,C_1^{-1},C_3,C_3^{-1})$; it satisfies the five
relations. By the bounds above, $\rank(A_1-C_1)\le r_1+\rank(U_1-C_1)$ and
$\rank(A_2-C_1^{-1})\le2r_1+\rank(U_1-C_1)$, both less than $\varepsilon n/2+\varepsilon n/2$ as
$r_1<\varepsilon n/4$; the same holds for $A_3$ and $A_4$. With $n'=n$ we have
$\rank(\hat A_i-\hat B_i)=\rank(A_i-B_i)$.
\end{proof}

\subsection{\texorpdfstring{The dependence of $\delta$ on $\varepsilon$}{The dependence of delta on epsilon}}

The proof of \cref{thm:main} is by compactness and gives no explicit $\delta$ with the property of
\cref{thm:main} for a given $\varepsilon$. The following pairs bound every such $\delta$ from above. For a finite set $J$
and a field $F$ we write $M_J(F)$ for the matrices over $F$ with rows and columns indexed by $J$ and
$e_p$, $p\in J$, for the standard basis vectors of $F^J$. For $m\ge1$ let
$\Lambda_m=\{0,\dots,2m-1\}\times\{0,\dots,m-1\}$, a set with $2m^2$ elements.

\begin{proposition}\label{prop:delta}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $m\ge1$, let $F$ be a field and let $A,B\in M_{\Lambda_m}(F)$ be given by
  $Ae_{(i,j)}=e_{(i+1\bmod2m,\,j)}$ and $Be_{(i,j)}=e_{(i,\,j+1\bmod m)}$, plus $e_{(i+m,0)}$ if
  $j=m-1$ and $i<m$, for $(i,j)\in\Lambda_m$. Then $\rank(AB-BA)=2$, and
  $m\le\rank(A-A')+\rank(B-B')$ for all $A',B'\in M_{\Lambda_m}(F)$ with $A'B'=B'A'$.
\item Let $m\ge1$, let $F$ be a field and let $A,B\in M_{\Lambda_m}(F)$ be given by
  $Ae_{(i,j)}=e_{(i,\,j+1\bmod m)}$, except $Ae_{(i,m-1)}=0$ for $i\ge m$, and $Be_{(i,j)}=e_{(i+1,j)}$,
  except $Be_{(2m-1,j)}=0$, for $(i,j)\in\Lambda_m$. Then $\rank(AB-BA)=1$, and
  $m/2\le\rank(A-A')+\rank(B-B')$ for all $A',B'\in M_{\Lambda_m}(F)$ with $A'B'=B'A'$.
\item Let $F$ be a field and let $\varepsilon>0$ and $\delta$ be real numbers such that for every
  $n\in\mathbb N$ and all $A,B\in M_n(F)$ with $\rank(AB-BA)<\delta n$ there are $A',B'\in M_n(F)$
  with $A'B'=B'A'$, $\rank(A-A')<\varepsilon n$ and $\rank(B-B')<\varepsilon n$. Then
  $\delta\le1/\lfloor1/(4\varepsilon)\rfloor^2$ if $\varepsilon\le1/4$, and
  $\delta<19\varepsilon^2$ if $\varepsilon\le1/64$.
\end{enumerate}
\end{proposition}

\begin{corollary}\label{cor:delta}
Let $\varepsilon>0$ and let $\delta$ be a real number that has the property of \cref{thm:main} for
$\varepsilon$: for every field $k$, every $n\in\mathbb N$ and all $A,B\in M_n(k)$ with
$\rank(AB-BA)<\delta n$ there are $A',B'\in M_n(k)$ with $A'B'=B'A'$, $\rank(A-A')<\varepsilon n$ and
$\rank(B-B')<\varepsilon n$, where $A'$ is invertible whenever $A$ is and $B'$ is invertible whenever
$B$ is. Then $\delta\le1/\lfloor1/(4\varepsilon)\rfloor^2$ if $\varepsilon\le1/4$, and
$\delta<19\varepsilon^2$ if $\varepsilon\le1/64$.
\end{corollary}

\begin{proof}
Applied to the field $k=\mathbb Q$, the property assumed of $\delta$ gives, for every $n$ and all
$A,B\in M_n(\mathbb Q)$ with $\rank(AB-BA)<\delta n$, commuting $A',B'\in M_n(\mathbb Q)$ with
$\rank(A-A')<\varepsilon n$ and $\rank(B-B')<\varepsilon n$. This is the hypothesis of
\cref{prop:delta}(c) for $F=\mathbb Q$.
\end{proof}

The proof uses the following facts on ranks.

\begin{lemma}\label{lem:delta-rank}
Let $F$ be a field, $J$ a finite set and $X,Y,U,X',U'\in M_J(F)$.
\begin{enumerate}[label=(\alph*)]
\item $\rank(X+Y)\le\rank X+\rank Y$ and $\rank(X-Y)=\rank(Y-X)$.
\item $\rank(XU-X'U')\le\rank(X-X')+\rank(U-U')$.
\item $\rank(X^k-X'^k)\le k\rank(X-X')$ for every $k\in\mathbb N$.
\item If $M\in M_J(F)$ and $u,v\in F^J$ satisfy $M_{pq}=u_pv_q$ for all $p,q\in J$, then
  $\rank M\le1$.
\item Let $\kappa$ be a finite set, $c,s\colon\kappa\to J$ maps with $s$ injective and
  $w\colon\kappa\to F$ a map with $w(t)\ne0$ for every $t\in\kappa$. If $M\in M_J(F)$ satisfies
  $Me_{c(t)}=w(t)e_{s(t)}$ for every $t\in\kappa$, then $|\kappa|\le\rank M$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The column space of $X+Y$ is contained in the sum of those of $X$ and $Y$, and
$X-Y=-(Y-X)$ has the same column space as $Y-X$. (b) We have $XU-X'U'=(X-X')U+X'(U-U')$, and the rank of a
product is at most the rank of each factor; apply (a). (c) By induction on $k$, since
$X^{k+1}-X'^{k+1}=X^kX-X'^kX'$ has rank at most $\rank(X^k-X'^k)+\rank(X-X')$ by (b). (d) Every
column of $M$ is a multiple of $u$. (e) The columns $Me_{c(t)}=w(t)e_{s(t)}$, $t\in\kappa$, are
nonzero multiples of pairwise distinct standard basis vectors, hence linearly independent, and they
lie in the column space of $M$.
\end{proof}

\begin{lemma}\label{lem:delta-telescope}
Let $F$ be a field, $J$ a finite set, $A,B,A',B'\in M_J(F)$ with $A'B'=B'A'$ and $L\in\mathbb N$. Then
\[
\rank(A^LB^L-B^LA^L)\le2L\bigl(\rank(A-A')+\rank(B-B')\bigr).
\]
\end{lemma}

\begin{proof}
Since $A'^L$ and $B'^L$ commute,
$A^LB^L-B^LA^L=(A^LB^L-A'^LB'^L)+(B'^LA'^L-B^LA^L)$. By \cref{lem:delta-rank}(a) and (b), each of
the two summands has rank at most $\rank(A^L-A'^L)+\rank(B^L-B'^L)$, and by
\cref{lem:delta-rank}(c) this is at most $L\rank(A-A')+L\rank(B-B')$; adding the two bounds by
\cref{lem:delta-rank}(a) gives the claim.
\end{proof}

\begin{lemma}\label{lem:delta-cyclic}
Let $m\ge1$, let $F$ be a field, let $A,B\in M_{\Lambda_m}(F)$ be the matrices of
\cref{prop:delta}(a) and let $(i,j)\in\Lambda_m$.
\begin{enumerate}[label=(\alph*)]
\item For $L\le2m$, $A^Le_{(i,j)}=e_{(i+L,j)}$ if $i+L<2m$ and $A^Le_{(i,j)}=e_{(i+L-2m,j)}$
  otherwise.
\item For $L\in\mathbb N$ with $j+L<m$, $B^Le_{(i,j)}=e_{(i,j+L)}$.
\item $B^me_{(i,j)}=e_{(i,j)}+e_{(i+m,j)}$ if $i<m$, and $B^me_{(i,j)}=e_{(i,j)}$ if $i\ge m$.
\item $(A^mB^m-B^mA^m)e_{(i,j)}=e_{(i,j)}$ if $i<m$, and
  $(A^mB^m-B^mA^m)e_{(i,j)}=-e_{(i,j)}$ if $i\ge m$.
\item $(AB-BA)e_{(i,j)}$ equals $e_{(0,0)}$ if $(i,j)=(m-1,m-1)$, equals $-e_{(m,0)}$ if
  $(i,j)=(2m-1,m-1)$, and is $0$ otherwise.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (b) follow by induction on $L$ from $Ae_{(k,j)}=e_{(k+1,j)}$ for $k+1<2m$,
$Ae_{(2m-1,j)}=e_{(0,j)}$ and $Be_{(i,l)}=e_{(i,l+1)}$ for $l+1<m$.

(c) We have $B^m=B^jBB^{m-1-j}$. By (b), $B^{m-1-j}e_{(i,j)}=e_{(i,m-1)}$, and by definition
$Be_{(i,m-1)}=e_{(i,0)}$, plus $e_{(i+m,0)}$ if $i<m$. Applying (b) to $B^j$ and to the indices
$(i,0)$ and $(i+m,0)$ gives the claim.

(d) By (a) with $L=m$, $A^me_{(k,j)}=e_{(k+m,j)}$ for $k<m$ and $A^me_{(k,j)}=e_{(k-m,j)}$ for
$k\ge m$. If $i<m$, then by (c)
$A^mB^me_{(i,j)}=A^m(e_{(i,j)}+e_{(i+m,j)})=e_{(i+m,j)}+e_{(i,j)}$ and
$B^mA^me_{(i,j)}=B^me_{(i+m,j)}=e_{(i+m,j)}$. If $i\ge m$, then
$A^mB^me_{(i,j)}=A^me_{(i,j)}=e_{(i-m,j)}$ and
$B^mA^me_{(i,j)}=B^me_{(i-m,j)}=e_{(i-m,j)}+e_{(i,j)}$.

(e) If $j+1<m$, then $ABe_{(i,j)}=Ae_{(i,j+1)}$ and $BAe_{(i,j)}=Be_{(i',j)}$ with
$i'=i+1\bmod2m$, and both equal $e_{(i',j+1)}$. Let $j=m-1$. Then
$ABe_{(i,m-1)}=Ae_{(i,0)}+[i<m]\,Ae_{(i+m,0)}$ and
$BAe_{(i,m-1)}=e_{(i',0)}+[i'<m]\,e_{(i'+m,0)}$, where $[\,\cdot\,]$ is $1$ if the condition holds
and $0$ otherwise. If $i+1<m$, both equal $e_{(i+1,0)}+e_{(i+1+m,0)}$. If $i=m-1$, the first is
$e_{(m,0)}+e_{(0,0)}$ and the second is $e_{(m,0)}$. If $m\le i<2m-1$, both equal $e_{(i+1,0)}$.
If $i=2m-1$, the first is $e_{(0,0)}$ and the second is $e_{(0,0)}+e_{(m,0)}$.
\end{proof}

For the second pair we use matrices of partial maps. A partial map $f$ on a finite set $J$ assigns
to each $q\in J$ either an element $f(q)\in J$ or no value. We write $M_f\in M_J(F)$ for the matrix
with $M_fe_q=e_{f(q)}$ if $f(q)$ is defined and $M_fe_q=0$ otherwise. For partial maps $f,g$ on $J$,
$f\circ g$ is the partial map with $(f\circ g)(q)=f(g(q))$ if $g(q)$ and $f(g(q))$ are defined and
no value otherwise, and $f^0$ is the identity and $f^{L+1}=f\circ f^L$. On $\Lambda_m$ let $\sigma$
and $\varphi$ be the partial maps with $\sigma(i,j)=(i,j+1)$ if $j+1<m$, $\sigma(i,m-1)=(i,0)$ if
$i<m$, $\sigma(i,m-1)$ undefined if $i\ge m$, $\varphi(i,j)=(i+1,j)$ if $i+1<2m$ and
$\varphi(2m-1,j)$ undefined.

\begin{lemma}\label{lem:delta-partial}
Let $F$ be a field.
\begin{enumerate}[label=(\alph*)]
\item For a finite set $J$, partial maps $f,g$ on $J$ and $L\in\mathbb N$ we have
  $M_fM_g=M_{f\circ g}$ and $M_f^L=M_{f^L}$.
\item Let $m\ge1$ and $p=(i',j')$, $q=(i,j)\in\Lambda_m$. Then $\sigma(q)=p$ if and only if $i'=i$
  and either $j'=j+1$, or $j=m-1$, $i<m$ and $j'=0$; and $\varphi(q)=p$ if and only if $i'=i+1$ and
  $j'=j$.
\item Let $m\ge1$. For $p\in\Lambda_m$ with $p\ne(m-1,m-1)$ we have $\varphi\circ\sigma(p)=
  \sigma\circ\varphi(p)$, in the sense that both are undefined or both are defined and equal.
  Moreover $\varphi\circ\sigma(m-1,m-1)=(m,0)$, and $\sigma\circ\varphi(m-1,m-1)$ is undefined.
\item Let $m\ge1$, $(i,j)\in\Lambda_m$ and $L\in\mathbb N$. Then $\varphi^L(i,j)=(i+L,j)$ if
  $i+L<2m$, and $\varphi^L(i,j)$ is undefined otherwise. If $j+L<2m$, then
  $\sigma^L(i,j)=(i,j+L)$ if $j+L<m$, $\sigma^L(i,j)=(i,j+L-m)$ if $j+L\ge m$ and $i<m$, and
  $\sigma^L(i,j)$ is undefined if $j+L\ge m$ and $i\ge m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Both sides of the first identity send $e_q$ to $e_{f(g(q))}$ if $g(q)$ and $f(g(q))$ are
defined and to $0$ otherwise; the second follows by induction on $L$. (b) Compare with the definitions of $\sigma$ and $\varphi$. (c) Let $p=(i,j)$. If $j+1<m$, then
$\sigma(p)=(i,j+1)$, and both sides are $(i+1,j+1)$ if $i+1<2m$ and undefined otherwise. Let
$j=m-1$. If $i+1<m$, both sides are $(i+1,0)$. If $i=m-1$, then $\sigma(p)=(m-1,0)$ and
$\varphi(\sigma(p))=(m,0)$, while $\varphi(p)=(m,m-1)$ and $\sigma(m,m-1)$ is undefined. If $i\ge m$,
then $\sigma(p)$ is undefined, and $\varphi(p)$ is undefined or equal to $(i+1,m-1)$ with
$i+1\ge m$, at which $\sigma$ is undefined. (d) By induction on $L$. For $\sigma$, the condition
$j+L<2m$ means that the second coordinate passes from $m-1$ to $0$ at most once in $L$ steps, and
this step is defined exactly when $i<m$.
\end{proof}

\begin{proof}[Proof of \cref{prop:delta}]
(a) By \cref{lem:delta-cyclic}(e), the entries of $AB-BA$ are $M_{pq}=u_pv_q+u'_pv'_q$ with
$u=e_{(0,0)}$, $v=e_{(m-1,m-1)}$, $u'=-e_{(m,0)}$ and $v'=e_{(2m-1,m-1)}$, so
$\rank(AB-BA)\le2$ by \cref{lem:delta-rank}(a) and (d). The columns of $AB-BA$ at $(m-1,m-1)$ and
$(2m-1,m-1)$ are $e_{(0,0)}$ and $-e_{(m,0)}$, and $(0,0)\ne(m,0)$, so $\rank(AB-BA)\ge2$ by
\cref{lem:delta-rank}(e). Now let $A',B'\in M_{\Lambda_m}(F)$ commute and put
$S=\rank(A-A')+\rank(B-B')$. By \cref{lem:delta-cyclic}(d), \cref{lem:delta-rank}(e) applies to
$A^mB^m-B^mA^m$ with $\kappa=\Lambda_m$, $c=s$ the identity, $w(i,j)=1$ for $i<m$ and $w(i,j)=-1$ for
$i\ge m$, so this matrix has rank at least $2m^2$. By \cref{lem:delta-telescope} with $L=m$, $2m^2\le2mS$, hence $m\le S$.

(b) By \cref{lem:delta-partial}(b), $A$ and $M_\sigma$ have the same entries, and so do $B$ and
$M_\varphi$; hence $A=M_\sigma$ and $B=M_\varphi$. By \cref{lem:delta-partial}(a),
$AB=M_{\sigma\circ\varphi}$ and $BA=M_{\varphi\circ\sigma}$. By \cref{lem:delta-partial}(c), the matrix $BA-AB$ has the single
nonzero entry $1$, in row $(m,0)$ and column $(m-1,m-1)$. Hence $\rank(AB-BA)=\rank(BA-AB)=1$ by
\cref{lem:delta-rank}(a), (d) and (e). Now let $A',B'\in M_{\Lambda_m}(F)$ commute and put
$S=\rank(A-A')+\rank(B-B')$. By \cref{lem:delta-partial}(a), $A^mB^m=M_{\sigma^m\circ\varphi^m}$ and
$B^mA^m=M_{\varphi^m\circ\sigma^m}$. Let $i,j<m$. By \cref{lem:delta-partial}(d),
$\sigma^m(i,j)=(i,j)$ and $\varphi^m(i,j)=(i+m,j)$, while $\sigma^m(i+m,j)$ is undefined. Hence
$(B^mA^m-A^mB^m)e_{(i,j)}=e_{(i+m,j)}$, and \cref{lem:delta-rank}(e) with
$\kappa=\{0,\dots,m-1\}^2$, $c(i,j)=(i,j)$, $s(i,j)=(i+m,j)$ and $w=1$ gives
$\rank(B^mA^m-A^mB^m)\ge m^2$. By \cref{lem:delta-rank}(a) and \cref{lem:delta-telescope} with
$L=m$, $m^2\le2mS$, hence $m/2\le S$.

(c) First let $m\ge1$ with $4\varepsilon m\le1$; we show $\delta m^2\le1$. Suppose
$\delta m^2>1$, let $n=2m^2$, fix a bijection between $\Lambda_m$ and the index set of $M_n(F)$, and
let $A_0,B_0\in M_n(F)$ correspond to the matrices $A,B$ of (a) under it. Renumbering rows and columns
by the same bijection preserves sums, products and ranks, so $\rank(A_0B_0-B_0A_0)=2<2\delta m^2=\delta n$
by (a). The hypothesis gives commuting $A',B'\in M_n(F)$ with $\rank(A_0-A')<\varepsilon n$ and
$\rank(B_0-B')<\varepsilon n$. The matrices in $M_{\Lambda_m}(F)$ corresponding to $A'$ and $B'$
commute, so by (a)
\[
m\le\rank(A_0-A')+\rank(B_0-B')<2\varepsilon n=4\varepsilon m\cdot m\le m,
\]
a contradiction.

Let $\varepsilon\le1/4$ and $q=\lfloor1/(4\varepsilon)\rfloor$. Then $1/(4\varepsilon)\ge1$, so
$q\ge1$, and $4\varepsilon q\le1$. The first step gives $\delta q^2\le1$, that is,
$\delta\le1/q^2$.

Let $\varepsilon\le1/64$. Then $\delta\le1/q^2$ by the previous step, and $1/(4\varepsilon)<q+1$
gives $4\varepsilon q>1-4\varepsilon\ge15/16$, that is, $64\varepsilon q>15$. Hence
$4096\cdot19\,\varepsilon^2q^2>19\cdot225>4096$, so $1/q^2<19\varepsilon^2$ and
$\delta<19\varepsilon^2$.
\end{proof}

SauersML states an earlier example of this kind: for
every $N\ge8$ divisible by $4$, a pair of permutation matrices $A,B$ of size $N^2$ with
$\rank(AB-BA)\le3$ such that, over any field, $\max\{\rank(A-A'),\rank(B-B')\}\ge(N-4)/32$ for all
commuting invertible $A',B'$ of that size \cite[Theorem]{SauersML2026}. The source also states that
$\rank(A^\ell B^\ell A^{-\ell}B^{-\ell}-I)\le4\ell C$ for every $\ell$ when $A$ and $B$ lie within rank
$C$ of a commuting pair \cite{SauersML2026}.

%% file: sections/fixed.tex
In \cref{thm:main} both matrices may be changed. In this section only one of them is changed, and the
new matrix has to commute with the other one itself; in \cref{thm:fixed} the changed matrix is $B$. For a field $F$ and $A\in M_n(F)$ we write $\mu_A$ for the
minimal polynomial of $A$, the monic polynomial of least degree with $\mu_A(A)=0$, and $\binom ab$ for
binomial coefficients. With $A$ fixed, the distance of $B$ from the matrices commuting with $A$ is
bounded by $\rank(AB-BA)$ times a factor that depends only on $\deg\mu_A$ (\cref{thm:fixed}), and for
$\varepsilon\le1/4$ no $\delta>0$ as in \cref{thm:main} exists when only one matrix may be changed
(\cref{prop:fixed-unstable}); \cref{cor:regimes} compares the two regimes.

\subsection{The bound in terms of the minimal polynomial}

\begin{theorem}\label{thm:fixed}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every field $F$, every $n\in\mathbb N$ and all $A,B\in M_n(F)$ there is $B'\in M_n(F)$ with
  $AB'=B'A$ and
  \[
  \rank(B-B')\le\binom{q+1}2\rank(AB-BA),
  \]
  where $q$ is the degree of the minimal polynomial of $A$.
\item For every field $F$, every $n\in\mathbb N$ and all $A,B\in M_n(F)$ with $B$ invertible there is
  an invertible $B'\in M_n(F)$ with $AB'=B'A$ and
  \[
  \rank(B-B')\le\binom{q+2}3\rank(AB-BA),
  \]
  where $q$ is the degree of the minimal polynomial of $A$.
\end{enumerate}
\end{theorem}

For invertible $A$ and $B$ such that the minimal polynomial of $A$ is a product of pairwise distinct
irreducible polynomials, Wright states the bound $\lfloor q\rank(AB-BA)/2\rfloor$ for an invertible
$B'$ commuting with $A$ \cite{WrightC82} (see \cref{sec:intro}). When the degree of the minimal
polynomial is bounded, \cref{thm:fixed} gives a statement of the form of \cref{thm:main} in which only
$B$ is changed.

\begin{corollary}\label{cor:fixed-bounded}
For every $q\in\mathbb N$ and every real number $\varepsilon>0$ there is a real number $\delta>0$ such
that for every field $F$, every $n\in\mathbb N$ and all $A,B\in M_n(F)$ such that the minimal
polynomial of $A$ has degree at most $q$ and $\rank(AB-BA)<\delta n$ there is $B'\in M_n(F)$ with
$AB'=B'A$ and $\rank(B-B')<\varepsilon n$, such that $B'$ is invertible if $B$ is invertible.
\end{corollary}

\begin{proof}
Let $c=\binom{q+2}3$ and $\delta=\varepsilon/(c+1)$. Let $A,B$ be as in the statement, let $d\le q$
be the degree of the minimal polynomial of $A$ and $r=\rank(AB-BA)$, so that $r(c+1)<\varepsilon n$.
By Pascal's rule and since $d\le q$, $\binom{d+1}2\le\binom{d+1}2+\binom{d+1}3=\binom{d+2}3\le c$. If $B$ is
invertible, \cref{thm:fixed}(b) gives an invertible $B'$ commuting with $A$ with
$\rank(B-B')\le\binom{d+2}3r\le cr$. Otherwise \cref{thm:fixed}(a) gives $B'$ commuting with $A$
with $\rank(B-B')\le\binom{d+1}2r\le cr$. In both cases $\rank(B-B')\le cr\le r(c+1)<\varepsilon n$.
\end{proof}

The proof of \cref{thm:fixed} is carried out for endomorphisms. Throughout the rest of this
subsection $F$ is a field, $V$ is a finite-dimensional vector space over $F$, $\Endo(V)$ is the
$F$-algebra of $F$-linear endomorphisms of $V$ with composition as product, $\Img X$ is the image of
$X\in\Endo(V)$, and $A\in\Endo(V)$. For
$w\in F[x]$ and $v\in V$ we write $w(A)v$ for the value of the endomorphism $w(A)$ at $v$, and
$F[A]v=\{w(A)v:w\in F[x]\}$ for the cyclic subspace generated by $v$. A subspace $W$ is
$A$-invariant if $Aw\in W$ for every $w\in W$. For $B\in\Endo(V)$ we write $[A,B]=AB-BA$.

\begin{lemma}\label{lem:fixed-cyclic}
Let $v\in V$.
\begin{enumerate}[label=(\alph*)]
\item $F[A]v$ is an $A$-invariant subspace containing $v$ and all $w(A)v$. If $W$ is an $A$-invariant
  subspace, then $w(A)z\in W$ for all $z\in W$ and $w\in F[x]$, and $F[A]v\subseteq W$ if $v\in W$.
  If $z\in F[A]v$, then $F[A]z\subseteq F[A]v$.
\item Let $W$ be an $A$-invariant subspace and $T\in\Endo(V)$ with $TAz=ATz$ for every $z\in W$.
  Then $T(w(A)z)=w(A)(Tz)$ for all $z\in W$ and $w\in F[x]$. If $T\in\Endo(V)$ and $z\in V$ satisfy
  $T(w(A)z)=w(A)(Tz)$ for every $w$, then $T(F[A]z)=F[A](Tz)$.
\item If $f,f'\in F[x]$ are coprime and $f(A)v=f'(A)v=0$, then $v=0$. If $p\in F[x]$ is irreducible,
  $p(A)v=0$, $v\ne0$ and $w(A)v=0$, then $p$ divides $w$. If $f(A)v=0$, then $f(A)z=0$ for every
  $z\in F[A]v$.
\item If $f$ is monic and $f(A)v=0$, then $\dim F[A]v\le\deg f$.
\item Let $p$ be monic and irreducible with $p(A)v=0$. If $v\ne0$, then $\dim F[A]v=\deg p$, and
  $F[A]z=F[A]v$ for every nonzero $z\in F[A]v$. If $W$ is an $A$-invariant subspace with
  $W\cap F[A]v\ne0$, then $F[A]v\subseteq W$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $F[A]v$ is the image of the linear map $w\mapsto w(A)v$ on $F[x]$; it contains $v=1(A)v$, and
$u(A)(w(A)v)=(uw)(A)v$ because evaluation at $A$ is a ring homomorphism, so $F[A]v$ is invariant
under every $u(A)$, in particular under $A$, and $F[A]z\subseteq F[A]v$ for $z\in F[A]v$. If $W$ is
$A$-invariant and $z\in W$, then $A^iz\in W$ for every $i$ by induction, hence
$w(A)z=\sum_iw_iA^iz\in W$; with $z=v$ this gives $F[A]v\subseteq W$.

(b) By induction on $i$, $TA^iz=A^iTz$ for $z\in W$, since $A^iz\in W$; then expand $w(A)$ as a
linear combination of powers of $A$. For the second claim, $T(w(A)z)=w(A)(Tz)$ shows that $T$ maps
$F[A]z$ onto $F[A](Tz)$.

(c) If $af+bf'=1$, then $v=a(A)f(A)v+b(A)f'(A)v=0$. If $p$ does not divide $w$, then $p$ and $w$ are
coprime, as $p$ is irreducible, and the first claim gives $v=0$. If $z=u(A)v$, then
$f(A)z=u(A)f(A)v=0$.

(d) For $w\in F[x]$ write $w=af+b$ with $\deg b<\deg f$. Then $w(A)v=a(A)f(A)v+b(A)v=b(A)v$, so
$F[A]v$ is the image of the space of polynomials of degree less than $\deg f$, which has dimension
$\deg f$.

(e) By (d), $\dim F[A]v\le\deg p$. If $w$ has degree less than $\deg p$ and $w(A)v=0$, then $p$
divides $w$ by (c), so $w=0$; hence $w\mapsto w(A)v$ is injective on the polynomials of degree less
than $\deg p$, and $\dim F[A]v\ge\deg p$. For nonzero $z\in F[A]v$ we have $F[A]z\subseteq F[A]v$ by
(a) and $p(A)z=0$ by (c), so both have dimension $\deg p$ and are equal. If $z\ne0$ lies in
$W\cap F[A]v$, then $v\ne0$ and $F[A]v=F[A]z\subseteq W$ by (a).
\end{proof}

\begin{definition}\label{def:fixed-decomp}
Let $\iota$ be a finite set. A primary cyclic decomposition of $V$ under $A$ indexed by $\iota$
consists of vectors $g_i\in V$, monic irreducible polynomials $p_i\in F[x]$ and integers $e_i\ge1$,
for $i\in\iota$, such that every $v\in V$ is of the form $\sum_{i\in\iota}a_i(A)g_i$ with $a_i\in
F[x]$, and such that for all $a\colon\iota\to F[x]$ we have $\sum_ia_i(A)g_i=0$ if and only if
$p_i^{e_i}$ divides $a_i$ for every $i$. The pair $(p_i,e_i)$ is the type of $i$, and for
$p\in F[x]$ and $e\in\mathbb N$ we write $I(p,e)=\{k\in\iota:p_k=p,\ e_k=e\}$.
\end{definition}

\begin{lemma}\label{lem:fixed-decomp}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item There is a primary cyclic decomposition of $V$ under $A$.
\end{enumerate}
Let $(g_i,p_i,e_i)_{i\in\iota}$ be a primary cyclic decomposition of $V$ under $A$.
\begin{enumerate}[label=(\alph*),resume]
\item For $i\in\iota$ and $w\in F[x]$ we have $w(A)g_i=0$ if and only if $p_i^{e_i}$ divides $w$. If
  $f\in F[x]$ satisfies $f(A)=0$, then $p_i^{e_i}$ divides $f$ for every $i$.
\item If $J\subseteq\iota$ and $w_k\in F[A]g_k$ for $k\in J$ satisfy $\sum_{k\in J}w_k=0$, then $w_k=0$
  for every $k\in J$.
\item Let $y\colon\iota\to V$ satisfy $p_i^{e_i}(A)y_i=0$ for every $i$. There is a linear map
  $\Phi_y\in\Endo(V)$ with $\Phi_y\bigl(\sum_ia_i(A)g_i\bigr)=\sum_ia_i(A)y_i$ for every
  $a\colon\iota\to F[x]$. It satisfies $\Phi_y(w(A)g_i)=w(A)y_i$ and $\Phi_yA=A\Phi_y$.
\item $\dim F[A]g_i\le\deg(p_i^{e_i})$ for every $i$. If $X\in\Endo(V)$ and a set $L\subseteq\iota$
  satisfy $X(w(A)g_k)=0$ for all $k\notin L$ and $w\in F[x]$, then
  $\dim\Img X\le\sum_{k\in L}\deg(p_k^{e_k})$.
\item Let $i\ne j$ be indices of the same type and $c\in F[x]$. Replacing $g_j$ by $g_j-c(A)g_i$ and
  keeping all other generators, primes and exponents gives a primary cyclic decomposition of $V$
  under $A$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $F[x]$ act on $V$ by $w\cdot v=w(A)v$. The minimal polynomial of $A$ is nonzero, as $V$ is
finite-dimensional, and annihilates every vector, so $V$ is a finitely generated torsion module over
the principal ideal domain $F[x]$. By the structure theorem for such modules, there are a finite set
$\iota$, irreducible $p_i$, integers $e_i\ge0$ and an isomorphism of $F[x]$-modules
$V\to\bigoplus_{i\in\iota}F[x]/(p_i^{e_i})$. Let $g_i$ be the preimage of the class of $1$ in the
$i$-th summand. The image of $\sum_ia_i(A)g_i$ has the class of $a_i$ in the $i$-th summand, which
gives both conditions of \cref{def:fixed-decomp}. Replacing $p_i$ by $p_i$ divided by its leading
coefficient changes no divisibility by its powers, and an index with $e_i=0$ has $g_i=0$, by the second
condition applied to the family that is $1$ at $i$ and $0$ elsewhere; removing these indices keeps
both conditions.

(b) Apply the second condition of \cref{def:fixed-decomp} to the family that is $w$ at $i$ and $0$
elsewhere. If $f(A)=0$, then $f(A)g_i=0$.

(c) Write $w_k=b_k(A)g_k$ and extend $b$ by $0$ outside $J$. Then $\sum_kb_k(A)g_k=0$, so
$p_k^{e_k}$ divides $b_k$ and $w_k=0$ by (b).

(d) If $\sum_ia_i(A)g_i=\sum_ib_i(A)g_i$, then $p_i^{e_i}$ divides $a_i-b_i$, so
$\sum_ia_i(A)y_i=\sum_ib_i(A)y_i$. Hence $\Phi_y$ is well defined by choosing for each $v$ one
family $a$ with $v=\sum_ia_i(A)g_i$; the same argument shows that $\Phi_y$ is additive and
homogeneous, and that the displayed formula holds for every family $a$. The formula for the family
that is $w$ at $i$ and $0$ elsewhere gives $\Phi_y(w(A)g_i)=w(A)y_i$, and since
$Av=\sum_i(xa_i)(A)g_i$ we get $\Phi_y(Av)=\sum_iA(a_i(A)y_i)=A\Phi_y(v)$.

(e) The first claim is \cref{lem:fixed-cyclic}(d) with $f=p_i^{e_i}$, which is monic. For
$v=\sum_ka_k(A)g_k$ we have $Xv=X\bigl(\sum_{k\in L}a_k(A)g_k\bigr)$, so $\Img X$ is the image under
$X$ of a subspace of $\sum_{k\in L}F[A]g_k$, whose dimension is at most
$\sum_{k\in L}\dim F[A]g_k$.

(f) Let $g'$ be the new family. For every $a$,
$\sum_ka_k(A)g'_k=\sum_ka'_k(A)g_k$ with $a'_i=a_i-a_jc$ and $a'_k=a_k$ for $k\ne i$. Every $v$ is
$\sum_kb_k(A)g_k=\sum_kb''_k(A)g'_k$ with $b''_i=b_i+b_jc$ and $b''_k=b_k$ otherwise. Moreover
$\sum_ka_k(A)g'_k=0$ if and only if $p_k^{e_k}$ divides $a'_k$ for every $k$. For $k\ne i$ this is
the condition on $a_k$; since $p_i^{e_i}=p_j^{e_j}$ divides $a_j$, it is also equivalent to
$p_i^{e_i}\mid a_i$ at $k=i$.
\end{proof}

For a monic polynomial $f$ of degree $d$ and $a\in F[x]$ let $\lambda_f(a)$ be the coefficient of
$x^{d-1}$ in the remainder of $a$ on division by $f$. It depends only on the class of $a$ modulo $f$.

\begin{lemma}\label{lem:fixed-functional}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $f\in F[x]$ be monic and let $\psi\colon F[x]\to F$ be linear with $\psi(fu)=0$ for every
  $u\in F[x]$. Then there is $a\in F[x]$ with $\psi(w)=\lambda_f(aw)$ for every $w\in F[x]$.
\item Let $p\in F[x]$ be prime, $n\in\mathbb N$ and $a,b\in F[x]$. Then $p^n$ divides $b-ca$ for some
  $c\in F[x]$, or $p^n$ divides $a-cb$ for some $c\in F[x]$.
\item Let $p\in F[x]$ be monic and irreducible, $n\in\mathbb N$, and let $\psi,\varphi\colon F[x]\to F$
  be linear maps vanishing on $p^nF[x]$. Then there is $c\in F[x]$ with $\varphi(w)=\psi(cw)$ for
  every $w$, or there is $c\in F[x]$ with $\psi(w)=\varphi(cw)$ for every $w$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $d=\deg f$ and let $P$ be the space of polynomials of degree less than $d$. The bilinear
form $(a,b)\mapsto\lambda_f(ab)$ on $P$ defines a linear map from $P$ to its dual. It is injective:
if $a\in P$ is nonzero of degree $k$, then $ax^{d-1-k}$ has degree $d-1<d$, so it is its own
remainder, and its coefficient of $x^{d-1}$ is the leading coefficient of $a$. As $P$ and its dual
have the same finite dimension, the map is surjective, and there is $a\in P$ with
$\lambda_f(ab)=\psi(b)$ for every $b\in P$. For $w\in F[x]$ with remainder $b$ and quotient $u$, we
have $\psi(w)=\psi(b)+\psi(fu)=\psi(b)$, and $aw\equiv ab$ modulo $f$, so $\lambda_f(aw)=\lambda_f(ab)$.

(b) The greatest common divisors of $a$ and $p^n$ and of $b$ and $p^n$ are associated with $p^i$
and $p^j$ for some $i,j\le n$. If $i\le j$, then $\gcd(a,p^n)$ divides $\gcd(b,p^n)$, hence $b$, so
$b=t\gcd(a,p^n)=t(sa+s'p^n)$ for some $t$, $s$ and $s'$ by B\'ezout's identity, and $c=ts$ works. The
case $j\le i$ is symmetric.

(c) By (a) with $f=p^n$, which is monic, there are $a,b$ with $\psi(w)=\lambda_f(aw)$ and
$\varphi(w)=\lambda_f(bw)$. An irreducible polynomial is prime. If $p^n$ divides $b-ca$, as in (b),
then $bw\equiv a(cw)$ modulo $p^n$ and $\varphi(w)=\lambda_f(bw)=\lambda_f(acw)=\psi(cw)$. The other
case is symmetric.
\end{proof}

\begin{lemma}\label{lem:fixed-eliminate}
Let $(g_i,p_i,e_i)_{i\in\iota}$ be a primary cyclic decomposition of $V$ under $A$.
\begin{enumerate}[label=(\alph*)]
\item If $W$ is a subspace and $z,y\in V$ satisfy $F[A]z\subseteq W$ and $F[A]y\subseteq W$, then
  $F[A](z-c(A)y)\subseteq W$ for every $c\in F[x]$. For a linear functional $l$ on $V$ and $i\in\iota$,
  the linear functional $l_i\colon w\mapsto l(w(A)g_i)$ on $F[x]$ vanishes on $p_i^{e_i}F[x]$.
\item Let $L\subseteq\iota$, let $W$ be a subspace with $F[A]g_k\subseteq W$ for every $k\notin L$, and
  let $l$ be a linear functional on $V$. There are a primary cyclic decomposition
  $(g'_i,p_i,e_i)_{i\in\iota}$ of $V$ under $A$ with the same primes and exponents and a set
  $L'\supseteq L$ such that $F[A]g'_k\subseteq W\cap\ker l$ for every $k\notin L'$ and $L'\setminus L$
  contains at most one index of each type.
\item Let $l_1,\dots,l_s$ be linear functionals on $V$. There are a primary cyclic decomposition
  $(g'_i,p_i,e_i)_{i\in\iota}$ with the same primes and exponents and a set $L\subseteq\iota$ such that
  $F[A]g'_k\subseteq\ker l_t$ for every $k\notin L$ and every $t$, and $L$ contains at most $s$
  indices of each type.
\item Let $C\in\Endo(V)$. There are a primary cyclic decomposition $(g'_i,p_i,e_i)_{i\in\iota}$ with
  the same primes and exponents and a set $L\subseteq\iota$ such that $F[A]g'_k\subseteq\ker C$ for
  every $k\notin L$, and $L$ contains at most $\dim\Img C$ indices of each type.
\item Let $B\in\Endo(V)$ and $r=\dim\Img[A,B]$. There are a finite set $\iota'$, a primary cyclic
  decomposition $(g'_i,p'_i,e'_i)_{i\in\iota'}$ of $V$ under $A$ and a set $L\subseteq\iota'$ such that
  $F[A]g'_k\subseteq\ker[A,B]$ for every $k\notin L$, and $L$ contains at most $r$ indices of each
  type.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We have $w(A)(z-c(A)y)=w(A)z-(wc)(A)y\in W$. The second claim holds because
$(p_i^{e_i}u)(A)g_i=u(A)p_i^{e_i}(A)g_i=0$.

(b) Call $k$ bad if $k\notin L$ and $l_k\ne0$. We argue by strong induction on the number of bad
indices. Suppose first that two distinct bad indices $i,j$ have the same type $(p,e)$. Then $l_i$ and
$l_j$ vanish on $p^eF[x]$ by (a), and \cref{lem:fixed-functional}(c) gives distinct bad indices $a,b$
of this type, equal to $i,j$ in some order, and $c\in F[x]$ with $l_b(w)=l_a(cw)$ for every $w$.
Replace $g_b$ by $g_b-c(A)g_a$; by \cref{lem:fixed-decomp}(f) this is a primary cyclic decomposition
with the same primes and exponents. In it the functional at $b$ is
$w\mapsto l_b(w)-l_a(wc)=0$, and the functionals at the other indices are unchanged, so the bad
indices of the new decomposition are bad indices of the old one other than $b$. As $a,b\notin L$,
(a) shows that the new $g_b$ still satisfies $F[A]g_b\subseteq W$. The induction hypothesis, applied
to the new decomposition, gives the claim. Otherwise the bad indices have pairwise distinct types,
and we take $g'=g$ and $L'=L\cup\{\text{bad indices}\}$: for $k\notin L'$ we have $l_k=0$, that is
$F[A]g_k\subseteq\ker l$, and $F[A]g_k\subseteq W$ by hypothesis.

(c) By induction on $s$; for $s=0$ take $g'=g$ and $L=\emptyset$. For $s\ge1$, the case of
$l_2,\dots,l_s$ gives a decomposition $g^{(1)}$ and a set $L_1$ with at most $s-1$ indices of each
type. Apply (b) to $g^{(1)}$, $L_1$, $W=\bigcap_{t\ge2}\ker l_t$ and $l=l_1$. The resulting set
$L'\supseteq L_1$ adds at most one index of each type.

(d) Let $b_1,\dots,b_r$ be a basis of $\Img C$, $r=\dim\Img C$, and let $l_t(v)$ be the $t$-th
coordinate of $Cv$ in this basis. Then $\bigcap_t\ker l_t=\ker C$, and (c) with $s=r$ gives the
claim.

(e) Apply (d) with $C=[A,B]$ to a decomposition given by \cref{lem:fixed-decomp}(a).
\end{proof}

For a primary cyclic decomposition and a polynomial $\pi$ that is one of the $p_i$ we write
$E(\pi)=\max\{e_k:p_k=\pi\}$.

\begin{lemma}\label{lem:fixed-count}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For all $t,a,b,E\in\mathbb N$ we have $2\binom{t+1}2=t(t+1)$, $6\binom{t+2}3=t(t+1)(t+2)$,
  \[
  \binom{a+1}2+\binom{b+1}2\le\binom{a+b+1}2,\qquad\binom{a+2}3+\binom{b+2}3\le\binom{a+b+2}3,
  \]
  $\sum_{j=0}^Ej=\binom{E+1}2$ and $\sum_{j=0}^E(E-j+1)j=\binom{E+2}3$.
\item Let $h\colon\mathbb N\to\mathbb N$ satisfy $h(0)=0$ and $h(a)+h(b)\le h(a+b)$ for all $a,b$.
  Then $dh(E)\le h(dE)$ for all $d,E\in\mathbb N$, and $\sum_{a\in S}d_ah(E_a)\le h\bigl(\sum_{a\in
  S}d_aE_a\bigr)$ for every finite set $S$ and all $d,E\colon S\to\mathbb N$.
\item Distinct monic irreducible polynomials $\pi,\pi'\in F[x]$ are coprime. If $\mu\in F[x]$ is nonzero,
  $S$ is a finite set of monic irreducible polynomials and $t\colon S\to\mathbb N$ satisfies
  $\pi^{t(\pi)}\mid\mu$ for $\pi\in S$, then $\sum_{\pi\in S}t(\pi)\deg\pi\le\deg\mu$.
\item Let $\iota$ be a finite set, $p_i\in F[x]$ monic irreducible and $e_i\in\mathbb N$ for
  $i\in\iota$, and let $E(\pi)=\max\{e_k:p_k=\pi\}$. Let $\mu\ne0$ with $p_i^{e_i}\mid\mu$ for every
  $i$, let $h\colon\mathbb N\to\mathbb N$ be monotone with $h(0)=0$ and $h(a)+h(b)\le h(a+b)$, and
  let $c\colon\mathbb N\times\mathbb N\to\mathbb N$ satisfy $\sum_{j=0}^Ec(E,j)j\le h(E)$ for every
  $E$. If $L\subseteq\iota$ contains, for every $i$, at most $c(E(p_i),e_i)$ indices $k$ with
  $(p_k,e_k)=(p_i,e_i)$, then
  \[
  \sum_{k\in L}\deg(p_k^{e_k})\le h(\deg\mu).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first two identities follow by induction from Pascal's rule. With them, the inequalities
follow from $(a+b)(a+b+1)=a(a+1)+b(b+1)+2ab$ and
$(a+b)(a+b+1)(a+b+2)=a(a+1)(a+2)+b(b+1)(b+2)+3ab(a+b+2)$. The first sum is classical. For the
second, by induction on $E$,
$\sum_{j=0}^{E+1}(E-j+2)j=\sum_{j=0}^E(E-j+1)j+\sum_{j=0}^{E+1}j=\binom{E+2}3+\binom{E+2}2=\binom{E+3}3$.

(b) The first claim follows by induction on $d$, as $(d+1)h(E)\le h(dE)+h(E)\le h(dE+E)$, and the
second by induction on $S$ from the first and superadditivity.

(c) If $\pi$ divides $\pi'$, then $\pi$ and $\pi'$ are associated, hence equal as both are monic;
otherwise they are coprime as $\pi$ is irreducible. So the powers $\pi^{t(\pi)}$, $\pi\in S$, are pairwise
coprime, their product divides $\mu$, and its degree $\sum_\pi t(\pi)\deg\pi$ is at most $\deg\mu$.

(d) Group $L$ by types. The indices of type $(\pi,e)$ in $L$ contribute at most
$c(E(\pi),e)\,e\deg\pi$. Group the types by their prime $\pi$: the exponents of the types with prime
$\pi$ are distinct and at most $E(\pi)$, so the contribution of $\pi$ is at most
$\deg\pi\sum_{j=0}^{E(\pi)}c(E(\pi),j)j\le\deg\pi\,h(E(\pi))$. By (b) the total is at most
$h\bigl(\sum_\pi\deg\pi\,E(\pi)\bigr)$. Since $\pi^{E(\pi)}=p_k^{e_k}$ for some $k$ divides $\mu$, (c)
gives $\sum_\pi\deg\pi\,E(\pi)\le\deg\mu$, and $h$ is monotone.
\end{proof}

\begin{proof}[Proof of \cref{thm:fixed}(a)]
We first prove the statement for $A,B\in\Endo(V)$, with $\dim\Img$ in place of $\rank$ and the
minimal polynomial of the endomorphism $A$. Let $r=\dim\Img[A,B]$ and let a finite set $\iota$, a
primary cyclic decomposition $(g_i,p_i,e_i)_{i\in\iota}$ and $L$ be given by
\cref{lem:fixed-eliminate}(e). Let $y_k=0$ for $k\in L$ and $y_k=g_k$ for $k\notin L$,
let $\Phi=\Phi_y$ be the map of \cref{lem:fixed-decomp}(d), and $B'=B\Phi$. For every $k$ we have
$F[A]y_k\subseteq\ker[A,B]$. For $v=\sum_ka_k(A)g_k$ the vector $\Phi v=\sum_ka_k(A)y_k$ therefore lies
in $\ker[A,B]$, so $AB\Phi v=BA\Phi v=B\Phi Av$, that is, $AB'=B'A$. For $k\notin L$ and every $w$,
$(B-B')(w(A)g_k)=B(w(A)g_k)-B(w(A)g_k)=0$, so $\dim\Img(B-B')\le\sum_{k\in L}\deg(p_k^{e_k})$ by
\cref{lem:fixed-decomp}(e). The minimal polynomial $\mu_A$ is nonzero and divisible by every
$p_k^{e_k}$ by \cref{lem:fixed-decomp}(b). Apply \cref{lem:fixed-count}(d) with $\mu=\mu_A$,
$h(t)=r\binom{t+1}2$ and $c(E,j)=r$; here $h$ is monotone with $h(0)=0$ and superadditive by \cref{lem:fixed-count}(a), and
$\sum_{j=0}^Erj=r\binom{E+1}2$. This gives $\dim\Img(B-B')\le r\binom{q+1}2$ with $q=\deg\mu_A$.

For $A,B\in M_n(F)$ apply this to $V=F^n$ and the endomorphisms defined by $A$ and $B$, and let
$B'$ also denote the matrix of the resulting endomorphism. The map from $M_n(F)$ to $\Endo(F^n)$ is an
isomorphism of algebras, so it preserves commutation, differences, products and minimal polynomials,
and the rank of a matrix is the dimension of the image of its endomorphism.
\end{proof}

For the invertible case we use the following subspaces. The map $B'=B\Phi$ of the proof of (a) kills the summands
in $L$ and is not invertible. In (b), $B'$ is $\Phi_y$ for a family $y$ that agrees with $Bg_k$ on as
many summands as possible: by \cref{lem:fixed-exchange}(c), $\Phi_y$ is injective once the vectors
$s_k(y)$ are nonzero and, for each type $(p,e)$, the cyclic subspaces generated by the vectors
$s_k(y)$ of that type are independent modulo $K(p,e)$, and \cref{lem:fixed-maximal} bounds the number
of summands outside $L$ that must get a new image. For $p\in F[x]$ and $j\in\mathbb N$ let
\[
K(p,j)=\ker p(A)\cap\Img p(A)^j.
\]
For a subspace $S$, subspaces $W_k$ for $k\in\iota$ and a finite set $J\subseteq\iota$, the family
$(W_k)_{k\in J}$ is independent modulo $S$ if, whenever $w_k\in W_k$ for $k\in J$ and
$\sum_{k\in J}w_k\in S$, we have $w_k=0$ for every $k\in J$. For a primary cyclic decomposition we
write $s_i=p_i^{e_i-1}(A)g_i$, and $s_k(y)=p_k^{e_k-1}(A)y_k$ for $y\colon\iota\to V$.

\begin{lemma}\label{lem:fixed-independent}
Let $S$ be a subspace, $W_k$ subspaces for $k\in\iota$ and $J\subseteq\iota$ finite, and write
$N_J=S+\sum_{j\in J}W_j$.
\begin{enumerate}[label=(\alph*)]
\item If $(W_k)_{k\in J}$ is independent modulo $S$, then so is $(W_k)_{k\in J'}$ modulo $S'$ for
  $J'\subseteq J$ and every subspace $S'\subseteq S$, and so is $(W'_k)_{k\in J}$ for subspaces with
  $W'_k=W_k$ for $k\in J$.
\item Let $k\notin J$. If $(W_j)_{j\in J}$ is independent modulo $S$ and $N_J\cap W_k=0$, then
  $(W_j)_{j\in J\cup\{k\}}$ is independent modulo $S$. Conversely, if $(W_j)_{j\in J\cup\{k\}}$ is
  independent modulo $S$, then $N_J\cap W_k=0$.
\item If $(W_k)_{k\in J}$ is independent modulo $S$, then $\dim N_J=\dim S+\sum_{j\in J}\dim W_j$.
\item For every finite $C\subseteq\iota$ there is $J\subseteq C$ such that $(W_k)_{k\in J}$ is
  independent modulo $S$ and $N_J\cap W_k\ne0$ for every $k\in C\setminus J$.
\item If $S$ and all $W_k$ are $A$-invariant, then $N_J$ is $A$-invariant.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Extend a family on $J'$ by $0$ to $J$. (b) If $\sum_{j\in J\cup\{k\}}w_j\in S$, then
$w_k\in N_J\cap W_k$, so $w_k=0$, and then $w_j=0$ for $j\in J$ by hypothesis. Conversely, if
$z=s+\sum_{j\in J}w_j$ with $s\in S$ lies in $W_k$, put $w_k=-z$; then $\sum_{j\in J\cup\{k\}}w_j=-s\in
S$, so $z=0$. (c) By induction on $J$, using (a), (b) and
$\dim(N_J+W_k)+\dim(N_J\cap W_k)=\dim N_J+\dim W_k$. (d) Among the subsets of $C$ whose family is
independent modulo $S$, of which $\emptyset$ is one, take $J$ of largest cardinality. If
$N_J\cap W_k=0$ for some $k\in C\setminus J$, then $J\cup\{k\}$ would be larger by (b). (e) $A$ maps
$s+\sum_jw_j$ to $As+\sum_jAw_j$.
\end{proof}

\begin{lemma}\label{lem:fixed-socle}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Every nonzero $A$-invariant subspace $W$ contains some $z\ne0$ with $p(A)z=0$ for a monic
  irreducible $p\in F[x]$.
\item For $p\in F[x]$ and $j\in\mathbb N$ the subspace $K(p,j)$ is $A$-invariant. If $e>0$ and
  $p^e(A)y=0$, then $p(A)p^{e-1}(A)y=0$, and $p^{e-1}(A)y\in K(p,j)$ for every $j<e$.
\end{enumerate}
Let $(g_i,p_i,e_i)_{i\in\iota}$ be a primary cyclic decomposition of $V$ under $A$.
\begin{enumerate}[label=(\alph*),resume]
\item For every $i$ we have $p_i(A)s_i=0$, $s_i\ne0$, $\dim F[A]s_i=\deg p_i$ and
  $F[A]s_i\subseteq F[A]g_i$.
\item Let $p$ be monic and irreducible and $j\in\mathbb N$. Then
  \[
  K(p,j)\subseteq\sum_{k:\,p_k=p,\ e_k>j}F[A]s_k,\qquad
  \dim K(p,j)\le\bigl|\{k:p_k=p,\ e_k>j\}\bigr|\deg p,
  \]
  and the family $(F[A]s_k)_{k\in I(p,j)}$ is independent modulo $K(p,j)$. For every finite
  $J\subseteq\iota$ the family $(F[A]s_k)_{k\in J}$ is independent modulo $0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $v\in W$ be nonzero. We show by induction on the factorisation of a nonzero $f\in F[x]$ that
if $f(A)v=0$ for a nonzero $v\in W$, then $W$ contains a vector as claimed; this applies to
$f=\mu_A$, which is nonzero. A nonzero constant does not annihilate $v\ne0$. If $f=a\pi$ with $\pi$
irreducible, then either $a(A)v=0$ and the induction hypothesis applies to $a$, or $z=a(A)v\in W$ is
nonzero with $\pi(A)z=f(A)v=0$; divide $\pi$ by its leading coefficient.

(b) $A$ commutes with $p(A)$ and with $p(A)^j$. We have $p(A)p^{e-1}(A)y=p^e(A)y=0$ and
$p^{e-1}(A)y=p(A)^j\bigl(p^{e-1-j}(A)y\bigr)$.

(c) The first claim is (b). If $s_i=0$, then $p_i^{e_i}$ divides $p_i^{e_i-1}$ by
\cref{lem:fixed-decomp}(b), which is impossible. Then \cref{lem:fixed-cyclic}(e) gives the dimension,
and \cref{lem:fixed-cyclic}(a) the inclusion.

(d) Let $v=p(A)^ju\in\ker p(A)$ with $u=\sum_ka_k(A)g_k$. Then $\sum_k(p^{j+1}a_k)(A)g_k=p(A)v=0$, so
$p_k^{e_k}$ divides $p^{j+1}a_k$ for every $k$. If $p_k=p$ and $e_k>j$, cancelling $p^{j+1}$ gives
$a_k=cp^{e_k-1-j}$, so $(p^ja_k)(A)g_k=c(A)s_k\in F[A]s_k$. If $p_k=p$ and $e_k\le j$, then
$p_k^{e_k}$ divides $p^j$ and $(p^ja_k)(A)g_k=0$. If $p_k\ne p$, then $p_k$ and $p$ are coprime by
\cref{lem:fixed-count}(c), hence so are $p_k^{e_k}$ and $p^{j+1}$, so $p_k^{e_k}$ divides $a_k$ and again the term is $0$. Hence
$v=\sum_k(p^ja_k)(A)g_k$ lies in the stated sum. The dimension bound follows by (c). If $w_k\in
F[A]s_k$ for $k\in I(p,j)$ and $\sum_{k\in I(p,j)}w_k\in K(p,j)$, write this sum as $\sum_{k\in I'}w'_k$
with $w'_k\in F[A]s_k$ and $I'=\{k:p_k=p,\ e_k>j\}$, which is disjoint from $I(p,j)$; then
\cref{lem:fixed-decomp}(c), applied on $I(p,j)\cup I'$ with (c), gives $w_k=0$. The last claim is
\cref{lem:fixed-decomp}(c) with (c).
\end{proof}

\begin{lemma}\label{lem:fixed-maximal}
Let $(g_i,p_i,e_i)_{i\in\iota}$ be a primary cyclic decomposition of $V$ under $A$ and let
$B\in\Endo(V)$.
\begin{enumerate}[label=(\alph*)]
\item Let $k\in\iota$ with $F[A]g_k\subseteq\ker[A,B]$. Then $B(w(A)z)=w(A)(Bz)$ for all $z\in F[A]g_k$
  and $w\in F[x]$, $p_k^{e_k}(A)Bg_k=0$, $Bs_k=p_k^{e_k-1}(A)Bg_k$ and $p_k(A)Bs_k=0$. If $B$ is
  injective, then $Bs_k\ne0$ for every $k\in\iota$.
\item Let $B$ be injective and let $L\subseteq\iota$ satisfy $F[A]g_k\subseteq\ker[A,B]$ for every
  $k\notin L$. Let $p$ be monic and irreducible, $e\in\mathbb N$, $G=\{k\notin L:p_k=p,\ e_k=e\}$ and
  $J\subseteq G$ such that $K(p,e)+\sum_{j\in J}F[A]Bs_j$ meets $F[A]Bs_k$ nontrivially for every
  $k\in G\setminus J$. Then
  \[
  |G\setminus J|\le\bigl|\{k\in L:p_k=p,\ e_k>e\}\bigr|.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) On the $A$-invariant subspace $F[A]g_k\subseteq\ker[A,B]$ we have $BAz=ABz$, so the first claim is
\cref{lem:fixed-cyclic}(b). The next two follow with $z=g_k$, and the fourth from the third by
\cref{lem:fixed-socle}(b). If $B$ is injective, $Bs_k\ne0$ because $s_k\ne0$.

(b) Let $M=K(p,e)+\sum_{j\in J}F[A]Bs_j$ and $Y=\{k\notin L:p_k=p,\ e_k>e\}$. By
\cref{lem:fixed-socle}(b) and \cref{lem:fixed-independent}(e), $M$ is $A$-invariant. For $k\notin L$,
(a) and \cref{lem:fixed-cyclic}(b) give $B(F[A]s_k)=F[A]Bs_k$. We show $F[A]Bs_k\subseteq M$ for
$k\in Y\cup G$. For $k\in Y$, $Bs_k=p^{e_k-1}(A)Bg_k$ with $p^{e_k}(A)Bg_k=0$ and $e<e_k$, so
$Bs_k\in K(p,e)$ by \cref{lem:fixed-socle}(b), and $F[A]Bs_k\subseteq K(p,e)$ by
\cref{lem:fixed-cyclic}(a). For $k\in J$ this is clear. For $k\in G\setminus J$, $p(A)Bs_k=0$ by (a)
and $M$ meets $F[A]Bs_k$ nontrivially, so $F[A]Bs_k\subseteq M$ by \cref{lem:fixed-cyclic}(e). Hence
$B$ maps $\sum_{k\in Y\cup G}F[A]s_k$ into $M$. As $B$ is injective, $Y\cap G=\emptyset$ and the
family $(F[A]s_k)_k$ is independent modulo $0$ with summands of dimension $\deg p$
(\cref{lem:fixed-socle}(c) and (d), \cref{lem:fixed-independent}(c)), the image has dimension
$(|Y|+|G|)\deg p$. On the other hand, by \cref{lem:fixed-socle}(d) and \cref{lem:fixed-cyclic}(d),
$\dim M\le|\{k:p_k=p,\ e_k>e\}|\deg p+|J|\deg p$. Dividing by $\deg p>0$ and writing
$|\{k:p_k=p,\ e_k>e\}|=|\{k\in L:p_k=p,\ e_k>e\}|+|Y|$ gives
$|G|-|J|\le|\{k\in L:p_k=p,\ e_k>e\}|$, and $|G\setminus J|=|G|-|J|$ as $J\subseteq G$.
\end{proof}

\begin{lemma}\label{lem:fixed-exchange}
Let $(g_i,p_i,e_i)_{i\in\iota}$ be a primary cyclic decomposition of $V$ under $A$.
\begin{enumerate}[label=(\alph*)]
\item Let $p$ be monic and irreducible, $e\in\mathbb N$, $M\subseteq\iota$ with $|M|<|I(p,e)|$ and
  $z_m\in V$ with $p(A)z_m=0$ for $m\in M$. Then there is $j\in I(p,e)$ with
  $\bigl(K(p,e)+\sum_{m\in M}F[A]z_m\bigr)\cap F[A]s_j=0$.
\item Let $B\in\Endo(V)$, let $L\subseteq\iota$ satisfy $F[A]g_k\subseteq\ker[A,B]$ for every
  $k\notin L$, and let $T\subseteq\iota$ be disjoint from $L$ such that for all $p\in F[x]$ and
  $e\in\mathbb N$ the family $(F[A]Bs_k)_{k\in I(p,e)\cap T}$ is independent modulo $K(p,e)$. Then
  there is $y\colon\iota\to V$ with $y_k=Bg_k$ for $k\in T$, with $y_k=g_j$ for some $j$ of the same
  type as $k$ for every $k\notin T$, and such that for all $p\in F[x]$ and $e\in\mathbb N$ the family
  $(F[A]s_k(y))_{k\in I(p,e)}$ is independent modulo $K(p,e)$.
\item Let $y\colon\iota\to V$ satisfy $p_k^{e_k}(A)y_k=0$ and $s_k(y)\ne0$ for every $k$, and let
  the family $(F[A]s_k(y))_{k\in I(p,e)}$ be independent modulo $K(p,e)$ for all $p\in F[x]$ and
  $e\in\mathbb N$. Then $\Phi_y$ is injective.
\item Let $L\subseteq\iota$ and $r\in\mathbb N$ be such that $L$ contains at most $r$ indices of each
  type. Then $|\{k\in L:p_k=p_i,\ e_k>e_i\}|\le(E(p_i)-e_i)r$ for every $i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $X=K(p,e)+\sum_{m\in M}F[A]z_m$, which is $A$-invariant by \cref{lem:fixed-socle}(b) and
\cref{lem:fixed-independent}(e). Suppose that $X$ meets $F[A]s_j$ nontrivially for every
$j\in I(p,e)$. Since $p(A)s_j=0$, \cref{lem:fixed-cyclic}(e) gives $F[A]s_j\subseteq X$, so
$K(p,e)+\sum_{j\in I(p,e)}F[A]s_j\subseteq X$. By \cref{lem:fixed-socle}(c), (d) and
\cref{lem:fixed-independent}(c) the left side has dimension $\dim K(p,e)+|I(p,e)|\deg p$, and by
\cref{lem:fixed-cyclic}(d) $\dim X\le\dim K(p,e)+|M|\deg p$. As $\deg p>0$, this contradicts
$|M|<|I(p,e)|$.

(b) We show, by induction on finite sets $U$ disjoint from $T$, that there is $y$ with $y_k=Bg_k$ for
$k\in T$, with $y_k=g_j$ for some $j$ of the type of $k$ for every $k\in U$, and such that
$(F[A]s_k(y))_{k\in I(p,e)\cap(T\cup U)}$ is independent modulo $K(p,e)$ for all $p,e$; the case
$U=\iota\setminus T$ is the claim. For $U=\emptyset$ take $y_k=Bg_k$ for all $k$; for $k\in T$ we have
$s_k(y)=p_k^{e_k-1}(A)Bg_k=Bs_k$ by \cref{lem:fixed-maximal}(a), so the hypothesis gives the
independence. For the step from $U$ to $U\cup\{a\}$ with $a\notin T\cup U$, let $(p,e)$ be the type
of $a$ and $M=I(p,e)\cap(T\cup U)$. Then $a\in I(p,e)\setminus M$, so $|M|<|I(p,e)|$. Every $s_m(y)$
with $m\in M$ is annihilated by $p(A)$, by \cref{lem:fixed-socle}(b): for $m\in T$ because
$p^e(A)Bg_m=0$ by \cref{lem:fixed-maximal}(a), and for $m\in U$ because $y_m$ is a generator of type
$(p,e)$. Part (a) gives $j\in I(p,e)$ with $\bigl(K(p,e)+\sum_{m\in M}F[A]s_m(y)\bigr)\cap F[A]s_j=0$.
Put $y_a=g_j$, so that $s_a(y)=s_j$, and keep all other $y_k$. By \cref{lem:fixed-independent}(a)
and (b) the family of type $(p,e)$ remains independent on $M\cup\{a\}$, and the families of the other
types do not involve $a$.

(c) The kernel of $\Phi_y$ is $A$-invariant by \cref{lem:fixed-decomp}(d). If it is nonzero,
\cref{lem:fixed-socle}(a) gives $z\ne0$ in it and a monic irreducible $p$ with $p(A)z=0$. Then
$z\in K(p,0)$, so $z=\sum_k\mu_k$ with $\mu_k\in F[A]s_k$, $p_k=p$ and $e_k>0$, by
\cref{lem:fixed-socle}(d). For $\mu_k=w(A)s_k$ we have $\Phi_y(\mu_k)=w(A)s_k(y)\in F[A]s_k(y)$, by
\cref{lem:fixed-decomp}(d). Some $\mu_k$ is nonzero, as $z\ne0$; among the $k$ with $\mu_k\ne0$ choose
$i_0$ with the least exponent $e_0$. From $\sum_k\Phi_y(\mu_k)=\Phi_y(z)=0$: for $e_k>e_0$ the term
$\Phi_y(\mu_k)$ lies in $K(p,e_0)$, by \cref{lem:fixed-socle}(b) and \cref{lem:fixed-cyclic}(a), since
$p^{e_k}(A)y_k=0$; for $e_k<e_0$ the term is $0$ by the choice of $i_0$. Hence
$\sum_{k\in I(p,e_0)}\Phi_y(\mu_k)\in K(p,e_0)$, and independence gives $\Phi_y(\mu_{i_0})=0$. Writing
$\mu_{i_0}=w(A)s_{i_0}$, this says $w(A)s_{i_0}(y)=0$. As $s_{i_0}(y)\ne0$ is annihilated by $p(A)$,
\cref{lem:fixed-cyclic}(c) shows that $p$ divides $w$, so $\mu_{i_0}=w(A)s_{i_0}=0$, a contradiction.

(d) The set is the union, over $e_i<f\le E(p_i)$, of the sets of indices of type $(p_i,f)$ in $L$,
each with at most $r$ elements.
\end{proof}

\begin{proof}[Proof of \cref{thm:fixed}(b)]
As for (a), it suffices to treat $A,B\in\Endo(V)$ with $B$ invertible, since the isomorphism of
algebras $M_n(F)\to\Endo(F^n)$ preserves invertibility. Let $r=\dim\Img[A,B]$ and let a finite set
$\iota$, a primary cyclic decomposition $(g_i,p_i,e_i)_{i\in\iota}$ and $L$ be given by
\cref{lem:fixed-eliminate}(e). For $p\in F[x]$ and
$e\in\mathbb N$ let $G(p,e)=\{k\notin L:p_k=p,\ e_k=e\}$, and let $J(p,e)\subseteq G(p,e)$ be given by
\cref{lem:fixed-independent}(d) for $S=K(p,e)$ and $W_k=F[A]Bs_k$: the family
$(F[A]Bs_k)_{k\in J(p,e)}$ is independent modulo $K(p,e)$, and $K(p,e)+\sum_{j\in J(p,e)}F[A]Bs_j$
meets $F[A]Bs_k$ nontrivially for every $k\in G(p,e)\setminus J(p,e)$. Let $T$ be the set of $k$ with
$k\in J(p_k,e_k)$. Then $T$ is disjoint from $L$ and $I(p,e)\cap T=J(p,e)$.

\Cref{lem:fixed-exchange}(b) gives $y$. Then $p_k^{e_k}(A)y_k=0$ for every $k$, by
\cref{lem:fixed-maximal}(a) for $k\in T$ and by \cref{lem:fixed-decomp}(b) for $k\notin T$. Moreover
$s_k(y)\ne0$ for every $k$: for $k\in T$ it is $Bs_k\ne0$ by \cref{lem:fixed-maximal}(a), as $B$ is
injective, and for $k\notin T$ it is $s_j\ne0$ for some $j$, by \cref{lem:fixed-socle}(c). Let
$B'=\Phi_y$. It commutes with $A$ by \cref{lem:fixed-decomp}(d) and is injective by
\cref{lem:fixed-exchange}(c), hence invertible. For $k\in T$ and every $w$,
$B'(w(A)g_k)=w(A)Bg_k=B(w(A)g_k)$ by \cref{lem:fixed-maximal}(a), so
$\dim\Img(B-B')\le\sum_{k\notin T}\deg(p_k^{e_k})$ by \cref{lem:fixed-decomp}(e).

Let $i\in\iota$. An index $k\notin T$ of the type of $i$ lies in $L$, which contains at most $r$ such
indices, or in $G(p_i,e_i)\setminus J(p_i,e_i)$, which has at most $(E(p_i)-e_i)r$ elements by
\cref{lem:fixed-maximal}(b) and \cref{lem:fixed-exchange}(d). So at most $r(E(p_i)-e_i+1)$ indices of
each type lie outside $T$. Apply \cref{lem:fixed-count}(d) to the set $\iota\setminus T$ with
$\mu=\mu_A$, $h(t)=r\binom{t+2}3$ and $c(E,j)=r(E-j+1)$; here $h$ is monotone with $h(0)=0$ and superadditive, and
$\sum_{j=0}^Er(E-j+1)j=r\binom{E+2}3$ by \cref{lem:fixed-count}(a). This gives
$\dim\Img(B-B')\le r\binom{q+2}3$.
\end{proof}

\subsection{Instability with one matrix fixed}

We use the notation $M_J(F)$ and $e_p$ of \cref{sec:consequences}. For $m\in\mathbb N$ let
$J_m=\{0,\dots,2m-1\}$, and let $S,U\in M_{J_m}(F)$ be given by $Se_i=e_{i+1\bmod2m}$, and $Ue_i=e_i+e_{i+m}$ for
$i<m$, $Ue_i=e_i$ for $i\ge m$. Let $A_m=S\oplus U$ and $B_m=U\oplus S$ be the block diagonal matrices in
$M_{J_m\sqcup J_m}(F)$, whose rows and columns are indexed by the disjoint union of two copies of
$J_m$, with $S$, respectively $U$, in the block of the first copy.

\begin{proposition}\label{prop:fixed-unstable}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $m\ge1$ and let $F$ be a field. Then $\rank(A_mB_m-B_mA_m)=4$, $m\le\rank(B_m-B')$ for
  every $B'\in M_{J_m\sqcup J_m}(F)$ with $A_mB'=B'A_m$, and $m\le\rank(A_m-A')$ for every
  $A'\in M_{J_m\sqcup J_m}(F)$ with $A'B_m=B_mA'$.
\item Let $F$ be a field and let $\varepsilon\le1/4$ and $\delta>0$ be real numbers. It is not true
  that for every $n\in\mathbb N$ all $A,B\in M_n(F)$ with $\rank(AB-BA)<\delta n$ have a
  $B'\in M_n(F)$ with $AB'=B'A$ and $\rank(B-B')<\varepsilon n$, and it is not true that for every
  $n\in\mathbb N$ all $A,B\in M_n(F)$ with $\rank(AB-BA)<\delta n$ have an $A'\in M_n(F)$ with
  $A'B=BA'$ and $\rank(A-A')<\varepsilon n$.
\end{enumerate}
\end{proposition}

Earlier examples with one matrix fixed are given over the complex numbers by Glebsky and Rivera
\cite[Theorem~8]{GlebskyRivera2008} and over every field with at least $2k$ distinct nonzero elements
by Wright \cite{WrightC80}; see \cref{sec:intro}.

\begin{lemma}\label{lem:fixed-rank}
Let $F$ be a field, $J$ a finite set and $X,Y,P,Q,M\in M_J(F)$.
\begin{enumerate}[label=(\alph*)]
\item $\rank(X+Y)\le\rank X+\rank Y$, $\rank(-X)=\rank X$ and $\rank(PQ-QP)\le2\rank Q$.
\item Let $\kappa$ be a finite set, $c,s\colon\kappa\to J$ maps with $s$ injective and
  $w\colon\kappa\to F$ with $w(t)\ne0$ for every $t$. If $Me_{c(t)}=w(t)e_{s(t)}$ for every
  $t\in\kappa$, then $|\kappa|\le\rank M$.
\item If $J_0\subseteq J$ and $Me_j=0$ for every $j\notin J_0$, then $\rank M\le|J_0|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The column space of $X+Y$ lies in the sum of those of $X$ and $Y$; $-X$ and $X$ have the same
column space; and $PQ-QP=PQ+(-Q)P$, where the rank of a product is at most the rank of each factor.
(b) The columns $w(t)e_{s(t)}$ are nonzero multiples of pairwise distinct standard basis vectors,
hence linearly independent, and lie in the column space of $M$. (c) The column space of $M$ is
spanned by the columns with index in $J_0$.
\end{proof}

\begin{lemma}\label{lem:fixed-shift}
Let $m\in\mathbb N$, let $F$ be a field and let $i<2m$.
\begin{enumerate}[label=(\alph*)]
\item $Se_i=e_{i+1}$ if $i+1<2m$ and $Se_i=e_0$ if $i+1=2m$. For $L\le2m$, $S^Le_i=e_{i+L}$ if $i+L<2m$
  and $S^Le_i=e_{i+L-2m}$ otherwise. $Ue_i=e_i+e_{i+m}$ if $i<m$ and $Ue_i=e_i$ if $i\ge m$.
\item $(S^mU-US^m)e_i=e_i$ if $i<m$ and $(S^mU-US^m)e_i=-e_i$ if $i\ge m$.
\item $(SU-US)e_i$ equals $e_0$ if $i=m-1$, equals $-e_m$ if $i=2m-1$, and is $0$ otherwise. In
  particular the entry of $SU-US$ in row $p$ and column $j$ is $1$ if $p=0$ and $j=m-1$, is $-1$ if
  $p=m$ and $j=2m-1$, and is $0$ otherwise.
\item If $X\in M_{J_m}(F)$ satisfies $SX=XS$, then $m\le\rank(U-X)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first and third claims are the definitions, and the second follows by induction on $L$.

(b) By (a), $S^me_k=e_{k+m}$ for $k<m$ and $S^me_k=e_{k-m}$ for $m\le k<2m$. If $i<m$, then
$S^mUe_i=S^me_i+S^me_{i+m}=e_{i+m}+e_i$ and $US^me_i=Ue_{i+m}=e_{i+m}$. If $i\ge m$, then
$S^mUe_i=S^me_i=e_{i-m}$ and $US^me_i=Ue_{i-m}=e_{i-m}+e_i$.

(c) If $i+1<m$, then $SUe_i=e_{i+1}+e_{i+m+1}=Ue_{i+1}=USe_i$. If $i=m-1$, then
$SUe_i=e_m+Se_{2m-1}=e_m+e_0$ and $USe_i=Ue_m=e_m$. If $m\le i$ and $i+1<2m$, then
$SUe_i=e_{i+1}=Ue_{i+1}=USe_i$. If $i=2m-1$, then $SUe_i=e_0$ and $USe_i=Ue_0=e_0+e_m$.

(d) $S^m$ commutes with $X$, so $S^m(U-X)-(U-X)S^m=S^mU-US^m$. By (b) and
\cref{lem:fixed-rank}(b) with $\kappa=J_m$, $c=s$ the identity and $w(i)=\pm1$, this matrix has rank
at least $2m$; by \cref{lem:fixed-rank}(a) its rank is at most $2\rank(U-X)$.
\end{proof}

\begin{proof}[Proof of \cref{prop:fixed-unstable}]
(a) Multiplying blockwise, $A_mB_m-B_mA_m=(SU-US)\oplus(-(SU-US))$. By \cref{lem:fixed-shift}(c) only the
columns with index $m-1$ and $2m-1$ in each of the two copies of $J_m$ are nonzero, so
$\rank(A_mB_m-B_mA_m)\le4$ by \cref{lem:fixed-rank}(c). These four columns are $e_0$ and $-e_m$ in the first
copy and $-e_0$ and $e_m$ in the second copy, and $0\ne m$, so $\rank(A_mB_m-B_mA_m)\ge4$ by
\cref{lem:fixed-rank}(b). Let $A_mB'=B'A_m$, and let $B'_{11}$ be the block of $B'$ with rows and columns
in the first copy. Comparing these blocks of $A_mB'$ and $B'A_m$ gives $SB'_{11}=B'_{11}S$, so
$m\le\rank(U-B'_{11})$ by \cref{lem:fixed-shift}(d). As $U-B'_{11}$ is a submatrix of $B_m-B'$, its
rank is at most $\rank(B_m-B')$. If $A'B_m=B_mA'$, the blocks with rows and columns in the second copy give
$A'_{22}S=SA'_{22}$, and the same argument gives $m\le\rank(U-A'_{22})\le\rank(A_m-A')$.

(b) Suppose that the first statement holds. Choose $m\in\mathbb N$ with $m>1/\delta$; then $m\delta>1$
and $m\ge1$. Let $n=4m$ and renumber $J_m\sqcup J_m$ as $\{0,\dots,4m-1\}$; this renumbering is an
isomorphism of algebras $M_{J_m\sqcup J_m}(F)\to M_n(F)$ that preserves ranks. Let $A_0,B_0\in M_n(F)$
correspond to $A_m,B_m$. By (a), $\rank(A_0B_0-B_0A_0)=4<4m\delta=\delta n$, so there is $B'$
commuting with $A_0$ with $\rank(B_0-B')<\varepsilon n\le m$. The matrix corresponding to $B'$
commutes with $A_m$, so (a) and the invariance of rank under the renumbering give
$m\le\rank(B_0-B')$, a contradiction. Suppose that the second statement held, and let
$X,Y\in M_n(F)$ with $\rank(XY-YX)<\delta n$. Since $\rank(YX-XY)=\rank(XY-YX)$ by
\cref{lem:fixed-rank}(a), the second statement for the pair $(Y,X)$ gives $Y'$ with $Y'X=XY'$ and
$\rank(Y-Y')<\varepsilon n$. So the first statement would hold with $B'=Y'$, which was just shown to
be false.
\end{proof}

\begin{corollary}\label{cor:fixed-degree}
Let $m\ge1$, let $F$ be a field, let $A_m\in M_{J_m\sqcup J_m}(F)$ be as in
\cref{prop:fixed-unstable} and let $q$ be the degree of its minimal polynomial. Then
$m\le4\binom{q+1}2$.
\end{corollary}

\begin{proof}
Renumber $J_m\sqcup J_m$ as $\{0,\dots,4m-1\}$ as in the proof of \cref{prop:fixed-unstable}(b), and
let $A_0,B_0\in M_{4m}(F)$ correspond to $A_m,B_m$. The renumbering is an isomorphism of algebras,
so $A_0$ has the same minimal polynomial as $A_m$, and $\rank(A_0B_0-B_0A_0)=4$ by
\cref{prop:fixed-unstable}(a). \Cref{thm:fixed}(a) gives $B'$ commuting with $A_0$ with
$\rank(B_0-B')\le4\binom{q+1}2$. The matrix corresponding to $B'$ commutes with $A_m$, and
\cref{prop:fixed-unstable}(a) and the invariance of rank under the renumbering give
$m\le\rank(B_0-B')$.
\end{proof}

By \cref{cor:fixed-degree}, for the matrices of \cref{prop:fixed-unstable} the factor $\binom{q+1}2$
of \cref{thm:fixed}(a) is at least $m/4$; this is how \cref{thm:fixed,prop:fixed-unstable} are
consistent. Over a fixed field the two regimes
compare as follows.

\begin{corollary}\label{cor:regimes}
Let $F$ be a field and let $\varepsilon$ be a real number with $0<\varepsilon\le1/4$.
\begin{enumerate}[label=(\alph*)]
\item There is a real number $\delta>0$ such that for every $n\in\mathbb N$ all $A,B\in M_n(F)$ with
  $\rank(AB-BA)<\delta n$ have $A',B'\in M_n(F)$ with $A'B'=B'A'$, $\rank(A-A')<\varepsilon n$ and
  $\rank(B-B')<\varepsilon n$.
\item For every real number $\delta>0$ it is not true that for every $n\in\mathbb N$ all
  $A,B\in M_n(F)$ with $\rank(AB-BA)<\delta n$ have a $B'\in M_n(F)$ with $AB'=B'A$ and
  $\rank(B-B')<\varepsilon n$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) is \cref{thm:main} for $\varepsilon$ and the field $k=F$, without the clauses on invertibility,
and (b) is the first statement of \cref{prop:fixed-unstable}(b).
\end{proof}

%% file: sections/prelim.tex
This section collects the linear algebra used throughout: the calculus of ranks of linear maps and
of commutators, the defect of a subspace under an endomorphism together with the compression of an
endomorphism to a subspace, block sums of endomorphisms over a decomposition of the space into
three subspaces, and the kernels of the powers of an endomorphism. All statements hold over an
arbitrary field, with constants that depend only on the integer parameters written in them.

\subsection{Conventions}

Throughout, $k$ is a field. Unless said otherwise, $U$, $V$, $W$, $Y$ and $Z$ denote
finite-dimensional vector spaces over $k$, and $\dim$ is the dimension over $k$. We write
$\Endo(V)$ for the $k$-algebra of $k$-linear endomorphisms of $V$; the product $FG$ of
$F,G\in\Endo(V)$ is the composition $F\circ G$, the unit is the identity $1=1_V$, and
$F\in\Endo(V)$ is invertible if it is a unit of $\Endo(V)$. For a subspace $Z\subseteq V$ we write
$\iota_Z\colon Z\to V$ for the inclusion. We write $V=Z\oplus C$ if $Z$ and $C$ are subspaces of $V$
with $Z\cap C=0$ and $Z+C=V$, and then call $C$ a complement of $Z$. For natural numbers $a$ and
$b$ we write $a\tm b=\max(a-b,0)$; where $b\le a$ is evident we write $a-b$.

\subsection{Ranks and commutators}

\begin{definition}\label{def:rank}
The rank of a linear map $f\colon U\to W$ is the natural number $\rk f=\dim\Img f$. The commutator
of $F,G\in\Endo(V)$ is $[F,G]=FG-GF$.
\end{definition}

Ranks are never normalised by a dimension in \cref{sec:prelim,sec:eval,sec:indep,sec:poly}.

\begin{lemma}\label{lem:rank}
Let $f,g\colon U\to W$ be linear, $c\in k$ and $F,G,H\in\Endo(V)$.
\begin{enumerate}[label=(\alph*)]
\item $\rk f\le\dim U$, and $\rk0=0$.
\item $\rk(f+g)\le\rk f+\rk g$, $\rk(f-g)\le\rk f+\rk g$, $\rk(-f)=\rk f$ and
  $\rk(f-g)=\rk(g-f)$; for linear maps $f_i\colon U\to W$ indexed by a finite set $s$,
  $\rk\sum_{i\in s}f_i\le\sum_{i\in s}\rk f_i$.
\item $\rk(cf)\le\rk f$, with equality if $c\ne0$.
\item For linear $f\colon U\to W$ and $g\colon W\to Y$, $\rk(g\circ f)\le\rk g$ and
  $\rk(g\circ f)\le\rk f$; in particular $\rk(FG)\le\rk F$ and $\rk(FG)\le\rk G$.
\item If $\rk f=0$ then $f=0$.
\item $\rk1_V=\dim V$.
\item $\rk(F-H)\le\rk(F-G)+\rk(G-H)$.
\end{enumerate}
\end{lemma}
\begin{proof}
All parts follow from the definitions: (b) from $\Img(f+g)\subseteq\Img f+\Img g$ and
$\Img(-f)=\Img f$, with induction on the number of elements of $s$ for finite sums; (c) from
$\Img(cf)\subseteq\Img f$ and $f=c^{-1}(cf)$; (d) from $\Img(g\circ f)=g(\Img f)\subseteq\Img g$;
and (g) from $F-H=(F-G)+(G-H)$ and (b).
\end{proof}

\begin{lemma}\label{lem:kernel}
Let $f\colon U\to W$ and $g\colon W\to Y$ be linear, let $S,S_1,S_2\subseteq U$ be subspaces and
let $F,G\colon U\to W$ be linear.
\begin{enumerate}[label=(\alph*)]
\item $\rk f+\dim\ker f=\dim U$, and $\dim f(S)+\dim(\ker f\cap S)=\dim S$.
\item $\dim S_1\le\dim(S_1\cap S_2)+(\dim U-\dim S_2)$, and $\dim(S_1\cap S_2)$ equals the dimension
  of the preimage of $S_1$ under $\iota_{S_2}\colon S_2\to U$.
\item $\dim\ker(F+G)\le\dim\ker F+\rk G$ and $\dim\ker F\le\dim\ker G+\rk(F-G)$.
\item $\dim S\le\dim f(S)+\dim\ker f$, and $\rk f\le\dim f(S)+(\dim U-\dim S)$.
\item $\dim\ker(g\circ f)\le\dim\ker g+\dim\ker f$, and $\rk f\le\rk(g\circ f)+\dim\ker g$.
\item If $h\colon U\to Y$ is linear with $\ker h\subseteq\ker f$, then $\rk f\le\rk h$; if
  $\ker h=\ker f$, then $\rk f=\rk h$.
\item If $f$ is surjective, then $\rk(g\circ f)=\rk g$.
\item If $(b_i)_{i\in I}$ is a basis of $U$ indexed by a finite set $I$, and $M\subseteq I$ is a
  subset with $f(b_i)=0$ for all $i\notin M$, then $\rk f\le|M|$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (a) is the rank-nullity theorem, applied for the second identity to $f\circ\iota_S$; the
inclusion $\iota_S$ identifies $\ker(f\circ\iota_S)$ with $\ker f\cap S$. The other parts are dimension counts based on (a) and on
$\dim(X+Y)+\dim(X\cap Y)=\dim X+\dim Y$. For (c), apply (b) to $S_1=\ker(F+G)$ and $S_2=\ker G$ and
note $\ker(F+G)\cap\ker G\subseteq\ker F$; the second bound is the first for $G$ and $F-G$. For (d),
$\Img f=f(S)+f(C)$ for a complement $C$ of $S$. For (e), $f(\ker(g\circ f))\subseteq\ker g$, and the
first bound of (d) for $g$ and $S=\Img f$. For (h), $\Img f$ is spanned by the $f(b_i)$ with $i\in M$.
\end{proof}

\begin{lemma}\label{lem:subspace}
Let $W,K,K_1,K_2\subseteq V$ be subspaces and $E\in\Endo(V)$.
\begin{enumerate}[label=(\alph*)]
\item $\dim W\le\dim(W\cap\ker E)+\rk E$.
\item If $K_1,K_2\subseteq K$ and $K_1\cap K_2=0$, then $\dim K_1+\dim K_2\le\dim K$.
\item For a finite set $s$ and $f_i\in\Endo(V)$ for $i\in s$,
  $\dim V\le\dim\bigcap_{i\in s}\ker f_i+\sum_{i\in s}\rk f_i$, and
  $\dim K\le\dim\bigl(K\cap\bigcap_{i\in s}\ker f_i\bigr)+\sum_{i\in s}\rk f_i$.
\item If $S\subseteq K$ is a subspace and $f\in\Endo(V)$, then
  $\dim f(K)\le\dim f(S)+(\dim K-\dim S)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Parts (a) and (b) follow from \cref{lem:kernel}(a) and the dimension formula. For (c) write
$K_t=\bigcap_{i\in t}\ker f_i$, with $K_\emptyset=V$; \cref{lem:kernel}(b) for $K_{s'}$ and $\ker f_a$ gives
$\dim K_{s'}\le\dim(K_{s'}\cap\ker f_a)+\rk f_a$, and the first bound follows by induction on the
number of elements of $s$. The second bound follows from the first and
$\dim K+\dim K_s\le\dim V+\dim(K\cap K_s)$. Part (d) is the second bound of \cref{lem:kernel}(d)
for $f\circ\iota_K$ and the preimage of $S$ in $K$.
\end{proof}

\begin{lemma}\label{lem:commutator}
Let $F,G,H,X,X',Y,A,B,A',B'\in\Endo(V)$, $c\in k$, $m,D,J\in\mathbb N$ and $p\in k[x]$.
\begin{enumerate}[label=(\alph*)]
\item $[G,F]=-[F,G]$ and $\rk[F,G]=\rk[G,F]$.
\item $[F,GH]=[F,G]H+G[F,H]$ and $[FG,H]=F[G,H]+[F,H]G$; hence $\rk[F,GH]\le\rk[F,G]+\rk[F,H]$.
\item The map $X\mapsto[X,Y]$ is $k$-linear; in particular $[\sum_{i\in s}X_i,Y]=\sum_{i\in s}[X_i,Y]$
  for a finite set $s$, $[cX,Y]=c[X,Y]$ and $[X-X',Y]=[X,Y]-[X',Y]$.
\item $p(F)F=Fp(F)$, so $[p(F),F]=0$; and $[G^m,G]=0$.
\item $\rk[F,G^m]\le m\rk[F,G]$ and $\rk[F^m,G]\le m\rk[F,G]$.
\item $\rk(F^m-G^m)\le m\rk(F-G)$, and $\rk(F^J)\le\rk(G^J)+J\rk(F-G)$.
\item For a finite-dimensional space $Z$, a linear map $\iota\colon Z\to V$, $T\in\Endo(V)$ and
  $T'\in\Endo(Z)$, $\rk(T^D\iota-\iota T'^D)\le D\rk(T\iota-\iota T')$.
\item $\rk[A',B']\le\rk[A,B]+2\rk(A-A')+2\rk(B-B')$.
\item If $c\ne0$ then $\rk((cF)^J)=\rk(F^J)$.
\item $[A-B^D,B]=[A,B]$.
\end{enumerate}
\end{lemma}
\begin{proof}
Parts (a) to (d) and (j) are direct calculations: (b) by expansion, together with
\cref{lem:rank}(b),(d); (c) by bilinearity of composition; (d) because $xp=px$ in $k[x]$; (j) by (c)
and (d). Parts (e), (f) and (g) follow by induction on $m$ and $D$: (e) from (b) and $G^{m+1}=G^mG$, and (f), (g)
from \cref{lem:rank}(b),(d) and the identities
\[
F^{m+1}-G^{m+1}=F^m(F-G)+(F^m-G^m)G,\qquad
T^{D+1}\iota-\iota T'^{D+1}=T^D(T\iota-\iota T')+(T^D\iota-\iota T'^D)T',
\]
the bound for $\rk[F^m,G]$ follows from the one for $\rk[F,G^m]$ by (a), and the second bound of (f)
is \cref{lem:rank}(g) for $F^J$, $G^J$ and $0$. For (h),
\[
[A',B']=[A,B]+(A'-A)B'+A(B'-B)-(B'-B)A'-B(A'-A),
\]
and each of the last four terms has rank at most $\rk(A-A')$ or $\rk(B-B')$. For (i),
$(cF)^J=c^JF^J$ with $c^J\ne0$.
\end{proof}

\subsection{Defect and compression}

\begin{definition}\label{def:defect}
Let $Z\subseteq V$ be a subspace and $F\in\Endo(V)$. The defect of $Z$ under $F$ is the rank
$\dfc(F,Z)$ of the map $Z\to V/Z$, $z\mapsto Fz+Z$. If $V=Z\oplus C$, let $\pi_{Z,C}\colon V\to Z$
be the projection onto $Z$ along $C$; the compression of $F$ to $Z$ along $C$ is
\[
F_{Z,C}=\pi_{Z,C}\circ F\circ\iota_Z\in\Endo(Z).
\]
When $C$ is fixed we write $F_Z$ for $F_{Z,C}$. We call $Z$ almost invariant under $F$ when
$\dfc(F,Z)$ is small compared with the quantities at hand; this phrase is used only informally.
\end{definition}

Thus $\dfc(F,Z)=\dim((FZ+Z)/Z)$, which vanishes exactly when $FZ\subseteq Z$. The compression depends
on the complement $C$; every bound below on a compression holds for every complement, and in each
statement the complement used is named.

\begin{lemma}\label{lem:defect}
Let $Z\subseteq V$ be a subspace, $F,G,A,B\in\Endo(V)$, $c\in k$ and $m,D\in\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item An element $z\in Z$ lies in the kernel of $Z\to V/Z$, $z\mapsto Fz+Z$, if and only if
  $Fz\in Z$.
\item If $V=Z\oplus C$, then $\rk(F\iota_Z-\iota_ZF_Z)=\dfc(F,Z)$.
\item $\dfc(F,Z)\le\dim Z$.
\item $\dfc(F+G,Z)\le\dfc(F,Z)+\dfc(G,Z)$, $\dfc(F-G,Z)\le\dfc(F,Z)+\dfc(G,Z)$ and
  $\dfc(\sum_{i\in s}F_i,Z)\le\sum_{i\in s}\dfc(F_i,Z)$ for a finite set $s$; $\dfc(cF,Z)\le\dfc(F,Z)$;
  $\dfc(0,Z)=\dfc(1,Z)=0$.
\item $\dfc(FG,Z)\le\dfc(F,Z)+\dfc(G,Z)$ and $\dfc(F^m,Z)\le m\dfc(F,Z)$.
\item $\dfc(A-B^D,Z)\le\dfc(A,Z)+D\dfc(B,Z)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $q\colon V\to V/Z$ be the quotient map and $d_F=q\circ F\circ\iota_Z$, so that
$\dfc(F,Z)=\rk d_F$, and part (a) is the definition. For (b), put $e_F=F\iota_Z-\iota_ZF_Z$, so that
$e_F(z)=Fz-\pi_{Z,C}(Fz)$; this vanishes exactly when $Fz\in Z$, so $\ker e_F=\ker d_F$ and
\cref{lem:kernel}(f) gives $\rk e_F=\rk d_F$. Part (c) is \cref{lem:rank}(a), and (d) follows from
\cref{lem:rank}(b),(c) because $F\mapsto d_F$ is linear and $d_1=0$. For (e) choose a complement $C$
of $Z$; since $Gz=\iota_ZG_Zz+e_G(z)$ for $z\in Z$,
\[
d_{FG}=d_F\circ G_Z+(q\circ F)\circ e_G ,
\]
so $\dfc(FG,Z)\le\rk d_F+\rk e_G=\dfc(F,Z)+\dfc(G,Z)$ by \cref{lem:rank}(b),(d) and (b), and the bound for $F^m$ follows by
induction on $m$. Part (f) follows from (d) and (e).
\end{proof}

\begin{lemma}\label{lem:defect-commutator}
For $F,P\in\Endo(V)$, $\dfc(F,\ker P)\le\rk[P,F]$ and $\dfc(F,\Img P)\le\rk[P,F]$.
\end{lemma}
\begin{proof}
Let $K=\ker P$ and $d\colon K\to V/K$, $z\mapsto Fz+K$. If $z\in K$ and $[P,F]z=0$, then $PFz=0$, so
$z\in\ker d$. Hence $\ker([P,F]\circ\iota_K)\subseteq\ker d$, and \cref{lem:kernel}(f) and \cref{lem:rank}(d) give
$\dfc(F,K)\le\rk[P,F]$.

Let $R=\Img P$, $q\colon V\to V/R$ the quotient map, $d\colon R\to V/R$, $y\mapsto Fy+R$, and
$\bar P\colon V\to R$, $x\mapsto Px$, which is surjective. Since $PFx\in R$,
$d(\bar Px)=FPx+R=-q([P,F]x)$, that is, $d\circ\bar P=-q\circ[P,F]$, and \cref{lem:kernel}(g) and \cref{lem:rank}(b),(d) give
$\dfc(F,R)=\rk(d\circ\bar P)\le\rk[P,F]$.
\end{proof}

\begin{lemma}\label{lem:compression}
Let $V=Z\oplus C$, let compressions be taken along $C$, and let $F,G,P,A,B\in\Endo(V)$, $c\in k$ and
$J,D\in\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item $F_Zz=\pi_{Z,C}(Fz)$ for $z\in Z$; the map $F\mapsto F_Z$ is $k$-linear, that is,
  $(F+G)_Z=F_Z+G_Z$, $(F-G)_Z=F_Z-G_Z$, $(cF)_Z=cF_Z$, $0_Z=0$ and
  $(\sum_{i\in s}F_i)_Z=\sum_{i\in s}(F_i)_Z$ for a finite set $s$; and $(1_V)_Z=1_Z$.
\item $\rk F_Z\le\rk F$.
\item $\rk((FG)_Z-F_ZG_Z)\le\dfc(G,Z)$ and $\rk((P^J)_Z-(P_Z)^J)\le J\dfc(P,Z)$.
\item $\rk[F_Z,G_Z]\le\rk[F,G]+\dfc(F,Z)+\dfc(G,Z)$.
\item $\dim\ker F_Z\le\dim(\ker F\cap Z)+\dfc(F,Z)$.
\item $\rk\bigl((A_Z-(B_Z)^D)-(A-B^D)_Z\bigr)\le D\dfc(B,Z)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $\pi=\pi_{Z,C}$. Part (a) holds because $F\mapsto\pi\circ F\circ\iota_Z$ is linear and $\pi$ is
the identity on $Z$, and (b) is \cref{lem:rank}(d). For (c), with $e_G=G\iota_Z-\iota_ZG_Z$,
\[
(FG)_Z-F_ZG_Z=\pi\circ F\circ e_G ,
\]
whose rank is at most $\rk e_G=\dfc(G,Z)$ by \cref{lem:defect}(b); this is why only the defect of $G$
occurs. The bound for powers follows by induction on $J$ from (a) and
\[
(P^{J+1})_Z-(P_Z)^{J+1}=\bigl((P^JP)_Z-(P^J)_ZP_Z\bigr)+\bigl((P^J)_Z-(P_Z)^J\bigr)P_Z .
\]
For (d), by (a),
\[
[F_Z,G_Z]=[F,G]_Z-\bigl((FG)_Z-F_ZG_Z\bigr)+\bigl((GF)_Z-G_ZF_Z\bigr),
\]
and (b) and (c) give the bound. For (e), let $d\colon Z\to V/Z$, $z\mapsto Fz+Z$. By
\cref{lem:kernel}(a),(b) in the space $Z$,
$\dim\ker F_Z\le\dim(\ker F_Z\cap\ker d)+\dfc(F,Z)$. If $z\in\ker F_Z\cap\ker d$, then $Fz\in Z$, so
$Fz=\pi(Fz)=F_Zz=0$; hence $\iota_Z$ maps $\ker F_Z\cap\ker d$ into $\ker F\cap Z$. For (f), by (a)
the map in question is $(B^D)_Z-(B_Z)^D$, and (c) applies.
\end{proof}

\subsection{Block sums}

\begin{lemma}\label{lem:three}
Let $Z_1,Z_2,C\subseteq V$ be subspaces.
\begin{enumerate}[label=(\alph*)]
\item If $Z_1\cap Z_2=0$ and $(Z_1+Z_2)\cap C=0$, then $Z_1\cap(Z_2+C)=0$.
\item If $Z_1\cap Z_2=0$ and $V=(Z_1+Z_2)\oplus C$, then $V=Z_1\oplus(Z_2+C)$,
  $V=Z_2\oplus(Z_1+C)$ and $V=C\oplus(Z_1+Z_2)$.
\item If $V=Z_1\oplus(Z_2+C)$ and $V=Z_2\oplus(Z_1+C)$, then $V=C\oplus(Z_1+Z_2)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $x=y+c\in Z_1$ with $y\in Z_2$ and $c\in C$, then $c=x-y\in(Z_1+Z_2)\cap C=0$, so
$x=y\in Z_1\cap Z_2=0$.

(b) This follows from (a), applied as stated and with $Z_1$ and $Z_2$ exchanged, and from $Z_1+Z_2+C=V$.

(c) If $v=y+z\in C$ with $y\in Z_1$ and $z\in Z_2$, then $y=v-z\in Z_1\cap(Z_2+C)=0$, so
$v=z\in Z_2\cap(Z_1+C)=0$; and $C+(Z_1+Z_2)=V$.
\end{proof}

We write $V=Z_1\oplus Z_2\oplus C$ if $V=Z_1\oplus(Z_2+C)$, $V=Z_2\oplus(Z_1+C)$ and
$V=C\oplus(Z_1+Z_2)$. In this case we write $p_1=\pi_{Z_1,Z_2+C}$, $p_2=\pi_{Z_2,Z_1+C}$ and
$p_C=\pi_{C,Z_1+Z_2}$.

\begin{definition}\label{def:blocksum}
Let $V=Z_1\oplus Z_2\oplus C$, $A_1\in\Endo(Z_1)$ and $A_2\in\Endo(Z_2)$. The block sum of $A_1$ and
$A_2$ is
\[
A_1\oplus A_2\oplus1_C=\iota_{Z_1}A_1p_1+\iota_{Z_2}A_2p_2+\iota_Cp_C\in\Endo(V),
\]
so that $(A_1\oplus A_2\oplus1_C)x=A_1p_1x+A_2p_2x+p_Cx$ for $x\in V$.
\end{definition}

\begin{lemma}\label{lem:blocksum}
Let $V=Z_1\oplus Z_2\oplus C$, $A_1,B_1\in\Endo(Z_1)$, $A_2,B_2\in\Endo(Z_2)$ and $x\in V$.
\begin{enumerate}[label=(\alph*)]
\item $p_1x+p_2x+p_Cx=x$.
\item $p_1(A_1\oplus A_2\oplus1_C)x=A_1p_1x$, $p_2(A_1\oplus A_2\oplus1_C)x=A_2p_2x$ and
  $p_C(A_1\oplus A_2\oplus1_C)x=p_Cx$.
\item $(A_1\oplus A_2\oplus1_C)(B_1\oplus B_2\oplus1_C)=A_1B_1\oplus A_2B_2\oplus1_C$ and
  $1_{Z_1}\oplus1_{Z_2}\oplus1_C=1_V$.
\item If $A_1B_1=B_1A_1$ and $A_2B_2=B_2A_2$, then $A_1\oplus A_2\oplus1_C$ and
  $B_1\oplus B_2\oplus1_C$ commute.
\item If $A_1$ and $A_2$ are invertible, then $A_1\oplus A_2\oplus1_C$ is invertible.
\end{enumerate}
\end{lemma}
\begin{proof}
For (a), write $x-p_1x=z+c$ with $z\in Z_2$ and $c\in C$; then $p_2x=z$ and $p_Cx=c$. Part (b)
holds because the three summands of $(A_1\oplus A_2\oplus1_C)x$ lie in $Z_1$, $Z_2$ and $C$. Part
(c) follows from (b) and, for the unit, from (a). Parts (d) and (e) follow from (c), the inverse in
(e) being $A_1^{-1}\oplus A_2^{-1}\oplus1_C$.
\end{proof}

\begin{lemma}\label{lem:blocksum-rank}
Let $V=Z_1\oplus Z_2\oplus C$, $A\in\Endo(V)$, $A_1\in\Endo(Z_1)$ and $A_2\in\Endo(Z_2)$.
\begin{enumerate}[label=(\alph*)]
\item For finite-dimensional spaces $W_1,W_2,W_3$ and linear maps $X_j\colon W_j\to V$,
  $q_j\colon V\to W_j$ ($j=1,2,3$),
  $\rk(X_1q_1+X_2q_2+X_3q_3)\le\rk X_1+\rk X_2+\dim W_3$.
\item $\rk\bigl(A-(A_1\oplus A_2\oplus1_C)\bigr)\le\dfc(A,Z_1)+\rk(A_{Z_1,Z_2+C}-A_1)+\dfc(A,Z_2)
  +\rk(A_{Z_2,Z_1+C}-A_2)+\dim C$.
\item $\rk\bigl(A-(A_1\oplus A_2\oplus1_C)\bigr)\le\rk(A\iota_{Z_1}-\iota_{Z_1}A_1)+\rk(A\iota_{Z_2}-\iota_{Z_2}A_2)
  +\dim C$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (a) follows from \cref{lem:rank}(a),(b),(d). For (c), let $M=A_1\oplus A_2\oplus1_C$. By
\cref{lem:blocksum}(a) and \cref{def:blocksum},
\[
A-M=(A\iota_{Z_1}-\iota_{Z_1}A_1)p_1+(A\iota_{Z_2}-\iota_{Z_2}A_2)p_2+(A\iota_C-\iota_C)p_C ,
\]
and (a) with $W_1=Z_1$, $W_2=Z_2$, $W_3=C$ gives (c). For (b), with compressions along $Z_2+C$ and
$Z_1+C$ respectively,
\[
A\iota_{Z_j}-\iota_{Z_j}A_j=(A\iota_{Z_j}-\iota_{Z_j}A_{Z_j})+\iota_{Z_j}(A_{Z_j}-A_j)\qquad(j=1,2),
\]
which by \cref{lem:defect}(b) has rank at most $\dfc(A,Z_j)+\rk(A_{Z_j}-A_j)$; insert this into (c).
\end{proof}

\begin{lemma}\label{lem:invariant-block}
Let $F\in\Endo(V)$, let $W\subseteq V$ be a subspace and $G\in\Endo(W)$ with $Gw=Fw$ for all
$w\in W$. Then $G^Dw=F^Dw$ for all $w\in W$ and $D\in\mathbb N$. Let further $A,B\in\Endo(V)$, let
$Z\subseteq V$ be a subspace with $AZ\subseteq Z$, $BZ\subseteq Z$ and $ABz=BAz$ for $z\in Z$, and
let $\alpha,\beta$ be propositions such that if $\alpha$ holds then $Az=0$ implies $z=0$ for
$z\in Z$, and if $\beta$ holds then $Bz=0$ implies $z=0$ for $z\in Z$. Then there are
$A',B'\in\Endo(V)$ with $A'B'=B'A'$, $A'$ invertible if $\alpha$ holds, $B'$ invertible if $\beta$
holds, and
\[
\rk(A-A')\le\dim V-\dim Z,\qquad\rk(B-B')\le\dim V-\dim Z.
\]
\end{lemma}
\begin{proof}
The first statement follows by induction on $D$, since $Gw\in W$ and $Gw=Fw$.

For the second, choose a complement $C$ of $Z$, so that $V=Z\oplus0\oplus C$ and
$\dim C=\dim V-\dim Z$. Let $A|_Z,B|_Z\in\Endo(Z)$ be the restrictions and put
\[
A'=A|_Z\oplus1_0\oplus1_C,\qquad B'=B|_Z\oplus1_0\oplus1_C .
\]
Since $A|_Z$ and $B|_Z$ commute, $A'B'=B'A'$ by \cref{lem:blocksum}(d). If $\alpha$ holds, $A|_Z$ is
injective, hence invertible, and $A'$ is invertible by \cref{lem:blocksum}(e); symmetrically for
$B'$ and $\beta$. Since $A\iota_Z=\iota_ZA|_Z$ and the summand $0$ contributes nothing,
\cref{lem:blocksum-rank}(c) gives $\rk(A-A')\le\dim C$, and likewise $\rk(B-B')\le\dim C$.
\end{proof}

\subsection{Kernels of powers}

\begin{definition}\label{def:layer}
For $P\in\Endo(V)$ and $j\in\mathbb N$ let $\cL_j(P)=P^{j\tm1}(\ker P^j)$. Since $\ker P^0=0$, this
is $0$ for $j=0$.
\end{definition}

\begin{lemma}\label{lem:kernel-powers}
Let $P\in\Endo(V)$ and $i,j,m,J\in\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item $\ker P^0=0$, and $\ker P^i\subseteq\ker P^j$ if $i\le j$.
\item $\dim(\ker P^j\cap\Img P^j)+\dim\ker P^j=\dim\ker P^{2j}$.
\item $\dim\ker P^m\le m\dim\ker P$.
\item If $j\ge1$ then $\cL_j(P)\subseteq\ker P$.
\item $\dim\cL_j(P)+\dim\ker P^{j\tm1}=\dim\ker P^j$, and
  $\sum_{j=1}^J\dim\cL_j(P)=\dim\ker P^J$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (a) holds because $P^0=1_V$ and $P^j=P^{j-i}P^i$, and (d) because $P(P^{j-1}x)=P^jx$. For (b),
\cref{lem:kernel}(a) for $P^j$ and $\Img P^j$ together with $P^j(\Img P^j)=\Img P^{2j}$ gives
$\rk P^{2j}+\dim(\ker P^j\cap\Img P^j)=\rk P^j$, and the claim follows by rank-nullity for $P^j$ and
$P^{2j}$. Part (c) follows by induction on $m$ from \cref{lem:kernel}(e). For (e), \cref{lem:kernel}(a)
for $P^{j\tm1}$ and $\ker P^j$ gives the first identity, since $\ker P^{j\tm1}\subseteq\ker P^j$ by
(a), and the second follows by summing over $j$, since $\ker P^0=0$.
\end{proof}

%% file: sections/eval.tex
Polynomials in two variables are evaluated at pairs of endomorphisms that need not commute. This
section fixes one order of the factors, records the algebraic identities of this evaluation, and
bounds by the rank of the commutator the failure of the evaluation to be multiplicative, together
with its behaviour under compression.

\subsection{Conventions}

We write $k[x][y]$ for the polynomial ring in $y$ over $k[x]$; every $f\in k[x][y]$ is written
$f=\sum_bf_by^b$ with $f_b\in k[x]$, and $f_{b,e}\in k$ denotes the coefficient of $x^e$ in $f_b$.
The degree of a nonzero polynomial is the usual one, and the zero polynomial has degree $0$; this
convention applies to $\deg p$ for $p\in k[x]$ and to the degree $\deg_yf$ of $f\in k[x][y]$ in $y$.
We write $\deg_xf=\max_b\deg f_b$. An element of $k[x][y]$ is monic if it is monic as a polynomial
in $y$, that is, $f_{\deg_yf}=1$. Elements of $k[x]$ are regarded as elements of $k[x][y]$ of degree
$0$ in $y$, and elements of $k$ as constants. For $T\in\Endo(V)$ and $p\in k[x]$, $p(T)$ is the
usual evaluation.

\begin{definition}\label{def:eval}
Let $R$ be a $k$-algebra, $s,t\in R$ and $f\in k[x][y]$. The ordered evaluation of $f$ at $(s,t)$
is
\[
f(s;t)=\sum_bf_b(s)\,t^b\in R,
\]
with every coefficient $f_b(s)$ on the left of the power of $t$. In particular, for
$F,G\in\Endo(V)$, $f(F;G)=\sum_bf_b(F)G^b\in\Endo(V)$. For $N\in\mathbb N$ let $\cP_N(k)$ be the set
of $f\in k[x][y]$ of degree at most $N$ in each variable, that is, with $\deg_yf\le N$ and
$\deg f_b\le N$ for every $b$.
\end{definition}

The map $f\mapsto f(F;G)$ is $k$-linear, but it is not multiplicative unless $F$ and $G$ commute.

\begin{lemma}\label{lem:degree-bounds}
Let $N,M,J,D\in\mathbb N$ and $f,g\in k[x][y]$.
\begin{enumerate}[label=(\alph*)]
\item $\cP_N(k)\subseteq\cP_M(k)$ if $N\le M$, and $1\in\cP_N(k)$.
\item If $f\in\cP_N(k)$, then $\deg_yf<N+1$ and $\deg f_b<N+1$ for every $b$.
\item If $\deg_xf\le N$ and $\deg_xg\le M$, then $\deg_x(fg)\le N+M$.
\item If $f\in\cP_N(k)$ and $g\in\cP_M(k)$, then $fg\in\cP_{N+M}(k)$, and $f^J\in\cP_{JN}(k)$.
\item If $p\in k[x]$ has $\deg p\le N$, then $p\in\cP_N(k)$.
\item $x+y^D\in\cP_{D+1}(k)$.
\end{enumerate}
\end{lemma}
\begin{proof}
We use $\deg(pq)\le\deg p+\deg q$ and the fact that the degree of a nonempty finite sum is at most
the largest degree of its summands; with the convention $\deg0=0$ both also hold when a polynomial
involved is zero. Items (a), (b) and (e) follow from the definitions, and (f) holds because $x+y^D$
has degree $D$ in $y$ and its coefficients in $y$ lie in $\{0,1,x,x+1\}$. For (c), the coefficient
$(fg)_n=\sum_{b+b'=n}f_bg_{b'}$ is a nonempty sum of terms of degree at most $N+M$. Item (d)
follows from (c) and $\deg_y(fg)\le\deg_yf+\deg_yg$, and the claim on $f^J$ by induction on $J$
from $f^0=1\in\cP_0(k)$.
\end{proof}

\subsection{Identities}

\begin{lemma}\label{lem:eval-identities}
Let $F,G\in\Endo(V)$, $f,g,Q,p\in k[x][y]$, $q\in k[x]$, $c\in k$ and $n,b,D\in\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item $(f+g)(F;G)=f(F;G)+g(F;G)$, $0(F;G)=0$, $1(F;G)=1$, and
  $(\sum_{i\in s}f_i)(F;G)=\sum_{i\in s}f_i(F;G)$ for a finite set $s$.
\item $q(F;G)=q(F)$, $y(F;G)=G$, $(qy^b)(F;G)=q(F)G^b$, $(y^D)(F;G)=G^D$ and
  $(x+y^D)(F;G)=F+G^D$.
\item $(cf)(F;G)=c\,f(F;G)$ and $(qf)(F;G)=q(F)f(F;G)$.
\item If $\deg_yf<n$, then $f(F;G)=\sum_{b<n}f_b(F)G^b$.
\item If $\deg_yf<n$ and $\deg_yg<n$, then
  \begin{align*}
  (fg)(F;G)&=\sum_{b<n}\sum_{b'<n}f_b(F)g_{b'}(F)G^{b+b'},\\
  f(F;G)g(F;G)-(fg)(F;G)&=\sum_{b<n}\sum_{b'<n}f_b(F)\,[G^b,g_{b'}(F)]\,G^{b'}.
  \end{align*}
\item $(Q\cdot qy^b)(F;G)=q(F)\,Q(F;G)\,G^b$, and if $p_b=0$ for all $b\ge n$, then
  $(Qp)(F;G)=\sum_{b<n}p_b(F)\,Q(F;G)\,G^b$.
\item If $P\in k[x][y]$ is monic and $d=\deg_yP$, then $P(F;G)=G^d+\sum_{b<d}P_b(F)G^b$. If
  moreover $H\in\mathbb N$ and $\deg P_b\le H$ for every $b$, then for all $a,c\in\mathbb N$
  \[
  F^aG^dP(F;G)^c=F^aP(F;G)^{c+1}-\sum_{b<d}\sum_{e\le H}P_{b,e}\,F^{a+e}G^bP(F;G)^c.
  \]
\end{enumerate}
\end{lemma}
\begin{proof}
Only finitely many terms of the sum in \cref{def:eval} are nonzero, and $u\mapsto u(F)$ is a
homomorphism of $k$-algebras $k[x]\to\Endo(V)$; in particular $u(F)v(F)=v(F)u(F)$ for $u,v\in k[x]$.
Items (a), (b), (c) and (d) follow directly from the definition. For (b), $q\in k[x]$ has
$q_0=q$ and $q_b=0$ for $b\ge1$, and the only possibly nonzero coefficient of $qy^b$ is
$(qy^b)_b=q$; for (c), $(qf)_b=qf_b$ and $(qf_b)(F)=q(F)f_b(F)$.

(e) Expanding $fg=\sum_{b<n}\sum_{b'<n}(f_bg_{b'})y^{b+b'}$ and using (a), (b) and
$(f_bg_{b'})(F)=f_b(F)g_{b'}(F)$ gives the first formula. By (d),
$f(F;G)g(F;G)=\sum_{b<n}\sum_{b'<n}f_b(F)G^bg_{b'}(F)G^{b'}$, and subtracting the first formula
term by term gives
\[
f_b(F)\,G^bg_{b'}(F)\,G^{b'}-f_b(F)\,g_{b'}(F)G^b\,G^{b'}=f_b(F)\,[G^b,g_{b'}(F)]\,G^{b'}.
\]

(f) With $Q=\sum_aQ_ay^a$ we have $Q\cdot qy^b=\sum_a(Q_aq)\,y^{a+b}$, and since
$(Q_aq)(F)=q(F)Q_a(F)$,
\[
(Q\cdot qy^b)(F;G)=\sum_aq(F)\,Q_a(F)\,G^aG^b=q(F)\,Q(F;G)\,G^b.
\]
Only the commutativity of the coefficients $q(F)$ and $Q_a(F)$ is used, not that of $F$ and $G$.
The second formula follows from $Qp=\sum_{b<n}Q\cdot p_by^b$ and (a); for $p=0$ both sides are $0$.

(g) The first formula is (d) with $n=d+1$ and $P_d=1$. Solving it for $G^d$, multiplying on the
left by $F^a$ and on the right by $P(F;G)^c$, and expanding $F^aP_b(F)=\sum_{e\le H}P_{b,e}F^{a+e}$
gives the second.
\end{proof}

\subsection{Bounds}

\begin{lemma}\label{lem:eval-bounds}
Let $F,G,T,T',U,A,B\in\Endo(V)$, $r=\rk[F,G]$, $N,n,j,J,D\in\mathbb N$ and $f,g\in\cP_N(k)$.
\begin{enumerate}[label=(\alph*)]
\item If $p\in k[x]$ and $\deg p<n$, then $\rk[p(F),G]\le n^2r$.
\item $\rk\bigl(f(F;G)g(F;G)-(fg)(F;G)\bigr)\le N(N+1)^4r$ and
  $\rk\bigl(g(F;G)f(F;G)-(fg)(F;G)\bigr)\le N(N+1)^4r$.
\item $\rk[f(F;G),F]\le(N+1)Nr$, $\rk[f(F;G),G]\le(N+1)^3r$, $\rk[f(F;G),G^j]\le j(N+1)^3r$, and
  $\rk[f(F;G),F]+\rk[f(F;G),G]\le\bigl((N+1)N+(N+1)^3\bigr)r$.
\item $\rk\bigl(f(T;U)-f(T';U)\bigr)\le(N+1)^2N\rk(T-T')$, and
  $\rk(p(T)-p(T'))\le(N+1)^2N\rk(T-T')$ for $p\in k[x]$ with $\deg p\le N$.
\item $\rk\bigl((f^J)(F;G)-f(F;G)^J\bigr)\le J\cdot JN(JN+1)^4r$.
\item If $g'\in k[x]$ and $\deg g'<n$, then
  $\rk[g'(A-B^D),A]+\rk[g'(A-B^D),B]\le(D+1)n^2\rk[A,B]$.
\item For a finite set $s$, natural numbers $a_i$ ($i\in s$) and $K\in\mathbb N$ with $a_i\le K$
  for every $i\in s$, $\sum_{i\in s}a_i\le|s|\,K$.
\end{enumerate}
\end{lemma}
\begin{proof}
Item (g) is immediate. Items (a)--(d) come from writing the evaluation as a sum of at most $n$,
$N+1$ or $(N+1)^2$ terms, bounding each term and adding by (g). By \cref{lem:degree-bounds}(b),
\cref{lem:eval-identities}(d),(e) apply with $n=N+1$, and powers inside commutators are handled by
\cref{lem:commutator}(e).

(a) With $p=\sum_{a<n}\lambda_ax^a$, $[p(F),G]=\sum_{a<n}\lambda_a[F^a,G]$ and
$\rk[F^a,G]\le ar\le nr$.

(b) By \cref{lem:eval-identities}(e),
\[
f(F;G)g(F;G)-(fg)(F;G)=\sum_{b\le N}\sum_{b'\le N}f_b(F)\,[G^b,g_{b'}(F)]\,G^{b'},
\]
and by (a) with $n=N+1$ each of the $(N+1)^2$ terms has rank at most
$\rk[G^b,g_{b'}(F)]\le b\rk[G,g_{b'}(F)]=b\rk[g_{b'}(F),G]\le N(N+1)^2r$ by
\cref{lem:commutator}(e),(a). Since $fg=gf$, the second inequality is
the first with $f$ and $g$ exchanged.

(c) Since $[f_b(F),F]=0$ and $[G^b,G]=0$, the product rule for commutators gives
\[
[f(F;G),F]=\sum_{b\le N}f_b(F)\,[G^b,F],\qquad[f(F;G),G]=\sum_{b\le N}[f_b(F),G]\,G^b,
\]
with terms of rank at most $br\le Nr$ and, by (a), at most $(N+1)^2r$. The third bound follows
from the second by \cref{lem:commutator}(e), and the fourth is the sum of the first two.

(d) Here
\[
f(T;U)-f(T';U)=\sum_{b\le N}\sum_{a\le N}f_{b,a}\bigl(T^a-T'^a\bigr)U^b,
\]
and $\rk(T^a-T'^a)\le a\rk(T-T')\le N\rk(T-T')$ by \cref{lem:commutator}(f). For $p\in k[x]$ with
$\deg p\le N$ we have $p\in\cP_N(k)$ and $p(T;U)=p(T)$, so the second bound is the first with
$f=p$.

(e) We use induction on $J$; for $J=0$ both evaluations equal $1$. Put $M=(J+1)N$, so that
$f,f^J\in\cP_M(k)$ by \cref{lem:degree-bounds}(a),(d), and write $X=(f^J)(F;G)$, $Y=f(F;G)$. Then
\[
(f^{J+1})(F;G)-Y^{J+1}=-\bigl(XY-(f^Jf)(F;G)\bigr)+\bigl(X-Y^J\bigr)Y.
\]
By (b) in $\cP_M(k)$ the first term has rank at most $M(M+1)^4r$, and by the induction hypothesis
the second has rank at most $J\cdot JN(JN+1)^4r\le J\,M(M+1)^4r$, and the two add up to the bound
for $J+1$.

(f) Put $T=A-B^D$. Then $[T,B]=[A,B]$ by \cref{lem:commutator}(j), so (a) for the pair $T,B$ gives
$\rk[g'(T),B]\le n^2\rk[A,B]$. Since $A=T+B^D$ and $[g'(T),T]=0$, we have
$[g'(T),A]=[g'(T),B^D]$, of rank at most $Dn^2\rk[A,B]$ by \cref{lem:commutator}(e). Adding the
bound for $\rk[g'(T),B]$ gives $(D+1)n^2\rk[A,B]$.
\end{proof}

\begin{lemma}\label{lem:eval-compress}
Let $V=Z\oplus C$, let compressions be taken along $C$, let $T,A,B,F,G\in\Endo(V)$, write
$d_X=\dfc(X,Z)$ for $X\in\Endo(V)$, and let $N,n,J,D\in\mathbb N$ and $f\in\cP_N(k)$.
\begin{enumerate}[label=(\alph*)]
\item If $p\in k[x]$ and $\deg p<n$, then $\dfc(p(T),Z)\le n^2d_T$,
  $\rk\bigl(p(T)_Z-p(T_Z)\bigr)\le n^2d_T$ and $\dim\ker p(T_Z)\le\dim(\ker p(T)\cap Z)+2n^2d_T$.
\item $\dfc(f(A;B),Z)\le(N+1)\bigl((N+1)^2d_A+Nd_B\bigr)$,
  $\rk\bigl(f(A;B)_Z-f(A_Z;B_Z)\bigr)\le(N+1)\bigl(2Nd_B+(N+1)^2d_A\bigr)$, and
  \[
  \dim\ker f(A_Z;B_Z)\le\dim(\ker f(A;B)\cap Z)+(N+1)\bigl((N+1)^2d_A+Nd_B\bigr)
  +(N+1)\bigl(2Nd_B+(N+1)^2d_A\bigr).
  \]
\item $\rk\bigl(f(F_Z;G_Z)^J\bigr)\le\rk\bigl((f(F;G)^J)_Z\bigr)+J(N+1)\bigl((N+1)^2d_F+Nd_G\bigr)
  +J(N+1)\bigl(2Nd_G+(N+1)^2d_F\bigr)$.
\item $\rk\bigl(f(A_Z-(B_Z)^D;B_Z)^J\bigr)\le\rk\bigl(f((A-B^D)_Z;B_Z)^J\bigr)+J(N+1)^2ND\,d_B$.
\end{enumerate}
\end{lemma}
\begin{proof}
Evaluations at compressed endomorphisms are taken in $\Endo(Z)$. The defects and the compression
errors are bounded term by term in the expansion of the evaluation, using \cref{lem:defect}(d),(e)
and \cref{lem:compression}(a),(c). The kernel bounds then follow from \cref{lem:kernel}(c) and
\cref{lem:compression}(e): for $X\in\Endo(V)$ and $X'\in\Endo(Z)$,
\[
\dim\ker X'\le\dim\ker X_Z+\rk(X_Z-X')\le\dim(\ker X\cap Z)+\dfc(X,Z)+\rk(X_Z-X'),
\]
applied with $X=p(T)$, $X'=p(T_Z)$ in (a) and with $X=f(A;B)$, $X'=f(A_Z;B_Z)$ in (b).

(a) With $p=\sum_{a<n}\lambda_ax^a$, for $a<n$ we have $\dfc(T^a,Z)\le ad_T\le nd_T$ and
$\rk((T^a)_Z-(T_Z)^a)\le ad_T\le nd_T$, and we sum the $n$ terms.

(b) By \cref{lem:degree-bounds}(b) and \cref{lem:eval-identities}(d), applied on $V$ and on $Z$,
$f(A;B)=\sum_{b\le N}f_b(A)B^b$ and $f(A_Z;B_Z)=\sum_{b\le N}f_b(A_Z)(B_Z)^b$, and $\deg f_b<N+1$
for every $b$. By (a) with $n=N+1$, $\dfc(f_b(A)B^b,Z)\le(N+1)^2d_A+Nd_B$. For the compression,
\[
\begin{aligned}
(f_b(A)B^b)_Z-f_b(A_Z)(B_Z)^b={}&\bigl((f_b(A)B^b)_Z-f_b(A)_Z(B^b)_Z\bigr)
+\bigl(f_b(A)_Z-f_b(A_Z)\bigr)(B^b)_Z\\
&+f_b(A_Z)\bigl((B^b)_Z-(B_Z)^b\bigr),
\end{aligned}
\]
and the three summands have rank at most $\dfc(B^b,Z)\le Nd_B$, at most $(N+1)^2d_A$ by (a), and
at most $bd_B\le Nd_B$, and we sum over the $N+1$ values of $b$.

(c) Put $X=f(F_Z;G_Z)$, $P=f(F;G)$ and $Y=P_Z$. By \cref{lem:commutator}(f) and
\cref{lem:compression}(c),
\[
\rk(X^J)\le\rk(Y^J)+J\rk(X-Y)\le\rk\bigl((P^J)_Z\bigr)+J\dfc(P,Z)+J\rk(X-Y),
\]
and (b) bounds $\dfc(P,Z)$ and $\rk(X-Y)$.

(d) Put $X=f(A_Z-(B_Z)^D;B_Z)$ and $Y=f((A-B^D)_Z;B_Z)$. By \cref{lem:commutator}(f),
$\rk(X^J)\le\rk(Y^J)+J\rk(X-Y)$, and by \cref{lem:eval-bounds}(d), applied on $Z$ with
$T=A_Z-(B_Z)^D$, $T'=(A-B^D)_Z$ and $U=B_Z$, and by \cref{lem:compression}(f),
\[
\rk(X-Y)\le(N+1)^2N\rk\bigl((A_Z-(B_Z)^D)-(A-B^D)_Z\bigr)\le(N+1)^2N\,D\,d_B.
\]
\end{proof}

\begin{lemma}\label{lem:kernel-product}
Let $V=Z\oplus C$, let compressions be taken along $C$, let $A,B\in\Endo(V)$, $d_A=\dfc(A,Z)$,
$d_B=\dfc(B,Z)$ and $N,D\in\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item If $f,g\in\cP_N(k)$ and $\ker f(A;B)\cap Z=0$, then
  \[
  \begin{split}
  \dim\ker f(A;B)+\dim\ker g(A_Z;B_Z)\le{}&\dim\ker(fg)(A;B)+2N(N+1)^4\rk[A,B]\\
  &+(N+1)\bigl((N+1)^2d_A+Nd_B\bigr)+(N+1)\bigl(2Nd_B+(N+1)^2d_A\bigr).
  \end{split}
  \]
\item If $g,h\in k[x]$, $\deg h\le N$ and $\ker g(A-B^D)\cap Z=0$, then
  \[
  \dim\ker g(A-B^D)+\dim\ker h(A_Z-(B_Z)^D)\le\dim\ker(gh)(A-B^D)+(N+1)^2ND\,d_B
  +2(N+1)^2(d_A+Dd_B).
  \]
\end{enumerate}
\end{lemma}
\begin{proof}
In both parts we exhibit two subspaces of the kernel of the product that meet only in $0$, one of
almost full dimension in the kernel of the first factor and one of almost full dimension in the
part of the kernel of the second factor inside $Z$, and then pass from the second factor to its
evaluation at the compressions.

(a) Write $r=\rk[A,B]$, $K=\ker(fg)(A;B)$ and
\[
E_1=(fg)(A;B)-g(A;B)f(A;B),\qquad E_2=(fg)(A;B)-f(A;B)g(A;B),
\]
so that $\rk E_1,\rk E_2\le N(N+1)^4r$ by \cref{lem:eval-bounds}(b). The subspaces
\[
K_1=\ker f(A;B)\cap\ker E_1,\qquad K_2=\ker g(A;B)\cap Z\cap\ker E_2
\]
lie in $K$, because $(fg)(A;B)=E_1+g(A;B)f(A;B)=E_2+f(A;B)g(A;B)$, and
$K_1\cap K_2\subseteq\ker f(A;B)\cap Z=0$. By \cref{lem:subspace}(a),(b),
\[
\dim\ker f(A;B)+\dim(\ker g(A;B)\cap Z)\le\dim K_1+\dim K_2+2N(N+1)^4r\le\dim K+2N(N+1)^4r,
\]
and \cref{lem:eval-compress}(b) applied to $g$ replaces $\dim(\ker g(A;B)\cap Z)$ by
$\dim\ker g(A_Z;B_Z)$ at the cost of the last two terms of (a).

(b) Put $T=A-B^D$. Since $k[x]$ is commutative, $(gh)(T)=g(T)h(T)=h(T)g(T)$, so $\ker g(T)$ and
$\ker h(T)\cap Z$ lie in $\ker(gh)(T)$ and meet only in $0$; hence, by \cref{lem:subspace}(b),
$\dim\ker g(T)+\dim(\ker h(T)\cap Z)\le\dim\ker(gh)(T)$. By \cref{lem:kernel}(c),
\cref{lem:eval-bounds}(d) on $Z$ and \cref{lem:compression}(f), and then by
\cref{lem:eval-compress}(a) with $n=N+1$ and \cref{lem:defect}(f),
\[
\begin{aligned}
\dim\ker h(A_Z-(B_Z)^D)&\le\dim\ker h(T_Z)+(N+1)^2ND\,d_B\\
&\le\dim(\ker h(T)\cap Z)+(N+1)^2ND\,d_B+2(N+1)^2(d_A+Dd_B).
\end{aligned}
\]
Adding the two inequalities gives (b).
\end{proof}

%% file: sections/indep.tex
Given linear maps $T_1,\dots,T_m\colon U\to Q$ whose linear combinations with nonzero coefficient
vector all have large rank, we find vectors $u$ such that $T_1u,\dots,T_mu$ are linearly
independent, and families of such vectors whose images are jointly independent. Part (b) of
\cref{lem:indep} below, which is part (c) with $W=0$, is the contrapositive, for finite-dimensional
spaces, of the theorem on locally linearly dependent operators, due to Bre\v{s}ar and \v{S}emrl \cite{BresarSemrl1999} for
infinite fields and to Meshulam and \v{S}emrl \cite{MeshulamSemrl2002} for all fields, as stated in
\cite[Theorem~2.2]{Bachner2026LinearSofic}. Meshulam and \v{S}emrl prove their Theorem~2.2 over
every field, by a counting argument over finite fields and, over infinite fields, by adapting the
argument of Bre\v{s}ar and \v{S}emrl to a vector $u$ at which the dimension of the space of images of
$u$ under the given operators is maximal \cite[Theorem~2.2 and its proof]{MeshulamSemrl2002}. The passage to a quotient in \cref{lem:indep}(c) is the
argument of Lemma~4.1 of \cite{Bachner2026LinearSofic}, and the greedy iteration in
\cref{lem:indep-many} is the linear tiling of Lemmas~4.1 and~4.2 there. We include a short proof
over every field to keep the paper self-contained; it treats finite and infinite fields separately, by a union bound over
finite fields and, over infinite fields, through a vector $u$ for which the rank of $s_u$ is maximal.

\subsection{Conventions}

In this section $U$ and $Q$ are vector spaces over $k$, finite-dimensional unless said otherwise.
For a finite set $I$ we write $k^I$ for the space of maps $I\to k$ and $k^m=k^{\{1,\dots,m\}}$. For
linear maps $T_1,\dots,T_m\colon U\to Q$ and $u\in U$ let $s_u\colon k^m\to Q$ be the linear map
$c\mapsto\sum_{j=1}^mc_jT_ju$.

\begin{lemma}\label{lem:injective-perturbation}
Let $E$ be a finite-dimensional vector space over $k$ and $Q$ any vector space over $k$.
\begin{enumerate}[label=(\alph*)]
\item If $N\in\Endo(E)$, $\mu\in k$ and $w\in E$ satisfy $Nw=\mu w$, then $p(N)w=p(\mu)w$ for
  every $p\in k[x]$.
\item If $k$ is infinite and $\Psi_0,\Psi_1\colon E\to Q$ are linear with $\Psi_0$ injective, then
  there is $t\in k$ with $t\ne0$ such that $\Psi_0+t\Psi_1$ is injective.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) We have $N^iw=\mu^iw$ by induction on $i$, and the claim follows by linearity.

(b) Choose a left inverse $L\colon Q\to E$ of $\Psi_0$ (it exists because $\Psi_0$ is injective;
$Q$ may be infinite-dimensional), and let $\chi\ne0$ be the minimal polynomial of
$N=L\Psi_1\in\Endo(E)$. Since $k$ is infinite, there is
$t\notin\{0\}\cup\{-\mu^{-1}:\mu\ne0,\ \chi(\mu)=0\}$. If $\Psi_0y+t\Psi_1y=0$, applying $L$ gives
$Ny=-t^{-1}y$, so $0=\chi(N)y=\chi(-t^{-1})y$ by (a); as $\chi(-t^{-1})\ne0$ by the choice of $t$,
we get $y=0$.
\end{proof}

\begin{lemma}\label{lem:rank-increase}
Let $k$ be infinite, let $E$ and $Q$ be finite-dimensional, let $A,B\colon E\to Q$ be linear and
let $c\in E$ with $Ac=0$ and $Bc\notin\Img A$. Then there is $t\in k$ with
$\rk(A+tB)\ge\rk A+1$.
\end{lemma}
\begin{proof}
Let $S$ be a complement of $\ker A$ in $E$, so $\dim S=\rk A$, and define on $S\times k$, of
dimension $\rk A+1$,
\[
\Psi_0(s,a)=As+aBc,\qquad\Psi_1(s,a)=Bs.
\]
The map $\Psi_0$ is injective: if $As+aBc=0$ with $a\ne0$ then $Bc\in\Img A$, so $a=0$, and then
$s\in\ker A\cap S=0$. By \cref{lem:injective-perturbation}(b) there is $t\ne0$ with
$\Psi_0+t\Psi_1$ injective. Since $Ac=0$,
\[
(A+tB)(s+t^{-1}ac)=As+tBs+aBc=(\Psi_0+t\Psi_1)(s,a),
\]
so $\Img(\Psi_0+t\Psi_1)\subseteq\Img(A+tB)$ and $\rk(A+tB)\ge\rk A+1$.
\end{proof}

\begin{lemma}\label{lem:indep}
Let $T_1,\dots,T_m\colon U\to Q$ be linear.
\begin{enumerate}[label=(\alph*)]
\item For $u,v\in U$ and $t\in k$, $s_u(c)=\sum_jc_jT_ju$, $s_{u+tv}=s_u+ts_v$ and $s_0=0$. If $s_u$
  is injective, then $T_1u,\dots,T_mu$ are linearly independent.
\item If $\rk\sum_{j=1}^mc_jT_j\ge m$ for every nonzero $c\in k^m$, then there is $u\in U$ such that
  $T_1u,\dots,T_mu$ are linearly independent.
\item If $W\subseteq Q$ is a subspace and $\rk\sum_{j=1}^mc_jT_j\ge m+\dim W$ for every nonzero
  $c\in k^m$, then there is $u\in U$ such that the classes of $T_1u,\dots,T_mu$ in $Q/W$ are
  linearly independent.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) This follows directly from the definition of $s_u$ and the linearity of the $T_j$.

(b) If $m=0$, take $u=0$. Let $m\ge1$ and $d=\dim U$, and put $f_c=\sum_jc_jT_j$ for $c\in k^m$.
The vectors $T_1u,\dots,T_mu$ are linearly dependent exactly when $u\in\ker f_c$ for some nonzero
$c$. By hypothesis $\dim\ker f_c=d-\rk f_c\le d-m$ for every nonzero $c$, and $d\ge\rk f_c\ge m$.

Let $k$ be finite with $q$ elements. The union of the kernels $\ker f_c$ over the $q^m-1$ nonzero
$c\in k^m$ has at most
\[
(q^m-1)q^{d-m}<q^d=|U|
\]
elements, so some $u\in U$ lies in none of them.

Let $k$ be infinite. Since $\rk s_u\le m$ for all $u$, we may choose $u_0\in U$ with $\rk s_{u_0}$ maximal. If $\rk s_{u_0}=m$, then
$s_{u_0}$ is injective and $u=u_0$ will do by (a). Otherwise let $c\in\ker s_{u_0}$ be nonzero. For
every $v\in U$ we have $s_v(c)\in\Img s_{u_0}$, since otherwise \cref{lem:rank-increase}, applied to
$A=s_{u_0}$, $B=s_v$ and $c$, gives $t$ with $\rk s_{u_0+tv}=\rk(s_{u_0}+ts_v)>\rk s_{u_0}$
(using (a)), contrary to the choice of $u_0$. As $f_c(v)=s_v(c)$, this gives $\Img f_c\subseteq\Img s_{u_0}$, hence $\rk f_c\le\rk s_{u_0}<m$,
contradicting the hypothesis.

(c) Let $\pi\colon Q\to Q/W$ be the quotient map. By \cref{lem:kernel}(e),
$\rk\sum_jc_j\pi T_j\ge\rk\sum_jc_jT_j-\dim W\ge m$ for every nonzero $c$, and (b) applied to
$\pi T_1,\dots,\pi T_m$ gives $u$.
\end{proof}

\begin{lemma}\label{lem:indep-many}
Let $I$ be a finite set and $T_j\colon U\to Q$ linear for $j\in I$.
\begin{enumerate}[label=(\alph*)]
\item Let $U$ and $Q$ be arbitrary vector spaces, $v_1,\dots,v_s,u\in U$, suppose that the family
  $(T_jv_l)_{1\le l\le s,\,j\in I}$ is linearly independent and that the classes of the vectors
  $T_ju$, $j\in I$, modulo the span of this family are linearly independent. Then with
  $v_{s+1}=u$ the family $(T_jv_l)_{1\le l\le s+1,\,j\in I}$ is linearly independent.
\item Let $U$ and $Q$ be finite-dimensional, $I$ nonempty and $R\in\mathbb N$ with
  $R\le\rk\sum_{j\in I}c_jT_j$ for every nonzero $c\in k^I$. Then there are $s\in\mathbb N$ and
  $v_1,\dots,v_s\in U$ such that the vectors $T_jv_l$ ($1\le l\le s$, $j\in I$) are linearly
  independent and $R<(s+1)|I|$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) In a vanishing linear combination, passing to the quotient by the span of the first $s|I|$
vectors kills the coefficients of the $T_ju$, and then the independence of the first family kills
the rest.

(b) Since an independent family in $Q$ has at most $\dim Q$ members and $|I|\ge1$, we may choose
$v_1,\dots,v_s$ as in the statement with $s$ maximal, including $s=0$. Suppose $R\ge(s+1)|I|$, and let
$W$ be the span of the family $(T_jv_l)$, so $\dim W=s|I|$. Every combination of the $T_j$ with
nonzero coefficient vector has rank at least $R\ge|I|+\dim W$, so \cref{lem:indep}(c), applied to
the maps $T_j$ in some enumeration of $I$, gives $u$ whose images $T_ju$ are independent modulo $W$.
By (a), $v_{s+1}=u$ extends the family, contradicting the maximality of $s$. Hence $R<(s+1)|I|$.
\end{proof}

%% file: sections/poly.tex
This section collects the facts about $k[x][y]$ that the proof uses: the substitution
$x\mapsto x+y^D$, which turns a relation into one that is monic in $y$, the sum of the degrees in
the two variables and the divisors of $x$ and $y$, resultants, the quotient algebras
$(k[x]/(G))[y]/(\bar P^{\,j})$, the passage from approximate to exact representations of these
algebras, and the part of a representation on which a given element acts invertibly.

\subsection{The substitution \texorpdfstring{$x\mapsto x+y^D$}{x -> x + y\^{}D}}

\begin{definition}\label{def:subst}
For $D\in\mathbb N$ let $\sigma_D$ and $\sigma_D^-$ be the $k$-algebra endomorphisms of $k[x][y]$
with $\sigma_D(x)=x+y^D$, $\sigma_D(y)=y$, $\sigma_D^-(x)=x-y^D$ and $\sigma_D^-(y)=y$. Thus
$\sigma_D(p)=p(x+y^D)$ for $p\in k[x]$.
\end{definition}

\begin{lemma}\label{lem:subst}
Let $D,a,b\in\mathbb N$, $c\in k$ and $p,r\in k[x][y]$.
\begin{enumerate}[label=(\alph*)]
\item $\sigma_D^-\circ\sigma_D$ and $\sigma_D\circ\sigma_D^-$ are the identity; thus $\sigma_D$ is a
  $k$-algebra automorphism of $k[x][y]$ with inverse $\sigma_D^-$.
\item $\sigma_D(p)$ divides $\sigma_D(r)$ if and only if $p$ divides $r$, and $\sigma_D(p)$ is
  irreducible if $p$ is irreducible.
\item $\sigma_D(cx^ay^b)=c(x+y^D)^ay^b$.
\item $\deg_y(x+y^D)=D$, and $x+y^D$ is monic if $D\ge1$.
\item If $D\ge1$ and $c\ne0$, then $\deg_y\bigl(c(x+y^D)^ay^b\bigr)=Da+b$ and its leading
  coefficient in $y$ is $c$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Both composites are $k$-algebra endomorphisms of $k[x][y]$ that fix $y$ and map $x$ to
$(x\mp y^D)\pm y^D=x$, so they are the identity. (b) follows from (a), since a ring automorphism
preserves divisibility, units and irreducible elements, and (c) holds because $\sigma_D$ is a
$k$-algebra homomorphism.

(d) If $D=0$, then $x+y^D=x+1\in k[x]$ has degree $0=D$ in $y$. If $D\ge1$, the coefficient of
$y^0$ in $x+y^D$ is $x$, that of $y^D$ is $1$ and those of higher powers of $y$ vanish, so
$\deg_y(x+y^D)=D$ and $x+y^D$ is monic.

(e) By (d), $(x+y^D)^ay^b$ is a product of monic polynomials over $k[x]$, hence monic of degree
$Da+b$ in $y$; multiplication by $c\ne0$ makes the leading coefficient $c$.
\end{proof}

\begin{lemma}\label{lem:xdeg}
Let $e,e',n,D\in\mathbb N$ and $Q,Q'\in k[x][y]$.
\begin{enumerate}[label=(\alph*)]
\item If $\deg_xQ\le e\le e'$, then $\deg_xQ\le e'$.
\item If $\deg_xQ\le e$ and $\deg_xQ'\le e'$, then $\deg_x(QQ')\le e+e'$ and
  $\deg_x(Q^n)\le ne$.
\item If $\deg_xQ\le e$ and $\deg_xQ'\le e$, then $\deg_x(Q+Q')\le e$; the same holds for finite
  sums.
\item $\deg_xc=0$ for $c\in k$, $\deg_x(y^n)=0$ and $\deg_x(x+y^D)\le1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Recall that $\deg_xQ\le e$ means $\deg Q_b\le e$ for every $b$. Part (a) is immediate, the first
assertion of (b) is \cref{lem:degree-bounds}(c) and the second follows from it by induction on
$n$, and (c) holds coefficientwise and then by induction on the number of summands. For (d), the
coefficients of $c$ and of $y^n$ lie in $k$, and those of $x+y^D$ are $x$, $1$, $x+1$ or $0$.
\end{proof}

\begin{lemma}\label{lem:lead}
Let $N<D$ and let $p\in\cP_N(k)$ be nonzero and not an element of $k$. Then there is $c\in k$ with
$c\ne0$ such that $c\,\sigma_D(p)$ is monic, $1\le\deg_y\sigma_D(p)\le DN+N$ and
$\deg_x\sigma_D(p)\le N$.
\end{lemma}
\begin{proof}
Since $D>N\ge0$, we have $D\ge1$. Since $p\in\cP_N(k)$, \cref{lem:subst}(c) gives
\[
\sigma_D(p)=\sum_{b\le N}\sum_{a\le N}t_{a,b},\qquad t_{a,b}=p_{b,a}(x+y^D)^ay^b.
\]
Let $S=\{(a,b):a,b\le N,\ p_{b,a}\ne0\}$, which is not empty since $p\ne0$. Choose
$(a_0,b_0)\in S$ at which $Da+b$ is maximal on $S$, and let $d=Da_0+b_0$. The maximum is attained
only at $(a_0,b_0)$: if $(a,b)\in S$, $Da+b=d$ and $a<a_0$, then, since $b\le N<D$,
\[
Da+b<Da+D\le Da_0\le d,
\]
a contradiction; symmetrically $a_0<a$ is impossible, so $a=a_0$ and $b=b_0$. Since $p\notin k$,
the set $S$ contains a pair other than $(0,0)$, so $d\ge1$.

By \cref{lem:subst}(e), $t_{a_0,b_0}$ has degree $d$ in $y$ and leading coefficient $p_{b_0,a_0}$,
and every other nonzero $t_{a,b}$ has degree $Da+b<d$ in $y$. Hence $\sigma_D(p)$ has degree $d$ in
$y$ and leading coefficient $p_{b_0,a_0}$, so $c=p_{b_0,a_0}^{-1}$ makes $c\,\sigma_D(p)$ monic,
and $1\le d\le DN+N$ as $a_0,b_0\le N$. Finally $\deg_xt_{a,b}\le a\le N$ by \cref{lem:xdeg}(b),(d),
so $\deg_x\sigma_D(p)\le N$ by \cref{lem:xdeg}(a),(c).
\end{proof}

\begin{lemma}\label{lem:subst-eval}
Let $F,G\in\Endo(V)$, $D,N\in\mathbb N$ and $f\in\cP_N(k)$. Then
\[
\rk\bigl(f(F;G)-(\sigma_Df)(F-G^D;G)\bigr)\le(N+1)^2N\cdot N(D+1)\bigl(N(D+1)+1\bigr)^4\rk[F,G].
\]
\end{lemma}
\begin{proof}
Let $T=F-G^D$. By \cref{lem:commutator}(j), $[T,G]=[F,G]$, and by
\cref{lem:eval-identities}(b), $(x+y^D)(T;G)=F$. Expanding $f=\sum_{b\le N}\sum_{a\le N}f_{b,a}x^ay^b$
and $\sigma_Df$ by \cref{lem:subst}(c), \cref{lem:eval-identities}(a),(b),(c),(f) give
\[
f(F;G)-(\sigma_Df)(T;G)=\sum_{b\le N}\sum_{a\le N}f_{b,a}
\bigl(((x+y^D)(T;G))^a-((x+y^D)^a)(T;G)\bigr)G^b.
\]
Since $x+y^D\in\cP_{D+1}(k)$ by \cref{lem:degree-bounds}(f), \cref{lem:eval-bounds}(e) bounds the
rank of the bracket by
\[
a\cdot a(D+1)\bigl(a(D+1)+1\bigr)^4\rk[T,G]\le N\cdot N(D+1)\bigl(N(D+1)+1\bigr)^4\rk[F,G],
\]
and summing over the $(N+1)^2$ pairs $(a,b)$ gives the assertion.
\end{proof}

\subsection{The degree sum and the divisors of \texorpdfstring{$x$}{x} and \texorpdfstring{$y$}{y}}

For $f\in k[x][y]$ let $f^{\mathrm{sw}}\in k[x][y]$ be the polynomial obtained by exchanging $x$
and $y$.

\begin{definition}\label{def:nu}
For $f\in k[x][y]$ let $\nu(f)=\deg_yf+\deg_yf^{\mathrm{sw}}$.
\end{definition}

\begin{lemma}\label{lem:nu}
Let $f,q,q'\in k[x][y]$ and $N\in\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item The coefficient of $x^b$ in $(f^{\mathrm{sw}})_a$ is the coefficient of $x^a$ in $f_b$;
  $\deg f_b\le\deg_yf^{\mathrm{sw}}$ for every $b$; and if $\deg f_b\le N$ for every $b$, then
  $\deg_yf^{\mathrm{sw}}\le N$. Hence $\deg_yf^{\mathrm{sw}}=\deg_xf$ and $\nu(f)=\deg_yf+\deg_xf$.
\item If $q\ne0$ and $q'\ne0$, then $\nu(qq')=\nu(q)+\nu(q')$.
\item If $f\in\cP_N(k)$, then $\nu(f)\le2N$; and $f\in\cP_{\nu(f)}(k)$.
\item If $q$ is irreducible, then $\nu(q)\ge1$. If $q$ is a unit, then $\nu(q)=0$. If $q\ne0$, then
  $\nu(q)=0$ if and only if $q$ is a nonzero element of $k$.
\end{enumerate}
\end{lemma}
\begin{proof}
The map $f\mapsto f^{\mathrm{sw}}$ is a $k$-algebra automorphism of $k[x][y]$ and its own inverse.
Since $k[x]$ is an integral domain, so is $k[x][y]$, the degree in $y$ of a product of nonzero
elements is the sum of the degrees, and the units of $k[x][y]$ are the nonzero elements of $k$.

(a) The first assertion is $k$-linear in $f$ and holds for monomials $f=x^ey^{b'}$, for which
$f^{\mathrm{sw}}=x^{b'}y^e$. Applied to $a=\deg f_b$ it gives the second assertion, and applied to
$a>N$ the third. The second and third (with $N=\deg_xf$) give $\deg_yf^{\mathrm{sw}}=\deg_xf$.

(b) Degrees in $y$ add for $qq'$ and for $(qq')^{\mathrm{sw}}=q^{\mathrm{sw}}q'^{\mathrm{sw}}$.

(c) follows from (a).

(d) By (a), $\nu(q)=0$ if and only if $q\in k[x]$ has degree $0$, that is $q\in k$. The units are
the nonzero elements of $k$, and an irreducible $q$ is nonzero and not a unit, so $\nu(q)\ge1$.
\end{proof}

\begin{lemma}\label{lem:divisors}
Let $p,q\in k[x][y]$.
\begin{enumerate}[label=(\alph*)]
\item $x$ is irreducible in $k[x][y]$.
\item If $q$ and $p$ are associated, then $p=cq$ for some $c\in k$ with $c\ne0$.
\item If $p$ is irreducible and divides $x$, then $p=cx$ for some $c\in k$ with $c\ne0$; if $p$ is
  irreducible and divides $y$, then $p=cy$ for some $c\in k$ with $c\ne0$.
\end{enumerate}
\end{lemma}
\begin{proof}
As in the proof of \cref{lem:nu}, the units of $k[x][y]$ are the nonzero elements of $k$, which
gives (b), and $f\mapsto f^{\mathrm{sw}}$ is a ring automorphism. The element $y$ is irreducible:
it is not a unit, and if $y=uv$, then $\deg_yu+\deg_yv=1$, so one factor, say $u$, lies in $k[x]$,
and the coefficient of $y$ gives $uv_1=1$. Hence $x=y^{\mathrm{sw}}$ is irreducible, which is (a).
For (c), an irreducible divisor of the irreducible element $x$ or $y$ is associated to it, and (b)
applies.
\end{proof}

\subsection{Resultants}

For $Q_1,Q_2\in k[x][y]$ we write $\Res(Q_1,Q_2)\in k[x]$ for the resultant of $Q_1$ and $Q_2$ with
respect to $y$, the determinant of the Sylvester matrix of size $\deg_yQ_1+\deg_yQ_2$ formed with
the degrees $\deg_yQ_1$ and $\deg_yQ_2$ (with the convention that the zero polynomial has degree
$0$).

\begin{lemma}\label{lem:resultant}
Let $P,F,Q_1,Q_2\in k[x][y]$ and $e\in\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item If $P$ is monic and irreducible and $P$ does not divide $F$, then $\Res(P,F)\ne0$.
\item If $P$ is monic, $F\ne0$ and $\deg_yF<\deg_yP$, then $P$ does not divide $F$.
\item If $M$ is a square matrix over $k[x]$ indexed by a finite set of $m$ elements and every entry
  of $M$ has degree at most $e$, then $\deg\det M\le me$.
\item If $\deg_xQ_1\le e$ and $\deg_xQ_2\le e$, then
  $\deg\Res(Q_1,Q_2)\le(\deg_yQ_1+\deg_yQ_2)e$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $K=k(x)$, let $\varphi\colon k[x]\to K$ be the inclusion, and for $f\in k[x][y]$ let
$f^\varphi\in K[y]$ be $f$ with $\varphi$ applied to its coefficients. We use the following
standard facts.
\begin{enumerate}[label=(\roman*)]
\item (Gauss's lemma for monic polynomials.) Since $k[x]$ is a unique factorisation domain, a monic
  $P\in k[x][y]$ is irreducible in $k[x][y]$ if and only if $P^\varphi$ is irreducible in $K[y]$.
\item (Division by a monic polynomial.) For a monic $P\in k[x][y]$ every $F\in k[x][y]$ has a
  unique remainder $F\bmod P$ that is zero or of degree less than $\deg_yP$, with
  $F-(F\bmod P)\in(P)$, and $P\mid F$ if and only if $F\bmod P=0$; the same holds in $K[y]$, and
  $(F\bmod P)^\varphi=F^\varphi\bmod P^\varphi$.
\item In the principal ideal domain $K[y]$, an irreducible element that does not divide $f$ is
  coprime to $f$, and if $f,g\in K[y]$ are coprime, then $\Res(f,g)\ne0$.
\item Since $\varphi$ is injective, it preserves degrees, and the determinant commutes with ring
  homomorphisms; so $\Res(f^\varphi,g^\varphi)=\varphi(\Res(f,g))$.
\end{enumerate}
By (i), $P^\varphi$ is irreducible. By (ii) and the injectivity of $\varphi$, $P^\varphi\mid F^\varphi$
would give $F\bmod P=0$ and $P\mid F$; so $P^\varphi\nmid F^\varphi$, and by (iii) and (iv)
$\varphi(\Res(P,F))=\Res(P^\varphi,F^\varphi)\ne0$.

(b) If $F=PQ$, then $Q\ne0$ and, as $P$ is monic, $\deg_yF=\deg_yP+\deg_yQ\ge\deg_yP$.

(c) By the Leibniz formula, $\det M$ is a signed sum of products of $m$ entries.

(d) Every entry of the Sylvester matrix is $0$ or a coefficient of $Q_1$ or $Q_2$, and the matrix
has $\deg_yQ_1+\deg_yQ_2$ rows; apply (c).
\end{proof}

\begin{lemma}\label{lem:resultant-kernel}
Let $T,U\in\Endo(V)$ and $Q_1,Q_2\in k[x][y]$ with $\deg_yQ_1\ne0$ or $\deg_yQ_2\ne0$, and let
$R=\Res(Q_1,Q_2)$. Then
\[
\dim\bigl(\ker Q_1(T;U)\cap\ker Q_2(T;U)\bigr)\le\dim\ker R(T)
+\sum_{j<\deg_yQ_1}\rk[Q_2(T;U),U^j]+\sum_{j<\deg_yQ_2}\rk[Q_1(T;U),U^j].
\]
\end{lemma}
\begin{proof}
Let $m=\deg_yQ_1$ and $n=\deg_yQ_2$. We use the standard Bezout identity for the resultant: for a
commutative ring $A$ and $f,g\in A[y]$ with $\deg_yf\ne0$ or $\deg_yg\ne0$ there are $p,q\in A[y]$
with $p_b=0$ for $b\ge\deg_yg$, $q_b=0$ for $b\ge\deg_yf$ and $fp+gq=\Res(f,g)$. Applied with
$A=k[x]$, it gives $p,q\in k[x][y]$ with $p_b=0$ for $b\ge n$, $q_b=0$ for $b\ge m$ and
$Q_1p+Q_2q=R$. By \cref{lem:eval-identities}(a),(b),(f),
\[
R(T)=(Q_1p+Q_2q)(T;U)=\sum_{b<n}p_b(T)\,Q_1(T;U)\,U^b+\sum_{b<m}q_b(T)\,Q_2(T;U)\,U^b.
\]
Let
\[
E_1=\sum_{b<n}p_b(T)\,[Q_1(T;U),U^b],\qquad E_2=\sum_{b<m}q_b(T)\,[Q_2(T;U),U^b].
\]
Since $Q_i(T;U)U^b-[Q_i(T;U),U^b]=U^bQ_i(T;U)$,
\[
R(T)-(E_1+E_2)=\sum_{b<n}p_b(T)\,U^b\,Q_1(T;U)+\sum_{b<m}q_b(T)\,U^b\,Q_2(T;U),
\]
which vanishes on $K=\ker Q_1(T;U)\cap\ker Q_2(T;U)$. Only $U^b$ is moved past $Q_i(T;U)$, so no
bound on the degrees in $x$ of $p$ and $q$ is needed. By \cref{lem:kernel}(c) and
\cref{lem:rank}(b),
\[
\dim K\le\dim\ker\bigl(R(T)-(E_1+E_2)\bigr)\le\dim\ker R(T)+\rk E_1+\rk E_2,
\]
and $\rk E_1\le\sum_{b<n}\rk[Q_1(T;U),U^b]$ and $\rk E_2\le\sum_{b<m}\rk[Q_2(T;U),U^b]$ by
\cref{lem:rank}(b),(d).
\end{proof}

\subsection{The quotient algebras}

\begin{definition}\label{def:quotient}
Let $G\in k[x]$, $P\in k[x][y]$ and $j\in\mathbb N$. Let $\bar P\in(k[x]/(G))[y]$ be the image of
$P$ under reduction of the coefficients modulo $G$, and let
\[
\cM(G,P,j)=\bigl(k[x]/(G)\bigr)[y]/(\bar P^{\,j}).
\]
For $r\in k[x][y]$ we call the image of $r$ under $k[x][y]\to(k[x]/(G))[y]\to\cM(G,P,j)$ the class
of $r$ in $\cM(G,P,j)$; $\bar x$ and $\bar y$ are the classes of $x$ and $y$. For $h\in k[x]$ and
$L\in\mathbb N$ let
\[
b_L(h)=1+x^{L\tm\deg h}\,h\,\lc(h)^{-1},
\]
where $\lc(h)$ is the leading coefficient of $h$ and $0^{-1}=0$, so that $b_L(0)=1$.
\end{definition}

\begin{lemma}\label{lem:quotient-basis}
Let $G,g\in k[x]$ be monic and $P\in k[x][y]$ monic, and let $j,h,J,H\in\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item Let $S$ be a commutative ring with $1\ne0$, $P'\in S[t]$ monic of degree $d>0$, and
  $\theta$ the class of $t$ in $S[t]/(P'^{\,j})$. Then the elements $\theta^aP'(\theta)^c$
  ($a<d$, $c<j$) form a basis of the $S$-module $S[t]/(P'^{\,j})$.
\item If $\deg G>0$, then $k[x]/(G)$ is not the zero ring.
\item If $\deg G>0$ and $\deg_yP>0$, then the elements $\bar x^a\bar y^b\bar P^{\,c}$
  ($a<\deg G$, $b<\deg_yP$, $c<j$) form a basis of $\cM(G,P,j)$ over $k$.
\item If $\deg G>0$, $d=\deg_yP>0$ and $\deg_xP\le H$, then in $\cM(G,P,j)$, for all
  $a,c\in\mathbb N$,
  \[
  \bar y\cdot\bar x^a\bar y^{d-1}\bar P^{\,c}=\bar x^a\bar P^{\,c+1}
  -\sum_{b<d}\sum_{e\le H}P_{b,e}\,\bar x^{a+e}\bar y^b\bar P^{\,c}.
  \]
\item $\cM(g^h,P,J)$ is finite-dimensional over $k$. If $\deg g>0$ and $h\ge1$, then
  $\dim_k\cM(g^h,P,J)=\deg g\cdot h\cdot\deg_yP\cdot J$.
\end{enumerate}
\end{lemma}
\begin{proof}
We use the standard fact on quotients by monic polynomials: if $S$ is a commutative ring and
$Q\in S[t]$ is monic of degree $m$, then every class in $S[t]/(Q)$ has a unique representative
that is $0$ or of degree less than $m$, so the classes of $1,t,\dots,t^{m-1}$ form a basis of the
$S$-module $S[t]/(Q)$. Over a commutative ring with $1\ne0$ a product of monic polynomials is monic
of degree the sum of the degrees.

(a) The polynomial $P'^{\,j}$ is monic of degree $dj$, so the elements $\theta^e$, $e<dj$, form a
basis of $S[t]/(P'^{\,j})$. The map $(a,c)\mapsto a+dc$ is a bijection from
$\{(a,c):a<d,\ c<j\}$ onto $\{e:e<dj\}$. For $e=a+dc<dj$, the polynomial $t^aP'^{\,c}$ is monic of
degree $e$, so
\[
\theta^aP'(\theta)^c=\theta^e+\sum_{i<e}s_{e,i}\theta^i
\]
with $s_{e,i}\in S$ the coefficients of $t^aP'^{\,c}$. Ordering both families by $e$, the matrix
expressing the family $(\theta^aP'(\theta)^c)$ in the basis $(\theta^e)_{e<dj}$ is lower
triangular with diagonal entries $1$, hence invertible over $S$, so the family is a basis. This
uses no hypothesis on zero divisors of $S$.

(b) Every nonzero multiple of $G$ has degree at least $\deg G>0$, so $1\notin(G)$.

(c) Let $S=k[x]/(G)$, so $1\ne0$ in $S$ by (b), and let $d=\deg_yP$. Since $P$ is monic, $\bar P$
is monic of degree $d>0$ in $S[y]$. By (a) with $t=y$, $P'=\bar P$ and $\theta=\bar y$, the
elements $\bar y^b\bar P^{\,c}$ ($b<d$, $c<j$) form a basis of the $S$-module $\cM(G,P,j)$. Since
$G$ is monic, the classes of $1,x,\dots,x^{\deg G-1}$ form a basis of $S$ over $k$, and the
products of the two bases form a basis of $\cM(G,P,j)$ over $k$.

(d) In $\cM(G,P,j)$, $\bar P=\bar y^d+\sum_{b<d}\bar P_b\bar y^b$ with
$\bar P_b=\sum_{e\le H}P_{b,e}\bar x^e$, as $\deg P_b\le H$. Since $d\ge1$ and $\cM(G,P,j)$ is
commutative,
\[
\bar y\cdot\bar x^a\bar y^{d-1}\bar P^{\,c}=\bar x^a\bar y^d\bar P^{\,c}
=\bar x^a\Bigl(\bar P-\sum_{b<d}\sum_{e\le H}P_{b,e}\bar x^e\bar y^b\Bigr)\bar P^{\,c}.
\]

(e) Let $S=k[x]/(g^h)$. As $g^h$ is monic, $S$ is finite-dimensional over $k$, and if $S\ne0$,
then $\bar P^J$ is monic in $S[y]$ and $\cM(g^h,P,J)=S[y]/(\bar P^J)$ is a finitely generated
$S$-module; if $S=0$, then $\cM(g^h,P,J)=0$. So $\cM(g^h,P,J)$ is finite-dimensional. If $\deg g>0$
and $h\ge1$, then $g^h$ is monic of degree $h\deg g>0$, so $S\ne0$ by (b) and $\dim_kS=h\deg g$,
and $\cM(g^h,P,J)$ is a free $S$-module of rank $J\deg_yP$; hence
$\dim_k\cM(g^h,P,J)=\deg g\cdot h\cdot\deg_yP\cdot J$. This includes $\deg_yP=0$, where $P=1$ and
$\cM(g^h,P,J)=0$.
\end{proof}

\begin{lemma}\label{lem:units}
Let $h\in k[x]$, $L,j\in\mathbb N$ and $P,r\in k[x][y]$.
\begin{enumerate}[label=(\alph*)]
\item If $h\ne0$ and $\deg h<L$, then $b_L(h)$ is monic of degree $L$.
\item The class of $h$ in $k[x]/(b_L(h))$ is a unit.
\item If $\deg_yP>0$ and $\Res(P,r)$ divides $h$, then the class of $r$ in $\cM(b_L(h),P,j)$ is a
  unit.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Since $h\ne0$ and $\deg h<L$, the polynomial $x^{L-\deg h}h\,\lc(h)^{-1}$ is monic of degree
$L>0$, and adding $1$ does not change this.

(b) Let $Q=x^{L\tm\deg h}\lc(h)^{-1}\in k[x]$. Then $b_L(h)=1+hQ$ (also for $h=0$), so
$[h]\cdot(-[Q])=1$ in $k[x]/(b_L(h))$.

(c) Let $G=b_L(h)$ and $\cM=\cM(G,P,j)$, and for $f\in k[x][y]$ let $\bar f$ be its class in $\cM$.
By the Bezout identity for the resultant quoted in the proof of \cref{lem:resultant-kernel}, applied
with $\deg_yP\ne0$, there are $p',q'\in k[x][y]$ with $Pp'+rq'=\Res(P,r)$. Hence
$\bar P\bar p'+\bar r\bar q'=u$, where $u$ is the image in $\cM$ of the class of $\Res(P,r)$ in
$k[x]/(G)$. That class divides the class of $h$, which is a unit by (b); so $u$ is a unit. Since
$\cM$ is commutative and $\bar P^{\,j}=0$, the element $n=u^{-1}\bar P\bar p'$ satisfies $n^j=0$,
so $1-n$ is a unit with inverse $\sum_{i<j}n^i$, and $\bar r\bar q'=u(1-n)$ is a unit. Hence
$\bar r$ is a unit, with inverse $\bar q'(\bar r\bar q')^{-1}$. This uses neither finiteness nor
perfectness of $k$, nor separability of $P$.
\end{proof}

\subsection{From approximate to exact representations}

For a commutative ring $A$, a ring homomorphism $\psi\colon A\to\Endo(V)$, $G\in\Endo(V)$ and
$f=\sum_bf_by^b\in A[y]$ we write $f^\psi(G)=\sum_b\psi(f_b)G^b$.

\begin{lemma}\label{lem:approx-rep}
Let $A$, $\psi$ and $G$ be as above, $f,g\in A[y]$ and $n,m,J,B\in\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item If $\deg_yf<n$ and $\deg_yg<n$, then $(fg)^\psi(G)=\sum_{b<n}\sum_{b'<n}\psi(f_b)\psi(g_{b'})G^{b+b'}$
  and $f^\psi(G)g^\psi(G)-(fg)^\psi(G)=\sum_{b<n}\sum_{b'<n}\psi(f_b)[G^b,\psi(g_{b'})]G^{b'}$.
\item Suppose that $\rk[\psi(s),G]\le B$ for every $s\in A$. If $\deg_yf<n$ and $\deg_yg<n$, then
  $\rk\bigl(f^\psi(G)g^\psi(G)-(fg)^\psi(G)\bigr)\le n^3B$; if $\deg_yf\le m$, then
  $\rk\bigl((f^J)^\psi(G)-f^\psi(G)^J\bigr)\le J(Jm+1)^3B$.
\item Let $T\in\Endo(V)$ and $q\in k[x]$ with $q(T)=0$. Then $[p]\mapsto p(T)$ is a well defined
  $k$-algebra homomorphism $\psi_T\colon k[x]/(q)\to\Endo(V)$, and $\psi_T(\bar x)=T$.
\item If moreover $q$ is monic and $\deg q>0$, then $\rk[\psi_T(s),U]\le(\deg q)^2\rk[T,U]$ for
  every $U\in\Endo(V)$ and $s\in k[x]/(q)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Write $f=\sum_{b<n}f_by^b$ and $g=\sum_{b'<n}g_{b'}y^{b'}$, expand both products using that
$\psi$ is multiplicative, and use $G^{b+b'}=G^bG^{b'}$.

(b) By \cref{lem:commutator}(a),(e), $\rk[G^b,\psi(s)]\le b\rk[\psi(s),G]\le nB$ for $b<n$, and
(a) is a sum of $n^2$ such terms; this gives the first assertion. The second follows by induction
on $J$ from the identity
\[
(f^{J+1})^\psi(G)-f^\psi(G)^{J+1}
=-\bigl((f^J)^\psi(G)f^\psi(G)-(f^Jf)^\psi(G)\bigr)
+\bigl((f^J)^\psi(G)-f^\psi(G)^J\bigr)f^\psi(G)
\]
and the first assertion with $n=(J+1)m+1$, which gives
$n^3B+J(Jm+1)^3B\le(J+1)\bigl((J+1)m+1\bigr)^3B$.

(c) The evaluation $p\mapsto p(T)$ is a $k$-algebra homomorphism vanishing on $(q)$.

(d) The class $s$ has a representative $p_0$ with $\deg p_0<\deg q$, the remainder of division by
the monic $q$, and $\psi_T(s)=p_0(T)$; apply \cref{lem:eval-bounds}(a) with $n=\deg q$.
\end{proof}

\begin{definition}\label{def:phi}
For $N_t,N_u,J\in\mathbb N$ let $\Phi(N_t,N_u,J)=\bigl(2(2N_u)^3+J(N_u+1)^3\bigr)N_t^2$.
\end{definition}

For a finite-dimensional algebra, Bauer, Blachar and Greenfeld extract a subspace of
codimension at most a constant times $\delta n$, the constant depending only on the dimension of the
algebra, that is invariant under the given matrices and on which they define an exact action of the
algebra \cite[proof of Theorem~5.1, Lemmas~5.4 and~5.5]{BauerBlacharGreenfeld2025}.

\begin{proposition}\label{prop:exact-rep}
Let $T,U\in\Endo(V)$, let $g\in k[x]$ be monic with $\deg g>0$, let $h,J\in\mathbb N$ with $h\ge1$,
let $P\in k[x][y]$ be monic with $\deg_yP\cdot J\ge2$, and suppose $g^h(T)=0$. Let
$R=\cM(g^h,P,J)$. Then there are a subspace $W\subseteq V$ and a $k$-algebra homomorphism
$\rho\colon R\to\Endo(W)$ with $\rho(\bar x)w=Tw$ and $\rho(\bar y)w=Uw$ for all $w\in W$, and
\[
\dim V\le\dim W+(\dim_kR)^2\bigl(\Phi(\deg g\cdot h,\deg_yP\cdot J,J)\rk[T,U]+\rk(P(T;U)^J)\bigr).
\]
\end{proposition}
\begin{proof}
We define a $k$-linear map $\Psi\colon R\to\Endo(V)$ by evaluating the unique representative of
$y$-degree less than $N_u=\deg_yP\cdot J$, with coefficients in $S=k[x]/(g^h)$, of each element of $R$, with $x$ replaced by $T$ and $y$ by $U$, and show that $\Psi$ is
multiplicative up to a map of small rank on every pair of basis elements. The common kernel $W$ of
these errors is the required subspace.

Let $N_t=\deg g\cdot h$, $N_u=\deg_yP\cdot J$, $r=\rk[T,U]$ and $B=N_t^2r$. Since $N_u\ge2$, we
have $J\ge1$ and $\deg_yP\ge1$. Let $S=k[x]/(g^h)$. As $g^h$ is monic of degree $N_t>0$, $S\ne0$ by
\cref{lem:quotient-basis}(b), and as in the proof of \cref{lem:quotient-basis}(c), $Q=\bar P^J\in
S[y]$ is monic of degree $N_u$ and $R=S[y]/(Q)$.

\emph{Step 1: the maps $\psi$ and $\Psi$.} Let $\psi=\psi_T\colon S\to\Endo(V)$ be the $k$-algebra
homomorphism of \cref{lem:approx-rep}(c) for $q=g^h$. By \cref{lem:approx-rep}(d),
$\rk[\psi(s),U]\le B$ for every $s\in S$, and
\[
\bar P^\psi(U)=\sum_b\psi([P_b])U^b=\sum_bP_b(T)U^b=P(T;U).
\]
Every $z\in R$ has a unique representative $f_z\in S[y]$ with $\deg_yf_z<N_u$, the remainder of
division by $Q$, and $z\mapsto f_z$ is $k$-linear. Let $\Psi(z)=f_z^\psi(U)$; then $\Psi$ is
$k$-linear.

\emph{Step 2: the error of multiplicativity.} Let $z,z'\in R$, $f=f_z$ and $f'=f_{z'}$. Division of
$ff'$ by $Q$ gives $ff'=f_{zz'}+Qq$ with $q\in S[y]$. If $q\ne0$, then $\deg_y(Qq)=N_u+\deg_yq$
because $Q$ is monic, while $\deg_y(ff'-f_{zz'})\le2N_u-2$; so $\deg_yq<2N_u$, and also
$\deg_yf,\deg_yf',\deg_yQ<2N_u$. Since $(ff')^\psi(U)=\Psi(zz')+(Qq)^\psi(U)$,
\begin{align*}
\Psi(z)\Psi(z')-\Psi(zz')={}&\bigl(f^\psi(U)f'^\psi(U)-(ff')^\psi(U)\bigr)
-\bigl(Q^\psi(U)q^\psi(U)-(Qq)^\psi(U)\bigr)\\
&+\bigl(Q^\psi(U)-P(T;U)^J\bigr)q^\psi(U)+P(T;U)^Jq^\psi(U).
\end{align*}
By the first assertion of \cref{lem:approx-rep}(b) with $n=2N_u$, each of the first two terms has
rank at most $(2N_u)^3B$. By the second assertion applied to $\bar P$ with $m=\deg_yP$, since
$\bar P^\psi(U)=P(T;U)$ and $J\deg_yP=N_u$, the third term has rank at most $J(N_u+1)^3B$. The
fourth has rank at most $\rk(P(T;U)^J)$. Hence
\[
\rk\bigl(\Psi(z)\Psi(z')-\Psi(zz')\bigr)\le\bigl(2(2N_u)^3+J(N_u+1)^3\bigr)N_t^2r+\rk(P(T;U)^J)
=\Phi(N_t,N_u,J)\,r+\rk(P(T;U)^J).
\]

\emph{Step 3: the subspace $W$.} By \cref{lem:quotient-basis}(e), $R$ has finite dimension
$m=\dim_kR$. Choose a basis $e_1,\dots,e_m$ of $R$ over $k$, let
$\delta_{ij}=\Psi(e_i)\Psi(e_j)-\Psi(e_ie_j)$ and $W=\bigcap_{i,j\le m}\ker\delta_{ij}$. By
\cref{lem:subspace}(c) and Step 2, summed over the $m^2$ ordered pairs $(i,j)$,
\[
\dim V\le\dim W+\sum_{i,j\le m}\rk\delta_{ij}
\le\dim W+m^2\bigl(\Phi(N_t,N_u,J)\,r+\rk(P(T;U)^J)\bigr).
\]

\emph{Step 4: the homomorphism $\rho$.} Fix $w\in W$. The map
$(z,z')\mapsto\Psi(z)\Psi(z')w-\Psi(zz')w$ is $k$-bilinear and vanishes at every $(e_i,e_j)$, so
$\Psi(z)\Psi(z')w=\Psi(zz')w$ for all $z,z'\in R$. Each application of this identity below is at the
vector $w$ itself, and with the associativity of $R$ we get for all $i,j$ and $z\in R$
\[
\delta_{ij}\Psi(z)w=\Psi(e_i)\Psi(e_jz)w-\Psi((e_ie_j)z)w
=\Psi(e_i(e_jz))w-\Psi((e_ie_j)z)w=0,
\]
so $\Psi(z)W\subseteq W$. Since $N_u\ge2$, the representatives of $1$, $\bar x$ and $\bar y$ of degree
less than $N_u$ are $1$, $[x]\in S$ and $y$, so $\Psi(1)=1$, $\Psi(\bar x)=\psi([x])=T$ by
\cref{lem:approx-rep}(c) and $\Psi(\bar y)=U$. Hence $\rho(z)=\Psi(z)|_W$ defines a $k$-algebra
homomorphism $\rho\colon R\to\Endo(W)$ with $\rho(\bar x)w=Tw$ and $\rho(\bar y)w=Uw$ for
$w\in W$, and Step 3 is the asserted bound.
\end{proof}

\begin{lemma}\label{lem:invertible-part}
Let $W$ and $V$ be finite-dimensional, let $R$ be a commutative $k$-algebra of finite dimension
over $k$, let $\iota\colon W\to V$ be linear and injective, let $\rho\colon R\to\Endo(W)$ be a
$k$-algebra homomorphism, let $z\in R$ and $X\in\Endo(V)$.
\begin{enumerate}[label=(\alph*)]
\item If $W'\subseteq W$ is a subspace with $\rho(r)W'\subseteq W'$ for every $r\in R$, then
  $r\mapsto\rho(r)|_{W'}$ is a $k$-algebra homomorphism $R\to\Endo(W')$.
\item There is a subspace $W'\subseteq W$ with $\rho(r)W'\subseteq W'$ for every $r\in R$ such that
  $\rho(z)$ maps $W'$ bijectively onto $W'$ and
  \[
  \dim W\le\dim W'+\dim_kR\cdot\bigl(\dim\ker X+\rk(X\iota-\iota\rho(z))\bigr).
  \]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The restriction is defined by the invariance of $W'$, and it is $k$-linear, unital and
multiplicative because $\rho$ is.

(b) We split $W$ into the part on which $\rho(z)$ is nilpotent and the part on which it is
invertible, and bound the first by the kernel of $\rho(z)$, which is compared with the kernel of
$X$.

Let $\varphi=\rho(z)$, so $p(\varphi)=\rho(p(z))$ for $p\in k[t]$. Since $R$ is finite-dimensional,
the minimal polynomial $\mu\in k[t]$ of $z$ is nonzero, $\mu(z)=0$ and $\deg\mu\le\dim_kR$. Write
$\mu=t^m\mu_1$ with $\mu_1(0)\ne0$, and let $W'=\ker\mu_1(\varphi)$.

$W'$ is invariant: for $r\in R$ and $w\in W'$,
$\mu_1(\varphi)\rho(r)w=\rho(r)\mu_1(\varphi)w=0$, as $R$ is commutative.

$\varphi$ maps $W'$ bijectively onto $W'$: if $w\in W'$ and $\varphi w=0$, then by
\cref{lem:injective-perturbation}(a) with eigenvalue $0$, $0=\mu_1(\varphi)w=\mu_1(0)w$, so $w=0$;
an injective endomorphism of the finite-dimensional space $W'$ is bijective.

The dimension bound. Since $t^m$ and $\mu_1$ are coprime, there are $u,v\in k[t]$ with
$ut^m+v\mu_1=1$. As $\mu(\varphi)=0$, every $w\in W$ is
$w=u(\varphi)\varphi^mw+v(\varphi)\mu_1(\varphi)w$ with the first summand in $W'$ and the second in
$\ker\varphi^m$. Thus $W=\ker\varphi^m+W'$, and by \cref{lem:kernel-powers}(c),
$\dim W\le\dim W'+m\dim\ker\varphi$ with $m\le\deg\mu\le\dim_kR$.

It remains to show $\dim\ker\varphi\le\dim\ker X+\rk(X\iota-\iota\varphi)$. Let
$K_2=\ker(X\iota-\iota\varphi)\subseteq W$. If $w\in\ker\varphi\cap K_2$, then
$X\iota w=\iota\varphi w=0$, so $\ker\varphi\cap K_2\subseteq\ker(X\iota)$. By
\cref{lem:kernel}(b),(a),(e) and the injectivity of $\iota$,
\[
\dim\ker\varphi\le\dim(\ker\varphi\cap K_2)+(\dim W-\dim K_2)
\le\dim\ker(X\iota)+\rk(X\iota-\iota\varphi)\le\dim\ker X+\rk(X\iota-\iota\varphi).
\]
Together with the previous paragraph this gives the bound.
\end{proof}

%% file: sections/seq.tex
The proof of \cref{thm:main} is by contradiction and compactness. This section sets up the
framework: a sequence of fields and of pairs of endomorphisms indexed by the natural numbers, an
ultrafilter $\omega$ on $\mathbb N$ containing all cofinite sets (equivalently, a non-principal
ultrafilter), and limits along $\omega$ of bounded real
sequences. No ultraproduct of fields is formed; the fields stay separate, and only real sequences
are passed to limits. We then define systems and their commuting approximations, and show that
these notions behave well under restriction to almost invariant subspaces, under perturbations of
small rank and under block sums.

\Cref{tab:notation} lists the notation used in \cref{sec:seq,sec:fitting,sec:free,sec:finite,sec:monic,sec:relation,sec:main}, with the place of its definition.

\begin{table}[ht]
\centering\small
\caption{Notation}\label{tab:notation}
\begin{tabular}{@{}lll@{}}
\toprule
Notation & Meaning & Definition\\
\midrule
$a\tm b$ & $\max(a-b,0)$ for natural numbers & \cref{sec:prelim}\\
$\rk F$, $[F,G]$ & rank, commutator & \cref{def:rank}\\
$\dfc(F,Z)$, $F_{Z,C}$, $\pi_{Z,C}$ & defect, compression, projection & \cref{def:defect}\\
$A_1\oplus A_2\oplus1_C$ & block sum & \cref{def:blocksum}\\
$\cL_j(P)$ & $P^{j\tm1}(\ker P^j)$ & \cref{def:layer}\\
$f(F;G)$, $\cP_N(k)$ & ordered evaluation, degree bound & \cref{def:eval}\\
$\sigma_D$ & substitution $x\mapsto x+y^D$ & \cref{def:subst}\\
$\nu(f)$ & $\deg_yf+\deg_xf$ & \cref{def:nu}\\
$\cM(G,P,j)$, $b_L(h)$ & quotient algebra, $1+x^{L\tm\deg h}h\lc(h)^{-1}$ & \cref{def:quotient}\\
$\Phi(N_t,N_u,J)$ & $\bigl(2(2N_u)^3+J(N_u+1)^3\bigr)N_t^2$ & \cref{def:phi}\\
$\Sf$, $k_i$, $n_i$, $\omega$, $\alpha$, $\beta$ & setting & \cref{def:setting}\\
$\lw x$, $\lim_{i\to\omega}x_i$ & limit along $\omega$ & after \cref{def:setting}\\
negligible & for every $\varepsilon>0$, $e_i\le\varepsilon n_i$ for $\omega$-almost all $i$ & \cref{def:negligible}\\
$f=(f_i)$, $h=(h_i)$ & sequences of polynomials & \cref{def:polyseq}\\
$S=(X_i,A_i,B_i)_i$ & system & \cref{def:system}\\
admissible & $(\dim\ker A_i)_i$ negligible if $\alpha$, $(\dim\ker B_i)_i$ negligible if $\beta$ & \cref{def:admissible}\\
level $\tau$ & commuting approximations within $\tau n_i$ for $\omega$-almost all $i$ & \cref{def:approx}\\
approximable & commuting approximations at every level $\tau>0$ & \cref{def:approx}\\
$\lambda_S(f)$, $\lambda^D_S(h)$ & kernel densities & \cref{def:kerdens}\\
$S|_{Z,C}$, $S[A',B']$ & restriction, perturbation & \cref{def:restrict,def:perturb}\\
$\cV_j(P)$, $\mu_P(J)$ & complement of $\ker P^j\cap\Img P^j$ in $\Img P^j$, density of $\ker P^J$ & \cref{def:fitV,def:powlen}\\
$E_{a,b}$, $U_L(A,B)$, $p_c$ & $BA^aB^b-A^aB^{b+1}$, common kernel, $\sum c(a,b)x^ay^b$ & \cref{def:free}\\
$T$, $U$, $E$, $d$ & $A-B^D$, $B$, $P(T;U)$, $\deg_yP$ & \cref{sec:monic}\\
$H$, $L$, $J$ & bound for $\deg_xP$, $\deg G$, exponent in $\rk(E^J)$ & \cref{sec:monic}\\
$\cY_j(J,L)$, $\Gamma(J,L,d,N)$ & vectors satisfying relations, constant & \cref{def:good}\\
top vectors of $(v,\ell)$ & $T^aU^bE^{\ell(l)\tm1}v_l$ for $l<s$, $a<L$, $b<d$ & before \cref{lem:extend}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Settings, negligible sequences and limits}

\begin{definition}\label{def:setting}
A setting $\Sf$ consists of fields $k_i$ for $i\in\mathbb N$, natural numbers $n_i$ for
$i\in\mathbb N$, an ultrafilter $\omega$ on $\mathbb N$ that contains every cofinite subset of
$\mathbb N$, and two propositions $\alpha$ and $\beta$, such that $n_i\to\infty$ along $\omega$,
that is, for every $M\in\mathbb N$ the set of $i$ with $n_i\ge M$ belongs to $\omega$.
\end{definition}

The numbers $n_i$ are the reference sizes. The propositions $\alpha$ and $\beta$ are two fixed truth
values for the whole sequence; $\alpha$ will express that $A$ must remain invertible and $\beta$
that $B$ must remain invertible. Fix a setting $\Sf$ for the rest of this section. A statement
holds for $\omega$-almost all $i$ if the set of $i$ for which it holds belongs to $\omega$. A real
sequence $x$ converges along $\omega$ to $L\in\mathbb R$ if for every $\varepsilon>0$ we have
$|x_i-L|<\varepsilon$ for $\omega$-almost all $i$; since $\omega$ is an ultrafilter, $L$ is unique,
and we write $\lw x=L$ or $\lim_{i\to\omega}x_i=L$. For natural numbers $a$ and $m$ the quotient $a/m$ is a real
number, with the convention $a/0=0$.

\begin{definition}\label{def:negligible}
A sequence $e\colon\mathbb N\to\mathbb R$ is negligible if for every real $\varepsilon>0$ we have
$e_i\le\varepsilon n_i$ for $\omega$-almost all $i$.
\end{definition}

\begin{lemma}\label{lem:negligible}
Let $e,e',e_1,e_2\colon\mathbb N\to\mathbb R$ and $M\in\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item For $\omega$-almost all $i$ we have $n_i\ge M$, $n_i>0$ and $i\ge M$.
\item If $e$ and $e'$ are negligible, then so is $e+e'$; if $e$ is negligible and $c\ge0$, then
  $(ce_i)_i$ is negligible.
\item If $e'$ is negligible and $e_i\le e'_i$ for $\omega$-almost all $i$, then $e$ is negligible.
\item If $e_1+e_2$ is negligible and $e_{2,i}\ge0$ for every $i$, then $e_1$ is negligible; if
  $e_1+e_2$ is negligible and $e_{1,i}\ge0$ for every $i$, then $e_2$ is negligible.
\item Every constant sequence is negligible.
\end{enumerate}
\end{lemma}
\begin{proof}
Each part follows from the definitions, since $\omega$ is closed under finite intersections and
supersets and contains the cofinite sets; (a) uses also \cref{def:setting}. For (b) one applies the
definition with $\varepsilon/2$, respectively $\varepsilon/(c+1)$; (d) is (c) with $e'=e_1+e_2$; and
for (e) with constant value $c$ one takes $M\ge c/\varepsilon$ in (a).
\end{proof}

\begin{lemma}\label{lem:limits}
Let $x,y,z\colon\mathbb N\to\mathbb N$ with $x_i,y_i,z_i\le n_i$ for every $i$, let $e$ be
negligible and $c\in\mathbb R$.
\begin{enumerate}[label=(\alph*)]
\item If $a\le b$ are real numbers and $w\colon\mathbb N\to\mathbb R$ has $w_i\in[a,b]$ for every
  $i$, then $w$ converges along $\omega$.
\item For natural numbers $a\le m$, $a/m\in[0,1]$. The sequence $(x_i/n_i)_i$ converges along
  $\omega$, and $\lim_{i\to\omega}x_i/n_i\in[0,1]$.
\item If $x_i\le y_i+e_i$ for $\omega$-almost all $i$, then $\lim_{i\to\omega}x_i/n_i\le\lim_{i\to\omega}y_i/n_i$.
\item If $y_i+z_i\le x_i+e_i$ for $\omega$-almost all $i$, then
  $\lim_{i\to\omega}y_i/n_i+\lim_{i\to\omega}z_i/n_i\le\lim_{i\to\omega}x_i/n_i$.
\item If $cn_i\le x_i$ for $\omega$-almost all $i$, then $c\le\lim_{i\to\omega}x_i/n_i$.
\item If $\lim_{i\to\omega}x_i/n_i<c$, then $x_i\le cn_i$ for $\omega$-almost all $i$; if $c<\lim_{i\to\omega}x_i/n_i$,
  then $cn_i\le x_i$ for $\omega$-almost all $i$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (a) is the compactness of $[a,b]$: a sequence with values in a compact interval converges
along every ultrafilter, and its limit lies in the interval. For (b), $0\le a/m\le1$ (with $a/0=0$),
so (a) applies to $(x_i/n_i)_i$. Limits along $\omega$ are additive, and an inequality between two
convergent sequences that holds for $\omega$-almost all $i$ passes to the limits, because $\omega$
does not contain the empty set. Write $\bar x=\lim_{i\to\omega}x_i/n_i$, and $\bar y$, $\bar z$ in
the same way; these limits exist by (b). By \cref{lem:negligible}(a) we have $n_i>0$ for
$\omega$-almost all $i$. In (c), for $\varepsilon>0$ we have $e_i\le\varepsilon n_i$ for
$\omega$-almost all $i$, and dividing by $n_i$ gives $x_i/n_i\le y_i/n_i+\varepsilon$, hence
$\bar x\le\bar y+\varepsilon$ for every $\varepsilon>0$; (d) is the same with
$y_i/n_i+z_i/n_i\le x_i/n_i+\varepsilon$. Part (e) follows by dividing by $n_i$, and (f) from the
definition of convergence with $\eta=|c-\bar x|$, after multiplication by $n_i$.
\end{proof}

\begin{lemma}\label{lem:diagonal}
If $S_m\in\omega$ for every $m\in\mathbb N$, then there is $m\colon\mathbb N\to\mathbb N$ such that
for every $M\in\mathbb N$ we have $m(i)\ge M$ and $i\in S_{m(i)}$ for $\omega$-almost all $i$.
\end{lemma}
\begin{proof}
For $m,i\in\mathbb N$ let $T(m,i)$ be the statement that $m\le i$ and $i\in S_j$ for every $j\le m$.
For fixed $m$, $T(m,i)$ holds for $\omega$-almost all $i$, since $\omega$ contains the cofinite set
of $i\ge m$ and the finite intersection $S_0\cap\dots\cap S_m$. For $i\in\mathbb N$ let $m(i)$ be the
largest $m\le i$ for which $T(m,i)$ holds, and $m(i)=0$ if there is none. If $T(M,i)$ holds, which is
the case for $\omega$-almost all $i$, then $M$ is a candidate in the definition of $m(i)$, so
$m(i)\ge M$, and $T(m(i),i)$ gives $i\in S_{m(i)}$.
\end{proof}

\begin{lemma}\label{lem:choice}
For every $i\in\mathbb N$ let $\Omega_i$ be a nonempty set and $P_i$ a property of elements of
$\Omega_i$. If it is not the case that for $\omega$-almost all $i$ no $a\in\Omega_i$ has property
$P_i$, then there are $a_i\in\Omega_i$ ($i\in\mathbb N$) such that $a_i$ has property $P_i$ for
$\omega$-almost all $i$.
\end{lemma}
\begin{proof}
The set $E$ of $i$ such that no $a\in\Omega_i$ has property $P_i$ is not in $\omega$, so its
complement is in $\omega$ since $\omega$ is an ultrafilter. Choose $a_i$ with property $P_i$ for
$i\notin E$ and any $a_i\in\Omega_i$ for $i\in E$.
\end{proof}

\subsection{Sequences of polynomials, systems and approximations}

\begin{definition}\label{def:polyseq}
A sequence of polynomials is a family $f=(f_i)_{i\in\mathbb N}$ with $f_i\in k_i[x][y]$ for which
there is $N\in\mathbb N$ such that $f_i\in\cP_N(k_i)$ and $f_i\ne0$ for $\omega$-almost all $i$. A
sequence of polynomials in one variable is a family $h=(h_i)_{i\in\mathbb N}$ with $h_i\in k_i[x]$
for which there is $N\in\mathbb N$ such that $\deg h_i\le N$ and $h_i\ne0$ for $\omega$-almost all
$i$.
\end{definition}

\begin{lemma}\label{lem:polyseq}
If $f,g$ are sequences of polynomials, then $(f_ig_i)_i$ is a sequence of polynomials, and there is
$N\in\mathbb N$ with $f_i,g_i\in\cP_N(k_i)$ for $\omega$-almost all $i$. If $g,h$ are sequences of
polynomials in one variable, then $(g_ih_i)_i$ is a sequence of polynomials in one variable, and
there is $N\in\mathbb N$ with $\deg g_i\le N$ and $\deg h_i\le N$ for $\omega$-almost all $i$.
\end{lemma}
\begin{proof}
Let $N_f$ and $N_g$ be the numbers of \cref{def:polyseq} for $f$ and $g$. For $\omega$-almost all
$i$ the degree bounds of \cref{def:polyseq} for both sequences hold and both
polynomials are nonzero. For such $i$ the product lies in $\cP_{N_f+N_g}(k_i)$ by
\cref{lem:degree-bounds}(d) and is nonzero, as $k_i[x][y]$ is an integral domain, and
$N=\max(N_f,N_g)$ is a common bound by \cref{lem:degree-bounds}(a). The case of one variable is the
same.
\end{proof}

\begin{definition}\label{def:system}
A system $S$ over $\Sf$ consists of finite-dimensional vector spaces $X_i$ over $k_i$ with
$\dim X_i\le n_i$ for every $i$, and of $A_i,B_i\in\Endo(X_i)$ for every $i$, such that the
sequence $(\rk[A_i,B_i])_i$ is negligible.
\end{definition}

All normalisations are by the reference sizes $n_i$ of the setting and never by $\dim X_i$. The
systems obtained below by restriction to subspaces keep the same setting, so that all kernel
dimensions and all ranks of differences are measured as fractions of the reference sizes $n_i$.

\begin{definition}\label{def:admissible}
A system $S$ over $\Sf$ is admissible if the sequence $(\dim\ker A_i)_i$ is negligible in case
$\alpha$ holds, and the sequence $(\dim\ker B_i)_i$ is negligible in case $\beta$ holds.
\end{definition}

\begin{definition}\label{def:approx}
Let $S$ be a system over $\Sf$, $i\in\mathbb N$ and $c,\tau\in\mathbb R$. A commuting
approximation of $S$ at $i$ within $c$ is a pair $A',B'\in\Endo(X_i)$ with $A'B'=B'A'$,
$\rk(A_i-A')\le c$, $\rk(B_i-B')\le c$, $A'$ invertible if $\alpha$ holds and $B'$ invertible if
$\beta$ holds. The system $S$ has commuting approximations at level $\tau$ if for $\omega$-almost all
$i$ there is a commuting approximation of $S$ at $i$ within $\tau n_i$. The system $S$ is
approximable if it has commuting approximations at every level $\tau>0$.
\end{definition}

Invertibility of $A'$ and $B'$ is required according to the propositions $\alpha$ and $\beta$ and
not according to the invertibility of $A_i$ and $B_i$.

\begin{definition}\label{def:kerdens}
Let $S$ be a system over $\Sf$, let $f$ be a sequence of polynomials, $h$ a sequence of polynomials
in one variable and $D\in\mathbb N$. Put
\[
\lambda_S(f)=\lim_{i\to\omega}\frac{\dim\ker f_i(A_i;B_i)}{n_i},\qquad
\lambda^D_S(h)=\lim_{i\to\omega}\frac{\dim\ker h_i(A_i-B_i^D)}{n_i}.
\]
The limits exist by \cref{lem:kerdens}(a) and \cref{lem:limits}(b).
\end{definition}

\begin{lemma}\label{lem:kerdens}
Let $S$ be a system over $\Sf$ and $D\in\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item $\dim W\le n_i$ for every $i$ and every subspace $W\subseteq X_i$.
\item $\lambda_S(f)\in[0,1]$ and $\lambda^D_S(h)\in[0,1]$ for every sequence of polynomials $f$ and
  every sequence of polynomials in one variable $h$. Hence the sets of values of $\lambda_S$ and of
  $\lambda^D_S$ are bounded above, and we write $\sup\lambda_S$ and $\sup\lambda^D_S$ for their
  suprema.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) holds as $\dim W\le\dim X_i\le n_i$. By (a) and \cref{lem:limits}(b) both limits exist and lie in
$[0,1]$. The sets of values are nonempty, since the constant families $f_i=1$ and $h_i=1$ are a
sequence of polynomials and a sequence of polynomials in one variable, so the suprema exist.
\end{proof}

\begin{lemma}\label{lem:approx-basic}
Let $S$ be a system over $\Sf$.
\begin{enumerate}[label=(\alph*)]
\item A commuting approximation of $S$ at $i$ within $c$ is one within every $c'\ge c$. If $S$ has
  commuting approximations at level $\tau$, then also at every level $\tau'\ge\tau$.
\item If for every $\tau>0$ there is $\tau'\le\tau$ such that $S$ has commuting approximations at
  level $\tau'$, then $S$ is approximable.
\item If the sequence $(\dim X_i)_i$ is negligible, then $S$ is approximable.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (a) follows from \cref{def:approx}, as $n_i\ge0$, and (b) follows from (a). For (c) and $\tau>0$, we have
$\dim X_i\le\tau n_i$ for $\omega$-almost all $i$, and for such $i$ the invertible commuting pair
$(1_{X_i},1_{X_i})$ is a commuting approximation within $\tau n_i$, whatever $\alpha$ and $\beta$
are, since $\rk(A_i-1_{X_i})$ and $\rk(B_i-1_{X_i})$ are at most $\dim X_i$ by \cref{lem:rank}(a).
\end{proof}

\subsection{Restriction, perturbation and block sums}

Let $S$ be a system over $\Sf$, and for every $i$ let $Z_i,C_i\subseteq X_i$ be subspaces with
$X_i=Z_i\oplus C_i$ such that the sequences $(\dfc(A_i,Z_i))_i$ and $(\dfc(B_i,Z_i))_i$ are
negligible.

\begin{definition}\label{def:restrict}
The restriction $S|_{Z,C}$ of $S$ to $Z$ along $C$ consists of the spaces $Z_i$ and the
compressions $(A_i)_{Z_i,C_i}$ and $(B_i)_{Z_i,C_i}$, over the same setting $\Sf$. It is a system by
\cref{lem:restrict}(a).
\end{definition}

\begin{lemma}\label{lem:restrict}
In the situation above:
\begin{enumerate}[label=(\alph*)]
\item $S|_{Z,C}$ is a system over $\Sf$.
\item If $S$ is admissible, then $S|_{Z,C}$ is admissible.
\item A pair $A',B'\in\Endo(Z_i)$ is a commuting approximation of $S|_{Z,C}$ at $i$ within $c$ if
  and only if $A'B'=B'A'$, $\rk((A_i)_{Z_i,C_i}-A')\le c$, $\rk((B_i)_{Z_i,C_i}-B')\le c$, $A'$ is
  invertible if $\alpha$ holds and $B'$ is invertible if $\beta$ holds.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $A_{i,Z}=(A_i)_{Z_i,C_i}$ and $B_{i,Z}=(B_i)_{Z_i,C_i}$. For (a), $\dim Z_i\le\dim X_i\le n_i$,
and by \cref{lem:compression}(d)
\[
\rk[A_{i,Z},B_{i,Z}]\le\rk[A_i,B_i]+\dfc(A_i,Z_i)+\dfc(B_i,Z_i),
\]
and for (b), if $\alpha$ holds, \cref{lem:compression}(e) gives
\[
\dim\ker A_{i,Z}\le\dim(\ker A_i\cap Z_i)+\dfc(A_i,Z_i)\le\dim\ker A_i+\dfc(A_i,Z_i),
\]
and symmetrically for $B_i$ if $\beta$ holds. In both bounds the right-hand side is negligible, so
the left-hand side is negligible by \cref{lem:negligible}(b),(c). Part (c) is \cref{def:approx} for
$S|_{Z,C}$, which has the same setting and hence the same $\alpha$ and $\beta$.
\end{proof}

\begin{definition}\label{def:perturb}
Let $S$ be a system over $\Sf$ and $A'_i,B'_i\in\Endo(X_i)$ for every $i$ such that
$(\rk(A_i-A'_i))_i$ and $(\rk(B_i-B'_i))_i$ are negligible. The perturbation $S[A',B']$ consists of
the spaces $X_i$ and the endomorphisms $A'_i$ and $B'_i$, over the same setting. It is a system by
\cref{lem:perturb}(a).
\end{definition}

\begin{lemma}\label{lem:perturb}
In the situation of \cref{def:perturb}:
\begin{enumerate}[label=(\alph*)]
\item $S[A',B']$ is a system over $\Sf$.
\item If $S$ is admissible, then $S[A',B']$ is admissible.
\item A pair $A'',B''\in\Endo(X_i)$ is a commuting approximation of $S[A',B']$ at $i$ within $c$ if
  and only if $A''B''=B''A''$, $\rk(A'_i-A'')\le c$, $\rk(B'_i-B'')\le c$, $A''$ is invertible if
  $\alpha$ holds and $B''$ is invertible if $\beta$ holds.
\item If $S[A',B']$ has commuting approximations at level $\tau$, then $S$ has commuting
  approximations at level $\tau+\varepsilon$ for every real $\varepsilon>0$.
\item If $S[A',B']$ is approximable, then $S$ is approximable.
\end{enumerate}
\end{lemma}
\begin{proof}
For (a), by \cref{lem:commutator}(h),
\[
\rk[A'_i,B'_i]\le\rk[A_i,B_i]+2\rk(A_i-A'_i)+2\rk(B_i-B'_i),
\]
and for (b), if $\alpha$ holds, \cref{lem:kernel}(c) and \cref{lem:rank}(b) give
$\dim\ker A'_i\le\dim\ker A_i+\rk(A_i-A'_i)$, and symmetrically for $B$ if $\beta$ holds. In both
bounds the right-hand side is negligible by \cref{lem:negligible}(b), and so is the left-hand side by
\cref{lem:negligible}(c). Part (c) is
\cref{def:approx} for $S[A',B']$. For (d), let $\varepsilon>0$; for $\omega$-almost all $i$ there is
a commuting approximation $A'',B''$ of $S[A',B']$ at $i$ within $\tau n_i$, and
$\rk(A_i-A'_i),\rk(B_i-B'_i)\le\varepsilon n_i$. Then by \cref{lem:rank}(g)
\[
\rk(A_i-A'')\le\rk(A_i-A'_i)+\rk(A'_i-A'')\le(\tau+\varepsilon)n_i,
\]
likewise for $B$, so $A'',B''$ is a commuting approximation of $S$ at $i$ within
$(\tau+\varepsilon)n_i$. Part (e) follows from (d) with level $\tau/2$ and $\varepsilon=\tau/2$.
\end{proof}

\begin{proposition}\label{prop:blocksum-approx}
Let $S$ be a system over $\Sf$ and for every $i$ let $Z_{1,i},Z_{2,i},C_i\subseteq X_i$ be subspaces
with $X_i=Z_{1,i}\oplus(Z_{2,i}+C_i)$ and $X_i=Z_{2,i}\oplus(Z_{1,i}+C_i)$. Suppose that the four
sequences $(\dfc(A_i,Z_{1,i}))_i$, $(\dfc(B_i,Z_{1,i}))_i$, $(\dfc(A_i,Z_{2,i}))_i$ and
$(\dfc(B_i,Z_{2,i}))_i$ are negligible. Let $\tau_1,\tau_2,\theta\in\mathbb R$, suppose that
$S|_{Z_1,Z_2+C}$ has commuting approximations at level $\tau_1$, that $S|_{Z_2,Z_1+C}$ has
commuting approximations at level $\tau_2$, and that $\dim C_i\le\theta n_i$ for $\omega$-almost
all $i$. Then for every real $\varepsilon>0$ the system $S$ has commuting approximations at level
$\tau_1+\tau_2+\theta+\varepsilon$.
\end{proposition}
\begin{proof}
Compressions to $Z_{1,i}$ are taken along $Z_{2,i}+C_i$ and compressions to $Z_{2,i}$ along
$Z_{1,i}+C_i$. Let $\varepsilon>0$. For $\omega$-almost all $i$ the following hold simultaneously:
there is a commuting approximation $E_1,F_1\in\Endo(Z_{1,i})$ of $S|_{Z_1,Z_2+C}$ at $i$ within
$\tau_1n_i$; there is a commuting approximation $E_2,F_2\in\Endo(Z_{2,i})$ of $S|_{Z_2,Z_1+C}$ at
$i$ within $\tau_2n_i$; $\dim C_i\le\theta n_i$; and the four defects $\dfc(A_i,Z_{1,i})$,
$\dfc(A_i,Z_{2,i})$, $\dfc(B_i,Z_{1,i})$, $\dfc(B_i,Z_{2,i})$ are at most $(\varepsilon/2)n_i$. Fix
such an $i$; \cref{lem:restrict}(c) describes the two approximations.

By \cref{lem:three}(c) also $X_i=C_i\oplus(Z_{1,i}+Z_{2,i})$, so $X_i=Z_{1,i}\oplus Z_{2,i}\oplus C_i$
and the block sums
\[
A'=E_1\oplus E_2\oplus1_{C_i},\qquad B'=F_1\oplus F_2\oplus1_{C_i}
\]
are defined. They commute by \cref{lem:blocksum}(d), and $A'$ (respectively $B'$) is invertible if
$\alpha$ (respectively $\beta$) holds by \cref{lem:blocksum}(e). By \cref{lem:blocksum-rank}(b),
\begin{align*}
\rk(A_i-A')&\le\dfc(A_i,Z_{1,i})+\rk\bigl((A_i)_{Z_{1,i},Z_{2,i}+C_i}-E_1\bigr)+\dfc(A_i,Z_{2,i})\\
&\qquad+\rk\bigl((A_i)_{Z_{2,i},Z_{1,i}+C_i}-E_2\bigr)+\dim C_i\\
&\le\tfrac\varepsilon2n_i+\tau_1n_i+\tfrac\varepsilon2n_i+\tau_2n_i+\theta n_i
=(\tau_1+\tau_2+\theta+\varepsilon)n_i,
\end{align*}
and in the same way $\rk(B_i-B')\le(\tau_1+\tau_2+\theta+\varepsilon)n_i$. So $A',B'$ is a
commuting approximation of $S$ at $i$ within $(\tau_1+\tau_2+\theta+\varepsilon)n_i$.
\end{proof}

%% file: sections/fitting.tex
For a sequence of endomorphisms $P_i$ that almost commute with $A_i$ and $B_i$, we split each space
$X_i$, up to a part of small dimension, into the kernel of a power of $P_i$ and a subspace $V_i$ almost
invariant under $A_i$, $B_i$ and $P_i$; for each fixed $J\ge1$, the restriction of $P_i^J$ to $V_i$
is injective for $\omega$-almost all $i$. We then show
that a polynomial whose normalised kernel dimension nearly attains the supremum gives, on the
complementary subspaces $V_i$, a system in which every sequence of polynomials of bounded degree that
are nonzero for $\omega$-almost all $i$ (\cref{def:polyseq}) has small kernel density, and we record the sequence
versions of the bounds of \cref{sec:eval}. Throughout, $\Sf$ is a setting and $S$ a system over
$\Sf$.

\subsection{A finite splitting}

\begin{definition}\label{def:fitV}
Let $P\in\Endo(V)$ and $j\in\mathbb N$, and put $K_j=\ker P^j\cap\Img P^j$. For every such $P$ and
$j$ fix a complement $W_j$ of $K_j$ in $V$, and let $\cV_j(P)=W_j\cap\Img P^j$.
\end{definition}

\begin{lemma}\label{lem:fitV}
Let $F,P\in\Endo(V)$, $j,J\in\mathbb N$ and $K_j=\ker P^j\cap\Img P^j$.
\begin{enumerate}[label=(\alph*)]
\item If $V_s\subseteq I\subseteq V_s+W$ are subspaces, then $\dfc(F,V_s)\le\dfc(F,I)+\dim W$.
  Moreover $\dfc(F,0)=0$ and $\dfc(P,\Img P^j)=0$.
\item $\cV_j(P)\subseteq\Img P^j$, $\cV_j(P)\cap K_j=0$ and $\cV_j(P)+K_j=\Img P^j$.
\item If $J\le j$, then $\ker P^J\cap\cV_j(P)=0$.
\item $\dim\cV_j(P)+\dim K_j=\rk P^j$ and $\dim V=\dim\cV_j(P)+\dim K_j+\dim\ker P^j$.
\item $\dfc(F,\cV_j(P))\le j\rk[P,F]+\dim K_j$ and $\dfc(P,\cV_j(P))\le\dim K_j$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $q\colon V\to V/V_s$ be the quotient map, $\psi\colon V_s\to V/V_s$, $v\mapsto q(Fv)$, and
$N=\{v\in V_s:Fv\in I\}$. Then $\rk\psi=\dfc(F,V_s)$, and $\dim V_s-\dim N\le\dfc(F,I)$, since $N$ is
the kernel of the restriction to $V_s$ of the map $I\to V/I$, $z\mapsto Fz+I$. For $v\in N$ write
$Fv=a+w$ with $a\in V_s$, $w\in W$; then $\psi(v)=q(w)$, so $\psi(N)\subseteq q(W)$. Hence
\[
\dfc(F,V_s)=\rk\psi\le\dim\psi(N)+(\dim V_s-\dim N)\le\dim W+\dfc(F,I).
\]
The equality $\dfc(F,0)=0$ is immediate, and $\dfc(P,\Img P^j)=0$ because $[P^j,P]=0$ (\cref{lem:commutator}(d))
(\cref{lem:defect-commutator}).

(b) The first two assertions hold by definition. For $x\in\Img P^j$ write $x=w+y$ with $w\in W_j$ and
$y\in K_j$; since $K_j\subseteq\Img P^j$, $w\in\cV_j(P)$.

(c) If $J\le j$, then $\ker P^J\cap\cV_j(P)\subseteq\ker P^j\cap\Img P^j\cap\cV_j(P)=K_j\cap\cV_j(P)=0$
by (b).

(d) The first identity follows from (b) and the dimension formula for sums of subspaces, the second
from the first and $\dim V=\rk P^j+\dim\ker P^j$.

(e) By (b), part (a) applies with $V_s=\cV_j(P)$, $I=\Img P^j$ and $W=K_j$. Together with
$\dfc(P,\Img P^j)=0$ and $\dfc(F,\Img P^j)\le\rk[P^j,F]\le j\rk[P,F]$ (\cref{lem:defect-commutator},
\cref{lem:commutator}(e)) this gives both bounds.
\end{proof}

\subsection{The asymptotic splitting}

\begin{definition}\label{def:powlen}
For $P_i\in\Endo(X_i)$ ($i\in\mathbb N$) and $J\in\mathbb N$ let
$\mu_P(J)=\lim_{i\to\omega}\dim\ker P_i^J/n_i$, which exists by \cref{lem:limits}(b) and \cref{lem:kerdens}(a).
\end{definition}

\begin{lemma}\label{lem:powlen}
For $P_i\in\Endo(X_i)$ ($i\in\mathbb N$), the function $J\mapsto\mu_P(J)$ is non-decreasing and
$\mu_P(J)\le1$ for every $J$.
\end{lemma}
\begin{proof}
This follows from $\ker P_i^J\subseteq\ker P_i^{J'}$ for $J\le J'$, $\dim\ker P_i^J\le n_i$
(\cref{lem:kerdens}(a)) and \cref{lem:limits}(b),(c) with $e=0$, which is negligible by \cref{lem:negligible}(e).
\end{proof}

\begin{lemma}\label{lem:split}
Let $P_i\in\Endo(X_i)$ ($i\in\mathbb N$) be such that $(\rk[P_i,A_i]+\rk[P_i,B_i])_i$ is
negligible. Then there are subspaces $V_i\subseteq X_i$ such that
\begin{enumerate}[label=(\arabic*)]
\item $(\dfc(A_i,V_i)+\dfc(B_i,V_i)+\dfc(P_i,V_i))_i$ is negligible;
\item for every $J\ge1$, $\ker P_i^J\cap V_i=0$ for $\omega$-almost all $i$;
\item there is $\theta\colon\mathbb N\to\mathbb R$ with $\theta_J\to0$ as $J\to\infty$ such that
  for every $J\ge1$ and every real $\varepsilon>0$, for $\omega$-almost all $i$,
  $\dim X_i\le\dim V_i+\dim\ker P_i^J+(\theta_J+\varepsilon)n_i$.
\end{enumerate}
\end{lemma}
\begin{proof}
We take $V_i=\cV_{j(i)}(P_i)$ for exponents $j(i)$ that tend to infinity along $\omega$ slowly
enough that $j(i)$ times the commutator ranks stays negligible, and such that
$\dim\ker P_i^{j(i)}$ and $\dim\ker P_i^{2j(i)}$ are both close to $\kappa n_i$, where $\kappa$ is
the limit of $\mu_P(J)$ as $J\to\infty$. Then $\ker P_i^{j(i)}\cap\Img P_i^{j(i)}$ is small, and
\cref{lem:fitV} gives the three properties.

Put $r_i=\rk[P_i,A_i]+\rk[P_i,B_i]$ and $\kappa=\sup_J\mu_P(J)\le1$; by \cref{lem:powlen},
$\mu_P(J)\to\kappa$ as $J\to\infty$. For $m\in\mathbb N$ let $\delta_m=1/(m+1)$, and choose
$J_m\ge m+1$ with $\kappa-\delta_m<\mu_P(J_m)$, which is possible by the definition of the supremum
and \cref{lem:powlen}. Let $S_m$ be the set of $i\in\mathbb N$ with
\begin{equation}\label{eq:split-Sm}
\dim\ker P_i^{2J_m}\le(\kappa+\delta_m)n_i,\qquad(\kappa-\delta_m)n_i\le\dim\ker P_i^{J_m},\qquad
J_mr_i\le\delta_mn_i.
\end{equation}
Then $S_m\in\omega$: the first two conditions hold for $\omega$-almost all $i$ by \cref{lem:limits}(f)
and \cref{lem:kerdens}(a), since $\mu_P(2J_m)\le\kappa<\kappa+\delta_m$ and $\mu_P(J_m)>\kappa-\delta_m$,
and the third by \cref{def:negligible} with $\varepsilon=\delta_m$, since $(J_mr_i)_i$ is negligible by
\cref{lem:negligible}(b).

\Cref{lem:diagonal} gives $m\colon\mathbb N\to\mathbb N$ such that for every $M$, $m(i)\ge M$ and
$i\in S_{m(i)}$ for $\omega$-almost all $i$. Put $j(i)=J_{m(i)}$ and
$K_i=\ker P_i^{j(i)}\cap\Img P_i^{j(i)}$. We show that for every $M\in\mathbb N$, for
$\omega$-almost all $i$,
\begin{equation}\label{eq:split-key}
j(i)\ge M+1,\quad\dim K_i\le2\delta_Mn_i,\quad\dim\ker P_i^{j(i)}\le(\kappa+\delta_M)n_i,\quad
j(i)r_i\le\delta_Mn_i.
\end{equation}
Let $i$ be such that $m(i)\ge M$ and $i\in S_{m(i)}$, which holds for $\omega$-almost all $i$. Then $j(i)\ge m(i)+1\ge M+1$ and $\delta_{m(i)}\le\delta_M$, so
the last three bounds follow from \eqref{eq:split-Sm} for $m=m(i)$ and
$\dim K_i+\dim\ker P_i^{j(i)}=\dim\ker P_i^{2j(i)}$ (\cref{lem:kernel-powers}(b)). Let
$V_i=\cV_{j(i)}(P_i)$ for every $i$.

(1) Let $\varepsilon>0$ and choose $M$ with $\delta_M<\varepsilon/8$. By both bounds of \cref{lem:fitV}(e)
with $j=j(i)$ and $F=A_i,B_i$, and by \eqref{eq:split-key}, for $\omega$-almost all $i$
\[
\dfc(A_i,V_i)+\dfc(B_i,V_i)+\dfc(P_i,V_i)\le j(i)r_i+3\dim K_i\le7\delta_Mn_i\le\varepsilon n_i.
\]

(2) Let $J\ge1$. By \eqref{eq:split-key} with $M=J$, $j(i)\ge J$ for $\omega$-almost all $i$, and for
these $i$, $\ker P_i^J\cap V_i=0$ by \cref{lem:fitV}(c).

(3) Put $\theta_J=\kappa-\mu_P(J)$, so that $\theta_J\to0$. Let $J\ge1$ and $\varepsilon>0$, and
choose $M$ with $\delta_M<\varepsilon/6$. By \cref{lem:limits}(f),
\begin{equation}\label{eq:split-low}
(\mu_P(J)-\varepsilon/2)n_i\le\dim\ker P_i^J
\end{equation}
for $\omega$-almost all $i$. For $i$ such that \eqref{eq:split-key} and \eqref{eq:split-low} hold,
\cref{lem:fitV}(d) and $\kappa=\theta_J+\mu_P(J)$ give
\[
\dim X_i=\dim V_i+\dim K_i+\dim\ker P_i^{j(i)}\le\dim V_i+\kappa n_i+3\delta_Mn_i
\le\dim V_i+\dim\ker P_i^J+(\theta_J+\varepsilon)n_i.
\]
\end{proof}

\begin{proposition}\label{prop:fitting}
Let $P_i\in\Endo(X_i)$ ($i\in\mathbb N$) be such that $(\rk[P_i,A_i]+\rk[P_i,B_i])_i$ is
negligible. Then there are subspaces $V_i\subseteq X_i$ and $\theta\colon\mathbb N\to\mathbb R$
with $\theta_J\to0$ as $J\to\infty$ such that:
\begin{enumerate}[label=(\arabic*)]
\item $(\dfc(A_i,V_i)+\dfc(B_i,V_i)+\dfc(P_i,V_i))_i$ is negligible;
\item for every $J\ge1$, $\ker P_i^J\cap V_i=0$ for $\omega$-almost all $i$;
\item for every $J\ge1$ there are subspaces $Z_i,C_i\subseteq X_i$ with
  $X_i=Z_i\oplus(V_i+C_i)$ and $X_i=V_i\oplus(Z_i+C_i)$ for every $i$, such that
  $Z_i=\ker P_i^J$ for $\omega$-almost all $i$, the sequence $(\dfc(A_i,Z_i)+\dfc(B_i,Z_i))_i$ is
  negligible, and for every real $\varepsilon>0$, $\dim C_i\le(\theta_J+\varepsilon)n_i$ for
  $\omega$-almost all $i$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $V_i$ and $\theta$ be given by \cref{lem:split}; this gives (1) and (2). Let $J\ge1$. Put
$Z_i=\ker P_i^J$ if $\ker P_i^J\cap V_i=0$ and $Z_i=0$ otherwise, and let $C_i$ be a complement of
$Z_i+V_i$ in $X_i$. Since $Z_i\cap V_i=0$ at every index, \cref{lem:three}(b) gives the two
decompositions for every $i$, and $Z_i=\ker P_i^J$ for $\omega$-almost all $i$ by \cref{lem:split}(2).
At every index, $\dfc(A_i,Z_i)+\dfc(B_i,Z_i)\le J(\rk[P_i,A_i]+\rk[P_i,B_i])$: for $Z_i=\ker P_i^J$ by
\cref{lem:defect-commutator} and \cref{lem:commutator}(e), and trivially for $Z_i=0$; this sequence is negligible. Finally, let
$\varepsilon>0$; for $\omega$-almost all $i$ we have $Z_i=\ker P_i^J$ and the bound of \cref{lem:split}(3), and then
$\dim C_i=\dim X_i-\dim V_i-\dim\ker P_i^J\le(\theta_J+\varepsilon)n_i$.
\end{proof}

\subsection{The choice of polynomials}

\begin{proposition}\label{prop:selection}
Let $V_i,C_i\subseteq X_i$ be subspaces with $X_i=V_i\oplus C_i$ for every $i$, such that
$(\dfc(A_i,V_i))_i$ and $(\dfc(B_i,V_i))_i$ are negligible, and let $S'=S|_{V,C}$.
\begin{enumerate}[label=(\alph*)]
\item Let $f$ be a sequence of polynomials and $\eta\in\mathbb R$ with
  $\sup\lambda_S-\eta<\lambda_S(f)$, and suppose that $\ker f_i(A_i;B_i)\cap V_i=0$ for
  $\omega$-almost all $i$. Then $\lambda_{S'}(g)<\eta$ for every sequence of polynomials $g$.
\item Let $D\in\mathbb N$, let $g$ be a sequence of polynomials in one variable and
  $\gamma\in\mathbb R$ with $\sup\lambda^D_S-\gamma<\lambda^D_S(g)$, and suppose that
  $\ker g_i(A_i-B_i^D)\cap V_i=0$ for $\omega$-almost all $i$. Then $\lambda^D_{S'}(h)<\gamma$ for
  every sequence of polynomials in one variable $h$.
\end{enumerate}
\end{proposition}
\begin{proof}
In both parts the kernel of the product polynomial contains, up to a negligible error, the kernel of
the first factor together with the kernel of the second factor on $V_i$; the two meet in $0$. The
normalised kernel dimension of the product is at most the supremum, and this bounds the kernel
dimension of the second factor on $V_i$.

By \cref{lem:restrict}(a), $S'$ is a system over $\Sf$ with spaces $V_i$ and endomorphisms
$(A_i)_{V_i}$, $(B_i)_{V_i}$, the compressions being taken along $C_i$. Write $r_i=\rk[A_i,B_i]$,
$a_i=\dfc(A_i,V_i)$ and $b_i=\dfc(B_i,V_i)$; these sequences are negligible.

(a) Let $g$ be a sequence of polynomials. By \cref{lem:polyseq}, $fg$ is a sequence of polynomials,
and there is $N$ with $f_i,g_i\in\cP_N(k_i)$ for $\omega$-almost all $i$. For such $i$ with
$\ker f_i(A_i;B_i)\cap V_i=0$, \cref{lem:kernel-product}(a) with $Z=V_i$ and $C=C_i$ gives
\[
\dim\ker f_i(A_i;B_i)+\dim\ker g_i\bigl((A_i)_{V_i};(B_i)_{V_i}\bigr)
\le\dim\ker(f_ig_i)(A_i;B_i)+e_i,
\]
where $e_i=2N(N+1)^4r_i+2(N+1)^3a_i+3N(N+1)b_i$ is the error term there, collected, and is
negligible. The three dimensions are at most $n_i$ by \cref{lem:kerdens}(a), applied to $S$ for the
first and third and to $S'$ for the second. By \cref{lem:limits}(d),
\[
\lambda_S(f)+\lambda_{S'}(g)\le\lambda_S(fg)\le\sup\lambda_S,
\]
the second inequality because $fg$ is a sequence of polynomials. Hence
$\lambda_{S'}(g)\le\sup\lambda_S-\lambda_S(f)<\eta$.

(b) Let $h$ be a sequence of polynomials in one variable. By \cref{lem:polyseq}, $gh$ is a sequence
of polynomials in one variable, and there is $N$ with $\deg g_i,\deg h_i\le N$ for $\omega$-almost
all $i$. \Cref{lem:kernel-product}(b) gives, for such $i$ with $\ker g_i(A_i-B_i^D)\cap V_i=0$,
\[
\dim\ker g_i(A_i-B_i^D)+\dim\ker h_i\bigl((A_i)_{V_i}-((B_i)_{V_i})^D\bigr)
\le\dim\ker(g_ih_i)(A_i-B_i^D)+e'_i
\]
with the negligible error $e'_i=2(N+1)^2a_i+(N+1)^2D(N+2)b_i$, and, as in (a), the three dimensions are at most $n_i$;
\cref{lem:limits}(d) then gives $\lambda^D_S(g)+\lambda^D_{S'}(h)\le\lambda^D_S(gh)\le\sup\lambda^D_S$ and
$\lambda^D_{S'}(h)<\gamma$.
\end{proof}

\subsection{Sequence versions of the evaluation bounds}

\begin{lemma}\label{lem:seq-eval}
Let $N,m,D,J\in\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item If $f_i\in k_i[x][y]$ and $f_i\in\cP_N(k_i)$ for $\omega$-almost all $i$, then
  $(\rk[f_i(A_i;B_i),A_i]+\rk[f_i(A_i;B_i),B_i])_i$ is negligible.
\item If $g_i\in k_i[x]$ and $\deg g_i<m$ for $\omega$-almost all $i$, then
  $(\rk[g_i(A_i-B_i^D),A_i]+\rk[g_i(A_i-B_i^D),B_i])_i$ is negligible.
\item Let $Y_i,Y'_i\subseteq X_i$ with $X_i=Y_i\oplus Y'_i$ for every $i$, let compressions be taken
  along $Y'_i$, let $F_i,G_i\in\Endo(X_i)$ with $(\dfc(F_i,Y_i))_i$ and $(\dfc(G_i,Y_i))_i$
  negligible, and let $f_i\in k_i[x][y]$ with $f_i\in\cP_N(k_i)$ for $\omega$-almost all $i$. If
  $(\rk((f_i(F_i;G_i)^J)_{Y_i}))_i$ is negligible, then $(\rk(f_i((F_i)_{Y_i};(G_i)_{Y_i})^J))_i$ is
  negligible.
\item Let $Y_i,Y'_i$ and $f_i$ be as in (c), with $(\dfc(A_i,Y_i))_i$ and $(\dfc(B_i,Y_i))_i$
  negligible. If $(\rk(f_i(A_i-B_i^D;B_i)^J))_i$ is negligible, then
  $(\rk(f_i((A_i)_{Y_i}-((B_i)_{Y_i})^D;(B_i)_{Y_i})^J))_i$ is negligible.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $r_i=\rk[A_i,B_i]$. In each part the sequence in question is bounded, for $\omega$-almost all
$i$, by a combination of negligible sequences with constant coefficients.

(a) By \cref{lem:eval-bounds}(c), the sum is at most $\bigl((N+1)N+(N+1)^3\bigr)r_i$ whenever
$f_i\in\cP_N(k_i)$.

(b) By \cref{lem:eval-bounds}(f), the sum is at most $(D+1)m^2r_i$ whenever $\deg g_i<m$.

(c) By \cref{lem:eval-compress}(c) with $Z=Y_i$ and $C=Y'_i$, whenever $f_i\in\cP_N(k_i)$,
\[
\rk\bigl(f_i((F_i)_{Y_i};(G_i)_{Y_i})^J\bigr)
\le\rk\bigl((f_i(F_i;G_i)^J)_{Y_i}\bigr)+2J(N+1)^3\dfc(F_i,Y_i)+3JN(N+1)\dfc(G_i,Y_i).
\]

(d) Apply (c) to $F_i=A_i-B_i^D$ and $G_i=B_i$: here
$\dfc(F_i,Y_i)\le\dfc(A_i,Y_i)+D\dfc(B_i,Y_i)$ by \cref{lem:defect}(f), and
$\rk\bigl((f_i(F_i;G_i)^J)_{Y_i}\bigr)\le\rk\bigl(f_i(F_i;G_i)^J\bigr)$ by
\cref{lem:compression}(b). So $\bigl(\rk(f_i((A_i-B_i^D)_{Y_i};(B_i)_{Y_i})^J)\bigr)_i$ is negligible,
and \cref{lem:eval-compress}(d) gives, whenever $f_i\in\cP_N(k_i)$,
\[
\rk\bigl(f_i((A_i)_{Y_i}-((B_i)_{Y_i})^D;(B_i)_{Y_i})^J\bigr)
\le\rk\bigl(f_i((A_i-B_i^D)_{Y_i};(B_i)_{Y_i})^J\bigr)+J(N+1)^2ND\,\dfc(B_i,Y_i).
\qedhere
\]
\end{proof}

%% file: sections/free.tex
This section treats systems in which no polynomial of bounded degree has a kernel of large
normalised dimension. On a subspace of small codimension the words $A^aB^b$ with $a,b<L$ applied to
suitable vectors $v_1,\dots,v_s$ give linearly independent vectors on which $A$ and $B$ act as
shifts; replacing the shifts by cyclic shifts gives commuting invertible endomorphisms close in rank
to $A$ and $B$.

\subsection{The finite statement}

\begin{definition}\label{def:free}
Let $A,B\in\Endo(V)$. For $a,b\in\mathbb N$ let $E_{a,b}=BA^aB^b-A^aB^{b+1}$, and for
$L\in\mathbb N$ let
\[
U_L(A,B)=\bigcap\{\ker E_{a,b}:a<L,\ b+1<L\}.
\]
For $L,M\in\mathbb N$ and $c\colon\{0,\dots,L-1\}\times\{0,\dots,M-1\}\to k$ let
$p_c=\sum_{a<L}\sum_{b<M}c(a,b)x^ay^b\in k[x][y]$.
\end{definition}

\begin{lemma}\label{lem:free-subspace}
Let $A,B\in\Endo(V)$ and $a,b,L\in\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item If $v\in U_L(A,B)$, $a<L$ and $b+1<L$, then $E_{a,b}v=0$.
\item $\rk E_{a,b}\le a\rk[A,B]$.
\item $\dim V\le\dim U_L(A,B)+L\cdot L\cdot L\rk[A,B]$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (a) is the definition of $U_L(A,B)$. For (b), $E_{a,b}=[B,A^a]B^b$, so
$\rk E_{a,b}\le\rk[A^a,B]\le a\rk[A,B]$ by \cref{lem:rank}(d) and \cref{lem:commutator}(a),(e). For (c), $U_L(A,B)$ is the
intersection of the kernels of at most $L\cdot L$ maps $E_{a,b}$ with $a<L$, each of rank at most
$L\rk[A,B]$ by (b), and \cref{lem:subspace}(c) applies.
\end{proof}

\begin{lemma}\label{lem:poly-coeffs}
Let $L,M\in\mathbb N$, $c\colon\{0,\dots,L-1\}\times\{0,\dots,M-1\}\to k$ and $F,G\in\Endo(V)$.
\begin{enumerate}[label=(\alph*)]
\item $p_c(F;G)=\sum_{a<L}\sum_{b<M}c(a,b)F^aG^b$.
\item For $a<L$ and $b<M$ the coefficient of $x^a$ in $(p_c)_b$ is $c(a,b)$.
\item If $c\ne0$, then $p_c\ne0$.
\item $\deg_yp_c\le M\tm1$ and $\deg_xp_c\le L\tm1$; if $M=L$, then $p_c\in\cP_{L\tm1}(k)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (a) follows from \cref{lem:eval-identities}(a) and \cref{lem:eval-identities}(b), since each
summand of $p_c$ is $(c(a,b)x^a)y^b$. Collecting powers of $y$, $(p_c)_b=\sum_{a<L}c(a,b)x^a$ for
$b<M$ and $(p_c)_b=0$ for $b\ge M$, which gives (b), hence (c), and the degree bounds of (d), with the
convention that the zero polynomial has degree $0$.
\end{proof}

\begin{lemma}\label{lem:rotation}
Let $A,B\in\Endo(V)$, $L',s\in\mathbb N$, and let $W\subseteq V$ be a subspace with a basis
$(w_{l,a,b})$ indexed by $l<s$ and $a,b\in\{0,\dots,L'\}$ such that $Aw_{l,a,b}=w_{l,a+1,b}$ for
$a\ne L'$ and $Bw_{l,a,b}=w_{l,a,b+1}$ for $b\ne L'$. Then there are invertible $A',B'\in\Endo(V)$
(on $W$ the maps $w_{l,a,b}\mapsto w_{l,a+1,b}$ and $w_{l,a,b}\mapsto w_{l,a,b+1}$ with indices
modulo $L'+1$, the identity on a complement of $W$) with $A'B'=B'A'$ and
\[
\rk(A-A')\le s(L'+1)+(\dim V-\dim W),\qquad\rk(B-B')\le s(L'+1)+(\dim V-\dim W).
\]
\end{lemma}
\begin{proof}
For $a\le L'$ let $a^+$ be the
residue of $a+1$ modulo $L'+1$, and let $A_W,B_W\in\Endo(W)$ be given by
$A_Ww_{l,a,b}=w_{l,a^+,b}$ and $B_Ww_{l,a,b}=w_{l,a,b^+}$. They permute the basis by commuting
permutations, so $A_WB_W=B_WA_W$ and both are invertible. Let $C$ be a complement of $W$, so
$V=W\oplus0\oplus C$ with $\dim C=\dim V-\dim W$, and put
\[
A'=A_W\oplus1_0\oplus1_C,\qquad B'=B_W\oplus1_0\oplus1_C
\]
(\cref{def:blocksum}). By \cref{lem:blocksum}(d) and \cref{lem:blocksum}(e), $A'$ and $B'$ commute
and are invertible.

By \cref{lem:blocksum-rank}(c), in which the term of the zero block vanishes,
$\rk(A-A')\le\rk(A\iota_W-\iota_WA_W)+\dim C$. By hypothesis $A\iota_W-\iota_WA_W$ vanishes on every
$w_{l,a,b}$ with $a\ne L'$, so by \cref{lem:kernel}(h) its rank is at most the number $s(L'+1)$ of
basis vectors with $a=L'$. This gives the bound for $A$, and symmetrically, using the basis vectors
with $b=L'$, the bound for $B$.
\end{proof}

\begin{proposition}\label{prop:free-core}
Let $A,B\in\Endo(V)$ and $L,\kappa\in\mathbb N$ with $L\ge1$, and suppose that
$\dim\ker\sum_{a<L}\sum_{b<L}c(a,b)A^aB^b\le\kappa$ for every nonzero
$c\colon\{0,\dots,L-1\}^2\to k$. Then there are invertible $A',B'\in\Endo(V)$ with $A'B'=B'A'$ and
\[
L\rk(A-A')\le\dim V+L\bigl(\kappa+L^2+L^2\cdot L\rk[A,B]\bigr),\qquad
L\rk(B-B')\le\dim V+L\bigl(\kappa+L^2+L^2\cdot L\rk[A,B]\bigr).
\]
\end{proposition}
\begin{proof}
The proof chooses vectors $v_1,\dots,v_s\in U_L(A,B)$ such that the vectors $A^aB^bv_l$ with
$a,b<L$ are linearly independent and span a subspace of small codimension, and applies
\cref{lem:rotation} to this span; the defining property of $U_L(A,B)$ makes $B$ act on these
vectors by raising the exponent $b$.

Write $L'=L-1$, $U=U_L(A,B)$, $I=\{0,\dots,L-1\}^2$, so $|I|=L^2\ge1$, and for $(a,b)\in I$ let
$T_{a,b}=A^aB^b\iota_U\colon U\to V$. Put $R=\dim U\tm\kappa$.

Let $c\colon I\to k$ be nonzero and $M_c=\sum_{(a,b)\in I}c(a,b)A^aB^b$. Then
$\sum_{(a,b)\in I}c(a,b)T_{a,b}=M_c\iota_U$, and since $\iota_U$ is injective,
$\dim\ker(M_c\iota_U)\le\dim\ker M_c\le\kappa$ by \cref{lem:kernel}(e) and the hypothesis, so
$\rk(M_c\iota_U)\ge R$. By \cref{lem:indep-many}(b), applied to $U$, $V$, $I$, the maps $T_{a,b}$ and
$R$, there are $s\in\mathbb N$ and $v_1,\dots,v_s\in U$ such that the $sL^2$ vectors
$A^aB^bv_l$ ($1\le l\le s$, $(a,b)\in I$) are linearly independent and
\begin{equation}\label{eq:free-core-R}
\dim U\tm\kappa<(s+1)L^2.
\end{equation}

Let $W$ be the span of these vectors and $w_{l,a,b}=A^aB^bv_{l+1}$ for $l<s$ and
$a,b\in\{0,\dots,L'\}$, a basis of $W$; thus $\dim W=sL^2\le\dim V$. If $a\ne L'$, then
$Aw_{l,a,b}=w_{l,a+1,b}$. If $b\ne L'$, then $b+1<L$, and \cref{lem:free-subspace}(a) gives
$E_{a,b}v_{l+1}=0$, that is,
\[
Bw_{l,a,b}=BA^aB^bv_{l+1}=A^aB^{b+1}v_{l+1}=w_{l,a,b+1}.
\]
By \cref{lem:rotation} there are invertible $A',B'\in\Endo(V)$ with $A'B'=B'A'$ and
\begin{equation}\label{eq:free-core-rot}
\rk(A-A')\le sL+(\dim V-sL^2),\qquad\rk(B-B')\le sL+(\dim V-sL^2).
\end{equation}

By \eqref{eq:free-core-R}, $\dim U<\kappa+sL^2+L^2$, and by \cref{lem:free-subspace}(c),
\[
\dim V\le\dim U+L\cdot L\cdot L\rk[A,B]\le\kappa+sL^2+L^2+L^2\cdot L\rk[A,B],
\]
so $\dim V-sL^2\le\kappa+L^2+L^2\cdot L\rk[A,B]$. Multiplying \eqref{eq:free-core-rot} by $L$ and
using $sL^2\le\dim V$,
\[
L\rk(A-A')\le sL^2+L(\dim V-sL^2)\le\dim V+L\bigl(\kappa+L^2+L^2\cdot L\rk[A,B]\bigr),
\]
and the same holds for $L\rk(B-B')$.
\end{proof}

The vectors $v_l$ are chosen by \cref{lem:indep-many}, which adapts the linear tiling of
\cite[Lemmas~4.1 and~4.2]{Bachner2026LinearSofic}, applied to the maps $A^aB^b\iota_U$ with
$a,b<L$. For these rectangular polynomial tiles we complete the two shifts periodically
(\cref{lem:rotation}), obtaining an explicit commuting invertible pair with a controlled boundary
error.

\subsection{The sequence statement}

Let $\Sf$ be a setting and $S$ a system over $\Sf$.

\begin{proposition}\label{prop:free}
Let $\eta\in\mathbb R$ be such that $\lambda_S(g)\le\eta$ for every sequence of polynomials $g$, let
$L\in\mathbb N$ with $L\ge1$ and let $\varepsilon>0$ be real. Then $S$ has commuting approximations
at level $\eta+1/L+\varepsilon$.
\end{proposition}
\begin{proof}
The proof shows that for $\omega$-almost all $i$ the hypothesis of \cref{prop:free-core} holds with
$\kappa$ close to $\eta n_i$, using that a failure along $\omega$ would produce a sequence of
polynomials $g$ with $\lambda_S(g)>\eta$, and then applies \cref{prop:free-core} at each such $i$.

First, $\eta\ge0$, since the constant sequence $(1)_i$ is a sequence of polynomials and
$0\le\lambda_S((1)_i)\le\eta$ by \cref{lem:kerdens}(b).

Next we show that for $\omega$-almost all $i$
\begin{equation}\label{eq:free-ker}
\dim\ker\sum_{a<L}\sum_{b<L}c(a,b)A_i^aB_i^b\le\bigl(\eta+\tfrac\varepsilon2\bigr)n_i
\quad\text{for every nonzero }c\colon\{0,\dots,L-1\}^2\to k_i.
\end{equation}
Suppose not. Applying \cref{lem:choice} to the sets $\Omega_i$ of all maps
$c\colon\{0,\dots,L-1\}^2\to k_i$ and to the property that $c\ne0$ and
$(\eta+\varepsilon/2)n_i<\dim\ker\sum_{a<L}\sum_{b<L}c(a,b)A_i^aB_i^b$, we obtain $c_i\in\Omega_i$
with this property for all $i$ in a set $G\in\omega$. Let $g_i=p_{c_i}$ (\cref{def:free} with
$M=L$). By \cref{lem:poly-coeffs}(c),(d), $g_i\in\cP_{L-1}(k_i)$ for every
$i$ and $g_i\ne0$ for $i\in G$, so $g=(g_i)_i$ is a sequence of polynomials, and by
\cref{lem:poly-coeffs}(a), $(\eta+\varepsilon/2)n_i\le\dim\ker g_i(A_i;B_i)$ for $i\in G$. Since
these dimensions are at most $n_i$, \cref{lem:limits}(e) gives
$\lambda_S(g)\ge\eta+\varepsilon/2>\eta$, contrary to the hypothesis.

Let $e_i=L^2+L^2\cdot L\rk[A_i,B_i]$. Since $(\rk[A_i,B_i])_i$ is negligible (\cref{def:system}),
so is $e$ by \cref{lem:negligible}. Fix $i$ such that \eqref{eq:free-ker} and
$e_i\le(\varepsilon/2)n_i$ hold, which is the case for $\omega$-almost all $i$. Let $\kappa_i$ be the
integer part of $(\eta+\varepsilon/2)n_i\ge0$. The dimensions in
\eqref{eq:free-ker} are natural numbers, hence at most $\kappa_i$, and \cref{prop:free-core}, applied
over $k_i$ to $V=X_i$, $A_i$, $B_i$, $L$ and $\kappa=\kappa_i$, gives invertible
$A',B'\in\Endo(X_i)$ with $A'B'=B'A'$ and
\[
L\rk(A_i-A')\le\dim X_i+L(\kappa_i+e_i),\qquad L\rk(B_i-B')\le\dim X_i+L(\kappa_i+e_i).
\]
Since $\dim X_i\le n_i$, $\kappa_i\le(\eta+\varepsilon/2)n_i$ and $e_i\le(\varepsilon/2)n_i$,
\[
L\rk(A_i-A')\le n_i+L(\eta+\varepsilon)n_i=L\Bigl(\eta+\frac1L+\varepsilon\Bigr)n_i,
\]
so $\rk(A_i-A')\le(\eta+1/L+\varepsilon)n_i$, and likewise for $B_i$. Since $A'$ and $B'$
are invertible, $A',B'$ is a commuting approximation of $S$ at $i$ within
$(\eta+1/L+\varepsilon)n_i$ (\cref{def:approx}). As this holds for $\omega$-almost all $i$, $S$ has
commuting approximations at level $\eta+1/L+\varepsilon$.
\end{proof}

%% file: sections/finite.tex
This section treats a pair for which $A-B^D$ is annihilated by a power of a polynomial in one
variable and a monic relation in $y$ holds up to small rank. The pair then gives, on a subspace of
small codimension, a representation of a finite-dimensional commutative algebra; passing to the part
on which the elements acting as $A$ and $B$ are invertible and adding the identity on a complement
gives the commuting approximation.

\subsection{The finite statement}

\begin{proposition}\label{prop:finite-core}
Let $A,B\in\Endo(V)$, $D,h,J\in\mathbb N$ with $h\ge1$, let $g\in k[x]$ be monic and
$P\in k[x][y]$ monic with $\deg_yP\cdot J\ge2$, and suppose that $g^h(A-B^D)=0$. Let
$\alpha,\beta$ be propositions and $k_a,k_b\in\mathbb N$ such that $\dim\ker A\le k_a$ if $\alpha$
holds and $\dim\ker B\le k_b$ if $\beta$ holds. Put $R=\deg g\cdot h\cdot\deg_yP\cdot J$. Then there
are $A',B'\in\Endo(V)$ with $A'B'=B'A'$, $A'$ invertible if $\alpha$ holds, $B'$ invertible if
$\beta$ holds, and both $\rk(A-A')$ and $\rk(B-B')$ at most
\[
R^2\Bigl(\Phi(\deg g\cdot h,\deg_yP\cdot J,J)\rk[A,B]+\rk\bigl(P(A-B^D;B)^J\bigr)\Bigr)+R(k_a+k_b).
\]
\end{proposition}
\begin{proof}
If $\deg g=0$, then $g=1$ and $g^h(A-B^D)=0$ says $1_V=0$, so $V=0$ and $A'=B'=1_V$ will do.

Suppose $\deg g>0$, write $\cM=\cM(g^h,P,J)$ and
\[
Q=\Phi(\deg g\cdot h,\deg_yP\cdot J,J)\rk[A,B]+\rk\bigl(P(A-B^D;B)^J\bigr).
\]
The algebra $\cM$ is commutative (\cref{def:quotient}) and, by \cref{lem:quotient-basis}(e), $\dim_k\cM=R$. Since
$[A-B^D,B]=[A,B]$ (\cref{lem:commutator}(j)), \cref{prop:exact-rep} applied to $T=A-B^D$ and $U=B$ gives a subspace
$W\subseteq V$ and a homomorphism of $k$-algebras $\rho\colon\cM\to\Endo(W)$ with
$\rho(\bar x)w=Tw$ and $\rho(\bar y)w=Bw$ for $w\in W$, and
\begin{equation}\label{eq:finite-core-W}
\dim V\le\dim W+R^2Q.
\end{equation}
Put $s=\bar x+\bar y^{\,D}\in\cM$. By the first part of \cref{lem:invariant-block},
$\rho(\bar y)^Dw=B^Dw$ for $w\in W$, hence
\begin{equation}\label{eq:finite-core-act}
\rho(s)w=Aw,\qquad\rho(\bar y)w=Bw\qquad(w\in W).
\end{equation}

If $\alpha$ holds, \cref{lem:invertible-part}(b), applied to the inclusion $W\to V$, $z=s$ and
$X=A$, gives a $\rho(\cM)$-invariant subspace $W_1\subseteq W$ on which $\rho(s)$ is injective, with
$\dim W\le\dim W_1+R\dim\ker A\le\dim W_1+Rk_a$, the intertwining error being $0$ by
\eqref{eq:finite-core-act}; otherwise put $W_1=W$. Restricting $\rho$ to $W_1$
(\cref{lem:invertible-part}(a)) and applying the same lemma with $z=\bar y$ and $X=B$ if $\beta$
holds, we obtain likewise a $\rho(\cM)$-invariant subspace $Z\subseteq W_1$ on which $\rho(\bar y)$
is injective, with $\dim W_1\le\dim Z+Rk_b$; otherwise $Z=W_1$. Since $Z\subseteq W_1$, $\rho(s)$
remains injective on $Z$ if $\alpha$ holds.

By \eqref{eq:finite-core-act}, $Z$ is invariant under $A$ and $B$, which act on it as $\rho(s)$ and
$\rho(\bar y)$. These commute because $\cM$ is commutative, $A|_Z$ is injective if $\alpha$ holds
and $B|_Z$ is injective if $\beta$ holds. The second part of \cref{lem:invariant-block} gives
$A',B'$ with the required commutation and invertibility and with both $\rk(A-A')$ and $\rk(B-B')$
at most $\dim V-\dim Z$, and by \eqref{eq:finite-core-W} and the two choices,
\[
\dim V\le\dim W+R^2Q\le\dim W_1+Rk_a+R^2Q\le\dim Z+R(k_a+k_b)+R^2Q.
\qedhere
\]
\end{proof}

\subsection{The sequence statement}

Let $\Sf$ be a setting and $S$ a system over $\Sf$.

\begin{lemma}\label{lem:phi-mono}
Let $N_t,N_t',N_u,N_u',J\in\mathbb N$ with $N_t\le N_t'$ and $N_u\le N_u'$. Then
$\Phi(N_t,N_u,J)\le\Phi(N_t',N_u',J)$.
\end{lemma}
\begin{proof}
By \cref{def:phi}, $\Phi(N_t,N_u,J)=\bigl(2(2N_u)^3+J(N_u+1)^3\bigr)N_t^2$, and both factors are
non-decreasing in their arguments.
\end{proof}

\begin{proposition}\label{prop:finite}
Let $S$ be admissible, let $D,N,h,J\in\mathbb N$ with $h\ge1$, and let $g_i\in k_i[x]$ and
$P_i\in k_i[x][y]$ ($i\in\mathbb N$) be such that for $\omega$-almost all $i$: $g_i$ is monic,
$\deg g_i\le N$, $P_i$ is monic, $1\le\deg_yP_i\le N$ and $g_i^h(A_i-B_i^D)=0$. If the sequence
$(\rk(P_i(A_i-B_i^D;B_i)^J))_i$ is negligible, then $S$ is approximable.
\end{proposition}
\begin{proof}
Write $E_i=P_i(A_i-B_i^D;B_i)$. Since $E_i^{J+2}=E_i^JE_i^2$, we have
$\rk(E_i^{J+2})\le\rk(E_i^J)$ by \cref{lem:rank}(d), so $(\rk(E_i^{J+2}))_i$ is negligible by
\cref{lem:negligible}(c). Let $\kappa_{a,i}=\dim\ker A_i$ if $\alpha$ holds and
$\kappa_{a,i}=0$ otherwise, and define $\kappa_{b,i}$ likewise with $B_i$ and $\beta$; both
sequences are negligible, by admissibility of $S$ (\cref{def:admissible}) when the condition
holds and as zero sequences (\cref{lem:negligible}(e)) otherwise. Put
\[
M=N\cdot h\cdot N\cdot(J+2),\qquad K=\Phi\bigl(N\cdot h,N\cdot(J+2),J+2\bigr),
\]
which do not depend on $i$, and
\[
e_i=M^2K\rk[A_i,B_i]+M^2\rk(E_i^{J+2})+M\kappa_{a,i}+M\kappa_{b,i},
\]
a negligible sequence by \cref{lem:negligible}(b), since $(\rk[A_i,B_i])_i$ is negligible by \cref{def:system}.

Let $\tau>0$. For $\omega$-almost all $i$ we have $e_i\le\tau n_i$ and the hypotheses on $g_i$ and
$P_i$. For such $i$, \cref{prop:finite-core} over $k_i$, with $V=X_i$, exponent $J+2$ (so that
$\deg_yP_i\cdot(J+2)\ge2$ also when $J=0$), $k_a=\kappa_{a,i}$ and $k_b=\kappa_{b,i}$, gives commuting $A',B'\in\Endo(X_i)$, invertible as
required, with both $\rk(A_i-A')$ and $\rk(B_i-B')$ at most
\[
R_i^2\Bigl(\Phi\bigl(\deg g_i\cdot h,\deg_yP_i\cdot(J+2),J+2\bigr)\rk[A_i,B_i]
+\rk(E_i^{J+2})\Bigr)+R_i(\kappa_{a,i}+\kappa_{b,i}),
\]
where $R_i=\deg g_i\cdot h\cdot\deg_yP_i\cdot(J+2)\le M$. By \cref{lem:phi-mono} the value of $\Phi$
here is at most $K$, so the bound is at most $e_i\le\tau n_i$. Thus $S$ has commuting
approximations at level $\tau$ (\cref{def:approx}) for every $\tau>0$, that is, $S$ is approximable.
\end{proof}

%% file: sections/curve.tex
This section treats a system on which, after replacing $A$ by $A-B^D$, a monic irreducible
polynomial $P$ evaluates to an endomorphism whose $J$-th power has small rank. We describe the
construction with $T=A-B^D$, $U=B$, $E=P(T;U)$, $d=\deg_yP$, $\deg_xP\le H$ and a monic
$G\in k[x]$ of degree $L>H$. The finite statement, \cref{lem:structure}, assumes a number $\kappa$
with $\dim(\ker f(T;U)\cap\ker E)\le\kappa$ for every nonzero $f\in k[x][y]$ with $\deg_yf<d$ and
$\deg_xf<L$. In \cref{prop:monic} this bound holds with $\kappa$ close to $\gamma n_i$, where
$\gamma$ bounds the kernel densities of polynomials in $A_i-B_i^D$; the resultant of $P_i$ and $f$
transfers that bound to the intersection with $\ker E_i$.

Fix $j$ with $1\le j\le J$. The classes $\bar x^a\bar y^b\bar P^{\,c}$ with $a<L$, $b<d$ and $c<j$
form a basis of $\cM(G,P,j)$ (\cref{lem:quotient-basis}(c)). Let $v\in\ker E^j$ be such that
$E^eT^aU^bE^cv=T^aU^bE^{c+e}v$ and $UT^aU^bE^cv=T^aU^{b+1}E^cv$ for $e,c<J$, $a<L$ and $b<d$; these
vectors form the subspace $\cY_j(J,L)$ of \cref{def:good}, whose codimension in $\ker E^j$ is at
most $\Gamma(J,L,d,N)\rk[T,U]$ for $P\in\cP_N(k)$ (\cref{lem:good}(e)). As $c<j\le J$, these
identities cover all exponents that occur, and if the vectors $T^aU^bE^cv$ with $a<L$, $b<d$ and
$c<j$ are linearly independent, then $T$ and $U$ act on them as multiplication by $\bar x$ and
$\bar y$ acts on the basis above, with $T^aU^bE^cv$ in the place of $\bar x^a\bar y^b\bar P^{\,c}$,
except at two kinds of vectors: those with $a=L-1$, where the product with $\bar x$ is reduced
modulo $G$, and those with $b=d-1$ and $a+H\ge L$, where the product with $\bar y$ is rewritten
through $\bar P$ (\cref{lem:quotient-basis}(d)) and involves powers $\bar x^{a+e}$ with $a+e\ge L$.
Their number is at most $1/L$, respectively $H/(Ld)$, times the dimension of the span, and this
gives the term $(1+DH)/L$ in \cref{prop:monic-core,prop:monic}. The vectors
$E^{j-1}v$ with $v\in\cY_j(J,L)$ lie in $\cL_j(E)\subseteq\ker E$, and the bound $\kappa$ shows that $f(T;U)E^{j-1}$ has large rank
on $\cY_j(J,L)$ (\cref{lem:layer-rank}). The vectors $v_l$ are therefore chosen layer by layer in
the subspaces $\cY_j(J,L)$, for $j=J,J-1,\dots,1$, so that all top vectors
$T^aU^bE^{\ell(l)\tm1}v_l$ are linearly independent (\cref{lem:family}), and \cref{lem:blocks-indep}
shows that then all the vectors $T^aU^bE^cv_l$ with $c<\ell(l)$ are linearly independent.
Finally $G=b_L(q)$ for a nonzero $q\in k[x]$ of degree less than $L$ is monic of degree $L$
(\cref{lem:units}(a)). If $\Res(P,x+y^D)$ divides $q$, then the class of $x+y^D$ in $\cM(G,P,j)$
is a unit, and if $\Res(P,y)$ divides $q$, then the class of $y$ is a unit (\cref{lem:units}(c));
these classes act as the approximations of $A=T+U^D$ and of $B=U$. The resultant
$\Res(P,x+y^D)$ enters $q$ only if $\alpha$ holds, when the approximation of $A$ must be
invertible and $P$ does not divide $x+y^D$, and $\Res(P,y)$ only if $\beta$ holds. Without these conditions the classes need
not be units: for $P=y$ the class of $y$ in $\cM(G,P,j)$ is nilpotent.

\emph{The case $J=2$.} Then $\ker E^2$ has the two layers $\cL_2(E)=E(\ker E^2)$ and
$\cL_1(E)=\ker E$, both contained in $\ker E$, and
$\dim\ker E^2=\dim\cL_1(E)+\dim\cL_2(E)$. One first chooses $v_0,\dots,v_{s_2-1}\in\cY_2(2,L)$
of length $\ell(l)=2$ whose top vectors $T^aU^bEv_l$ ($a<L$, $b<d$) are linearly independent; they
lie in $E(\ker E^2)\subseteq\ker E$. Each such $v_l$ carries the $2Ld$ vectors $T^aU^bv_l$ and
$T^aU^bEv_l$, in the places of the basis elements $\bar x^a\bar y^b$ and $\bar x^a\bar y^b\bar P$
of $\cM(G,P,2)$. One then chooses $v_{s_2},\dots,v_{s-1}\in\cY_1(2,L)\subseteq\ker E$ of length
$\ell(l)=1$ whose vectors $T^aU^bv_l$, which are their top vectors, are linearly independent modulo
the span of the top vectors already chosen; each carries the $Ld$ vectors $T^aU^bv_l$, in the
places of the basis elements $\bar x^a\bar y^b$ of $\cM(G,P,1)$. If a linear combination of all
these vectors vanishes, applying $E$ kills the vectors $T^aU^bEv_l$ of the first family and all
vectors of the second, and maps $T^aU^bv_l$ of the first family to its top vector $T^aU^bEv_l$; so
the coefficients of the vectors $T^aU^bv_l$ of the first family vanish, and the remaining relation
is one among top vectors. The span $W$ of all these vectors has dimension $Ld(2s_2+(s-s_2))=Ld(s+s_2)$. Since each
choice is maximal, the two layer counts are, with $\Gamma=\Gamma(2,L,d,N)$,
\[
\dim\cL_2(E)\le Ld\,s_2+\Gamma\rk[T,U]+\kappa+Ld,\qquad
\dim\cL_1(E)\le Ld\,s+\Gamma\rk[T,U]+\kappa+Ld,
\]
and their sum is $\dim\ker E^2\le\dim W+2(\Gamma\rk[T,U]+\kappa+Ld)$. The two boundary counts
concern the basis of $W$: $T$ differs from multiplication by $\bar x$ only at the $d(s+s_2)$
vectors with $a=L-1$, which is $\dim W/L$, and $U$ differs from multiplication by $\bar y$ only at
the at most $H(s+s_2)=H\dim W/(Ld)$ vectors with $b=d-1$ and $a\ge L-H$. At $b=d-1$ with
$c+1=\ell(l)$, that is $T^aU^{d-1}Ev_l$ in the first family and $T^aU^{d-1}v_l$ in the second, the
term $\bar P^{\,\ell(l)}$ of \cref{lem:quotient-basis}(d) vanishes in $\cM(G,P,\ell(l))$, and on
the side of the vectors $E^{\ell(l)}v_l=0$.

\subsection{Vectors on which the relations hold exactly}

In this subsection $T,U\in\Endo(V)$, $P\in k[x][y]$, $d=\deg_yP$ and $E=P(T;U)$.

\begin{definition}\label{def:good}
For $e,a,b,c\in\mathbb N$ let
\[
O^1_{e,a,b,c}=E^eT^aU^bE^c-T^aU^bE^{c+e},\qquad O^2_{a,b,c}=UT^aU^bE^c-T^aU^{b+1}E^c.
\]
For $J,L,j\in\mathbb N$ let $\cY_j(J,L)$ be the intersection of $\ker E^j$, of the kernels of
$O^1_{e,a,b,c}$ for $e<J$, $a<L$, $b<d$, $c<J$, and of the kernels of $O^2_{a,b,c}$ for $a<L$,
$b<d$, $c<J$. For $J,L,d',N\in\mathbb N$ let
\[
\Gamma(J,L,d',N)=J\cdot L\cdot d'\cdot J\cdot J\bigl(L(N+1)N+d'(N+1)^3\bigr)+L\cdot d'\cdot J\cdot L.
\]
\end{definition}

\begin{lemma}\label{lem:good}
Let $J,L,j,N,e,a,b,c\in\mathbb N$ and $v\in\cY_j(J,L)$.
\begin{enumerate}[label=(\alph*)]
\item $\cY_j(J,L)\subseteq\ker E^j$, and $\cY_j(J,L)$ is contained in the kernel of every
  $O^1_{e,a,b,c}$ with $e<J$, $a<L$, $b<d$, $c<J$ and of every $O^2_{a,b,c}$ with $a<L$, $b<d$,
  $c<J$.
\item If $c\ge j$, then $E^cv=0$.
\item If $e<J$, $a<L$, $b<d$ and $c<J$, then $E^eT^aU^bE^cv=T^aU^bE^{c+e}v$. If $a<L$, $b<d$ and
  $c<J$, then $UT^aU^bE^cv=T^aU^{b+1}E^cv$.
\item $\rk O^1_{e,a,b,c}\le e\bigl(a\rk[E,T]+b\rk[E,U]\bigr)$ and $\rk O^2_{a,b,c}\le a\rk[T,U]$.
\item If $P\in\cP_N(k)$, then $\dim\ker E^j\le\dim\cY_j(J,L)+\Gamma(J,L,d,N)\rk[T,U]$.
\item If $d_1,d_2,N_1,N_2\in\mathbb N$ with $d_1\le d_2$ and $N_1\le N_2$, then
  $\Gamma(J,L,d_1,N_1)\le\Gamma(J,L,d_2,N_2)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Parts (a) and (c) are the definition, and (b) follows from $E^cv=E^{c-j}E^jv$.

(d) We have $O^1_{e,a,b,c}=[E^e,T^aU^b]E^c$ and $O^2_{a,b,c}=[U,T^a]U^bE^c$, so by
\cref{lem:commutator}(b),(e)
\[
\rk O^1_{e,a,b,c}\le e\rk[E,T^aU^b]\le e\bigl(a\rk[E,T]+b\rk[E,U]\bigr),\qquad
\rk O^2_{a,b,c}\le\rk[T^a,U]\le a\rk[T,U].
\]

(e) The subspace $\cY_j(J,L)$ is the intersection of $\ker E^j$ with the kernels of the
$J\cdot L\cdot d\cdot J$ maps $O^1_{e,a,b,c}$ and the $L\cdot d\cdot J$ maps $O^2_{a,b,c}$ of
\cref{def:good}, so by \cref{lem:subspace}(c)
\begin{equation}\label{eq:good-e}
\dim\ker E^j\le\dim\cY_j(J,L)+\sum_{e,a,b,c}\rk O^1_{e,a,b,c}+\sum_{a,b,c}\rk O^2_{a,b,c},
\end{equation}
the sums running over the indices of \cref{def:good}. By \cref{lem:eval-bounds}(c),
$\rk[E,T]\le(N+1)N\rk[T,U]$ and $\rk[E,U]\le(N+1)^3\rk[T,U]$. By (d) every $O^1_{e,a,b,c}$ in the
first sum has rank at most $J\bigl(L(N+1)N+d(N+1)^3\bigr)\rk[T,U]$ and every $O^2_{a,b,c}$ in the
second rank at most $L\rk[T,U]$, so the two sums are at most the two terms of
$\Gamma(J,L,d,N)\rk[T,U]$.

(f) Every factor in the definition of $\Gamma$ is non-decreasing in $d'$ and in $N$.
\end{proof}

\begin{lemma}\label{lem:layer-rank}
Let $N,J,L,j,\kappa\in\mathbb N$ with $j\ge1$, $d\ge1$ and $L\ge1$, let $P\in\cP_N(k)$, and suppose
that $\dim(\ker f(T;U)\cap\ker E)\le\kappa$ for every nonzero $f\in k[x][y]$ with $\deg_yf<d$ and
$\deg_xf<L$. Then for every nonzero $c\colon\{0,\dots,L-1\}\times\{0,\dots,d-1\}\to k$,
\[
\bigl(\dim\cL_j(E)\tm\Gamma(J,L,d,N)\rk[T,U]\bigr)\tm\kappa\le
\rk\Bigl(\Bigl(\sum_{a<L}\sum_{b<d}c(a,b)\,T^aU^bE^{j-1}\Bigr)\circ\iota_{\cY_j(J,L)}\Bigr).
\]
\end{lemma}
\begin{proof}
Let $p=p_c$ be the polynomial of \cref{def:free} for $L$, $M=d$ and $c$. By
\cref{lem:poly-coeffs}(a),(c),(d) the map on the right is $p(T;U)E^{j-1}$ restricted to
$Y=\cY_j(J,L)$, and $p\ne0$, $\deg_yp<d$, $\deg_xp<L$. Let $\varrho$ be its rank and
$S=E^{j-1}(Y)$. As $Y\subseteq\ker E^j$ (\cref{lem:good}(a)), we have
$S\subseteq\cL_j(E)\subseteq\ker E$ (\cref{lem:kernel-powers}(d)), so by \cref{lem:kernel}(a) and
the hypothesis $\dim S=\varrho+\dim(\ker p(T;U)\cap S)\le\varrho+\kappa$. By \cref{lem:subspace}(d)
and \cref{lem:good}(e),
\[
\dim\cL_j(E)=\dim E^{j-1}(\ker E^j)\le\dim S+(\dim\ker E^j-\dim Y)
\le\varrho+\kappa+\Gamma(J,L,d,N)\rk[T,U],
\]
which is the claim.
\end{proof}

For $s\in\mathbb N$, vectors $v_0,v_1,\dots\in V$, natural numbers $\ell(0),\ell(1),\dots$ and
$L\in\mathbb N$, the top vectors of $(v,\ell)$ up to $s$ form the family
$(T^aU^bE^{\ell(l)\tm1}v_l)_{(l,a,b)}$ indexed by $l<s$, $a<L$ and $b<d$; linear independence of the
top vectors means linear independence of this indexed family. For $J,j,t\in\mathbb N$ we say that
$(v,\ell)$ extends by $t$ vectors of $\cY_j(J,L)$ if there are families $v',\ell'$ with $v'_l=v_l$
and $\ell'(l)=\ell(l)$ for $l<s$, with $\ell'(l)=j$ and $v'_l\in\cY_j(J,L)$ for $s\le l<s+t$, such
that the top vectors of $(v',\ell')$ up to $s+t$ are linearly independent.

\begin{lemma}\label{lem:extend}
Let $J,L,j,s\in\mathbb N$, $v_0,v_1,\dots\in V$ and $\ell(0),\ell(1),\dots\in\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item Let $I$ be a finite set, $Q$ a vector space and $F\colon\{0,\dots,s\}\times I\to Q$. If the
  family $(F(l,i))_{l<s,\,i\in I}$ is linearly independent and the classes of $F(s,i)$, $i\in I$,
  modulo its span are linearly independent, then $F$ is linearly independent.
\item Suppose that the top vectors of $(v,\ell)$ up to $s$ are linearly independent, and let
  $u\in V$ be such that the classes of the vectors $T^aU^bE^{j\tm1}u$ ($a<L$, $b<d$) modulo the span
  of these top vectors are linearly independent. Let $v'$ and $\ell'$ agree with $v$ and $\ell$
  except that $v'_s=u$ and $\ell'(s)=j$. Then the top vectors of $(v',\ell')$ up to $s+1$ are
  linearly independent.
\item Suppose that $Ld>0$, that the top vectors of $(v,\ell)$ up to $s$ are linearly independent,
  and that $R\in\mathbb N$ satisfies
  $R\le\rk\bigl((\sum_{a<L}\sum_{b<d}c(a,b)T^aU^bE^{j\tm1})\circ\iota_{\cY_j(J,L)}\bigr)$ for every
  nonzero $c\colon\{0,\dots,L-1\}\times\{0,\dots,d-1\}\to k$. Then there are $s'\ge s$ and families
  $v'$, $\ell'$ with $v'_l=v_l$ and $\ell'(l)=\ell(l)$ for $l<s$, with $\ell'(l)=j$ and
  $v'_l\in\cY_j(J,L)$ for $s\le l<s'$, such that the top vectors of $(v',\ell')$ up to $s'$ are
  linearly independent and $R<s'Ld+Ld$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Reducing a vanishing linear combination of the $F(l,i)$ modulo the span of the $F(l,i)$ with
$l<s$ shows that its coefficients at $l=s$ vanish; the remaining ones vanish by the independence of
the $F(l,i)$ with $l<s$. Part (b) is (a) applied to the top vectors of $(v',\ell')$, with $u$ at
the index $s$.

(c) Write $Y=\cY_j(J,L)$ and $m=Ld\ge1$. The numbers $t$ such that $(v,\ell)$ extends by $t$
vectors of $Y$ include $0$ and are at most $\dim V$, since the extended family has $(s+t)m$
linearly independent top vectors. Let $t_0$ be the largest, $v',\ell'$ families that witness it,
$s'=s+t_0$, and $W$ the span of the top vectors of $(v',\ell')$ up to $s'$, so $\dim W=s'm$.
Suppose that $R\ge s'm+m$. Then for the $m$ maps $T^aU^bE^{j\tm1}\iota_Y\colon Y\to V$ ($a<L$,
$b<d$) every nonzero linear combination has rank at least $m+\dim W$, and \cref{lem:indep}(c)
gives $u\in Y$ whose vectors $T^aU^bE^{j\tm1}u$ are linearly independent modulo $W$. By (b),
setting $v'_{s'}=u$ and $\ell'(s')=j$ shows that $(v,\ell)$ extends by $t_0+1$ vectors of $Y$,
contrary to the choice of $t_0$. Hence $R<s'm+m$.
\end{proof}

\begin{lemma}\label{lem:family}
Let $N,J,L,\kappa\in\mathbb N$ with $d\ge1$ and $L\ge1$, let $P\in\cP_N(k)$, and suppose that
$\dim(\ker f(T;U)\cap\ker E)\le\kappa$ for every nonzero $f\in k[x][y]$ with $\deg_yf<d$ and
$\deg_xf<L$. Then there are $s\in\mathbb N$, $v_0,v_1,\dots\in V$ and
$\ell(0),\ell(1),\dots\in\mathbb N$ such that $1\le\ell(l)\le J$ and $v_l\in\cY_{\ell(l)}(J,L)$ for
$l<s$, the top vectors of $(v,\ell)$ up to $s$ are linearly independent, and for $1\le j\le J$
\[
\dim\cL_j(E)\le Ld\cdot\#\{l<s:\ell(l)\ge j\}+\Gamma(J,L,d,N)\rk[T,U]+\kappa+Ld.
\]
\end{lemma}
\begin{proof}
Write $m=Ld$ and $\Gamma=\Gamma(J,L,d,N)$. The vectors are chosen layer by layer, first in
$\cY_J(J,L)$, then in $\cY_{J-1}(J,L)$, down to $\cY_1(J,L)$. We show by induction on $t\le J$
that there are $s$, $v$, $\ell$ with $J-t<\ell(l)\le J$ and $v_l\in\cY_{\ell(l)}(J,L)$ for $l<s$,
with linearly independent top vectors up to $s$, and with
\begin{equation}\label{eq:family-count}
\dim\cL_j(E)\le m\cdot\#\{l<s:\ell(l)\ge j\}+\Gamma\rk[T,U]+\kappa+m
\end{equation}
for $J-t<j\le J$; for $t=J$ this is the lemma, and for $t=0$ we take $s=0$. Given such families
for some $t<J$, put $j=J-t\ge1$ and $R=(\dim\cL_j(E)\tm\Gamma\rk[T,U])\tm\kappa$. By
\cref{lem:layer-rank}, $R$ satisfies the hypothesis of \cref{lem:extend}(c), which extends the
family by vectors of $\cY_j(J,L)$ of length $j$ to $s'\ge s$ vectors with $R<s'm+m$. Consequently
$\dim\cL_j(E)\le s'm+\Gamma\rk[T,U]+\kappa+m$. All $s'$ vectors have length at least $j$, so this
is \eqref{eq:family-count} at $j$, and for $j'>j$ the left side of \eqref{eq:family-count} is
unchanged and the count on the right does not decrease.
\end{proof}

The choice of the vectors $v_l$ layer by layer, by the greedy extension of \cref{lem:extend}(c),
is again the linear tiling of \cite[Lemmas~4.1 and~4.2]{Bachner2026LinearSofic}.

\begin{lemma}\label{lem:blocks-indep}
Let $J,L,s\in\mathbb N$, $v_0,v_1,\dots\in V$ and $\ell(0),\ell(1),\dots\in\mathbb N$ with
$1\le\ell(l)\le J$ and $v_l\in\cY_{\ell(l)}(J,L)$ for $l<s$, and suppose that the top vectors of
$(v,\ell)$ up to $s$ are linearly independent. Then the vectors $T^aU^bE^cv_l$ with $l<s$, $a<L$,
$b<d$ and $c<\ell(l)$ are linearly independent.
\end{lemma}
\begin{proof}
Let $\Lambda$ be the set of quadruples $(l,a,b,c)$ with $l<s$, $a<L$, $b<d$ and $c<\ell(l)$, and
let $g\colon\Lambda\to k$ satisfy
\begin{equation}\label{eq:blocks-rel}
\sum_{(l,a,b,c)\in\Lambda}g(l,a,b,c)\,T^aU^bE^cv_l=0.
\end{equation}
Call $\ell(l)-c\in\{1,\dots,J\}$ the height of $(l,a,b,c)$. We show by downward induction on $h$,
from $h=J$ to $h=1$, that $g$ vanishes at every element of height $h$; suppose it vanishes at every
element of height greater than $h$. Since $h-1<J$, \cref{lem:good}(c) gives
$E^{h-1}T^aU^bE^cv_l=T^aU^bE^{c+h-1}v_l$, which is $0$ if the height is less than $h$
(\cref{lem:good}(b)) and the top vector $T^aU^bE^{\ell(l)-1}v_l$ if the height is $h$. Applying
$E^{h-1}$ to \eqref{eq:blocks-rel} therefore gives
\[
\sum_{l<s,\ \ell(l)\ge h}\ \sum_{a<L}\sum_{b<d}g(l,a,b,\ell(l)-h)\,T^aU^bE^{\ell(l)-1}v_l=0,
\]
a linear combination of distinct top vectors, and their linear independence gives
$g(l,a,b,\ell(l)-h)=0$ whenever $\ell(l)\ge h$.
\end{proof}

\subsection{The structure of the kernels of the powers}

\begin{lemma}\label{lem:structure-aux}
Let $k$-algebras and rings below be associative with unit.
\begin{enumerate}[label=(\alph*)]
\item Let $R$ be a $k$-algebra, $W$ a vector space, $\varphi\colon R\to\Endo(W)$ a $k$-algebra
  homomorphism, $a,b\in R$ and $f\in k[x][y]$. Then $f(\varphi(a);\varphi(b))=\varphi(f(a;b))$.
\item Let $(R_l)_{l\in\Lambda}$ be commutative $k$-algebras, $t,s\in\prod_lR_l$ and
  $f\in k[x][y]$. Then $f(t;s)_l=f(t_l;s_l)$ for every $l$.
\item Let $G\in k[x]$, $P,f\in k[x][y]$ and $j\in\mathbb N$. Then $f(\bar x;\bar y)$ is the class
  of $f$ in $\cM(G,P,j)$.
\item Let $(R_l)_{l\in\Lambda}$ be commutative rings, $t\in\prod_lR_l$, $l\in\Lambda$ and
  $z\in R_l$, and let $e_l(z)\in\prod R_l$ have component $z$ at $l$ and $0$ elsewhere. Then
  $t\,e_l(z)=e_l(t_lz)$.
\item For $L,H\in\mathbb N$, $\#\{a<L:L\le a+H\}\le H$.
\item For $s,J\in\mathbb N$ and $\ell(0),\dots,\ell(s-1)\le J$,
  $\sum_{j=1}^J\#\{l<s:j\le\ell(l)\}=\sum_{l<s}\ell(l)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Parts (a) to (c) hold because a homomorphism of $k$-algebras commutes with the evaluation of
\cref{def:eval}; in (b) it is the projection to $R_l$, in (c) the map from $k[x][y]$ to
$\cM(G,P,j)$. Part (d) is the componentwise product. In (e), $a\mapsto L-1-a$ maps the set
injectively into $\{0,\dots,H-1\}$, and in (f) both sides count the pairs $(j,l)$ with $l<s$ and
$1\le j\le\ell(l)$.
\end{proof}

\begin{lemma}\label{lem:structure}
Let $T,U\in\Endo(V)$, let $P\in k[x][y]$ be monic with $d=\deg_yP\ge1$, let $H\in\mathbb N$ with
$\deg_xP\le H$, let $J\in\mathbb N$, let $G\in k[x]$ be monic with $H+1\le\deg G$, put $E=P(T;U)$,
and let $\kappa\in\mathbb N$ be such that $\dim(\ker f(T;U)\cap\ker E)\le\kappa$ for every nonzero
$f\in k[x][y]$ with $\deg_yf<d$ and $\deg_xf<\deg G$. Then there are a subspace $W\subseteq V$ and
$T',U'\in\Endo(W)$ with $T'U'=U'T'$ such that, with $\iota=\iota_W$,
\begin{enumerate}[label=(\arabic*)]
\item $\rk(T\iota-\iota T')\cdot\deg G\le\dim W$;
\item $\rk(U\iota-\iota U')\cdot\deg G\cdot d\le H\dim W$;
\item $\dim V\le\dim W+\rk(E^J)+J\bigl(\Gamma(J,\deg G,d,H+d)\rk[T,U]+\kappa+\deg G\cdot d\bigr)$;
\item for every $r\in k[x][y]$ such that the class of $r$ in $\cM(G,P,j)$ is a unit for every
  $j$ with $1\le j\le J$, the endomorphism $r(T';U')$ is invertible.
\end{enumerate}
\end{lemma}
\begin{proof}
Put $L=\deg G\ge H+1\ge1$ and $N=H+d$, so that $P\in\cP_N(k)$.

\emph{The vectors.} \Cref{lem:family} gives $s\in\mathbb N$ and families $v,\ell$ with
$1\le\ell(l)\le J$ and $v_l\in\cY_{\ell(l)}(J,L)$ for $l<s$, with linearly independent top vectors
up to $s$, and with
\begin{equation}\label{eq:structure-count}
\dim\cL_j(E)\le Ld\cdot\#\{l<s:\ell(l)\ge j\}+\Gamma(J,L,d,N)\rk[T,U]+\kappa+Ld
\qquad(1\le j\le J).
\end{equation}
Let $\Lambda$ be the set of quadruples $(l,a,b,c)$ with $l<s$, $a<L$, $b<d$ and $c<\ell(l)$, and
put $w_{l,a,b,c}=T^aU^bE^cv_l$. By \cref{lem:blocks-indep} these vectors form a basis of their
span $W$, and
\begin{equation}\label{eq:structure-dim}
\dim W=\sum_{l<s}L\,d\,\ell(l).
\end{equation}

\emph{The algebra.} For $l<s$ let $\cM_l=\cM(G,P,\ell(l))$, and let $\mathcal R=\prod_{l<s}\cM_l$
(the zero algebra if $s=0$). By \cref{lem:quotient-basis}(c) and with $e_l$ as in
\cref{lem:structure-aux}(d), the elements $e_l(\bar x^a\bar y^b\bar P^{\,c})$,
$(l,a,b,c)\in\Lambda$, form a basis of $\mathcal R$. Let $\Xi\colon\mathcal R\to W$ be the linear
isomorphism that maps this basis to the basis $(w_{l,a,b,c})$, and put $\Xi_l(z)=\Xi(e_l(z))$ for
$z\in\cM_l$, so that
\begin{equation}\label{eq:structure-basis}
\Xi_l(\bar x^a\bar y^b\bar P^{\,c})=w_{l,a,b,c}=T^aU^bE^cv_l\qquad(a<L,\ b<d,\ c<\ell(l)).
\end{equation}
Transporting the multiplication of $\mathcal R$ along $\Xi$, $\rho(z)=\Xi\circ(z\,\cdot)\circ\Xi^{-1}$
defines a homomorphism of $k$-algebras $\rho\colon\mathcal R\to\Endo(W)$. Let $t,u\in\mathcal R$
have all components $t_l=\bar x$ and $u_l=\bar y$, and put $T'=\rho(t)$ and $U'=\rho(u)$. They
commute because $\mathcal R$ is commutative, and by \cref{lem:structure-aux}(d)
\begin{equation}\label{eq:structure-act}
\iota T'\Xi_l(z)=\Xi_l(\bar xz),\qquad\iota U'\Xi_l(z)=\Xi_l(\bar yz)\qquad(l<s,\ z\in\cM_l).
\end{equation}

\emph{Proof of (1).} If $a+1<L$, then $\bar x\cdot\bar x^a\bar y^b\bar P^{\,c}$ is again a basis
element, and \eqref{eq:structure-act}, \eqref{eq:structure-basis} give
$\iota T'w_{l,a,b,c}=T^{a+1}U^bE^cv_l=Tw_{l,a,b,c}$. So $T\iota-\iota T'$ vanishes at all basis
vectors except the $\sum_{l<s}d\,\ell(l)=\dim W/L$ with $a=L-1$, and (1) follows from
\cref{lem:kernel}(h).

\emph{Proof of (2).} By \cref{lem:good}(c), as $c<\ell(l)\le J$,
\begin{equation}\label{eq:structure-U}
Uw_{l,a,b,c}=UT^aU^bE^cv_l=T^aU^{b+1}E^cv_l.
\end{equation}
If $b+1<d$, then as in (1) $\iota U'w_{l,a,b,c}=Uw_{l,a,b,c}$. Let $b=d-1$ and $a+H<L$. By
\cref{lem:quotient-basis}(d), in $\cM_l$
\[
\bar y\cdot\bar x^a\bar y^{d-1}\bar P^{\,c}=\bar x^a\bar P^{\,c+1}
-\sum_{b'<d}\sum_{e\le H}P_{b',e}\,\bar x^{a+e}\bar y^{b'}\bar P^{\,c},
\]
where every $\bar x^{a+e}\bar y^{b'}\bar P^{\,c}$ is a basis element since $a+e<L$. Moreover
$\Xi_l(\bar x^a\bar P^{\,c+1})=T^aE^{c+1}v_l$: for $c+1<\ell(l)$ by \eqref{eq:structure-basis}, and
for $c+1=\ell(l)$ because $\bar P^{\,\ell(l)}=0$ in $\cM_l$ and $E^{\ell(l)}v_l=0$
(\cref{lem:good}(b)). On the other side, \eqref{eq:structure-U} with $b+1=d$ and
\cref{lem:eval-identities}(g), applied to the monic $P$ and evaluated at $v_l$, expand
$Uw_{l,a,d-1,c}=T^aU^dE^cv_l$ in the same way, so that
\[
\iota U'w_{l,a,d-1,c}=T^aE^{c+1}v_l-\sum_{b'<d}\sum_{e\le H}P_{b',e}\,T^{a+e}U^{b'}E^cv_l
=Uw_{l,a,d-1,c}.
\]
Thus $U\iota-\iota U'$ vanishes at all basis vectors except those with $b=d-1$ and $L\le a+H$, of
which there are at most $H\ell(l)$ for each $l$ by \cref{lem:structure-aux}(e). By
\cref{lem:kernel}(h), $\rk(U\iota-\iota U')\le\sum_{l<s}H\ell(l)$, and \eqref{eq:structure-dim}
gives (2).

\emph{Proof of (3).} By \cref{lem:kernel}(a) and \cref{lem:kernel-powers}(e),
$\dim V=\rk(E^J)+\sum_{j=1}^J\dim\cL_j(E)$. Summing \eqref{eq:structure-count} over $1\le j\le J$,
with \cref{lem:structure-aux}(f) and \eqref{eq:structure-dim},
\[
\sum_{j=1}^J\dim\cL_j(E)\le\dim W+J\bigl(\Gamma(J,\deg G,d,H+d)\rk[T,U]+\kappa+\deg G\cdot d\bigr).
\]

\emph{Proof of (4).} By \cref{lem:structure-aux}(a), $r(T';U')=\rho(r(t;u))$, and by
\cref{lem:structure-aux}(b),(c) the component of $r(t;u)$ at $l$ is the class of $r$ in $\cM_l$,
a unit as $1\le\ell(l)\le J$. Hence $r(t;u)$ is a unit of $\mathcal R$, and $r(T';U')$ is
invertible.
\end{proof}

\begin{proposition}\label{prop:monic-core}
Let $A,B\in\Endo(V)$, $D\in\mathbb N$ with $D\ge1$, let $P\in k[x][y]$ be monic with
$d=\deg_yP\ge1$, let $H\in\mathbb N$ with $\deg_xP\le H$, let $J\in\mathbb N$, let $G\in k[x]$ be
monic with $H+1\le\deg G$, and put $E=P(A-B^D;B)$. Let $\kappa\in\mathbb N$ be such that
$\dim(\ker f(A-B^D;B)\cap\ker E)\le\kappa$ for every nonzero $f\in k[x][y]$ with $\deg_yf<d$ and
$\deg_xf<\deg G$. Let $\alpha,\beta$ be propositions such that if $\alpha$ holds, then the class of
$x+y^D$ in $\cM(G,P,j)$ is a unit for $1\le j\le J$, and if $\beta$ holds, then the class of $y$ in
$\cM(G,P,j)$ is a unit for $1\le j\le J$. Put
\[
\mathrm{Err}=\rk(E^J)+J\bigl(\Gamma(J,\deg G,d,H+d)\rk[A,B]+\kappa+\deg G\cdot d\bigr).
\]
Then there are $A',B'\in\Endo(V)$ with $A'B'=B'A'$, $A'$ invertible if $\alpha$ holds, $B'$
invertible if $\beta$ holds, and
\[
\deg G\cdot\rk(A-A')\le(1+DH)\dim V+\deg G\cdot\mathrm{Err},\qquad
\deg G\cdot\rk(B-B')\le(1+DH)\dim V+\deg G\cdot\mathrm{Err}.
\]
\end{proposition}
\begin{proof}
Put $T=A-B^D$ and $U=B$, so that $E=P(T;U)$ and $[T,U]=[A,B]$ (\cref{lem:commutator}(j)).
\Cref{lem:structure} gives $W\subseteq V$ and commuting $T',U'\in\Endo(W)$ with (1) to (4), where
(3) reads $\dim V\le\dim W+\mathrm{Err}$. Write $\iota=\iota_W$ and choose a complement $C_0$ of
$W$ in $V$, so that
\begin{equation}\label{eq:monic-core-C}
\dim C_0\le\mathrm{Err}.
\end{equation}
Then $V=W\oplus0\oplus C_0$ (\cref{def:blocksum}), and we put
\[
A'=(T'+U'^D)\oplus1_0\oplus1_{C_0},\qquad B'=U'\oplus1_0\oplus1_{C_0}.
\]
As $T'+U'^D$ commutes with $U'$, \cref{lem:blocksum}(d) gives $A'B'=B'A'$. If $\alpha$ holds,
\cref{lem:structure}(4) with $r=x+y^D$ and \cref{lem:eval-identities}(b) show that $T'+U'^D$ is
invertible, and so is $A'$ by \cref{lem:blocksum}(e); if $\beta$ holds, $r=y$ shows in the same way
that $U'$ and $B'$ are invertible.

Since $d\ge1$, (2) of \cref{lem:structure} gives
\begin{equation}\label{eq:monic-core-U}
\deg G\cdot\rk(B\iota-\iota U')\le\deg G\cdot d\cdot\rk(B\iota-\iota U')\le H\dim W.
\end{equation}
By \cref{lem:blocksum-rank}(c), in which the zero block contributes nothing, and since
$A\iota-\iota(T'+U'^D)=(T\iota-\iota T')+(B^D\iota-\iota U'^D)$ with
$\rk(B^D\iota-\iota U'^D)\le D\rk(B\iota-\iota U')$ (\cref{lem:commutator}(g)), we obtain with
(1) of \cref{lem:structure}, \eqref{eq:monic-core-U} and \eqref{eq:monic-core-C}
\begin{align*}
\deg G\cdot\rk(A-A')&\le\deg G\cdot\bigl(\rk(T\iota-\iota T')+D\rk(B\iota-\iota U')+\dim C_0\bigr)\\
&\le\dim W+DH\dim W+\deg G\cdot\mathrm{Err}\le(1+DH)\dim V+\deg G\cdot\mathrm{Err}.
\end{align*}
In the same way $\rk(B-B')\le\rk(B\iota-\iota U')+\dim C_0$, and
\[
\deg G\cdot\rk(B-B')\le H\dim W+\deg G\cdot\mathrm{Err}\le(1+DH)\dim V+\deg G\cdot\mathrm{Err},
\]
as $H\le DH$ for $D\ge1$.
\end{proof}

\subsection{The sequence statement}

Let $\Sf$ be a setting and $S$ a system over $\Sf$.

\begin{proposition}\label{prop:monic}
Let $D,H,N_d,J\in\mathbb N$ with $D\ge1$, let $\gamma\in\mathbb R$, and let $P_i\in k_i[x][y]$
($i\in\mathbb N$) be such that for $\omega$-almost all $i$: $P_i$ is monic,
$1\le\deg_yP_i\le N_d$, $\deg_xP_i\le H$, $P_i$ is irreducible in $k_i[x][y]$, if $\alpha$ holds
then $P_i$ does not divide $x+y^D$, and if $\beta$ holds then $P_i$ does not divide $y$. Suppose
that $(\rk(P_i(A_i-B_i^D;B_i)^J))_i$ is negligible and that $\lambda^D_S(h)\le\gamma$ for every
sequence of polynomials in one variable $h$. Let $L\in\mathbb N$ with
$(2N_d+D+1)(H+1)+1\le L$ and let $\varepsilon>0$ be real. Then $S$ has commuting approximations at
level
\[
\frac{1+DH}L+J\gamma+(J+1)\varepsilon.
\]
\end{proposition}
\begin{proof}
At each index the proof applies \cref{prop:monic-core} with $G_i=b_L(q_i)$, where $q_i$ is the
product of the resultants that $\alpha$ and $\beta$ require, and with
$\kappa_i=\lfloor(\gamma+\varepsilon)n_i\rfloor$. The main step shows that this $\kappa_i$ bounds
the common kernels for $\omega$-almost all $i$; otherwise a resultant would give a sequence of
polynomials in one variable with too large a kernel.

Write $T_i=A_i-B_i^D$, $E_i=P_i(T_i;B_i)$ and $d_i=\deg_yP_i$. Note that $L\ge1$, and that
$\gamma\ge0$, by \cref{lem:kerdens}(b) applied to the constant sequence $1$ (\cref{def:polyseq}).

\emph{Step 1: the common kernels.} We claim that for $\omega$-almost all $i$, every nonzero
$f\in k_i[x][y]$ with $\deg_yf<d_i$ and $\deg_xf<L$ satisfies
\begin{equation}\label{eq:monic-ker}
\dim\bigl(\ker f(T_i;B_i)\cap\ker E_i\bigr)\le(\gamma+\varepsilon)n_i.
\end{equation}
Suppose not. Call such an $f$ bad at $i$ if it violates \eqref{eq:monic-ker}. By
\cref{lem:choice} there are $f_i\in k_i[x][y]$ that are bad at $i$ for $\omega$-almost all $i$.
Put $N'=L+H+N_d$ and $h_i=\Res(P_i,f_i)$. Whenever the hypotheses on $P_i$ hold and $f_i$ is bad
at $i$, $P_i$ is irreducible and does not divide $f_i$, as $\deg_yf_i<d_i$, so $h_i\ne0$, and
$\deg h_i\le(d_i+\deg_yf_i)(L+H)\le2N_d(L+H)$ (\cref{lem:resultant}(a),(b),(d) with $e=L+H$, as $\deg_xP_i\le H$ and $\deg_xf_i<L$). Hence $h$ is a
sequence of polynomials in one variable, $\lambda^D_S(h)\le\gamma<\gamma+\varepsilon/2$, and, as
$\dim\ker h_i(T_i)\le n_i$ (\cref{lem:kerdens}(a)), \cref{lem:limits}(f) shows that
\begin{equation}\label{eq:monic-h}
\dim\ker h_i(T_i)\le(\gamma+\varepsilon/2)n_i
\end{equation}
for $\omega$-almost all $i$. Whenever the hypotheses on $P_i$ hold and $f_i$ is bad at $i$,
\cref{lem:resultant-kernel} with $Q_1=P_i$ and
$Q_2=f_i$ gives
\[
\dim\bigl(\ker E_i\cap\ker f_i(T_i;B_i)\bigr)\le\dim\ker h_i(T_i)
+\sum_{j<d_i}\rk[f_i(T_i;B_i),B_i^j]+\sum_{j<\deg_yf_i}\rk[E_i,B_i^j].
\]
Both $P_i$ and $f_i$ lie in $\cP_{N'}(k_i)$, so by \cref{lem:eval-bounds}(c) and
\cref{lem:commutator}(j) each of the at most $2N_d$ terms of the two sums is at most
$N_d(N'+1)^3\rk[A_i,B_i]$. With $c_0=2N_d^2(N'+1)^3$,
\begin{equation}\label{eq:monic-res}
\dim\bigl(\ker f_i(T_i;B_i)\cap\ker E_i\bigr)\le\dim\ker h_i(T_i)+c_0\rk[A_i,B_i].
\end{equation}
As $(c_0\rk[A_i,B_i])_i$ is negligible (\cref{def:system}, \cref{lem:negligible}(b), \cref{def:negligible}) and
$n_i>0$ for $\omega$-almost all $i$ (\cref{lem:negligible}(a)), we may fix an $i$ at which the
hypotheses on $P_i$ hold, $f_i$ is bad, \eqref{eq:monic-h} holds, $c_0\rk[A_i,B_i]\le(\varepsilon/4)n_i$
and $n_i>0$. At this $i$, \eqref{eq:monic-res} and \eqref{eq:monic-h} give
\[
(\gamma+\varepsilon)n_i<(\gamma+\varepsilon/2)n_i+(\varepsilon/4)n_i,
\]
a contradiction.

\emph{Step 2: the polynomials $q_i$ and $G_i$.} Let $q^\alpha_i=\Res(P_i,x+y^D)$ if $\alpha$ holds
and $q^\alpha_i=1$ otherwise, let $q^\beta_i=\Res(P_i,y)$ if $\beta$ holds and $q^\beta_i=1$
otherwise, and put $q_i=q^\alpha_iq^\beta_i$. Let $i$ be an index at which the hypotheses on
$P_i$ hold. We have $\deg_y(x+y^D)=D$,
$\deg_x(x+y^D)\le1$, $\deg_yy=1$ and $\deg_xy=0$ by \cref{lem:subst}(d) and \cref{lem:xdeg}(d). If
$\alpha$ holds, \cref{lem:resultant}(a),(d) with $e=H+1$ give $q^\alpha_i\ne0$ and
$\deg q^\alpha_i\le(N_d+D)(H+1)$; if $\beta$ holds, they give $q^\beta_i\ne0$ and
$\deg q^\beta_i\le(N_d+1)(H+1)$. If $\alpha$ or $\beta$ fails, the corresponding factor is $1$, and
these bounds hold trivially. As $k_i[x]$ is an integral domain, $q_i\ne0$,
$\deg q_i=\deg q^\alpha_i+\deg q^\beta_i$ and
\[
\deg q_i\le(2N_d+D+1)(H+1)<L.
\]
Let $G_i=b_L(q_i)$. By \cref{lem:units}(a), $G_i$ is monic of degree $L\ge H+1$. If $\alpha$ holds,
$\Res(P_i,x+y^D)$ divides $q_i$, and the class of $x+y^D$ in every $\cM(G_i,P_i,j)$ is a unit by
\cref{lem:units}(c), as $d_i\ge1$; if $\beta$ holds, the same holds for the class of $y$.

\emph{Step 3: the approximations.} As $\gamma\ge0$, $\kappa_i=\lfloor(\gamma+\varepsilon)n_i\rfloor$
is a natural number at most $(\gamma+\varepsilon)n_i$. Put $\Gamma'=\Gamma(J,L,N_d,H+N_d)$ and
\[
e_i=\rk(E_i^J)+J\Gamma'\rk[A_i,B_i]+JLN_d.
\]
The sequence $e$ is negligible by the hypothesis on $\rk(E_i^J)$, \cref{def:system} and
\cref{lem:negligible}(b),(e), so for $\omega$-almost all $i$ the hypotheses on $P_i$ and the claim
of Step 1 hold and $e_i\le\varepsilon n_i$; let $i$ be any such index. The dimensions in \eqref{eq:monic-ker} are natural numbers, hence at most $\kappa_i$, and with Step 2
\cref{prop:monic-core} applies to $V=X_i$, $A_i$, $B_i$, $D$, $P_i$, $H$, $J$, $G_i$, $\kappa_i$,
$\alpha$ and $\beta$. It gives $A',B'\in\Endo(X_i)$ with $A'B'=B'A'$, $A'$ invertible if $\alpha$
holds, $B'$ invertible if $\beta$ holds, and
\[
L\rk(A_i-A')\le(1+DH)\dim X_i+L\,\mathrm{Err}_i,\qquad L\rk(B_i-B')\le(1+DH)\dim X_i+L\,\mathrm{Err}_i,
\]
where $\mathrm{Err}_i=\rk(E_i^J)+J\bigl(\Gamma(J,L,d_i,H+d_i)\rk[A_i,B_i]+\kappa_i+Ld_i\bigr)$. By
\cref{lem:good}(f), as $d_i\le N_d$, $H+d_i\le H+N_d$ and $Ld_i\le LN_d$, $\mathrm{Err}_i\le e_i+J\kappa_i\le\varepsilon n_i+J(\gamma+\varepsilon)n_i$.
As $\dim X_i\le n_i$, dividing by $L$ shows that both $\rk(A_i-A')$ and $\rk(B_i-B')$ are at most
\[
\Bigl(\frac{1+DH}L+J\gamma+(J+1)\varepsilon\Bigr)n_i.
\]
Thus $A',B'$ is a commuting approximation of $S$ at $i$ within this bound for $\omega$-almost all
$i$ (\cref{def:approx}).
\end{proof}

%% file: sections/relation.tex
We show that an admissible system is approximable as soon as a sequence of polynomials of bounded
degree evaluates to endomorphisms of negligible rank. For an irreducible relation, the substitution
$x\mapsto x+y^D$ makes the relation monic in $y$, and the splitting of \cref{sec:fitting} for a
polynomial in $A-B^D$ separates the situation of \cref{sec:monic} from that of \cref{sec:finite}.
The general case follows by induction on $\nu$, splitting off one irreducible factor at a time.
Throughout, $\Sf$ is a setting and $S$ a system over $\Sf$.

\subsection{One irreducible relation}

\begin{lemma}\label{lem:degenerate}
Let $S$ be admissible and $J\in\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item If $\alpha$ holds and $(\rk(A_i^J))_i$ is negligible, then $S$ is approximable.
\item If $\beta$ holds and $(\rk(B_i^J))_i$ is negligible, then $S$ is approximable.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By \cref{lem:kernel}(a) and \cref{lem:kernel-powers}(c),
$\dim X_i=\rk(A_i^J)+\dim\ker A_i^J\le\rk(A_i^J)+J\dim\ker A_i$ for every $i$. Under $\alpha$ the
sequence $(\dim\ker A_i)_i$ is negligible since $S$ is admissible, so $(\dim X_i)_i$ is negligible
and $S$ is approximable by \cref{lem:approx-basic}(c). Part (b) follows symmetrically, with $B_i$
and $\beta$.
\end{proof}

\begin{proposition}\label{prop:irr-main}
Let $S$ be admissible, let $p$ be a sequence of polynomials such that $p_i$ is irreducible for
$\omega$-almost all $i$, and let $J\in\mathbb N$ with $J\ge1$ be such that $(\rk(p_i(A_i;B_i)^J))_i$
is negligible. Suppose that if $\alpha$ holds, then $p_i$ does not divide $x$ for $\omega$-almost
all $i$, and if $\beta$ holds, then $p_i$ does not divide $y$ for $\omega$-almost all $i$. Then $S$
is approximable.
\end{proposition}
\begin{proof}
The substitution $x\mapsto x+y^{N+1}$ followed by scalar normalisation turns $p_i$ into a monic
irreducible relation $P_i$ for the pair $(A_i-B_i^{N+1},B_i)$. We then fix a polynomial $g_i$ in one
variable whose kernel at $A_i-B_i^{N+1}$ is nearly as large as possible, split $X_i$ by
\cref{prop:fitting} applied to $g_i(A_i-B_i^{N+1})$, apply \cref{prop:monic} on the subspace $V_i$,
on which $g_i(A_i-B_i^{N+1})$ is injective for $\omega$-almost all $i$, and \cref{prop:finite} on the
kernel of a power of $g_i(A_i-B_i^{N+1})$, and combine the two by \cref{prop:blocksum-approx}.

\Cref{prop:monic,prop:finite} require a relation that is monic in $y$. Their proofs work in the
quotient algebras $\cM(G,P,j)$ for various monic $G\in k[x]$ of positive degree, and monicity ensures that
\cref{lem:quotient-basis} applies uniformly after reduction modulo $G$: the class of a monic
$P$ in $(k[x]/(G))[y]$ is again monic of degree $\deg_yP$, for every monic $G$ with $\deg G>0$. For $p\in\cP_N(k)$ and
$D=N+1$, the substitution $\sigma_D$ maps $x^ay^b$ with $a,b\le N$ to $(x+y^D)^ay^b$, of degree
$Da+b$ in $y$; these degrees are distinct because $b<D$, so the leading coefficient in $y$ of
$\sigma_D(p)$ is a nonzero constant when $p\ne0$.

\emph{Step 1: the monic relation.} Choose $N\in\mathbb N$ such that $p_i\in\cP_N(k_i)$ and
$p_i\ne0$ for $\omega$-almost all $i$, and put $D=N+1$, $N_d=(N+1)N+N$ and
$T_i=A_i-B_i^D\in\Endo(X_i)$ for every $i$. Let $I_1\in\omega$ be the set of $i$ such that
$p_i\in\cP_N(k_i)$, $p_i\ne0$, $p_i$ is irreducible, $p_i$ does not divide $x$ if $\alpha$ holds,
and $p_i$ does not divide $y$ if $\beta$ holds. For $i\in I_1$ the irreducible $p_i$ is not a
constant, and \cref{lem:lead} gives $c_i\in k_i$ with $c_i\ne0$ such that $c_i\sigma_D(p_i)$ is
monic, $1\le\deg_y\sigma_D(p_i)\le N_d$ and $\deg_x\sigma_D(p_i)\le N$. For $i\notin I_1$ put
$c_i=1$. For every $i$ let
\[
P_i=c_i\,\sigma_D(p_i)\in k_i[x][y].
\]
We claim that for every $i\in I_1$:
\begin{enumerate}[label=(\roman*)]
\item $P_i$ is monic, $1\le\deg_yP_i\le N_d$ and $\deg_xP_i\le N$; in particular
  $P_i\in\cP_{N_d}(k_i)$;
\item $P_i$ is irreducible in $k_i[x][y]$;
\item if $\alpha$ holds, then $P_i$ does not divide $x+y^D$; if $\beta$ holds, then $P_i$ does not
  divide $y$.
\end{enumerate}
Multiplication by $c_i\ne0$ changes no degree, which gives (i), and $P_i$ is associated with
$\sigma_D(p_i)$, which is irreducible by \cref{lem:subst}(b), which gives (ii). For (iii), since $P_i$
is associated with $\sigma_D(p_i)$, $x+y^D=\sigma_D(x)$ and $y=\sigma_D(y)$, \cref{lem:subst}(b)
shows the following. If $\alpha$ holds, divisibility of $x+y^D$ by $P_i$ would imply $p_i\mid x$. If
$\beta$ holds, divisibility of $y$ by $P_i$ would imply $p_i\mid y$. Both implications contradict
the corresponding defining condition of $I_1$.

\emph{Step 2: the rank of the monic relation.} Put
\[
K=(N+1)^2N\cdot N(N+2)\bigl(N(N+2)+1\bigr)^4.
\]
Let $i\in I_1$. By \cref{lem:eval-identities}(c), $P_i(T_i;B_i)=c_i\,\sigma_D(p_i)(T_i;B_i)$, so
$\rk(P_i(T_i;B_i)^J)=\rk(\sigma_D(p_i)(T_i;B_i)^J)$ by \cref{lem:commutator}(i) as $c_i\ne0$;
\cref{lem:subst-eval} for $p_i\in\cP_N(k_i)$ and \cref{lem:commutator}(f) for the $J$-th power give
\begin{equation}\label{eq:irr-rank}
\rk\bigl(P_i(T_i;B_i)^J\bigr)\le\rk\bigl(p_i(A_i;B_i)^J\bigr)+J\,K\rk[A_i,B_i].
\end{equation}
Both terms on the right are negligible, so
\begin{equation}\label{eq:irr-negl}
\bigl(\rk(P_i(T_i;B_i)^J)\bigr)_i\text{ is negligible.}
\end{equation}

\emph{Step 3: the choice of $g$.} Let $\tau>0$; we show that $S$ has commuting approximations at
level $\tau$. Put $\gamma=\tau/(4J)$. The values of $\lambda^D_S$ form a nonempty set (the constant
sequence $1$ is a sequence of polynomials in one variable), bounded above by \cref{lem:kerdens}(b),
so there is a sequence of polynomials in one variable $g$ with
$\sup\lambda^D_S-\gamma<\lambda^D_S(g)$. Let $N_g\in\mathbb N$ be such that $\deg g_i\le N_g$ and
$g_i\ne0$ for $\omega$-almost all $i$.

\emph{Step 4: the splitting.} Put $Q_i=g_i(T_i)\in\Endo(X_i)$. By \cref{lem:seq-eval}(b) with
$m=N_g+1$, the sequence $(\rk[Q_i,A_i]+\rk[Q_i,B_i])_i$ is negligible. Let $V_i$ and $\theta$ be
given by \cref{prop:fitting} for the endomorphisms $Q_i$, choose $e\in\mathbb N$ with $e\ge1$ and
$\theta_e<\tau/16$, and let $Z_i,C_i$ be given by \cref{prop:fitting}(3) with $e$ in place of $J$.
Thus $X_i=Z_i\oplus(V_i+C_i)$ and $X_i=V_i\oplus(Z_i+C_i)$ for every $i$, $Z_i=\ker Q_i^e$ for
$\omega$-almost all $i$, the defects of $A_i$ and $B_i$ at $V_i$ and at $Z_i$ form negligible
sequences (\cref{prop:fitting}(1),(3) and \cref{lem:negligible}(d)), and, with $\varepsilon_1=\tau/16$ for the $\varepsilon$ of \cref{prop:fitting}(3),
\begin{equation}\label{eq:irr-C}
\dim C_i\le(\theta_e+\tau/16)\,n_i\quad\text{for $\omega$-almost all $i$.}
\end{equation}
For $F\in\Endo(X_i)$ we write $F_{V_i}$ for the compression of $F$ to $V_i$ along $Z_i+C_i$ and
$F_{Z_i}$ for the compression of $F$ to $Z_i$ along $V_i+C_i$. Let $S_V=S|_{V,Z+C}$ and
$S_Z=S|_{Z,V+C}$; they are systems over $\Sf$ by \cref{lem:restrict}(a), with the endomorphisms
$(A_i)_{V_i},(B_i)_{V_i}$ and $(A_i)_{Z_i},(B_i)_{Z_i}$ respectively.

\emph{Step 5: the system $S_V$.} By \cref{prop:fitting}(2) with exponent $1$,
$\ker Q_i\cap V_i=0$ for $\omega$-almost all $i$. Since
$\sup\lambda^D_S-\gamma<\lambda^D_S(g)$, \cref{prop:selection}(b), applied with the complements
$Z_i+C_i$ of $V_i$, gives
\begin{equation}\label{eq:irr-sel}
\lambda^D_{S_V}(u)<\gamma\quad\text{for every sequence of polynomials in one variable $u$.}
\end{equation}
By \eqref{eq:irr-negl} and \cref{lem:seq-eval}(d), applied with $Y_i=V_i$, $Y'_i=Z_i+C_i$,
$f_i=P_i$ and the bound $N_d$ (Step 1(i)), the sequence
\[
\Bigl(\rk\bigl(P_i\bigl((A_i)_{V_i}-((B_i)_{V_i})^D;(B_i)_{V_i}\bigr)^J\bigr)\Bigr)_i
\]
is negligible. Choose $L\in\mathbb N$ with $L\ge(2N_d+D+1)(N+1)+1$ and $L>8(1+DN)/\tau$, and put
$\varepsilon_2=\tau/(8(J+1))$. \Cref{prop:monic}, applied to $S_V$ with $D$, $H=N$, the bound
$N_d$, the exponent $J$, the number $\gamma$, the polynomials $P_i$, this $L$ and $\varepsilon_2$
for its $\varepsilon$ (its hypotheses are Step 1, the negligible sequence above and
\eqref{eq:irr-sel}), shows that $S_V$ has commuting approximations at level
\[
\frac{1+DN}{L}+J\gamma+(J+1)\varepsilon_2<\frac\tau8+\frac\tau4+\frac\tau8=\frac\tau2,
\]
hence at level $\tau/2$ by \cref{lem:approx-basic}(a).

\emph{Step 6: the system $S_Z$.} The system $S_Z$ is admissible by \cref{lem:restrict}(b).
\Cref{prop:finite} requires an exact relation $g_i^h(A-B^D)=0$ in the first sheared coordinate,
which we obtain with $h=e$. For $\omega$-almost all $i$ we have $Z_i=\ker Q_i^e$, and then the compression $(T_i)_{Z_i}$
satisfies this relation exactly, with $g_i$ normalised to be monic as below. The sheared coordinate $(A_i)_{Z_i}-((B_i)_{Z_i})^D$ of the compressed pair differs
from $(T_i)_{Z_i}$ by a map of rank at most $D\dfc(B_i,Z_i)$. We therefore correct the first
compressed matrix before applying \cref{prop:finite}. For every $i$ put
\[
\bar A_i=(T_i)_{Z_i}+\bigl((B_i)_{Z_i}\bigr)^D\in\Endo(Z_i),
\qquad\text{so that}\qquad
\bar A_i-\bigl((B_i)_{Z_i}\bigr)^D=(T_i)_{Z_i}.
\]
By \cref{lem:compression}(a),(c),
\[
\rk\bigl((A_i)_{Z_i}-\bar A_i\bigr)=\rk\bigl((B_i^D)_{Z_i}-((B_i)_{Z_i})^D\bigr)\le D\dfc(B_i,Z_i),
\]
which is negligible. Let $S'$ be the perturbation of $S_Z$ in which $(A_i)_{Z_i}$ is replaced by
$\bar A_i$ and $(B_i)_{Z_i}$ is kept (\cref{def:perturb}). It is an admissible system over $\Sf$ by
\cref{lem:perturb}(a),(b), and by \cref{lem:perturb}(e) it suffices to show that $S'$ is approximable.

The exact relation. Let $I_2\in\omega$ be the set of $i$ with $g_i\ne0$, $\deg g_i\le N_g$ and
$Z_i=\ker Q_i^e$, and put $g'_i=\lc(g_i)^{-1}g_i\in k_i[x]$ for every $i$ (with $0^{-1}=0$). Let
$i\in I_2$. Then $g'_i$ is monic of degree at most $N_g$. Since $Q_i^e=(g_i^e)(T_i)$ commutes with
$T_i$, \cref{lem:defect-commutator} gives $\dfc(T_i,Z_i)=0$, so by \cref{lem:eval-compress}(a)
evaluation of $r_i=(g'_i)^e$ commutes with compression to $Z_i$:
$r_i((T_i)_{Z_i})=r_i(T_i)_{Z_i}$. As $r_i(T_i)=\lc(g_i)^{-e}Q_i^e$ vanishes on $Z_i$, its
compression to $Z_i$ is zero, so
\begin{equation}\label{eq:irr-exact}
(g'_i)^e\bigl(\bar A_i-((B_i)_{Z_i})^D\bigr)=(g'_i)^e\bigl((T_i)_{Z_i}\bigr)=0
\qquad\text{for all $i\in I_2$.}
\end{equation}

The rank condition. By \cref{lem:defect}(f), $\dfc(T_i,Z_i)\le\dfc(A_i,Z_i)+D\dfc(B_i,Z_i)$, so
$(\dfc(T_i,Z_i))_i$ is negligible. Compression does not increase the rank
(\cref{lem:compression}(b)), so $(\rk((P_i(T_i;B_i)^J)_{Z_i}))_i$ is negligible by
\eqref{eq:irr-negl}, and \cref{lem:seq-eval}(c), applied with $Y_i=Z_i$, $Y'_i=V_i+C_i$, $F_i=T_i$,
$G_i=B_i$, $f_i=P_i$ and the bound $N_d$, together with the definition of $\bar A_i$, shows that
\[
\Bigl(\rk\bigl(P_i\bigl(\bar A_i-((B_i)_{Z_i})^D;(B_i)_{Z_i}\bigr)^J\bigr)\Bigr)_i
\text{ is negligible.}
\]

\Cref{prop:finite}, applied to $S'$ with $D$, the bound $N'=\max(N_g,N_d)$, the exponent $e$ in
place of $h$, the exponent $J$ and the polynomials $g'_i$ and $P_i$ (its hypotheses hold for
$i\in I_1\cap I_2$ by Step 1(i), \eqref{eq:irr-exact} and the negligible sequence above), shows that
$S'$ is approximable. Hence so is $S_Z$, and in particular $S_Z$ has commuting approximations at
level $\tau/8$.

\emph{Step 7: the block sum.} We apply \cref{prop:blocksum-approx} with $Z_{1,i}=V_i$,
$Z_{2,i}=Z_i$, the subspaces $C_i$, $\tau_1=\tau/2$, $\tau_2=\tau/8$, $\theta=\theta_e+\tau/16$ and
$\varepsilon_3=\tau/8$ for its $\varepsilon$; its hypotheses
are Steps 4 to 6 and \eqref{eq:irr-C}. Since $\theta_e<\tau/16$, the system $S$ has commuting
approximations at level
\[
\frac\tau2+\frac\tau8+\Bigl(\theta_e+\frac\tau{16}\Bigr)+\frac\tau8
<\frac\tau2+\frac\tau8+\frac\tau{16}+\frac\tau{16}+\frac\tau8=\frac{7\tau}8<\tau,
\]
hence at level $\tau$ by \cref{lem:approx-basic}(a). As $\tau>0$ was arbitrary, $S$ is approximable.
\end{proof}

\begin{proposition}\label{prop:irr}
Let $S$ be admissible, let $p$ be a sequence of polynomials such that $p_i$ is irreducible for
$\omega$-almost all $i$, and let $J\in\mathbb N$ with $J\ge1$ be such that $(\rk(p_i(A_i;B_i)^J))_i$
is negligible. Then $S$ is approximable.
\end{proposition}
\begin{proof}
If $\alpha$ holds and $p_i$ divides $x$ for $\omega$-almost all $i$, then $p_i=c_ix$ with
$c_i\in k_i$, $c_i\ne0$, for $\omega$-almost all $i$ by \cref{lem:divisors}(c). For these $i$,
$p_i(A_i;B_i)=c_iA_i$ by \cref{lem:eval-identities}(b),(c), so $\rk(A_i^J)=\rk(p_i(A_i;B_i)^J)$ by
\cref{lem:commutator}(i); hence $(\rk(A_i^J))_i$ is negligible by \cref{lem:negligible}(c), and $S$
is approximable by \cref{lem:degenerate}(a). If $\beta$ holds and $p_i$ divides $y$ for
$\omega$-almost all $i$, the same argument with $p_i(A_i;B_i)=c_iB_i$ shows that $(\rk(B_i^J))_i$ is
negligible, and \cref{lem:degenerate}(b) applies. Otherwise, since $\omega$ is an ultrafilter, the
non-divisibility hypotheses of \cref{prop:irr-main} hold, and that proposition applies.
\end{proof}

\subsection{Several factors}

\begin{lemma}\label{lem:factor}
Let $V=Z\oplus C$, let compressions be taken along $C$, let $A,B\in\Endo(V)$, $d_A=\dfc(A,Z)$,
$d_B=\dfc(B,Z)$, $N\in\mathbb N$ and $p,q'\in\cP_N(k)$. Then
\begin{multline*}
\rk q'(A_Z;B_Z)\le\rk(pq')(A;B)+\dim(\ker p(A;B)\cap Z)+N(N+1)^4\rk[A_Z,B_Z]\\
+(2N+1)\bigl(4Nd_B+(2N+1)^2d_A\bigr)+(N+1)\bigl((N+1)^2d_A+Nd_B\bigr)+(N+1)\bigl(2Nd_B+(N+1)^2d_A\bigr).
\end{multline*}
\end{lemma}
\begin{proof}
Put $P=p(A_Z;B_Z)$ and $Q=q'(A_Z;B_Z)$. By \cref{lem:kernel}(e),
\begin{equation}\label{eq:factor-1}
\rk Q\le\rk(PQ)+\dim\ker P.
\end{equation}
By \cref{lem:eval-bounds}(b) on $Z$,
\begin{equation}\label{eq:factor-2}
\rk(PQ)\le N(N+1)^4\rk[A_Z,B_Z]+\rk\bigl((pq')(A_Z;B_Z)\bigr).
\end{equation}
Since $pq'\in\cP_{2N}(k)$ (\cref{lem:degree-bounds}(d)), the second inequality of
\cref{lem:eval-compress}(b) and \cref{lem:compression}(b) give
\begin{equation}\label{eq:factor-3}
\rk\bigl((pq')(A_Z;B_Z)\bigr)\le(2N+1)\bigl(4Nd_B+(2N+1)^2d_A\bigr)+\rk(pq')(A;B),
\end{equation}
and the third inequality of \cref{lem:eval-compress}(b) for $p$ gives
\begin{equation}\label{eq:factor-4}
\dim\ker P\le\dim(\ker p(A;B)\cap Z)+(N+1)\bigl((N+1)^2d_A+Nd_B\bigr)
+(N+1)\bigl(2Nd_B+(N+1)^2d_A\bigr).
\end{equation}
Combining \eqref{eq:factor-1} to \eqref{eq:factor-4} gives the assertion.
\end{proof}

\begin{lemma}\label{lem:const}
Let $q$ be a sequence of polynomials with $\nu(q_i)=0$ for $\omega$-almost all $i$ and
$(\rk q_i(A_i;B_i))_i$ negligible. Then $S$ is approximable.
\end{lemma}
\begin{proof}
For $\omega$-almost all $i$, $q_i$ is a nonzero constant $c_i$ by \cref{lem:nu}(d), so
$q_i(A_i;B_i)=c_i1_{X_i}$ has rank $\dim X_i$. Hence $(\dim X_i)_i$ is negligible and $S$ is
approximable by \cref{lem:approx-basic}(c).
\end{proof}

\begin{proposition}\label{prop:induction}
Let $M\in\mathbb N$. For every admissible system $S$ over $\Sf$ and every sequence of polynomials
$q$ with $\nu(q_i)\le M$ for $\omega$-almost all $i$ and $(\rk q_i(A_i;B_i))_i$ negligible, $S$ is
approximable.
\end{proposition}
\begin{proof}
We argue by induction on $M$, the statement for $M$ being about all admissible systems over the
fixed setting $\Sf$. In the inductive step we split off an irreducible factor $p_i$ of $q_i$ and
apply \cref{prop:fitting} to $p_i(A_i;B_i)$: on the subspace $V_i$, on which $p_i(A_i;B_i)$ is
injective for $\omega$-almost all $i$, the remaining factor gives a relation of smaller $\nu$, and on
the kernel of a power of $p_i(A_i;B_i)$ we apply \cref{prop:irr}.

The case $M=0$ is \cref{lem:const}. Assume the statement for $M$, and let $S$ be admissible and $q$
a sequence of polynomials with $\nu(q_i)\le M+1$ for $\omega$-almost all $i$ and
$(\rk q_i(A_i;B_i))_i$ negligible. If $\nu(q_i)=0$ for $\omega$-almost all $i$, \cref{lem:const}
applies; otherwise, $\omega$ being an ultrafilter, $\nu(q_i)\ne0$ for $\omega$-almost all $i$.

\emph{The factorisation.} Let $N\in\mathbb N$ be such that $q_i\in\cP_N(k_i)$ and $q_i\ne0$ for
$\omega$-almost all $i$. If $q_i\ne0$ and $\nu(q_i)\ne0$, then $q_i$ is not a unit (\cref{lem:nu}(d)),
and since in the noetherian domain $k_i[x][y]$ every nonzero non-unit has an irreducible divisor,
there are $p_i,q'_i$ with $p_i$ irreducible and $q_i=p_iq'_i$. For the other $i$ put $p_i=x$ and
$q'_i=1$. For $\omega$-almost all $i$ we have $q_i\in\cP_N(k_i)$, $q_i\ne0$ and
$1\le\nu(q_i)\le M+1$, and for such $i$, \cref{lem:nu}(b),(c),(d) give
\[
\nu(p_i)+\nu(q'_i)=\nu(q_i)\le\min(2N,M+1),\qquad\nu(p_i)\ge1,
\]
so $\nu(q'_i)\le M$ and, by \cref{lem:nu}(c) and \cref{lem:degree-bounds}(a),
$p_i,q'_i\in\cP_{2N}(k_i)$. Thus $p$ and $q'$ are sequences of polynomials with the bound $2N$,
$p_i$ is irreducible and $\nu(q'_i)\le M$ for $\omega$-almost all $i$.

\emph{The splitting.} Put $Q_i=p_i(A_i;B_i)$. By \cref{lem:seq-eval}(a),
$(\rk[Q_i,A_i]+\rk[Q_i,B_i])_i$ is negligible. Let $V_i$ and $\theta$ be given by
\cref{prop:fitting} for the endomorphisms $Q_i$. We show that $S$ is approximable by
\cref{lem:approx-basic}(b). Let $\tau>0$, choose $J\in\mathbb N$ with $J\ge1$ and
$\theta_J<\tau/4$, and let $Z_i,C_i$ be given by \cref{prop:fitting}(3) for this $J$: thus
$X_i=Z_i\oplus(V_i+C_i)$ and $X_i=V_i\oplus(Z_i+C_i)$ for every $i$, $Z_i=\ker Q_i^J$ for
$\omega$-almost all $i$, the defects of $A_i$ and $B_i$ at $V_i$ and at $Z_i$ form negligible
sequences (\cref{prop:fitting}(1),(3) and \cref{lem:negligible}(d)), and, taking $\varepsilon=\tau/8$, $\dim C_i\le(\theta_J+\tau/8)n_i$ for $\omega$-almost
all $i$. For $F\in\Endo(X_i)$ we write $F_{V_i}$ for the compression of $F$ to $V_i$ along
$Z_i+C_i$ and $F_{Z_i}$ for the compression of $F$ to $Z_i$ along $V_i+C_i$. Let
$S_V=S|_{V,Z+C}$ and $S_Z=S|_{Z,V+C}$; they are admissible systems over $\Sf$ by
\cref{lem:restrict}(a),(b).

\emph{The system $S_V$.} For $\omega$-almost all $i$ the conditions of the factorisation hold and
$\ker Q_i\cap V_i=0$ (\cref{prop:fitting}(2) with exponent $1$). For these $i$, \cref{lem:factor}
on $X_i=V_i\oplus(Z_i+C_i)$ with the bound $2N$ and the polynomials $p_i,q'_i$ gives, with
constants $c_1,c_2,c_3$ depending only on $N$,
\[
\rk q'_i\bigl((A_i)_{V_i};(B_i)_{V_i}\bigr)
\le\rk q_i(A_i;B_i)+c_1\rk\bigl[(A_i)_{V_i},(B_i)_{V_i}\bigr]
+c_2\dfc(A_i,V_i)+c_3\dfc(B_i,V_i).
\]
Every term on the right forms a negligible sequence, so the left-hand side does, and the induction
hypothesis applied to $S_V$ and $q'$ shows that $S_V$ is approximable. In particular $S_V$ has
commuting approximations at level $\tau/8$.

\emph{The system $S_Z$.} For $\omega$-almost all $i$ we have $Z_i=\ker Q_i^J$, so $Q_i^J$ vanishes on
$Z_i$ and $(Q_i^J)_{Z_i}=0$. By \cref{lem:seq-eval}(c), applied with $Y_i=Z_i$, $Y'_i=V_i+C_i$,
$F_i=A_i$, $G_i=B_i$, $f_i=p_i$ and the bound $2N$, the sequence
$(\rk(p_i((A_i)_{Z_i};(B_i)_{Z_i})^J))_i$ is negligible, and \cref{prop:irr} applied to $S_Z$ and $p$
shows that $S_Z$ is approximable. In particular $S_Z$ has commuting approximations at level
$\tau/8$.

\emph{The block sum.} By \cref{prop:blocksum-approx} with $Z_{1,i}=V_i$, $Z_{2,i}=Z_i$, the
subspaces $C_i$, $\tau_1=\tau_2=\tau/8$, $\theta=\theta_J+\tau/8$ and $\varepsilon=\tau/8$, the system
$S$ has commuting approximations at level
\[
\frac\tau8+\frac\tau8+\Bigl(\theta_J+\frac\tau8\Bigr)+\frac\tau8=\theta_J+\frac\tau2<\frac{3\tau}4.
\]
Since $\tau>0$ was arbitrary, \cref{lem:approx-basic}(b) shows that $S$ is approximable.
\end{proof}

\begin{proposition}\label{prop:relation}
Let $S$ be admissible and let $q$ be a sequence of polynomials such that $(\rk q_i(A_i;B_i))_i$ is
negligible. Then $S$ is approximable.
\end{proposition}
\begin{proof}
Choose $N\in\mathbb N$ with $q_i\in\cP_N(k_i)$ for $\omega$-almost all $i$; for these $i$,
$\nu(q_i)\le2N$ by \cref{lem:nu}(c), and \cref{prop:induction} with $M=2N$ applies.
\end{proof}

%% file: sections/main.tex
We combine the results of the previous sections. The sequence statement \cref{thm:seq} follows from
the splitting for one polynomial of nearly maximal kernel density, the statement for pairs without
relations on one part and the statement for polynomial relations on the other. \Cref{thm:main}
follows from \cref{thm:seq} by contradiction.

\subsection{The sequence statement}

\begin{theorem}\label{thm:seq}
Let $\Sf$ be a setting. Every admissible system over $\Sf$ is approximable.
\end{theorem}
\begin{proof}
Let $S=(X_i,A_i,B_i)$ be an admissible system over $\Sf$. We choose a sequence of polynomials $f$
whose value $\lambda_S(f)$ is close to $\sup\lambda_S$ and split $X_i$, up to a subspace of small
dimension, into a part $V_i$ and the kernel $Z_i$ of a fixed power of $f_i(A_i;B_i)$, where for each
fixed $j\ge1$ the restriction of $f_i(A_i;B_i)^j$ to $V_i$ is injective for $\omega$-almost all $i$.
On $V_i$ no sequence of polynomials has a large kernel, and \cref{prop:free} applies; on $Z_i$ a
power of $f$ is a relation, and \cref{prop:relation} applies. The two approximations are combined by
\cref{prop:blocksum-approx}.

By \cref{lem:approx-basic}(b) it suffices to show that for every real $\tau>0$ there is a real
$\tau'\le\tau$ such that $S$ has commuting approximations at level $\tau'$. Fix a real $\tau>0$.

\emph{Step 1: the polynomial.} The set of values of $\lambda_S$ contains the value of the constant
sequence $f_i=1$ and is bounded above by \cref{lem:kerdens}(b), so there is a sequence of
polynomials $f$ with
\begin{equation}\label{eq:seq-f}
\sup\lambda_S-\tau/4<\lambda_S(f).
\end{equation}
By \cref{def:polyseq} there is $N\in\mathbb N$ such that $f_i\in\cP_N(k_i)$ and $f_i\ne0$ for
$\omega$-almost all $i$. Put $Q_i=f_i(A_i;B_i)\in\Endo(X_i)$.

\emph{Step 2: the splitting.} By \cref{lem:seq-eval}(a) the sequence
$(\rk[Q_i,A_i]+\rk[Q_i,B_i])_i$ is negligible, and \cref{prop:fitting} applied to $(Q_i)_i$ gives
subspaces $V_i\subseteq X_i$ and $\theta\colon\mathbb N\to\mathbb R$ with $\theta_J\to0$ and with
the properties (1), (2) and (3) of \cref{prop:fitting}. By (1) and \cref{lem:negligible}(d) the
sequences $(\dfc(A_i,V_i))_i$ and $(\dfc(B_i,V_i))_i$ are negligible.

Fix $J\ge1$ with $\theta_J<\tau/8$. Property (3) for this $J$ gives subspaces $Z_i,C_i\subseteq X_i$
with
\begin{equation}\label{eq:seq-decomp}
X_i=Z_i\oplus(V_i+C_i),\qquad X_i=V_i\oplus(Z_i+C_i)
\end{equation}
for every $i$, with $Z_i=\ker Q_i^J$ for $\omega$-almost all $i$, with $(\dfc(A_i,Z_i))_i$ and
$(\dfc(B_i,Z_i))_i$ negligible (\cref{lem:negligible}(d)), and with $\dim C_i\le(\theta_J+\varepsilon)n_i$
for $\omega$-almost all $i$, for every real $\varepsilon>0$. By \eqref{eq:seq-decomp} and
\cref{lem:restrict}(a) the restrictions $S_V=S|_{V,Z+C}$ and $S_Z=S|_{Z,V+C}$ are systems over $\Sf$.

\emph{Step 3: the part $V$.} By property (2) of \cref{prop:fitting} with $J=1$ we have
$\ker Q_i\cap V_i=0$ for $\omega$-almost all $i$. Together with \eqref{eq:seq-f}, the second
decomposition in \eqref{eq:seq-decomp} and the negligibility of the defects on $V_i$,
\cref{prop:selection}(a) with $\eta=\tau/4$ gives $\lambda_{S_V}(g)<\tau/4$ for every sequence of
polynomials $g$. Choose $L\in\mathbb N$ with $L>8/\tau$; then $L\ge1$ and
\begin{equation}\label{eq:seq-L}
1/L<\tau/8.
\end{equation}
\Cref{prop:free} applied to $S_V$ with $\eta=\tau/4$, this $L$ and $\varepsilon=\tau/8$ shows that
$S_V$ has commuting approximations at level
\[
\tau_1=\tau/4+1/L+\tau/8.
\]

\emph{Step 4: the part $Z$.} Write $F_i=(A_i)_{Z_i,V_i+C_i}$ and $G_i=(B_i)_{Z_i,V_i+C_i}$, and take
all compressions to $Z_i$ along $V_i+C_i$. We pass through the three operators
\[
(Q_i^J)_{Z_i},\qquad f_i(F_i;G_i)^J,\qquad (f_i^J)(F_i;G_i)
\]
on $Z_i$. The first is $0$ whenever $Z_i=\ker Q_i^J$, by \cref{lem:compression}(a), so its rank is $0$ for
$\omega$-almost all $i$ and $(\rk((Q_i^J)_{Z_i}))_i$ is negligible by \cref{lem:rank}(a) and
\cref{lem:negligible}(e), (c); hence \cref{lem:seq-eval}(c), applied with $A_i,B_i$ in the roles of its $F_i,G_i$ and with $Y_i=Z_i$,
$Y'_i=V_i+C_i$, shows that $(\rk(f_i(F_i;G_i)^J))_i$ is negligible. For every $i$ with
$f_i\in\cP_N(k_i)$, \cref{lem:eval-bounds}(e) over $k_i$ on $Z_i$ and subadditivity of the rank give
\[
\rk\bigl((f_i^J)(F_i;G_i)\bigr)\le\rk\bigl(f_i(F_i;G_i)^J\bigr)+J\cdot JN(JN+1)^4\rk[F_i,G_i].
\]
Since $S_Z$ is a system, $(\rk((f_i^J)(F_i;G_i)))_i$ is negligible by \cref{lem:negligible}(b), (c).

The family $f^J=(f_i^J)_i$ is a sequence of polynomials, since for $\omega$-almost all $i$ we have
$f_i^J\in\cP_{JN}(k_i)$ by \cref{lem:degree-bounds}(d) and $f_i^J\ne0$ because $k_i[x][y]$ is
an integral domain. Since $S$ is admissible, the system $S_Z$ is admissible by
\cref{lem:restrict}(b), and \cref{prop:relation} applied to $S_Z$ and $q=f^J$ shows that $S_Z$ is approximable; in particular it has commuting approximations at level
$\tau_2=\tau/8$.

\emph{Step 5: the block sum.} By property (3) of \cref{prop:fitting} with $\varepsilon=\tau/8$ we
have $\dim C_i\le(\theta_J+\tau/8)n_i$ for $\omega$-almost all $i$. \Cref{prop:blocksum-approx}
with $Z_{1,i}=V_i$, $Z_{2,i}=Z_i$, the subspaces $C_i$, $\theta=\theta_J+\tau/8$ and
$\varepsilon=\tau/8$, whose hypotheses are given by Steps 2 to 4 and the bound just stated, shows that $S$ has commuting approximations
at level
\[
\tau'=\Bigl(\frac\tau4+\frac1L+\frac\tau8\Bigr)+\frac\tau8+\Bigl(\theta_J+\frac\tau8\Bigr)
+\frac\tau8<\tau,
\]
by \eqref{eq:seq-L} and $\theta_J<\tau/8$. Hence $S$ is approximable by \cref{lem:approx-basic}(b).
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:main}}{Theorem 1.1}}

\begin{lemma}\label{lem:matrices}
For $M\in M_n(k)$ let $L_M\in\Endo(k^n)$ be the endomorphism $v\mapsto Mv$. Then
$\rk L_M=\rank M$.
\end{lemma}
\begin{proof}
The image of $L_M$ is the span of the columns of $M$.
\end{proof}

We also use the standard fact that $M\mapsto L_M$ is an isomorphism of $k$-algebras
$M_n(k)\to\Endo(k^n)$, whose inverse sends an endomorphism to its matrix in the standard basis. In
particular $L_{MM'}=L_ML_{M'}$ and $L_{M-M'}=L_M-L_{M'}$, the map $M\mapsto L_M$ is injective, and
$M$ is invertible if and only if $L_M$ is invertible.

\begin{proof}[Proof of \cref{thm:main}]
We argue by contradiction. A sequence of counterexamples with $\delta=1/(i+1)$ is turned into an
admissible system over a setting whose propositions $\alpha$ and $\beta$ record whether $A_i$,
respectively $B_i$, is invertible for $\omega$-almost all $i$. \Cref{thm:seq} gives commuting
approximations of this system, and at one suitable index they contradict the choice of the
counterexample.

Fix a real $\varepsilon>0$ and suppose that no real $\delta>0$ has the property of the theorem for
this $\varepsilon$. Call a pair $A',B'\in M_n(k)$ good for $(A,B)$ if $A'B'=B'A'$,
$\rank(A-A')<\varepsilon n$, $\rank(B-B')<\varepsilon n$, $A'$ is invertible if $A$ is invertible
and $B'$ is invertible if $B$ is invertible.

\emph{Step 1: the counterexamples.} For every $i\in\mathbb N$ the number $\delta=1/(i+1)$ does not
have the property, so there are a field $k_i$, a number $n_i\in\mathbb N$ and
$A_i,B_i\in M_{n_i}(k_i)$ with
\begin{equation}\label{eq:main-cex}
\rank(A_iB_i-B_iA_i)<\frac{n_i}{i+1}
\end{equation}
such that no pair in $M_{n_i}(k_i)$ is good for $(A_i,B_i)$.

\emph{Step 2: $i+1<n_i$ for every $i$.} The strict inequality \eqref{eq:main-cex} gives $n_i>0$. If
$A_iB_i=B_iA_i$, the pair $A_i,B_i$ would be good for $(A_i,B_i)$, contrary to Step 1. Hence
$1\le\rank(A_iB_i-B_iA_i)<n_i/(i+1)$, that is, $i+1<n_i$.

\emph{Step 3: the setting.} By the ultrafilter lemma there is an ultrafilter $\omega$ on
$\mathbb N$ that contains every cofinite subset of $\mathbb N$. Since $n_i>i$, we have
$n_i\to\infty$ along $\omega$. Let $\alpha$ be the proposition that $A_i$ is invertible for
$\omega$-almost all $i$, and $\beta$ the proposition that $B_i$ is invertible for $\omega$-almost
all $i$. The fields $k_i$, the numbers $n_i$, the ultrafilter $\omega$ and the propositions $\alpha$
and $\beta$ form a setting $\Sf$ (\cref{def:setting}).

\emph{Step 4: the system.} Put $X_i=k_i^{n_i}$. By the algebra isomorphism and \cref{lem:matrices},
$\rk[L_{A_i},L_{B_i}]=\rank(A_iB_i-B_iA_i)<n_i/(i+1)$, and since $i\to\infty$ along $\omega$
(\cref{lem:negligible}(a)) the sequence $(\rk[L_{A_i},L_{B_i}])_i$ is negligible. Hence
$S=(X_i,L_{A_i},L_{B_i})$ is a system over $\Sf$.

\emph{Step 5: $S$ is admissible.} If $\alpha$ holds, then $L_{A_i}$ is invertible and
$\dim\ker L_{A_i}=0$ for $\omega$-almost all $i$, so $(\dim\ker L_{A_i})_i$ is negligible.
Symmetrically for $\beta$.

\emph{Step 6: the approximations.} By \cref{thm:seq}, $S$ is approximable, so the set $I_1$ of
indices $i$ at which there is a commuting approximation of $S$ within $(\varepsilon/2)n_i$ belongs to
$\omega$ (\cref{def:approx}).

\emph{Step 7: invertibility.} Let $I_2$ be the set of $i$ such that $\alpha$ holds whenever $A_i$
is invertible. If $\alpha$ holds, then $I_2=\mathbb N\in\omega$. If $\alpha$ fails, the set of $i$
with $A_i$ invertible does not belong to $\omega$, so its complement, which is contained in $I_2$,
does, since $\omega$ is an ultrafilter; hence $I_2\in\omega$. Likewise the set $I_3$ of $i$ such
that $\beta$ holds whenever $B_i$ is invertible belongs to $\omega$.

\emph{Step 8: the contradiction.} The set $I_1\cap I_2\cap I_3$ belongs to $\omega$ and is
therefore nonempty; fix $i$ in it and a commuting approximation
$A',B'\in\Endo(X_i)$ of $S$ at $i$ within $(\varepsilon/2)n_i$. Let $A'',B''\in M_{n_i}(k_i)$ be the matrices with $L_{A''}=A'$ and
$L_{B''}=B'$. By injectivity $A''B''=B''A''$, and by \cref{lem:matrices} and $n_i>0$
\[
\rank(A_i-A'')=\rk(L_{A_i}-A')\le\frac\varepsilon2n_i<\varepsilon n_i,
\]
and symmetrically $\rank(B_i-B'')<\varepsilon n_i$. If $A_i$ is invertible, then $\alpha$ holds
because $i\in I_2$, so $A'$ is invertible by \cref{def:approx}, and hence so is $A''$; likewise for
$B''$ since $i\in I_3$. Thus $A'',B''$ is good for $(A_i,B_i)$, which contradicts Step 1.
\end{proof}

%% file: leanmap.tex
\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:main}] \path{Statements.CommutingPairsRankStable}, \path{commuting_pairs_rank_stable}, \path{R0087}, \path{thm_main_complex}, in \path{B0038/Statements/Main.lean}, \path{B0038/Main.lean}, \path{B0038/Verify.lean}, \path{P0010/Consequences.lean}
\item[\cref{lem:eigenvalue}] \path{exists_diagonal_rank_sub_le_two_mul}, \path{exists_commute_of_simultaneously_diagonalizable}, in \path{P0010/Consequences.lean}
\item[\cref{cor:question}] \path{cor_question}, \path{rank_commutatorElement_sub_one}, in \path{P0010/Consequences.lean}
\item[\cref{cor:z2}] \path{cor_z2_a}, \path{cor_z2_b}, \path{cor_z2_c}, \path{z2_pointwise_uniform}, \path{z2_rank_uniform}, \path{z2_rank_same_size}, \path{z2_gl_uniform}, \path{presentedGroupCommutatorRelatorEquiv}, \path{presentedGroupCommutatorRelatorEquiv_of}, in \path{P0010/Consequences.lean}, \path{P0010/Presentations.lean}
\item[\cref{cor:poly}] \path{cor_poly_a}, \path{cor_poly_b}, \path{poly_rank_uniform}, \path{poly_rank_same_size}, \path{lie_pointwise_uniform}, \path{presentedAlgebraCommutatorRelationEquiv}, \texttt{presentedAlgebraCommutatorRelationEquiv\_mk\_$\iota$}, \path{lieQuotientLieBracketRelationEquiv}, \path{lieQuotientLieBracketRelationEquiv_mkQ_of}, in \path{P0010/Consequences.lean}, \path{P0010/Presentations.lean}
\item[\cref{cor:laurent}] \path{cor_laurent}, \path{laurent_rank_uniform}, \path{laurent_rank_same_size}, \path{presentedAlgebraLaurentRelationsEquiv}, \texttt{presentedAlgebraLaurentRelationsEquiv\_mk\_$\iota$}, in \path{P0010/Consequences.lean}, \path{P0010/Presentations.lean}
\item[\cref{prop:delta}] \path{Statements.AlmostCommutingRankDistance}, \path{R0100}, \path{almostCommutingRankDistance}, \path{shift_commutator_rank}, \path{shift_rank_sum}, \path{partialShift_commutator_rank}, \path{partialShift_rank_sum}, \path{delta_le_of_stable}, \path{prop_delta}, in \path{B0044/Statements/Main.lean}, \path{B0044/Verify.lean}, \path{B0044/Main.lean}, \path{B0044/CyclicShifts.lean}, \path{B0044/PartialShifts.lean}, \path{B0044/StabilityBound.lean}, \path{P0010/Consequences.lean}
\item[\cref{cor:delta}] \path{cor_delta}, \path{delta_le_of_stable}, in \path{P0010/Consequences.lean}, \path{B0044/StabilityBound.lean}
\item[\cref{lem:delta-rank}] \path{rank_add_le}, \path{rank_sub_comm}, \path{rank_mul_sub_mul_le}, \path{rank_pow_sub_pow_le}, \path{rank_le_one_of_eq_mul}, \path{card_le_rank_of_cols}, in \path{B0044/Rank.lean}
\item[\cref{lem:delta-telescope}] \path{rank_commutator_pow_le}, in \path{B0044/Rank.lean}
\item[\cref{lem:delta-cyclic}] \path{shiftMatrix}, \path{perturbedShiftMatrix}, \path{unitVector}, \path{finRotate_val}, \path{mulVec_unitVector}, \path{shiftMatrix_mulVec}, \path{perturbedShiftMatrix_mulVec}, \path{shiftMatrix_pow_mulVec}, \path{perturbedShiftMatrix_pow_mulVec_of_lt}, \path{perturbedShiftMatrix_pow_mulVec}, \path{commutator_pow_mulVec}, \path{commutator_mulVec}, in \path{B0044/CyclicShifts.lean}
\item[\cref{lem:delta-partial}] \path{partialMapMatrix}, \path{partialIterate}, \path{partialMapMatrix_sub_apply}, \path{partialMapMatrix_mul}, \path{partialMapMatrix_pow}, \path{secondShift}, \path{firstShift}, \path{secondShift_eq_some}, \path{firstShift_eq_some}, \path{bind_comm_of_ne_corner}, \path{secondShift_firstShift_corner}, \path{firstShift_secondShift_corner}, \path{partialIterate_firstShift}, \path{partialIterate_secondShift}, in \path{B0044/PartialShifts.lean}
\item[\cref{thm:fixed}] \path{Statements.CommutingApproximation}, \path{Statements.InvertibleCommutingApproximation}, \path{R0109}, \path{R0110}, \path{commutingApproximation}, \path{invertibleCommutingApproximation}, \path{commute_symm_and_rank_le}, \path{rank_eq_finrank_range}, \path{exists_commuting_approximation}, \path{exists_invertible_commuting_approximation}, \path{thm_fixed_a}, \path{thm_fixed_b}, in \path{B0050/Statements/Main.lean}, \path{B0050/Verify.lean}, \path{B0050/Main.lean}, \path{B0050/Approximation.lean}, \path{B0050/Invertible.lean}, \path{P0010/OneSided.lean}
\item[\cref{cor:fixed-bounded}] \path{cor_fixed_bounded}, \path{choose_two_le_choose_three}, in \path{P0010/OneSided.lean}
\item[\cref{lem:fixed-cyclic}] \path{cyclicMap}, \path{cyclicMap_apply}, \path{cyclicSubspace}, \path{mem_cyclicSubspace}, \path{aeval_mem_cyclicSubspace}, \path{mem_cyclicSubspace_self}, \path{aeval_aeval_comm}, \path{aeval_mem_of_mem}, \path{apply_mem_of_mem}, \path{cyclicSubspace_le_of_mem}, \path{pow_apply_mem}, \path{aeval_apply_mem}, \path{cyclicSubspace_le}, \path{map_aeval_of_commute_on}, \path{map_cyclicSubspace}, \path{eq_zero_of_isCoprime}, \path{dvd_of_aeval_eq_zero}, \path{aeval_eq_zero_of_mem}, \path{finrank_cyclicSubspace_le}, \path{finrank_cyclicSubspace_eq}, \path{cyclicSubspace_eq_of_mem}, \path{cyclicSubspace_le_of_not_disjoint}, in \path{B0050/Cyclic.lean}
\item[\cref{def:fixed-decomp}] \path{CyclicDecomposition}, in \path{B0050/Decomposition.lean}
\item[\cref{lem:fixed-decomp}] \path{exists_primary_generators}, \path{exists_cyclicDecomposition}, \path{sum_aeval_single}, \path{aeval_C_mul_apply}, \path{aeval_X_mul_apply}, \path{aeval_dvd_eq_zero}, \path{finrank_biSup_le}, \path{CyclicDecomposition.aeval_gen_eq_zero_iff}, \path{CyclicDecomposition.aeval_gen}, \path{CyclicDecomposition.dvd_of_aeval_eq_zero}, \path{CyclicDecomposition.sum_eq_sum_of}, \path{CyclicDecomposition.lift}, \path{CyclicDecomposition.lift_sum}, \path{CyclicDecomposition.lift_aeval_gen}, \path{CyclicDecomposition.lift_commute}, \path{CyclicDecomposition.eq_zero_of_sum_eq_zero}, \path{CyclicDecomposition.finrank_cyclicSubspace_gen_le}, \path{CyclicDecomposition.finrank_range_le}, \path{CyclicDecomposition.sum_update_sub}, \path{CyclicDecomposition.shear}, \path{CyclicDecomposition.shear_gen_of_ne}, \path{CyclicDecomposition.shear_gen_self}, in \path{B0050/Existence.lean}, \path{B0050/Decomposition.lean}
\item[\cref{lem:fixed-functional}] \path{remainderPairing}, \path{remainderPairing_injective}, \path{exists_eq_remainder_coeff}, \path{dvd_sub_mul_or_dvd_sub_mul}, \path{exists_comp_mul_of_prime_pow}, in \path{B0050/Functional.lean}
\item[\cref{lem:fixed-eliminate}] \path{cyclicSubspace_sub_le}, \path{CyclicDecomposition.coefficient}, \path{CyclicDecomposition.coefficient_apply}, \path{CyclicDecomposition.coefficient_mul_eq_zero}, \path{CyclicDecomposition.exists_eliminate}, \path{CyclicDecomposition.exists_decomposition_ker_list}, \path{CyclicDecomposition.exists_decomposition_le_ker}, \path{exists_kernel_summands}, in \path{B0050/Elimination.lean}, \path{B0050/Approximation.lean}
\item[\cref{lem:fixed-count}] \path{choose_two_mul}, \path{choose_three_mul}, \path{choose_two_add_le}, \path{choose_three_add_le}, \path{sum_range_id_eq_choose}, \path{sum_range_mul_eq_choose}, \path{mul_le_of_superadditive}, \path{sum_le_of_superadditive}, \path{isCoprime_of_monic_of_ne}, \path{sum_natDegree_mul_le}, \path{sum_natDegree_le}, in \path{B0050/Counting.lean}
\item[\cref{lem:fixed-independent}] \path{IndependentModulo}, \path{IndependentModulo.mono}, \path{IndependentModulo.congr}, \path{IndependentModulo.insert_of_disjoint}, \path{IndependentModulo.disjoint_of_insert}, \path{IndependentModulo.finrank_eq}, \path{exists_maximal_independentModulo}, \path{invariant_sup_biSup}, in \path{B0050/Independence.lean}
\item[\cref{lem:fixed-socle}] \path{exists_irreducible_aeval_eq_zero}, \path{socleFiltration}, \path{socleFiltration_invariant}, \path{aeval_prime_aeval_pow}, \path{aeval_pow_mem_socleFiltration}, \path{CyclicDecomposition.socleGen}, \path{CyclicDecomposition.aeval_prime_socleGen}, \path{CyclicDecomposition.socleGen_ne_zero}, \path{CyclicDecomposition.finrank_cyclicSubspace_socleGen}, \path{CyclicDecomposition.cyclicSubspace_socleGen_le}, \path{CyclicDecomposition.socleFiltration_le}, \path{CyclicDecomposition.finrank_socleFiltration_le}, \path{CyclicDecomposition.independentModulo_socleGen}, \path{CyclicDecomposition.independentModulo_bot}, in \path{B0050/Socle.lean}
\item[\cref{lem:fixed-maximal}] \path{CyclicDecomposition.map_aeval_of_le_ker}, \path{CyclicDecomposition.aeval_gen_apply_eq_zero}, \path{CyclicDecomposition.apply_socleGen}, \path{CyclicDecomposition.aeval_prime_apply_socleGen}, \path{CyclicDecomposition.apply_socleGen_ne_zero}, \path{CyclicDecomposition.card_sdiff_le_of_maximal}, in \path{B0050/MaximalFamily.lean}
\item[\cref{lem:fixed-exchange}] \path{CyclicDecomposition.socleImage}, \path{CyclicDecomposition.exists_exchange_step}, \path{CyclicDecomposition.exists_exchange}, \path{CyclicDecomposition.lift_injective}, \path{card_filter_exponent_gt_le}, in \path{B0050/Exchange.lean}, \path{B0050/Invertible.lean}
\item[\cref{prop:fixed-unstable}] \path{Statements.OneSidedRankInstability}, \path{R0111}, \path{oneSidedRankInstability}, \path{not_forall_exists_commute_right}, \path{not_forall_exists_commute_left}, \path{shiftUnipotent}, \path{unipotentShift}, \path{blockCommutator_eq}, \path{blockCommutator_rank}, \path{le_rank_sub_of_commute_shiftUnipotent}, \path{le_rank_sub_of_commute_unipotentShift}, \path{prop_fixed_unstable}, in \path{B0050/Statements/Main.lean}, \path{B0050/Verify.lean}, \path{B0050/Main.lean}, \path{B0050/Counterexample.lean}, \path{P0010/OneSided.lean}
\item[\cref{lem:fixed-rank}] \path{rank_add_le}, \path{rank_neg}, \path{rank_commutator_le}, \path{card_le_rank_of_cols}, \path{rank_le_card_of_cols}, in \path{B0050/Rank.lean}
\item[\cref{lem:fixed-shift}] \path{finRotate_val}, \path{shiftMatrix}, \path{unipotentMatrix}, \path{unitVector}, \path{mulVec_unitVector}, \path{shiftMatrix_mulVec}, \path{shiftMatrix_pow_mulVec}, \path{unipotentMatrix_mulVec}, \path{commutator_pow_mulVec}, \path{commutator_mulVec}, \path{commutator_apply}, \path{le_rank_sub_of_commute}, in \path{B0050/Counterexample.lean}
\item[\cref{cor:fixed-degree}] \path{le_four_mul_choose_minpoly_shiftUnipotent}, \path{shiftUnipotent}, in \path{P0010/OneSided.lean}, \path{B0050/Counterexample.lean}
\item[\cref{cor:regimes}] \path{cor_regimes}, in \path{P0010/OneSided.lean}
\item[\cref{def:rank}] \path{rk}, \path{comm}, in \path{B0038/Linear/Rank.lean}
\item[\cref{lem:rank}] \path{rk_le_finrank_dom}, \path{rk_zero}, \path{rk_add_le}, \path{rk_sub_le}, \path{rk_neg}, \path{rk_sub_comm}, \path{rk_sum_le}, \path{rk_smul_le}, \path{rk_comp_le_left}, \path{rk_comp_le_right}, \path{rk_mul_le_left}, \path{rk_mul_le_right}, \path{eq_zero_of_rk_eq_zero}, \path{rk_smul_eq}, \path{rk_one_eq}, \path{rk_sub_le_rk_sub_add}, in \path{B0038/Linear/Rank.lean}, \path{B0038/Linear/Seed.lean}, \path{B0038/Blocks/Torsion.lean}, \path{B0038/Seq/System.lean}
\item[\cref{lem:kernel}] \path{rk_add_finrank_ker}, \path{finrank_le_inf_add}, \path{finrank_ker_add_le}, \path{finrank_ker_le_add_rk_sub}, \path{finrank_le_map_add_ker}, \path{finrank_map_add_le}, \path{finrank_ker_comp_le}, \path{rk_le_rk_comp_add}, \path{rk_le_of_ker_le}, \path{rk_comp_of_surjective}, \path{rk_le_card_of_basis}, \path{finrank_map_add_finrank_inf_ker}, \path{finrank_inf_eq_comap}, \path{rk_eq_of_ker_eq}, in \path{B0038/Linear/Rank.lean}, \path{B0038/Linear/Defect.lean}
\item[\cref{lem:subspace}] \path{finrank_le_inf_ker_add_rk}, \path{finrank_add_le_of_disjoint}, \path{finrank_le_iInf_ker_add}, \path{finrank_le_iInf_ker_add_univ}, \path{finrank_le_inf_iInf_ker_add}, \path{finrank_map_le_map_add}, in \path{B0038/Seq/Select.lean}, \path{B0038/Algebra/FinAlg.lean}, \path{B0038/Blocks/CurveSeeds.lean}
\item[\cref{lem:commutator}] \path{comm_eq_neg}, \path{rk_comm_symm}, \path{comm_mul_right}, \path{comm_mul_left}, \path{rk_comm_mul_le}, \path{rk_comm_pow_le}, \path{rk_pow_sub_pow_le}, \path{rk_pow_comp_sub_le}, \path{comm_eq_lin}, \path{comm_sum_left}, \path{comm_smul_left}, \path{comm_sub_left}, \path{aeval_mul_self_comm}, \path{comm_aeval_self}, \path{comm_pow_self}, \path{rk_comm_pow_left_le}, \path{rk_comm_le_of_sub}, \path{rk_smul_pow}, \path{rk_pow_le_add}, \path{comm_shear}, in \path{B0038/Linear/Rank.lean}, \path{B0038/Linear/Eval.lean}, \path{B0038/Seq/System.lean}, \path{B0038/Blocks/Thick.lean}, \path{B0038/Blocks/FinAlg.lean}
\item[\cref{def:defect}] \path{defect}, \path{compress}, in \path{B0038/Linear/Defect.lean}
\item[\cref{lem:defect}] \path{mem_ker_defect}, \path{rk_sub_compress}, \path{defect_le_finrank}, \path{defect_add_le}, \path{defect_sub_le}, \path{defect_sum_le}, \path{defect_smul_le}, \path{defect_zero}, \path{defect_one}, \path{defect_mul_le}, \path{defect_pow_le}, \path{defect_shear_le}, in \path{B0038/Linear/Defect.lean}
\item[\cref{lem:defect-commutator}] \path{defect_ker_le}, \path{defect_range_le}, in \path{B0038/Linear/Defect.lean}
\item[\cref{lem:compression}] \path{compress_apply}, \path{compress_add}, \path{compress_sub}, \path{compress_smul}, \path{compress_zero}, \path{compress_one}, \path{compress_sum}, \path{rk_compress_le}, \path{rk_compress_mul_sub_le}, \path{rk_compress_pow_sub_le}, \path{rk_comm_compress_le}, \path{finrank_ker_compress_le}, \path{rk_shear_compress_le}, in \path{B0038/Linear/Defect.lean}
\item[\cref{lem:three}] \path{disjoint_sup_of_disjoint}, \path{isCompl_three}, \path{isCompl_of_isCompl_isCompl}, in \path{B0038/Linear/Glue.lean}, \path{B0038/Seq/System.lean}
\item[\cref{def:blocksum}] \path{glue}, \path{glue_apply}, in \path{B0038/Linear/Glue.lean}
\item[\cref{lem:blocksum}] \path{decomp}, \texttt{proj\textsubscript{1}\_glue}, \texttt{proj\textsubscript{2}\_glue}, \path{projC_glue}, \path{glue_mul}, \path{glue_one}, \path{glue_mul_comm}, \path{isUnit_glue}, in \path{B0038/Linear/Glue.lean}
\item[\cref{lem:blocksum-rank}] \path{rk_three_le}, \path{rk_sub_glue_le}, \path{rk_sub_glue_le_comp}, in \path{B0038/Linear/Glue.lean}, \path{B0038/Blocks/Free.lean}
\item[\cref{lem:invariant-block}] \path{coe_pow_apply_of_intertwine}, \path{block_repair}, in \path{B0038/Blocks/FinAlg.lean}
\item[\cref{def:layer}] \path{layer}, in \path{B0038/Linear/Fitting.lean}
\item[\cref{lem:kernel-powers}] \path{ker_pow_zero}, \path{ker_pow_mono}, \path{finrank_ker_pow_inf_range_pow}, \path{finrank_ker_pow_le}, \path{layer_le_ker}, \path{finrank_layer}, \path{sum_finrank_layer}, in \path{B0038/Linear/Fitting.lean}
\item[\cref{def:eval}] \path{ev2}, \path{BoxLE}, in \path{B0038/Linear/Eval.lean}
\item[\cref{lem:degree-bounds}] \path{BoxLE.mono}, \path{BoxLE.one}, \path{BoxLE.natDegree_lt}, \path{BoxLE.coeff_lt}, \path{natDegree_coeff_mul_le}, \path{BoxLE.mul}, \path{BoxLE.pow}, \path{boxLE_C}, \path{boxLE_shearX}, in \path{B0038/Linear/Eval.lean}, \path{B0038/Seq/Select.lean}, \path{B0038/Algebra/ShearEval.lean}
\item[\cref{lem:eval-identities}] \path{ev2_add}, \path{ev2_zero}, \path{ev2_one}, \path{ev2_sum}, \path{ev2_C}, \path{ev2_X}, \path{ev2_monomial}, \path{ev2_eq_sum}, \path{ev2_mul_eq}, \path{ev2_mul_sub_eq}, \path{ev2_C_mul}, \path{ev2_X_pow}, \path{ev2_C_C_mul}, \path{ev2_mul_monomial}, \path{ev2_mul_right_eq}, \path{ev2_shearX}, \path{ev2_monic_eq}, \path{pow_natDegree_mul_ev2_pow}, in \path{B0038/Linear/Eval.lean}, \path{B0038/Algebra/ShearEval.lean}, \path{B0038/Blocks/Thick.lean}, \path{B0038/Algebra/Resultant.lean}, \path{B0038/Blocks/Curve.lean}, \path{B0038/Blocks/CurveAlg.lean}
\item[\cref{lem:eval-bounds}] \path{sum_le_of_le}, \path{rk_comm_aeval_le}, \path{rk_ev2_mul_sub_le}, \path{rk_ev2_mul_sub_le_swap}, \path{rk_comm_ev2_left_le}, \path{rk_comm_ev2_right_le}, \path{rk_comm_ev2_pow_le}, \path{rk_ev2_sub_ev2_le}, \path{rk_ev2_pow_sub_le}, \path{rk_aeval_sub_aeval_le}, \path{rk_comm_ev2_both_le}, \path{rk_comm_aeval_shear_le}, in \path{B0038/Linear/Eval.lean}, \path{B0038/Seq/Select.lean}, \path{B0038/Seq/Approx.lean}
\item[\cref{lem:eval-compress}] \path{defect_aeval_le}, \path{rk_compress_aeval_sub_le}, \path{finrank_ker_aeval_compress_le}, \path{defect_ev2_le}, \path{rk_compress_ev2_sub_le}, \path{finrank_ker_ev2_compress_le}, \path{rk_ev2_compress_pow_le}, \path{rk_ev2_shear_compress_pow_le}, in \path{B0038/Linear/Eval.lean}, \path{B0038/Seq/Approx.lean}
\item[\cref{lem:kernel-product}] \path{finrank_ker_ev2_mul_ge}, \path{finrank_ker_aeval_mul_ge}, in \path{B0038/Seq/Select.lean}
\item[\cref{lem:injective-perturbation}] \path{aeval_apply_of_eigen}, \path{exists_injective_add_smul}, in \path{B0038/Linear/Seed.lean}
\item[\cref{lem:rank-increase}] \path{rank_jump}, in \path{B0038/Linear/Seed.lean}
\item[\cref{lem:indep}] \path{seedMap}, \path{seedMap_apply}, \path{seedMap_add_smul}, \path{seedMap_zero}, \path{linearIndependent_of_seedMap_injective}, \path{exists_seed_core_finite}, \path{exists_seed_core_infinite}, \path{exists_seed_core}, \path{exists_seed}, in \path{B0038/Linear/Seed.lean}
\item[\cref{lem:indep-many}] \path{linearIndependent_snoc}, \path{exists_seeds}, in \path{B0038/Blocks/Free.lean}
\item[\cref{def:subst}] \path{shear}, \path{unshear}, \path{shear_CX}, \path{shear_X}, \path{shear_C}, \path{unshear_CX}, \path{unshear_X}, in \path{B0038/Algebra/Shear.lean}
\item[\cref{lem:subst}] \path{unshear_comp_shear}, \path{shear_comp_unshear}, \path{unshear_shear}, \path{shearEquiv}, \path{shear_dvd_iff}, \path{irreducible_shear}, \path{shear_monomial}, \path{natDegree_shearX}, \path{monic_shearX}, \path{shear_monomial_lead}, in \path{B0038/Algebra/Shear.lean}
\item[\cref{lem:xdeg}] \path{CoeffDegLE}, \path{CoeffDegLE.mono}, \path{CoeffDegLE.mul}, \path{CoeffDegLE.pow}, \path{CoeffDegLE.add}, \path{CoeffDegLE.sum}, \path{CoeffDegLE.C_C}, \path{CoeffDegLE.X_pow}, \path{coeffDegLE_shearX}, in \path{B0038/Algebra/Shear.lean}
\item[\cref{lem:lead}] \path{shear_lead}, in \path{B0038/Algebra/Shear.lean}
\item[\cref{lem:subst-eval}] \path{rk_ev2_shear_sub_le}, in \path{B0038/Algebra/ShearEval.lean}
\item[\cref{def:nu}] \path{bideg}, in \path{B0038/Algebra/Shear.lean}
\item[\cref{lem:nu}] \path{natDegree_swap_le}, \path{bideg_mul}, \path{bideg_le_of_boxLE}, \path{bideg_pos_of_irreducible}, \path{bideg_eq_zero_iff}, \path{coeff_coeff_swap}, \path{natDegree_coeff_le_swap}, \path{boxLE_bideg}, \path{bideg_eq_zero_of_isUnit}, in \path{B0038/Algebra/Shear.lean}, \path{B0038/Blocks/Torsion.lean}
\item[\cref{lem:divisors}] \path{irreducible_CX}, \path{eq_C_C_mul_of_associated}, \path{eq_smul_X_of_dvd_X}, \path{eq_smul_Y_of_dvd_Y}, in \path{B0038/Algebra/Shear.lean}
\item[\cref{lem:resultant}] \path{resultant_ne_zero_of_irreducible}, \path{not_dvd_of_natDegree_lt}, \path{natDegree_det_le}, \path{natDegree_resultant_le}, in \path{B0038/Algebra/Resultant.lean}
\item[\cref{lem:resultant-kernel}] \path{finrank_ker_inf_le_resultant}, in \path{B0038/Algebra/Resultant.lean}
\item[\cref{def:quotient}] \path{Model}, \path{FinAlg}, \path{bdry}, in \path{B0038/Algebra/Model.lean}, \path{B0038/Algebra/FinAlg.lean}
\item[\cref{lem:quotient-basis}] \path{exists_padicBasis}, \path{nontrivial_adjoinRoot}, \path{exists_modelBasis}, \path{root_mul_root_pow_natDegree_sub_one}, \path{finite_finAlg}, \path{finrank_finAlg}, in \path{B0038/Algebra/Model.lean}, \path{B0038/Algebra/FinAlg.lean}
\item[\cref{lem:units}] \path{bdry_monic_natDegree}, \path{isUnit_mk_bdry}, \path{isUnit_model}, in \path{B0038/Algebra/Model.lean}
\item[\cref{lem:approx-rep}] \texttt{eval\textsubscript{2}\_mul\_eq\_sum}, \texttt{eval\textsubscript{2}\_mul\_sub\_eq}, \texttt{rk\_eval\textsubscript{2}\_mul\_sub\_le}, \texttt{rk\_eval\textsubscript{2}\_pow\_sub\_le}, \path{liftT}, \path{liftT_mk}, \path{liftT_root}, \path{rk_comm_liftT_le}, in \path{B0038/Algebra/FinAlg.lean}
\item[\cref{def:phi}] \path{finAlgBound}, in \path{B0038/Algebra/FinAlg.lean}
\item[\cref{prop:exact-rep}] \path{exists_invariant_rep}, in \path{B0038/Algebra/FinAlg.lean}
\item[\cref{lem:invertible-part}] \path{restrictRep}, \path{restrictRep_apply}, \path{exists_invertible_part}, in \path{B0038/Algebra/FinAlg.lean}
\item[\cref{def:setting}] \path{Setting}, in \path{B0038/Seq/Setting.lean}
\item[\cref{def:negligible}] \path{Setting.Negl}, in \path{B0038/Seq/Setting.lean}
\item[\cref{lem:negligible}] \path{Setting.eventually_ge}, \path{Setting.eventually_pos}, \path{Setting.eventually_le_index}, \path{Setting.Negl.add}, \path{Setting.Negl.add_fun}, \path{Setting.Negl.const_mul}, \path{Setting.Negl.mono}, \path{Setting.Negl.left}, \path{Setting.Negl.right}, \path{Setting.negl_const}, \path{Setting.negl_zero}, in \path{B0038/Seq/Setting.lean}
\item[\cref{lem:limits}] \path{Setting.tendsto_limUnder_of_bounded}, \path{Setting.ratio_mem_Icc}, \path{Setting.tendsto_ratio}, \path{Setting.limUnder_ratio_mem_Icc}, \path{Setting.limUnder_ratio_le}, \path{Setting.add_limUnder_ratio_le}, \path{Setting.le_limUnder_ratio_of_eventually}, \path{Setting.eventually_lt_of_limUnder_ratio_lt}, \path{Setting.eventually_gt_of_lt_limUnder_ratio}, in \path{B0038/Seq/Setting.lean}
\item[\cref{lem:diagonal}] \path{Setting.exists_diagonal}, in \path{B0038/Seq/Setting.lean}
\item[\cref{lem:choice}] \path{Setting.exists_seq_of_not_eventually}, in \path{B0038/Seq/Setting.lean}
\item[\cref{def:polyseq}] \path{Setting.PolySeq}, \path{Setting.PolySeq1}, in \path{B0038/Seq/Setting.lean}
\item[\cref{lem:polyseq}] \path{Setting.PolySeq.mul}, \texttt{Setting.PolySeq.exists\_boxLE\textsubscript{2}}, \path{Setting.PolySeq1.mul}, \texttt{Setting.PolySeq1.exists\_natDegree\_le\textsubscript{2}}, in \path{B0038/Seq/Setting.lean}
\item[\cref{def:system}] \path{System}, in \path{B0038/Seq/System.lean}
\item[\cref{def:admissible}] \path{System.Admissible}, in \path{B0038/Seq/System.lean}
\item[\cref{def:approx}] \path{System.RepairAt}, \path{System.Repairable}, \path{System.FullyRepairable}, in \path{B0038/Seq/System.lean}
\item[\cref{def:kerdens}] \path{System.kerLen}, \path{System.kerLen1}, in \path{B0038/Seq/System.lean}
\item[\cref{lem:kerdens}] \path{System.finrank_le_n}, \path{System.kerLen_mem_Icc}, \path{System.kerLen1_mem_Icc}, \path{System.bddAbove_kerLen}, \path{System.bddAbove_kerLen1}, in \path{B0038/Seq/System.lean}
\item[\cref{lem:approx-basic}] \path{System.RepairAt.mono}, \path{System.Repairable.mono}, \path{System.fullyRepairable_of_forall}, \path{System.fullyRepairable_of_negl_dim}, in \path{B0038/Seq/System.lean}
\item[\cref{def:restrict}] \path{System.restrict}, in \path{B0038/Seq/System.lean}
\item[\cref{lem:restrict}] \path{System.restrict_admissible}, \path{System.restrict_repairAt_iff}, in \path{B0038/Seq/System.lean}
\item[\cref{def:perturb}] \path{System.perturb}, in \path{B0038/Seq/System.lean}
\item[\cref{lem:perturb}] \path{System.perturb_admissible}, \path{System.perturb_repairAt_iff}, \path{System.repairable_of_perturb}, \path{System.fullyRepairable_of_perturb}, in \path{B0038/Seq/System.lean}
\item[\cref{prop:blocksum-approx}] \path{System.repairable_glue}, in \path{B0038/Seq/System.lean}
\item[\cref{def:fitV}] \path{fitV}, in \path{B0038/Seq/Split.lean}
\item[\cref{lem:fitV}] \path{defect_le_of_le_sup}, \path{defect_bot}, \path{defect_range_pow_self}, \path{fitV_le}, \path{fitV_inf}, \path{fitV_sup_eq}, \path{fitV_sup}, \path{disjoint_ker_fitV}, \path{finrank_fitV}, \path{finrank_eq_fitV}, \path{defect_fitV_le}, \path{defect_fitV_self_le}, in \path{B0038/Seq/Split.lean}
\item[\cref{def:powlen}] \path{System.powLen}, in \path{B0038/Seq/Split.lean}
\item[\cref{lem:powlen}] \path{System.powLen_mono}, \path{System.powLen_le_one}, in \path{B0038/Seq/Split.lean}
\item[\cref{lem:split}] \path{System.fitting_split}, in \path{B0038/Seq/Split.lean}
\item[\cref{prop:fitting}] \path{System.fitting_decomp}, in \path{B0038/Seq/Split.lean}
\item[\cref{prop:selection}] \path{System.bivariate_selection}, \path{System.univariate_selection}, in \path{B0038/Seq/Select.lean}
\item[\cref{lem:seq-eval}] \path{System.negl_comm_ev2}, \path{System.negl_comm_aeval_shear}, \path{System.negl_rk_ev2_compress_pow}, \path{System.negl_rk_ev2_shear_compress_pow}, in \path{B0038/Seq/Approx.lean}
\item[\cref{def:free}] \path{freeOp}, \path{freeSeeds}, \path{boxPoly}, in \path{B0038/Blocks/Free.lean}
\item[\cref{lem:free-subspace}] \path{freeOp_apply_of_mem}, \path{rk_freeOp_le}, \path{finrank_le_freeSeeds}, in \path{B0038/Blocks/Free.lean}
\item[\cref{lem:poly-coeffs}] \path{ev2_boxPoly}, \path{coeff_coeff_boxPoly}, \path{boxPoly_ne_zero}, \path{natDegree_boxPoly_le}, \path{natDegree_coeff_boxPoly_le}, \path{boxLE_boxPoly}, in \path{B0038/Blocks/Free.lean}
\item[\cref{lem:rotation}] \path{shiftA}, \path{shiftB}, \path{shiftA_apply}, \path{shiftB_apply}, \path{exists_box_repair}, in \path{B0038/Blocks/Free.lean}
\item[\cref{prop:free-core}] \path{free_level}, in \path{B0038/Blocks/Free.lean}
\item[\cref{prop:free}] \path{System.free_blocks}, in \path{B0038/Blocks/Free.lean}
\item[\cref{prop:finite-core}] \path{finAlg_level}, in \path{B0038/Blocks/FinAlg.lean}
\item[\cref{lem:phi-mono}] \path{finAlgBound_mono}, in \path{B0038/Blocks/FinAlg.lean}
\item[\cref{prop:finite}] \path{System.finAlg_blocks}, in \path{B0038/Blocks/FinAlg.lean}
\item[\cref{def:good}] \path{seedOp1}, \path{seedOp2}, \path{seedOp}, \path{goodSeeds}, \path{seedBound}, in \path{B0038/Blocks/CurveSeeds.lean}
\item[\cref{lem:good}] \path{goodSeeds_le_ker}, \path{goodSeeds_le_iInf}, \path{seed_ev2_pow_eq_zero}, \path{seed_ev2_pow_shift}, \path{seed_u_shift}, \path{rk_seedOp1_le}, \path{rk_seedOp2_le}, \path{finrank_goodSeeds_ge}, \path{seedBound_mono}, in \path{B0038/Blocks/CurveSeeds.lean}, \path{B0038/Blocks/Curve.lean}
\item[\cref{lem:layer-rank}] \path{rank_bound_layer}, in \path{B0038/Blocks/CurveSeeds.lean}
\item[\cref{lem:extend}] \path{linearIndependent_of_castSucc}, \path{TopIndep}, \path{topIndep_extend}, \path{SeedExt}, \path{exists_seed_extension}, in \path{B0038/Blocks/CurveSeeds.lean}
\item[\cref{lem:family}] \path{exists_seedFamily}, in \path{B0038/Blocks/CurveSeeds.lean}
\item[\cref{lem:blocks-indep}] \path{blocks_linearIndependent}, in \path{B0038/Blocks/CurveLevel.lean}
\item[\cref{lem:structure-aux}] \path{ev2_map_algHom}, \texttt{pi\_eval\textsubscript{2}\_apply}, \texttt{model\_eval\textsubscript{2}}, \path{mul_pi_single}, \path{card_filter_le_add}, \path{sum_card_filter_le_eq}, in \path{B0038/Blocks/CurveAlg.lean}, \path{B0038/Blocks/CurveLevel.lean}
\item[\cref{lem:structure}] \path{curve_one_level}, in \path{B0038/Blocks/CurveLevel.lean}
\item[\cref{prop:monic-core}] \path{curve_repair_level}, in \path{B0038/Blocks/Curve.lean}
\item[\cref{prop:monic}] \path{System.curve_blocks}, in \path{B0038/Blocks/Curve.lean}
\item[\cref{lem:degenerate}] \path{System.fullyRepairable_of_pow_negl_A}, \path{System.fullyRepairable_of_pow_negl_B}, in \path{B0038/Blocks/Thick.lean}
\item[\cref{prop:irr-main}] \path{System.thick_blocks_of_not_dvd}, in \path{B0038/Blocks/Thick.lean}
\item[\cref{prop:irr}] \path{System.thick_blocks}, in \path{B0038/Blocks/Thick.lean}
\item[\cref{lem:factor}] \path{rk_ev2_compress_factor_le}, in \path{B0038/Blocks/Torsion.lean}
\item[\cref{lem:const}] \path{System.fullyRepairable_of_const}, in \path{B0038/Blocks/Torsion.lean}
\item[\cref{prop:induction}] \path{System.torsion_of_bideg_le}, in \path{B0038/Blocks/Torsion.lean}
\item[\cref{prop:relation}] \path{System.torsion_blocks}, in \path{B0038/Blocks/Torsion.lean}
\item[\cref{thm:seq}] \path{System.fully_repairable}, in \path{B0038/Main.lean}
\item[\cref{lem:matrices}] \path{rk_toLinAlgEquiv'}, in \path{B0038/Main.lean}
\end{itemize}
\end{small}

%% file: refs.bib
@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{ClareLab}},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository},
  year      = {2026},
  url       = {https://github.com/clareLab/math}
}

@misc{li2026math,
  author    = {Yifeng Li},
  title     = {{yifen9/math}},
  howpublished = {GitHub repository},
  year      = {2026},
  url       = {https://github.com/yifen9/math}
}

@article{Arzhantseva2024OWRQuestions,
  author       = {Arzhantseva, Goulnara},
  title        = {Questions by {G.} {Arzhantseva}},
  journaltitle = {Oberwolfach Reports},
  volume       = {21},
  number       = {2},
  date         = {2024},
  pages        = {1034--1035},
  doi          = {10.4171/OWR/2024/17},
  addendum     = {In: Contributions to the open problem session, Mini-Workshop: Growth and Expansion in Groups,
                  organised by J.~Bajpai and D.~Dona, Report No.~17/2024, pp.~1005--1040},
}

@article{ArzhantsevaPaunescu2015,
  author       = {Arzhantseva, Goulnara and P{\u{a}}unescu, Liviu},
  title        = {Almost commuting permutations are near commuting permutations},
  journaltitle = {Journal of Functional Analysis},
  volume       = {269},
  number       = {3},
  date         = {2015},
  pages        = {745--757},
  doi          = {10.1016/j.jfa.2015.02.013},
  eprint       = {1410.2626},
  eprinttype   = {arxiv},
  eprintclass  = {math.GR},
}

@article{ArzhantsevaPaunescu2017,
  author       = {Arzhantseva, Goulnara and P{\u{a}}unescu, Liviu},
  title        = {Linear sofic groups and algebras},
  journaltitle = {Transactions of the American Mathematical Society},
  volume       = {369},
  number       = {4},
  date         = {2017},
  pages        = {2285--2310},
  doi          = {10.1090/tran/6706},
  eprint       = {1212.6780},
  eprinttype   = {arxiv},
  eprintclass  = {math.GR},
}

@article{ElekGrabowski2021,
  author       = {Elek, G{\'a}bor and Grabowski, {\L}ukasz},
  title        = {Almost commuting matrices with respect to the rank metric},
  journaltitle = {Groups, Geometry, and Dynamics},
  volume       = {15},
  number       = {3},
  date         = {2021},
  pages        = {1059--1083},
  doi          = {10.4171/GGD/623},
  eprint       = {1708.05338},
  eprinttype   = {arxiv},
  eprintclass  = {math.RA},
}

@article{ArzhantsevaCherix2024,
  author       = {Arzhantseva, Goulnara and Cherix, Pierre-Alain},
  title        = {Quantifying metric approximations of discrete groups},
  journaltitle = {Annales de la Facult{\'e} des Sciences de Toulouse. Math{\'e}matiques. S{\'e}rie 6},
  volume       = {33},
  number       = {3},
  date         = {2024},
  pages        = {831--877},
  doi          = {10.5802/afst.1788},
  eprint       = {2008.12954},
  eprinttype   = {arxiv},
  eprintclass  = {math.GR},
}

@article{MallahiKaraiMohammadiYekta2025,
  author       = {Mallahi-Karai, Keivan and Mohammadi Yekta, Maryam},
  title        = {Optimal linear sofic approximations of countable groups},
  journaltitle = {Glasgow Mathematical Journal},
  volume       = {67},
  number       = {2},
  date         = {2025},
  pages        = {245--268},
  doi          = {10.1017/S0017089524000351},
  eprint       = {2112.10111},
  eprinttype   = {arxiv},
  eprintclass  = {math.GR},
  note         = {Page numbers refer to arXiv version~3},
}

@article{BauerBlacharGreenfeld2025,
  author       = {Bauer, Tomer and Blachar, Guy and Greenfeld, Be'eri},
  title        = {Rank-Stability of Polynomial Equations},
  journaltitle = {International Mathematics Research Notices},
  date         = {2025},
  volume       = {2025},
  number       = {13},
  eid          = {rnaf173},
  doi          = {10.1093/imrn/rnaf173},
  eprint       = {2401.04676},
  eprinttype   = {arxiv},
  eprintclass  = {math.RA},
  note         = {Page numbers refer to arXiv version~2},
}

@online{Bachner2026Uniform,
  author      = {Bachner, Benjamin},
  title       = {Uniform rank-metric stability of {Lie} algebras and groups},
  date        = {2026-04-15},
  eprint      = {2408.15614v2},
  eprinttype  = {arxiv},
  eprintclass = {math.GR},
  note        = {Version 2},
}

@online{Bachner2026LinearSofic,
  author      = {Bachner, Benjamin},
  title       = {Linear sofic representations of amenable algebras},
  date        = {2026-05-27},
  eprint      = {2602.05039v3},
  eprinttype  = {arxiv},
  eprintclass = {math.RA},
  note        = {Version 3},
}

@online{WrightC82,
  author       = {Wright, Devin},
  title        = {Let {A,B} be invertible over any field and suppose the minimal polynomial of {A} is a product of distinct irreducibles, possibly inseparable},
  date         = {2026-11-30},
  organization = {Cairn Commons},
  number       = {C-82},
  url          = {https://cairn-commons.com/claims/C-82},
  urldate      = {2026-12-21},
}

@online{SauersML2026,
  author       = {{SauersML}},
  title        = {group-approximation},
  date         = {2026-09-17},
  url          = {https://github.com/SauersML/group-approximation/blob/c77cd01a8ab3cdeb60b02bb96a85a14f44873448/research/z2-commuting-pairs-are-not-bounded-rank-stable.md},
  urldate      = {2026-12-21},
  note         = {GitHub repository, file research/z2-commuting-pairs-are-not-bounded-rank-stable.md at commit c77cd01a8ab3cdeb60b02bb96a85a14f44873448},
}

@article{BresarSemrl1999,
  author       = {Bre{\v{s}}ar, Matej and {\v{S}}emrl, Peter},
  title        = {On locally linearly dependent operators and derivations},
  journaltitle = {Transactions of the American Mathematical Society},
  volume       = {351},
  number       = {3},
  date         = {1999},
  pages        = {1257--1275},
  doi          = {10.1090/S0002-9947-99-02370-3},
}

@article{MeshulamSemrl2002,
  author       = {Meshulam, Roy and {\v{S}}emrl, Peter},
  title        = {Locally linearly dependent operators},
  journaltitle = {Pacific Journal of Mathematics},
  volume       = {203},
  number       = {2},
  date         = {2002},
  pages        = {441--459},
  doi          = {10.2140/pjm.2002.203.441},
}

@article{Rosenthal1969,
  author       = {Rosenthal, Peter},
  title        = {Research Problems: Are Almost Commuting Matrices Near Commuting Matrices?},
  journaltitle = {American Mathematical Monthly},
  volume       = {76},
  number       = {8},
  date         = {1969},
  pages        = {925--926},
  doi          = {10.1080/00029890.1969.12000370},
}

@article{Halmos1976,
  author       = {Halmos, P. R.},
  title        = {Some unsolved problems of unknown depth about operators on {H}ilbert space},
  journaltitle = {Proceedings of the Royal Society of Edinburgh. Section A},
  volume       = {76},
  number       = {1},
  date         = {1976},
  pages        = {67--76},
  doi          = {10.1017/S0308210500019491},
}

@incollection{Lin1997,
  author       = {Lin, Huaxin},
  title        = {Almost commuting selfadjoint matrices and applications},
  booktitle    = {Operator Algebras and Their Applications ({W}aterloo, {ON}, 1994/1995)},
  series       = {Fields Inst. Commun.},
  volume       = {13},
  publisher    = {Amer. Math. Soc.},
  location     = {Providence, RI},
  date         = {1997},
  pages        = {193--233},
  doi          = {10.1090/fic/013/11},
}

@article{Voiculescu1983,
  author       = {Voiculescu, Dan},
  title        = {Asymptotically commuting finite rank unitary operators without commuting approximants},
  journaltitle = {Acta Scientiarum Mathematicarum (Szeged)},
  volume       = {45},
  number       = {1-4},
  date         = {1983},
  pages        = {429--431},
}

@article{Choi1988,
  author       = {Choi, M.-D.},
  title        = {Almost commuting matrices need not be nearly commuting},
  journaltitle = {Proceedings of the American Mathematical Society},
  volume       = {102},
  date         = {1988},
  pages        = {529--533},
  doi          = {10.1090/S0002-9939-1988-0928973-3},
}

@article{Hastings2009,
  author       = {Hastings, M. B.},
  title        = {Making almost commuting matrices commute},
  journaltitle = {Communications in Mathematical Physics},
  volume       = {291},
  number       = {2},
  date         = {2009},
  pages        = {321--345},
  doi          = {10.1007/s00220-009-0877-2},
  eprint       = {0808.2474},
  eprinttype   = {arxiv},
  note         = {Page numbers refer to arXiv version~4},
}

@article{HadwinLi2009,
  author       = {Hadwin, Don and Li, Weihua},
  title        = {A note on approximate liftings},
  journaltitle = {Operators and Matrices},
  volume       = {3},
  number       = {1},
  date         = {2009},
  pages        = {125--143},
  doi          = {10.7153/oam-03-06},
  eprint       = {0804.1387},
  eprinttype   = {arxiv},
}

@article{Ioana2025,
  author       = {Ioana, Adrian},
  title        = {Almost commuting matrices and stability for product groups},
  journaltitle = {Journal of the European Mathematical Society},
  volume       = {27},
  number       = {10},
  date         = {2025},
  pages        = {4027--4068},
  doi          = {10.4171/JEMS/1483},
  eprint       = {2108.09589},
  eprinttype   = {arxiv},
}

@article{ExelLoring1989,
  author       = {Exel, Ruy and Loring, Terry},
  title        = {Almost commuting unitary matrices},
  journaltitle = {Proceedings of the American Mathematical Society},
  volume       = {106},
  number       = {4},
  date         = {1989},
  pages        = {913--915},
  doi          = {10.1090/S0002-9939-1989-0975641-9},
}

@book{Aupetit1991,
  author       = {Aupetit, Bernard},
  title        = {A Primer on Spectral Theory},
  series       = {Universitext},
  publisher    = {Springer-Verlag},
  location     = {New York},
  date         = {1991},
  isbn         = {978-0-387-97390-6},
  doi          = {10.1007/978-1-4612-3048-9},
}

@online{WrightC80,
  author       = {Wright, Devin},
  title        = {Let {A,B} be invertible $n\times n$ matrices over a field and suppose {A} is diagonalizable over that field with $q$ distinct eigenvalues},
  date         = {2026-11-30},
  organization = {Cairn Commons},
  number       = {C-80},
  url          = {https://cairn-commons.com/claims/C-80},
  urldate      = {2026-12-22},
}

@online{GlebskyRivera2008,
  author      = {Glebsky, Lev and Rivera, Luis Manuel},
  title       = {On low rank perturbations of complex matrices and some discrete metric spaces},
  date        = {2008-09-02},
  eprint      = {0802.3874v2},
  eprinttype  = {arxiv},
  eprintclass = {math.FA},
  note        = {Version 2},
}
